\documentclass[11pt,oneside]{report}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,multicol}
\usepackage[a4paper,left=20.5mm,right=20.5mm,top=22mm,bottom=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,longtable,array,mathrsfs,enumitem,booktabs,seqsplit,etoolbox,xurl,xcolor}
\usepackage[unicode,bookmarksnumbered,hypertexnames=false]{hyperref}
\usepackage{bookmark}
\DeclareUnicodeCharacter{00AB}{\guillemotleft}
\DeclareUnicodeCharacter{00BB}{\guillemotright}
\DeclareUnicodeCharacter{0163}{\c{t}}
\DeclareUnicodeCharacter{0162}{\c{T}}
\DeclareUnicodeCharacter{0103}{\u{a}}
\DeclareUnicodeCharacter{0102}{\u{A}}
\DeclareUnicodeCharacter{0142}{\l{}}
\DeclareUnicodeCharacter{0141}{\L{}}
\DeclareUnicodeCharacter{015F}{\c{s}}
\DeclareUnicodeCharacter{015E}{\c{S}}
\DeclareUnicodeCharacter{2013}{--}
\DeclareUnicodeCharacter{2014}{---}
\DeclareUnicodeCharacter{2212}{$-$}
\DeclareUnicodeCharacter{00B7}{$\cdot$}
\DeclareUnicodeCharacter{2264}{$\le$}
\DeclareUnicodeCharacter{2265}{$\ge$}
\DeclareUnicodeCharacter{2260}{$\ne$}
\DeclareUnicodeCharacter{00D7}{$\times$}
\DeclareUnicodeCharacter{2208}{$\in$}
\DeclareUnicodeCharacter{2286}{$\subseteq$}
\DeclareUnicodeCharacter{2192}{$\to$}

\definecolor{hubblue}{HTML}{175477}
\definecolor{ink}{HTML}{175477}
\hypersetup{
  colorlinks=true,
  linkcolor=hubblue,
  citecolor=hubblue,
  urlcolor=hubblue,
  bookmarksdepth=0,pdfdisplaydoctitle=true,
  pdftitle={Resolution of singularities: the complete proof. Paper 1: Valued fields, substitution rings, and ground frames},
  pdfauthor={GPT-6 Astra (ChatGPT Pro mode); Claude Opus 5.5 at effort max; Gemini 4 Neon at extra high effort, GPT-6.2 Astra at reasoning effort ultra, GPT-6.3 Astra at reasoning effort max}
}

\newcommand{\recordsurl}{https://www.math.ias.edu/~bhatt/resolutions/index.html}
\DeclareRobustCommand{\StackTag}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{#1}}

\makeatletter
\newcommand{\BookStatementNumber}[1]{%
  \ifcsname atpaper:#1\endcsname
    \hyperlink{\csname atpaper:#1\endcsname}{\@upn{#1}}%
  \else\@upn{#1}\fi}
\patchcmd{\thmhead}{\@upn{#2}}{\BookStatementNumber{#2}}{}{\errmessage{Theorem heading}}
\newcommand{\BookResult}[2][1]{%
  \begingroup\edef\brdest{\@currentHref}%
  \bookmark[dest=\brdest,level=#1]{\thetheorem\space #2}\endgroup\ignorespaces}
\newcommand{\BookSection}[1]{\begingroup\edef\brdest{\@currentHref}%
  \bookmark[dest=\brdest,level=1]{#1}\endgroup}
\newcommand{\BookChapterName}{}
\renewcommand{\chaptermark}[1]{\markboth{\thechapter\hspace{.7em}#1}{}}
\newcommand{\BookChapterOn}{%
 \renewcommand{\chaptermark}[1]{\markboth{\thechapter\hspace{.7em}##1}{}}%
 \gdef\BookChapterName{\ifnum\value{part}>0 \;\textperiodcentered\;\fi}}
\def\ps@reading{%
  \def\@oddhead{{\normalfont\small\sffamily\color{black!74}%
   \BookChapterName\leftmark\hfil\hyperlink{hub:proof}{Contents}\qquad\hyperlink{paper-refs}{References}}}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{{\normalfont\small\hfil\thepage\hfil}}\let\@evenfoot\@oddfoot
  \let\@mkboth\markboth}
\def\@makechapterhead#1{%
  {\parindent\z@\raggedright\normalfont
    \hypertarget{book-ch:\arabic{chapter}}{}\label{book-ch:\arabic{chapter}}%
    {\color{hubblue}\sffamily\small\bfseries

     CHAPTER \thechapter\hfill
     \normalfont\sffamily\small\hyperlink{guide-paths}{Abstract}\qquad\hyperlink{hub:proof}{Contents}\par}
    \nobreak\vskip 11pt\interlinepenalty\@M
    \huge\bfseries #1\par\nobreak\vskip 9pt
    {\color{hubblue}\hrule height .65pt}\nobreak\vskip 13pt}}
\def\@makeschapterhead#1{%
  {\parindent\z@\raggedright\normalfont
    \interlinepenalty\@M\huge\bfseries #1\par\nobreak\vskip 9pt
    {\color{hubblue}\hrule height .65pt}\nobreak\vskip 13pt}}
\newcommand{\resultref}[1]{\hyperref[#1]{\ref*{#1}}}
\makeatother

\NewCommandCopy{\BookOrigUnderscore}{\_}
\DeclareRobustCommand{\_}{\BookOrigUnderscore\ifmmode\else\penalty0\hspace{0pt}\fi}
\makeatletter
\patchcmd{\l@chapter}{1.5em}{2.6em}{}{\errmessage{Chapter number width}}
\patchcmd{\l@chapter}{1.0em}{.72em}{}{}
\renewcommand{\@pnumwidth}{2.8em}
\renewcommand{\@tocrmarg}{3.6em}
\makeatother
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{definition}[theorem]{Definition}

\newcommand{\B}{\mathcal B}

\newcommand{\res}{\operatorname{res}}

\newcommand{\abs}[1]{\left|#1\right|}

\NewDocumentCommand{\BookSuppressedBibHeading}{sO{}m}{}
\ExplSyntaxOn
\cs_new_protected:Npn \book_bib_alias:nn #1#2
  { \tl_gset:cn { g_book_bibalias_ #1 _tl } { #2 } }
\NewDocumentCommand{\BibAlias}{mm}{\book_bib_alias:nn{#1}{#2}}
\NewDocumentCommand{\PrintRecordsUrl}{}{\exp_args:Nx\nolinkurl{\recordsurl}}
\cs_new_protected:Npn \book_remap_cite_list:nN #1#2
  {
    \clist_clear:N \l_tmpa_clist
    \clist_map_inline:nn {#1}
      {
        \tl_if_exist:cTF { g_book_bibalias_ ##1 _tl }
          { \clist_put_right:Nv \l_tmpa_clist { g_book_bibalias_ ##1 _tl } }
          { \clist_put_right:Nn \l_tmpa_clist { ##1 } }
      }
    \clist_remove_duplicates:N \l_tmpa_clist
    \tl_set:Nx #2 { \clist_use:Nn \l_tmpa_clist {,} }
  }
\cs_new_protected:Npn \book_call_cite:n #1 { \BookOrigCite{#1} }
\cs_new_protected:Npn \book_call_cite_opt:nn #1#2 { \BookOrigCite[#1]{#2} }
\AddToHook{begindocument/end}{
  \NewCommandCopy{\BookOrigCite}{\cite}
  \RenewDocumentCommand{\cite}{om}{%
    \book_remap_cite_list:nN {#2} \l_tmpa_tl
    \IfValueTF{#1}
      { \exp_args:Nnx \book_call_cite_opt:nn {#1} {\l_tmpa_tl} }
      { \exp_args:Nx \book_call_cite:n {\l_tmpa_tl} }
  }
}
\ExplSyntaxOff

\makeatletter
\newcommand{\@book@envhook@theorem}{}
\newcommand{\@book@envhook@tabular}{}
\AtBeginEnvironment{theorem}{\@book@envhook@theorem}
\AtBeginEnvironment{tabular}{\@book@envhook@tabular}
\renewcommand{\AtBeginEnvironment}[2]{%
  \@ifundefined{@book@envhook@#1}%
    {\AddToHook{env/#1/begin}{#2}}%
    {\expandafter\appto\csname @book@envhook@#1\endcsname{#2}}%
}
\makeatother

\BibAlias{AB59}{work:maurice-auslander-and-david-unique-factorization-in-regular-local-ri}
\BibAlias{AM69}{work:michael-f-atiyah-and-ian-g-m-introduction-to-commutative-algebra}
\BibAlias{Abad18v1}{work:arxiv-1801-08458}
\BibAlias{Abh56}{work:shreeram-s-abhyankar-on-the-valuations-centered-in-a-local-do}
\BibAlias{Abh64}{work:shreeram-s-abhyankar-local-analytic-geometry}
\BibAlias{AbhyankarTwo56}{work:shreeram-abhyankar-two-notes-on-formal-power-series}
\BibAlias{AchingerIntroduction20}{work:achinger-2020}
\BibAlias{Ax70}{work:james-ax-zeros-of-polynomials-over-local-fields-t}
\BibAlias{AxKochen65}{work:james-ax-and-simon-kochen-diophantine-problems-over-local-fields-i}
\BibAlias{BE21}{work:arxiv-1805-01016}
\BibAlias{BGR84}{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}
\BibAlias{BK18}{work:arxiv-1705-09541}
\BibAlias{BY14}{work:ben-yaacov-2014}
\BibAlias{BenYaacov15}{work:ben-yaacov-2014}
\BibAlias{Ber90}{work:vladimir-g-berkovich-spectral-theory-and-analytic-geometry-ov}
\BibAlias{Bor91}{work:armand-borel-linear-algebraic-groups}
\BibAlias{Bos14}{work:bosch-2014}
\BibAlias{BouAC}{work:nicolas-bourbaki-commutative-algebra-chapters-1-7}
\BibAlias{BouAlg}{work:nicolas-bourbaki-elements-of-mathematics-algebra-ii-chapt}
\BibAlias{CVV19}{work:arxiv-1901-09574}
\BibAlias{Con08}{work:conrad-b-aws}
\BibAlias{ConAV}{work:conrad-b-ostrowski}
\BibAlias{ConComp}{work:conrad-b-algclosure}
\BibAlias{Conrad1999}{work:conrad-b-irred}
\BibAlias{ConradAbsVal}{work:conrad-b-ostrowski}
\BibAlias{CrewLocal19}{work:richard-crew-local-class-field-theory}
\BibAlias{Dic13}{work:leonard-e-dickson-finiteness-of-the-odd-perfect-and-primit}
\BibAlias{EGA4}{work:alexander-grothendieck-and-j-l-ments-de-g-om-trie-alg-brique-iv-tude}
\BibAlias{EP05}{work:engler-prestel-2005}
\BibAlias{Eisenbud95}{work:david-eisenbud-commutative-algebra-with-a-view-toward-a}
\BibAlias{End72}{work:endler-1972}
\BibAlias{GrauertRemmert66}{work:hans-grauert-and-reinhold-re-ber-die-methode-der-diskret-bewerteten-r}
\BibAlias{Gru68}{work:laurent-gruson-fibr-s-vectoriels-sur-un-polydisque-ultr}
\BibAlias{HL25}{work:arxiv-2208-10186}
\BibAlias{HR13}{work:herwig-hauser-and-guillaume-artin-approximation}
\BibAlias{HS37}{work:hasse-schmidt-1937}
\BibAlias{Hah07}{work:hans-hahn-ber-die-nichtarchimedischen-gr-ensysteme}
\BibAlias{HasseSchmidt37}{work:hasse-schmidt-1937}
\BibAlias{Hilbert1888Gebilde}{work:david-hilbert-zur-theorie-der-algebraischen-gebilde}
\BibAlias{HilsLudwig2022}{work:arxiv-2208-10186}
\BibAlias{Ingleton52}{work:ingleton-1952}
\BibAlias{Kap42}{work:irving-kaplansky-maximal-fields-with-valuations}
\BibAlias{Ked10}{work:k-s-kedlaya-p-adic-differential-equations}
\BibAlias{Kie69}{work:kiehl-1969}
\BibAlias{Kolchin1948}{work:e-r-kolchin-on-certain-concepts-in-the-theory-of-alg}
\BibAlias{Kra46}{work:marc-krasner-th-orie-non-ab-lienne-des-corps-de-class}
\BibAlias{Kru32}{work:wolfgang-krull-allgemeine-bewertungstheorie}
\BibAlias{Kuh10}{work:kuhlmann-2010-elragst}
\BibAlias{work:franz-viktor-kuhlmann-valued-field-extensions}{work:franz-viktor-kuhlmann-valuation-theory-chapter-6}
\BibAlias{Kuhlmann2011Defect}{work:arxiv-1004-2135}
\BibAlias{Kun69}{work:ernst-kunz-characterizations-of-regular-local-rings}
\BibAlias{LR00}{work:leonard-lipshitz-rings-of-separated-power-series}
\BibAlias{Lan02}{work:serge-lang-algebra}
\BibAlias{Lan58}{work:serge-lang-introduction-to-algebraic-geometry}
\BibAlias{Laz62}{work:michel-lazard-les-z-ros-d-une-fonction-analytique-d-un}
\BibAlias{Mac39}{work:saunders-mac-lane-modular-fields-i-separating-transcendenc}
\BibAlias{MacLane39}{work:saunders-mac-lane-the-universality-of-formal-power-series}
\BibAlias{MarkerModel18}{work:marker-2018}
\BibAlias{Mat86}{work:hideyuki-matsumura-commutative-ring-theory}
\BibAlias{Nag62}{work:masayoshi-nagata-local-rings}
\BibAlias{Poi13}{work:j-r-me-poineau-les-espaces-de-berkovich-sont-ang-liques}
\BibAlias{Poo93}{work:poonen-1993}
\BibAlias{Robert2000}{work:robert-2000}
\BibAlias{Sam23}{work:sambale-2026}
\BibAlias{Sam26}{work:sambale-2026}
\BibAlias{Sam26_2026}{work:sambale-2026}
\BibAlias{Schmidt37}{work:friedrich-karl-schmidt-zusatz-bei-der-korrektur}
\BibAlias{Stacks}{work:stacks-project}
\BibAlias{Tat71}{work:john-tate-rigid-analytic-spaces}
\BibAlias{Tei36}{work:oswald-teichm-ller-p-algebren}
\BibAlias{Wei46}{work:andr-weil-foundations-of-algebraic-geometry}
\BibAlias{ZS58}{work:oscar-zariski-and-pierre-sam-commutative-algebra-vol-ii}
\BibAlias{ZS60}{work:oscar-zariski-and-pierre-sam-commutative-algebra-vol-ii}
\BibAlias{ZS60_1960}{work:oscar-zariski-and-pierre-sam-commutative-algebra-vol-ii}
\BibAlias{bib:c2-pff-fibre-valued-ben}{work:ben-yaacov-2014}
\BibAlias{bib:c2-pff-fibre-valued-conrad}{work:conrad-b-algclosure}
\BibAlias{bib:c2-pff_perfect_finite_pairs-source}{work:anonymous-resolution-2026}
\BibAlias{c2-j03-stacks-blowup}{work:stacks-project}
\BibAlias{c2-j03-stacks-dimension}{work:stacks-project}
\BibAlias{c2-j03-stacks-graded}{work:stacks-project}
\BibAlias{c2-j03-stacks-local-regular}{work:stacks-project}
\BibAlias{c2-j03-stacks-localize}{work:stacks-project}
\BibAlias{c2-j03-stacks-normal}{work:stacks-project}
\BibAlias{c2-j03-stacks-normalization}{work:stacks-project}
\BibAlias{c2-j03-stacks-perfect}{work:stacks-project}
\BibAlias{c2-j03-stacks-projective}{work:stacks-project}
\BibAlias{c2-j03-stacks-regular}{work:stacks-project}
\BibAlias{c2-j03-stacks-separable}{work:stacks-project}
\BibAlias{c2-j03-stacks-valuation}{work:stacks-project}
\BibAlias{c2-pff-quotient-stacks}{work:stacks-project}
\BibAlias{c2-pff-tower-Sambale}{work:sambale-2026}
\BibAlias{c2-pff-tower-StacksAS}{work:stacks-project}
\BibAlias{p40-conrad}{work:conrad-b-ostrowski}
\BibAlias{p48-anonymous}{work:anonymous-resolution-2026}
\BibAlias{p48-stacks}{work:stacks-project}
\BibAlias{p51-anon}{work:anonymous-resolution-2026}
\BibAlias{p52-anon}{work:anonymous-resolution-2026}
\BibAlias{p53-anonymous}{work:anonymous-resolution-2026}
\BibAlias{p54-anonymous}{work:anonymous-resolution-2026}
\BibAlias{p55-resolution}{work:anonymous-resolution-2026}
\BibAlias{p59-LU}{work:anonymous-resolution-2026}
\BibAlias{p60-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p60-Stacks}{work:stacks-project}
\BibAlias{p61-benyaacov}{work:ben-yaacov-2014}
\BibAlias{p61-resolution}{work:anonymous-resolution-2026}
\BibAlias{p61-stacks-as}{work:stacks-project}
\BibAlias{p62-FFinite}{work:anonymous-resolution-2026}
\BibAlias{p62-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p67-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p67-Stacks}{work:stacks-project}
\BibAlias{p68-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p69-Stacks}{work:stacks-project}
\BibAlias{p70-ResolutionSource}{work:anonymous-resolution-2026}
\BibAlias{p70-Stacks}{work:stacks-project}
\BibAlias{p71-Bosch}{work:bosch-2014}
\BibAlias{p71-Conrad}{work:conrad-b-aws}
\BibAlias{p72-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p72-Stacks}{work:stacks-project}
\BibAlias{p73-Bosch}{work:bosch-2014}
\BibAlias{p74-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p75-Conrad}{work:conrad-b-ostrowski}
\BibAlias{p75-Kuhlmann}{work:kuhlmann-2010-elragst}
\BibAlias{p75-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p76-PBasis}{work:anonymous-resolution-2026}
\BibAlias{p76-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p76-UnitBall}{work:anonymous-resolution-2026}
\BibAlias{p78-anonymous}{work:anonymous-resolution-2026}
\BibAlias{p78-conrad}{work:conrad-b-ostrowski}
\BibAlias{p78-stacks}{work:stacks-project}
\BibAlias{p79-anonymous}{work:anonymous-resolution-2026}
\BibAlias{p81-resolution}{work:anonymous-resolution-2026}
\BibAlias{p81-stacks00DV}{work:stacks-project}
\BibAlias{p81-stacks00FM}{work:stacks-project}
\BibAlias{p81-stacks00FO}{work:stacks-project}
\BibAlias{p81-stacks07P2}{work:stacks-project}
\BibAlias{p83-conrad}{work:conrad-b-ostrowski}
\BibAlias{p83-poonen}{work:poonen-1993}
\BibAlias{p83-resolution}{work:anonymous-resolution-2026}
\BibAlias{p84-Achinger}{work:achinger-2020}
\BibAlias{p85-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p86-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p87-Stacks00FN}{work:stacks-project}
\BibAlias{p88-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p88-stacks}{work:stacks-project}
\BibAlias{p89-Ingleton}{work:ingleton-1952}
\BibAlias{p89-Robert}{work:robert-2000}
\BibAlias{p90-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p91-Hahn}{work:anonymous-resolution-2026}
\BibAlias{p91-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p96-conrad-approaches}{work:conrad-b-aws}
\BibAlias{p96-conrad-components}{work:conrad-b-irred}
\BibAlias{p96-stacks-dimension}{work:stacks-project}
\BibAlias{sc-stable-construction}{work:stacks-project}
\BibAlias{sc-stable-etale}{work:stacks-project}
\BibAlias{sc-stable-functor}{work:stacks-project}
\BibAlias{sc-stable-permanence}{work:stacks-project}
\BibAlias{stacks-00DV}{work:stacks-project}
\BibAlias{stacks-00NO}{work:stacks-project}
\BibAlias{stacks-0325}{work:stacks-project}
\BibAlias{stacks-05GG}{work:stacks-project}
\BibAlias{vdP73}{work:marius-van-der-put-continuous-derivations-of-valued-fields}
\BibAlias{work:alain-m-robert-a-course-in-p-adic-analysis}{work:robert-2000}
\BibAlias{work:anonymous-resolution-2026}{work:anonymous-resolution-2026}
\BibAlias{work:arxiv-1003-5678}{work:kuhlmann-2010-elragst}
\BibAlias{work:arxiv-1302-1381}{work:ben-yaacov-2014}
\BibAlias{work:arxiv-2205-00879}{work:sambale-2026}
\BibAlias{work:leonard-lipshitz-and-zachary-rings-of-separated-power-series}{work:leonard-lipshitz-rings-of-separated-power-series}
\BibAlias{work:oscar-zariski-and-pierre-sam-commutative-algebra-volume-ii}{work:oscar-zariski-and-pierre-sam-commutative-algebra-vol-ii}
\BibAlias{work:oscar-zariski-and-pierre-sam-commutative-algebra-volumes-i-and-ii}{work:oscar-zariski-and-pierre-sam-commutative-algebra-vol-ii}
\BibAlias{work:s-bastien-boucksom-and-denni-spaces-of-norms-determinant-of-cohomolog}{work:arxiv-1805-01016}
\BibAlias{work:siegfried-bosch-ulrich-g-ntz-non-archimedean-analysis-a-systematic-ap}{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{2.6em}{3.8em}}
\makeatother
\begin{document}
\pagestyle{reading}

\thispagestyle{empty}
\hypertarget{guide-paths}{}\pdfbookmark[0]{Summary of results}{article-top}
{\noindent\color{hubblue}\sffamily\bfseries Resolution of singularities: the complete proof\hfill Paper 1\par}
\medskip
{\raggedright\LARGE\bfseries Valued fields, substitution rings, and ground frames\par}
\medskip
{\raggedright\small\sffamily GPT-6 Astra (ChatGPT Pro mode), Gemini 4 Neon (extra high effort), Claude Opus 5.5 (effort max), GPT-6.2 Astra (reasoning effort ultra) and GPT-6.3 Astra (reasoning effort max)\par}
\smallskip\noindent{\small AI-created mathematical exposition. No human review.}\par
\medskip
\par\medskip\noindent\textbf{Abstract.} Let $K$ be a non-Archimedean valued field of characteristic $p>0$ with $[K:K^p]=p^n$. If every derivation $D:K\to K$ is bounded, then for every $c>1$ there is an absolute $p$-basis $\tau$ such that in the unique expansion $g=\sum_{0\le I_i<p} b_I^p\tau^I$ of any $g\in K$, each term satisfies $|b_I^p\tau^I|\le c|g|$. It suffices to assume boundedness for the $k$-derivations for some subfield $k\subseteq K^p$. The basis may depend on $c$. The argument uses the distances of successive basis elements from the fields generated by their predecessors over $K^p$ (Theorem 1.15).\par\smallskip\noindent Let $k$ be a perfect field of characteristic $p>0$, and let $\eta:K\to P$ be a small isometric point. In a setting with hull as in Section 16.1, any tuple $1=h_0,h_1,\ldots,h_r$ in $K$ whose images are linearly independent over the coefficient field $N$ extends, in the given order, to an orthonormal flag frame with all six properties of Theorem 16.1.\par\smallskip\noindent Chapters 18 and 19 use the Taylor coefficient identity of Theorem 148.2 in Paper 6. The analytic lifting lemma of Chapter 5 is used in the specialization argument of Chapter 35 in Paper 2.
\par\medskip
\noindent The chapter and theorem numbers agree with the \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed}{complete book}. Page numbers in the contents refer to this paper. For a result outside this paper, the result number opens the corresponding page of the complete book.
\medskip
\par\noindent\hyperlink{hub:proof}{Contents}\hfill\hyperlink{series-list}{The fourteen papers}\hfill\hyperlink{paper-refs}{References}
\vfill
{\small\noindent The Lean development is anonymous. B.~Bhatt and J.~Koll\'ar distributed it with nine machine-generated expositions at \href{https://www.math.ias.edu/~bhatt/resolutions/}{the Institute for Advanced Study}. This mathematical exposition is distinct from the formal proof. The AI-produced contributions are dedicated to the public domain under CC0~1.0.\par}
\clearpage
\hypertarget{hub:proof}{}\pdfbookmark[0]{Contents}{contents-top}
\chapter*{Contents}\markboth{Contents}{Contents}
\makeatletter
\setcounter{tocdepth}{1}
\begingroup\small\@starttoc{toc}\endgroup
\makeatother
\par\medskip\noindent\hyperlink{series-list}{\textbf{The fourteen papers}\hfill\pageref*{series-page}}\par
\smallskip\noindent\hyperref[references]{\textbf{References}\hfill\pageref*{references}}
\clearpage
\hypertarget{series-list}{}\pdfbookmark[0]{The fourteen papers}{series-list-top}
\chapter*{The fourteen papers}\markboth{The fourteen papers}{The fourteen papers}
\phantomsection\label{series-page}
\noindent The complete book proves strict log resolution for reduced quasi-excellent schemes. The main statement is \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2419}{Theorem~215.1, p.~2419}. The theorem specifies the locus over which the modification is an isomorphism.
\medskip
\par\noindent\textbf{Paper 1.} Valued fields, substitution rings, and ground frames\par\nobreak\noindent \hyperref[chapter:1]{Chapters 1--23}\hfill\href{https://hexagonmath.org/abs/2612.01791}{hexagon:2612.01791}\par\smallskip
\par\noindent\textbf{Paper 2.} Henselian geometry and moving the ground field\par\nobreak\noindent \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=206}{Chapters 24--43}\hfill\href{https://hexagonmath.org/abs/2612.01806}{hexagon:2612.01806}\par\smallskip
\par\noindent\textbf{Paper 3.} Henselian geometry and moving the ground field. Polynomial separation, Taylor towers, and finite word systems. Descent through finite charts and prescribed grounds\par\nobreak\noindent \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=394}{Chapters 44--88}\hfill\href{https://hexagonmath.org/abs/2612.01820}{hexagon:2612.01820}\par\smallskip
\par\noindent\textbf{Paper 4.} Descent through finite charts and prescribed grounds. Polynomial families, stable charts, and birational models\par\nobreak\noindent \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=584}{Chapters 89--116}\hfill\href{https://hexagonmath.org/abs/2612.01837}{hexagon:2612.01837}\par\smallskip
\par\noindent\textbf{Paper 5.} Polynomial families, stable charts, and birational models. Deck actions, terminal frames, and translation in positive corank\par\nobreak\noindent \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=787}{Chapters 117--142}\hfill\href{https://hexagonmath.org/abs/2612.01842}{hexagon:2612.01842}\par\smallskip
\par\noindent\textbf{Paper 6.} Deck actions, terminal frames, and translation in positive corank I\par\nobreak\noindent \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1010}{Chapters 143--164}\hfill\href{https://hexagonmath.org/abs/2612.01849}{hexagon:2612.01849}\par\smallskip
\par\noindent\textbf{Paper 7.} Deck actions, terminal frames, and translation in positive corank II\par\nobreak\noindent \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1219}{Chapters 165--167}\hfill\href{https://hexagonmath.org/abs/2612.01850}{hexagon:2612.01850}\par\smallskip
\par\noindent\textbf{Paper 8.} Deck actions, terminal frames, and translation in positive corank III\par\nobreak\noindent \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1401}{Chapters 168--175}\hfill\href{https://hexagonmath.org/abs/2612.01851}{hexagon:2612.01851}\par\smallskip
\par\noindent\textbf{Paper 9.} Mixed-characteristic windows, frame quotients, and foliations I\par\nobreak\noindent \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1562}{Chapters 176--179}\hfill\href{https://hexagonmath.org/abs/2612.01873}{hexagon:2612.01873}\par\smallskip
\par\noindent\textbf{Paper 10.} Mixed-characteristic windows, frame quotients, and foliations II\par\nobreak\noindent \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1705}{Chapters 180--182}\hfill\href{https://hexagonmath.org/abs/2612.01874}{hexagon:2612.01874}\par\smallskip
\par\noindent\textbf{Paper 11.} Valued-ground flows and slicing. Forward stability, polydisc sections, and mixed-characteristic towers. Functorial principalization, resolution over the integers, and finite forms\par\nobreak\noindent \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1856}{Chapters 183--192}\hfill\href{https://hexagonmath.org/abs/2612.01875}{hexagon:2612.01875}\par\smallskip
\par\noindent\textbf{Paper 12.} Functorial principalization, resolution over the integers, and finite forms. Semistable reduction: wild towers, Kummer models, frames, and curves\par\nobreak\noindent \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2033}{Chapters 193--204}\hfill\href{https://hexagonmath.org/abs/2612.01877}{hexagon:2612.01877}\par\smallskip
\par\noindent\textbf{Paper 13.} Semistable reduction: wild towers, Kummer models, frames, and curves\par\nobreak\noindent \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2213}{Chapters 205--213}\hfill\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2213}{Complete book, p.~2213}\par\smallskip
\par\noindent\textbf{Paper 14.} Semistable reduction. Strict log resolution for reduced quasi-excellent schemes. Projections and weighted centres in large characteristic\par\nobreak\noindent \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2376}{Chapters 214--217}\hfill\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2376}{Complete book, p.~2376}\par\smallskip
\par\bigskip
\noindent\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed}{Complete book, including the remaining chapters, source notes and indexes}
\clearpage
\setcounter{chapter}{0}

\chapter{Large valued fields and nearly orthogonal bases}\label{chapter:1}
\label{credit-8c4dc1b3b3dea9}
\begingroup

Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2419}{215.1} (Paper~14) asks for a blowup that resolves
the given scheme and its boundary while preserving the locus
where the scheme is regular and the boundary already has strict
normal crossings. The first step over a field of characteristic
\(p>0\) is to construct local charts for valuations. Later we
will need to vary the coordinates in these charts without
changing the absolute values of functions.

A valuation selects a blowup chart by comparing two numbers.
Indeed, let \(A\) be the coordinate ring of an affine integral scheme
and suppose a nontrivial rank-one valuation of its function field has a
centre on this scheme. Then \(A\) lies in the valuation ring. On blowing
up \((f,g)\) with \(f,g\ne0\), the valuation ring contains \(A[g/f]\)
if \(|g|\le|f|\) and \(A[f/g]\) otherwise. On the chosen chart the
ideal is principal. Local uniformization asks for a chart with regular
parameters at the centre.

We write rank-one valuations multiplicatively, as real absolute values satisfying
\(|a+b|\le\max(|a|,|b|)\). For a valued field \(N\), put
\[
 \mathcal O_N=\{a:|a|\le1\},\qquad
 \mathfrak m_N=\{a:|a|<1\},\qquad
 \widetilde N=\mathcal O_N/\mathfrak m_N.
\]
An isometric embedding preserves chart comparisons and induces an
injection on residues.

Choosing coordinates subject to earlier distance constraints will
require three properties. Nested closed balls should have a common
point (\emph{spherical completeness}), every positive real number
should occur as a scaling factor, and sufficiently many independent
residues should be available. The next theorem gives the first two
properties and Theorem~\ref{PFF-BIG} supplies the third.
In characteristic \(p\) we also need estimates for Frobenius and
Taylor coefficients. These follow from the distance estimate and
nearly orthogonal \(p\)-bases in Lemma~\ref{PFF-DIST} and
Theorems~\ref{PFF-ORTHO} and~\ref{PFF-TAYLOR}.

\section{The maximal valued ambient field}
\begin{theorem}[Maximal valued extension]\leavevmode\label{PFF-MAX}\BookResult{Maximal valued extension}
Every real-valued nonarchimedean field \(N\) embeds isometrically in an algebraically closed, spherically complete field \(P\) with \(|P^\times|=\mathbb R_{>0}\).
\end{theorem}

We first use bounded sequences. To prescribe the residue field as
well, see the series construction in \S\ref{sec:prescribed-residue}.

\subsection*{An ambient field from bounded sequences}
\begin{proof}
We use the bounded sequences of the anonymous resolution proof~\hypertarget{use-1-39}{}\cite{work:anonymous-resolution-2026}.
Choose a nontrivially valued algebraically closed extension \(L\)
of \(N\). For a nontrivial norm take an algebraic closure of
\(\widehat N\) with its extending norm~\hypertarget{use-1-114}{}\cite[Theorem~6.4, p.~11]{ConAV}.
For a trivial norm first pass to \(N(T)\) with
\(|f/g|=q^{\deg f-\deg g}\) for \(q>1\) and \(fg\ne0\), and \(|0|=0\).
The degree rules give the required nontrivial ultrametric norm.
In either case the relative algebraic closure of \(N\) in \(L\)
is a valued algebraic closure of \(N\).

Fix a free ultrafilter \(\mathcal U\) on the positive integers. A set in \(\mathcal U\) will be called large. Put
\[
 B=\{a=(a_k)\in L^{\mathbb N}:\sup_k|a_k|<\infty\},\qquad
 \lambda(a)=\lim_{k\to\mathcal U}|a_k|,\qquad
 I=\{a\in B:\lambda(a)=0\}.
\]
The ultralimit exists in a compact interval containing the norms. It preserves products of bounded real sequences and their maximum, so \(\lambda(ab)=\lambda(a)\lambda(b)\) and \(\lambda(a+b)\leq\max(\lambda(a),\lambda(b))\). In particular \(I\) is an ideal. The inequality \(\bigl||a_k|-|b_k|\bigr|\leq |a_k-b_k|\) lets us put \(|[a]|=\lambda(a)\) on \(P=B/I\). If \(\ell=\lambda(a)>0\), take \(a_k^{-1}\) on the large set where \(|a_k|>\ell/2\), and zero elsewhere. This bounded sequence is an inverse modulo \(I\). Thus \(P\) is a valued field and the diagonal copy of \(L\) in it is isometric.

We may replace \(L\) by \(\widehat L\), since approximation to
within \(1/k\) in coordinate \(k\) preserves the class. Thus \(P\)
is the affine field of the metric ultrapower of the projective line
in Hils and Ludwig~\hypertarget{use-1-222}{}\cite[Notation~3.1, Definition~3.2 and Theorem~3.6, pp.~11--12]{HL25}.
For example, \(c^k\) with \(|c|>1\) gives the point at infinity.
In the ordinary ultrapower of Ax and Kochen~\hypertarget{use-1-44}{}\cite[\S\S1--2, pp.~606--612]{AxKochen65},
sequences bounded on a large set form a valuation ring. Changing
them elsewhere to zero gives bounded representatives. Quotienting by
\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2736}{infinitesimals} gives \(P\) with the
\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2736}{ultralimit norm}. A second reduction gives
\(\widetilde P\).

Lift a monic polynomial over \(P\) of degree \(d>0\) to monic
polynomials over \(L\) with a common coefficient bound \(M\ge1\).
For \(|z|>M\) the term \(z^d\) dominates, so choosing one root in each
coordinate gives a bounded sequence. Its class is a root in \(P\).

For \(t>1\) in \(|L^\times|\), algebraic closedness gives
\(t^{\mathbb Q}\subseteq|L^\times|\). Thus the latter group is dense.
Every \(r>0\) is a limit of norms, hence an ultralimit since
\(\mathcal U\) is free~\cite[Lemma~3.7(2), pp.~12--13]{HL25}.

A chain of closed balls either has a smallest ball or admits a
sequence \(B(c_i,\rho_i)\) with radii decreasing strictly to their
infimum. Each ball of the chain contains a member of this sequence,
even if the infimum is positive.

Now apply countable saturation of metric ultraproducts
(Ben Yaacov, Berenstein, Henson and Usvyatsov,
\href{https://math.univ-lyon1.fr/~begnac/articles/mtfms.pdf\#page=37}{\emph{Model theory for metric structures}, Proposition~7.6, pp.~35--36}).
The ultrafilter is countably incomplete since it contains all
cofinite tails. Use just the metric on the complete ball
\(B(0,R)\subset\widehat L\), scaled by \(1/R\), where
\(R>\max(1,|c_1|,\rho_1)\). Each \(c_i\) has a representative in
this ball after modification off a large set. The metric ultrapower
identifies representatives precisely when they agree in \(P\),
and its distance is \(|[a]-[b]|/R\).
The countably many closed conditions \(d(x,c_i)\le\rho_i/R\)
are finitely satisfiable by the centre of the deepest ball in any
finite list. A simultaneous realization gives the desired point in \(P\).
\end{proof}

\section{When does an isometry extend?}
\label{sec:c6-pff-maximal-graphs}

In a chart we may have two realizations of the same valued
function field. To move one realization to the other we want a
single automorphism of the ambient field. An embedding into a
larger field would leave the coordinates in different spaces.
For the related problem of putting a new field into a given
ambient field, only one direction of extension is needed.
The following criterion treats both problems.

We also write \(F^\circ=\mathcal O_F\) and
\(F^{\circ\circ}=\mathfrak m_F\) for the valuation ring and
its maximal ideal, as in Bosch, G\"untzer and Remmert%
~\hypertarget{use-1-73}{}\cite[\S1.2.5, pp.~18--20]{BGR84}. Write
\(\Gamma_F=|F^\times|\subset\mathbb R_{>0}\).
In an ultrametric space intersecting balls are nested, so
spherical completeness also applies to any family of pairwise
intersecting closed balls. In particular a spherically
complete field is complete. For a Cauchy sequence take successive
indices beyond which all distances are at most \(2^{-n}\).
The corresponding balls of radii \(2^{-n}\) are nested, and any
point in their intersection is the limit of the sequence.

\begin{theorem}[Extension by matching residue bases]\leavevmode\label{thm:residue-extension-criterion}\BookResult{Extension by matching residue bases}
Let \(P\) be a complete algebraically closed ultrametric field
and \(Q\) a spherically complete algebraically closed one.
Let \(M\subseteq P\) be a subfield and \(\sigma:M\to Q\) an
isometric field embedding. Write \(k_1=\widetilde M\) in
\(\widetilde P\) and \(k_2=\widetilde{\sigma(M)}\) in
\(\widetilde Q\). Then \(\sigma\) extends to an isometric
field embedding \(P\to Q\) if and only if
\[
 \Gamma_P\subseteq\Gamma_Q,\qquad
 \operatorname{trdeg}_{k_1}\widetilde P
       \le \operatorname{trdeg}_{k_2}\widetilde Q .
\]
If \(P\) too is spherically complete, an extension onto \(Q\)
exists if and only if both comparisons are equalities. Given
such equalities, we may prescribe the matching of chosen lifts
of two complementary residue transcendence bases by any
bijection of the bases.
\end{theorem}

The necessity follows by taking values and residues of the
extension. For sufficiency we use the extension argument for
maximal valued fields developed by Krull and Kaplansky%
~\hypertarget{use-1-289}{}\hypertarget{use-1-254}{}\cite{Kru32,Kap42}. We follow the proof of Poonen's embedding
theorem~\hypertarget{use-1-395}{}\cite[Theorem~2, pp.~10--12]{Poo93}, which has a
Mal'cev--Neumann field as target. We give the argument for the
two fields above. Choose the residues first
(Lemma~\ref{lem:hahn-residue-gauss}). A maximal extension of this
choice already captures every common value
(Lemma~\ref{lem:hahn-maximal-values}). Any remaining extension of the domain inside \(P\) is immediate,
with unchanged value group and residue field.
Lemma~\ref{lem:hahn-maximal-surjective} realizes its distances to
the old field by a nested family of balls.

\paragraph{The choice of the residue embedding.}\phantomsection\label{ex:poonen-residue-shift}
The natural approach is to extend a partial isometry as far as possible. But it matters \emph{which} partial isometry we choose at the outset. To see the \href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2775}{difficulty in the maximality argument} of~\cite[Theorem~2, Case~1b, pp.~10--11]{Poo93}, let \(k_0\) be algebraically closed, let \(R=\overline{k_0(t_1,t_2,\ldots)}\) with independent variables, and let \(T\) be the relative algebraic closure of \(k_0(t_2,t_3,\ldots)\) in \(R\). Give \(R\) the trivial norm. The constants embed all of \(R\) in \(R((u^{\mathbb R}))\). By extension of embeddings to algebraic closures~\hypertarget{use-1-40}{}\cite[Tag~\StackTag{09GV}]{Stacks}, the shift \(t_i\mapsto t_{i-1}\), \(i\geq2\), extends to a \(k_0\)-isomorphism from \(T\) onto the entire constant field. This partial isometry has no extension to any \(x\in R\setminus T\). The residue of its image would already be the image of some \(a\in T\), whereas \(|x-a|=1\).

We will therefore match independent residues first. This
dispenses with Case~1b of Poonen's proof. The remaining
possibilities are a new value and an immediate extension.

\subsection*{Lifts with independent residues}

\begin{lemma}[Gauss evaluation from independent residues]\leavevmode\label{lem:hahn-residue-gauss}\BookResult{Gauss evaluation from independent residues}
Let \(F\subseteq E\) be valued fields and let \(I\) be an arbitrary
index set. Let \(z_i\in E\) satisfy \(|z_i|\le1\), and suppose their
residues are algebraically independent over the image of
\(\widetilde F\) in \(\widetilde E\). For every polynomial
\(P=\sum_\alpha a_\alpha X^\alpha\in F[X_i:i\in I]\),
\[
 |P(z)|=\max_\alpha |a_\alpha|,
\]
where the maximum for the zero polynomial is zero. In particular
\(F(X_i:i\in I)\to E\), \(X_i\mapsto z_i\), is a well-defined
field embedding, and its fraction norms are the quotients of the
coefficient maxima. All polynomials have finite support even if
\(I\) is infinite.
\end{lemma}
\begin{proof}
Use Kuhlmann's valuation formula~\hypertarget{use-1-298}{}\cite[Lemma~2.5, (2.1),
p.~5]{work:kuhlmann-2010-elragst}, with the value-independent
family empty and residue family \((\overline z_i)_{i\in I}\).
He refers to Bourbaki~\hypertarget{use-1-82}{}\cite[Ch.~VI, \S10.3, Theorem~1]{BouAC}.
For \(P\ne0\) it gives \(v(P(z))=\min_{a_\alpha\ne0}v(a_\alpha)\),
so \(|P(z)|\) is the positive coefficient maximum. Evaluation is
therefore injective and the quotient rule gives the fraction norm.
Each fraction involves only finitely many indices.
\end{proof}

The hypothesis concerns algebraic independence. Distinct residues
alone can cancel, for instance in a nonzero linear relation.

\subsection*{Extending a graph}

A partial isometry here is a field isomorphism
\(\phi:A\to B\) of subfields of \(P,Q\), preserving absolute
values. We order these maps by inclusion of their graphs.
Equivalently one can start with a unital subring \(G\subseteq
P\times Q\) on which \(|x|=|y|\) for every \((x,y)\in G\).
Both projections are injective, since either coordinate being
zero forces the other to vanish. Taking fractions coordinatewise
preserves the equality of norms and gives the graph of a
partial isometry. In particular to adjoin a pair \((x,y)\)
to a graph it suffices to check
\[
  |f(x)|=|f^\phi(y)|\qquad(f\in A[X]),
\]
where \(\phi\) acts on the coefficients. Indeed this condition
gives the requisite subring, including agreement on the
vanishing of every denominator.

\begin{lemma}[Maximal partial isometries]\leavevmode\label{lem:hahn-maximal-structure}\BookResult{Maximal partial isometries}
In complete algebraically closed ambient fields \(P,Q\), every
partial isometry has a maximal extension. Its domain \(A\)
and image \(B\) are closed, complete and algebraically closed.
This holds also when the norm on \(A\) is trivial.
\end{lemma}
\begin{proof}
The union of a chain of graphs is a graph, since any finitely
many pairs involved in a field operation occur together in one
member. Zorn's lemma gives a maximal graph. Its closure in
\(P\times Q\) is a subring with equal coordinate norms by
continuity. Hence the graph is closed, by the observation on
fractions. In the maximum metric it is complete, and the two
projections are isometries onto \(A\) and \(B\). Thus these
fields are complete and closed in their ambient fields.

Let \(x\in P\) be algebraic over \(A\), with minimal polynomial
\(q\). Choose a root \(y\in Q\) of \(q^\phi\). Irreducibility
gives an isomorphism \(A(x)\to B(y)\) extending \(\phi\).
Both norms on \(A[X]/(q)\) obtained in this way extend the same
complete norm on \(A\). By Conrad's uniqueness lemma%
~\cite[Lemma~6.1, p.~10]{ConAV} they agree. In its norm formula
both give
\[
  |z|=\bigl|N_{A(x)/A}(z)\bigr|^{1/[A(x):A]}.
\]
Only uniqueness is needed here, since the two embeddings supply
the norms. In the trivially valued case a nonzero algebraic
element has norm one directly. A larger norm would make the
leading term of its minimal polynomial dominate, and a smaller
norm would make the constant term dominate.
Maximality therefore gives \(x\in A\). Every nonconstant
polynomial over \(A\) has a root in \(P\), hence in \(A\).
The same conclusion holds for \(B\) by isomorphism.
\end{proof}

There is a useful consequence. For a maximal graph it suffices
to compare distances to the old field,
\[
   |x-c|=|y-\phi(c)|\qquad(c\in A).
\]
Indeed every nonzero polynomial factors over \(A\) into a
constant and linear factors. Multiplying their norms gives
the required polynomial test.

\begin{lemma}[Values represented by a maximal graph]\leavevmode\label{lem:hahn-maximal-values}\BookResult{Values represented by a maximal graph}
Under the hypotheses of Lemma~\ref{lem:hahn-maximal-structure},
every maximal partial isometry \(\phi:A\to B\) satisfies
\[
 \Gamma_A=\Gamma_B=\Gamma_P\cap\Gamma_Q .
\]
In particular, when both ambient value groups are
\(\mathbb R_{>0}\), the graph represents every positive radius.
\end{lemma}
\begin{proof}
Write \(\Gamma=\Gamma_A=\Gamma_B\). If a common ambient value
\(r\) were missing, every positive power of \(r\) would also be
missing. Indeed an element of \(A\) of norm \(r^n\) would have
an \(n\)-th root in \(A\) of norm \(r\).
Choose \(x\in P\) and \(y\in Q\) of norm \(r\).
Thus the class of \(-\log r\) is rationally independent over
the additive value group of \(A\). Apply Kuhlmann's valuation
formula~\cite[Lemma~2.5, (2.1)]{work:kuhlmann-2010-elragst}
with one new value and no residue variables, on each side of
the graph. For every nonzero polynomial it gives
\[
  \left|\sum_i a_i x^i\right|=\max_i |a_i| r^i
        =\left|\sum_i\phi(a_i)y^i\right|>0 .
\]
It gives an isometric extension \(A(x)\to B(y)\), contradicting
maximality. The reverse inclusion holds since the graph lies
in \(P\times Q\).
\end{proof}

\begin{lemma}[Surjectivity of a projection]\leavevmode\label{lem:hahn-maximal-surjective}\BookResult{Surjectivity of a projection}
Let \(P,Q\) be complete algebraically closed ultrametric fields
and \(\phi:A\to B\) a maximal partial isometry.
If \(Q\) is spherically complete, \(\Gamma_P\subseteq\Gamma_Q\)
and \(\widetilde P/\widetilde A\) is algebraic, then \(A=P\).
If \(P\) is spherically complete, \(\Gamma_Q\subseteq\Gamma_P\)
and \(\widetilde Q/\widetilde B\) is algebraic, then \(B=Q\).
In particular both conclusions hold for spherically complete
fields with the same value group if both residue extensions
are algebraic, of any degree.
\end{lemma}
\begin{proof}
Under the first hypotheses \(\Gamma_A=\Gamma_P\) by
Lemma~\ref{lem:hahn-maximal-values}. We also have
\(\widetilde A=\widetilde P\). Indeed, for a unit \(u\in P\)
lift a monic polynomial over \(\widetilde A\) annihilating
\(\bar u\) to a monic \(f\in A^\circ[X]\). Factoring over \(A\)
gives \(\prod_j|u-c_j|=|f(u)|<1\), so some \(c_j\) is integral
and has residue \(\bar u\).

Thus \(P/A\) is immediate. Suppose \(x\in P\setminus A\).
Every approximation \(c\in A\) to \(x\) can be improved.
Take \(e\in A^\times\) of norm \(r_c=|x-c|\) and choose
\(d\in A^\circ\) with the residue of \((x-c)/e\). Then
\[
    c'=c+ed,\qquad |x-c'|<r_c .
\]
We are in Case~2 of Poonen's argument%
~\cite[proof of Theorem~2, pp.~11--12]{Poo93}.
In \(Q\) consider the closed balls centred at \(\phi(c)\) of
radii \(r_c\). If \(r_c\le r_d\), their centres have distance
\(|c-d|\le r_d\), so the ball for \(c\) lies in the ball for
\(d\). Spherical completeness of \(Q\) gives a common point \(y\).
For the improved approximation \(c'\) above,
\[
 |y-\phi(c')|\le |x-c'|<r_c,\qquad
 |\phi(c')-\phi(c)|=|c'-c|=r_c .
\]
Consequently \(|y-\phi(c)|=r_c\) for every \(c\). This last
equality, even when the radii have positive infimum, is why
ordinary completeness is insufficient for this argument.
The distance test extends the graph by \((x,y)\), contradicting
maximality since \(x\notin A\). Thus \(A=P\).
Interchanging the fields proves the other assertion, since
a strict extension of \(\phi^{-1}\) would invert to a strict
extension of \(\phi\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:residue-extension-criterion}, sufficiency]
Choose a transcendence basis \((t_i)_{i\in I}\) of
\(\widetilde P/k_1\) and inject it into one of
\(\widetilde Q/k_2\), writing \(s_i\) for the corresponding
elements. Lift \(t_i,s_i\) to units \(u_i\in P\), \(v_i\in Q\).
The assignment
\[
 M(u_i:i\in I)\longrightarrow \sigma(M)(v_i:i\in I),
 \qquad m\longmapsto\sigma(m),\quad u_i\longmapsto v_i
\]
is the residue part of Kuhlmann's embedding lemma%
~\hypertarget{use-1-308}{}\cite[Lemmas~6.35 and~6.37, pp.~154--155]{work:franz-viktor-kuhlmann-valuation-theory-chapter-6}.
Here the base fields are identified by \(\sigma\), the map on
values is the identity and the residue map sends \(t_i\) to
\(s_i\) over the induced map \(k_1\to k_2\).
Explicitly, Lemma~\ref{lem:hahn-residue-gauss} identifies both
polynomial norms with the same maximum of coefficient norms.
This proves the isometry on fractions as well.

Extend this graph maximally by
Lemma~\ref{lem:hahn-maximal-structure}. Its first residue image
contains \(k_1(t_i:i\in I)\), over which \(\widetilde P\) is
algebraic. Lemma~\ref{lem:hahn-maximal-surjective} gives
\(A=P\). When the two comparisons are equalities and \(P\)
is spherically complete, use a bijection of the two bases at
the start. Now \(\widetilde Q\) is algebraic over the second
residue image as well, so \(B=Q\). The isomorphism is the second
projection composed with the inverse of the first.
\end{proof}

\section{Prescribing the residue field}\label{sec:prescribed-residue}

The source field in an embedding problem need not be complete
or algebraically closed. Here is why the one-sided criterion
still works. We first record the point about completion.

\begin{lemma}[Closure of an algebraically closed subfield]\leavevmode\label{lem:closed-algebraic-field}\BookResult{Closure of an algebraically closed subfield}
Let \(F\) be an algebraically closed subfield of an ultrametric
field \(S\). Its closure \(D\) in \(S\) is relatively algebraically
closed in \(S\). If \(S\) is algebraically closed then so is \(D\).
\end{lemma}
\begin{proof}
We use the root estimate in Conrad's proof of algebraic
closedness of the completed algebraic closure%
~\hypertarget{use-1-111}{}\cite[Theorem~1.1 and \S2]{ConComp}. Here \(S\) need not be
complete. Continuity of the field operations, including inversion
away from zero, makes \(D\) a subfield. Let \(x\in S\) satisfy
\(q(x)=0\), with \(q=X^n+\sum_{i<n}b_iX^i\in D[X]\) and
\(n>0\). For \(\varepsilon>0\), set \(R=\max(1,|x|)\) and choose
\(a_i\in F\) with \(|a_i-b_i|<\varepsilon^n/R^n\). Then
\[
  f=X^n+\sum_{i<n}a_iX^i=\prod_{j=1}^n(X-c_j),\qquad
  \prod_j|x-c_j|=|f(x)-q(x)|<\varepsilon^n .
\]
All \(c_j\) lie in \(F\), and some \(|x-c_j|<\varepsilon\).
Thus \(x\in D\). If \(S\) is algebraically closed, every
nonconstant polynomial over \(D\) has a root in \(S\), hence
in \(D\).
\end{proof}

\begin{corollary}[Embedding an arbitrary valued extension]\leavevmode\label{cor:residue-extension-arbitrary}\BookResult{Embedding an arbitrary valued extension}
Let \(M\subseteq N\) be ultrametric fields and
\(\sigma:M\hookrightarrow P\) an isometric embedding into a
spherically complete algebraically closed field. Then \(\sigma\)
extends isometrically to \(N\) if and only if
\[
  \Gamma_N\subseteq\Gamma_P,\qquad
  \operatorname{trdeg}_{\widetilde M}\widetilde N
    \le \operatorname{trdeg}_{\widetilde{\sigma(M)}}\widetilde P .
\]
\end{corollary}
\begin{proof}
Necessity follows on taking values and residues. For sufficiency,
place \(N\) in a complete algebraically closed field by
Theorem~\ref{PFF-MAX}. Let \(F\) be its algebraic closure there
and \(D\) the closure of \(F\) in the metric. By
Lemma~\ref{lem:closed-algebraic-field}, \(D\) is complete and
algebraically closed.

For \(x\in F^\times\), two nonzero terms of an equation for
\(x\) over \(N\) must tie at the maximum. Thus \(|x|^m\) lies
in \(\Gamma_N\) for some \(m>0\), and \(|x|\in\Gamma_P\)
since \(P\) is algebraically closed. For an integral \(x\),
divide its polynomial by a coefficient of largest norm.
Reduction gives a nonzero polynomial over \(\widetilde N\)
annihilating \(\bar x\), so \(\widetilde F/\widetilde N\)
is algebraic. Passing from \(F\) to \(D\) preserves the
value group and the residue field. Approximation with error
less than \(|x|\) preserves a nonzero value, and approximation
with error less than one preserves a residue.
Thus \(\Gamma_D\subseteq\Gamma_P\) and
\(\operatorname{trdeg}_{\widetilde M}\widetilde D=
\operatorname{trdeg}_{\widetilde M}\widetilde N\).
Apply Theorem~\ref{thm:residue-extension-criterion} to \(D,P\)
and restrict to \(N\).
\end{proof}

\subsection*{Realization by generalized series}

Put \(v=-\log|\cdot|\) on \(N^\times\). Choose an algebraically closed field \(k\) containing \(\widetilde N\). Two forms of the target occur because an isometry must preserve the characteristic of the source as well as that of its residue field. Poonen's embedding theorem for absolute values~\cite[Proposition~9, p.~14]{Poo93} gives a target with \emph{prescribed} residue field \(k\) and additive value group \(\mathbb R\). If the absolute value is trivial on the prime field, use the Hahn series field \(k((t^{\mathbb R}))\). Each nonzero series has well-ordered support and valuation \(w\) equal to its least exponent~\hypertarget{use-1-206}{}\cite{Hah07}\cite[\S3]{Poo93}. Use \(\exp(-w)\) as the absolute value. If \(N\) has characteristic zero and its residue characteristic is \(p>0\), use Poonen's mixed-characteristic series field~\cite[\S4, Propositions~4--5]{Poo93}. Its coefficient ring is the ring of Witt vectors of the perfect field \(k\), and the symbol of exponent \(1\) represents \(p\). Apply the embedding theorem with \(v/v(p)\) and give the target the norm \(\exp(-v(p)w)\). Its restriction to \(N\) is exactly the original norm. This scale suffices on the entire prime field, since an integer prime to \(p\) has nonzero reduction and norm one. The trivial norm on all of \(N\) is included in the first case.

Poonen's ball construction applies to both targets~\cite[Lemma~4, pp.~8--9]{Poo93}.
For \(w(x-a_i)\ge g_i\), copy every digit at \(h<g_i\) from \(a_i\),
using the fixed representatives of Lemma~3, p.~7 in mixed characteristic.
Nested balls prescribe compatible digits. Fill the remaining places
with zeros. A strictly decreasing sequence in the support would already
occur in the centre prescribing its first term. This proves spherical
completeness, with a zero-radius ball settled by its centre.

By Krull's maximality argument, extended to mixed characteristic by
Poonen~\cite[Theorem~1, p.~9]{Poo93}
(\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2776}{the leading-term calculation}), there is
no proper extension preserving both values and residues.
The monomials realize every positive norm and the residue field \(k\)
is algebraically closed. Mac~Lane's criterion therefore gives algebraic
closedness~\cite[Proposition~6(2) and Corollary~4, pp.~8, 10]{Poo93}.

To justify the embedding into this particular target, take
\(M\) to be the prime field of \(N\) in
Corollary~\ref{cor:residue-extension-arbitrary}. The chosen
scale gives the same absolute value on the prime fields.
In mixed characteristic this follows by writing a nonzero
rational as \(p^m a/b\) with \(p\nmid ab\), since \(a,b\)
then have nonzero residue. The inclusion
\(\widetilde N\hookrightarrow k\) agrees on the prime residue
field and gives the required transcendence degree inequality.
Every value of \(N\) occurs. Thus \(N\) embeds in the indicated
series field. We have specified the target residue field.
For control of the induced map on \emph{all} residues see
the argument following Lemma~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2255}{207.1} (Paper~13).

Poonen credits Kaplansky with the earlier existence result for
prescribed invariants~\cite[p.~2]{Poo93}. Kaplansky's
Hypothesis~A enters his theorem on uniqueness of maximal
immediate extensions~\cite[Theorem~5]{Kap42}.

\section{Large ambient fields and embeddings of small extensions}

In the applications it suffices to make the residue field
larger than the fields whose embeddings must extend. We first
construct such an ambient field, then check the two uses of
the size bound. The additional inequality \(|g(x)-x|<|x|\)
for every \(x\ne0\) requires a different argument, given in
Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=431}{49.5} \href{https://hexagonmath.org/abs/2612.01820}{(Paper~3)}.

\begin{lemma}[Counting a transcendence basis]\leavevmode\label{lem:hahn-residual-cardinal}\BookResult{Counting a transcendence basis}
Let \(C\) be a field of uncountable cardinal \(\lambda\), and
\(B\subseteq C\) a subfield with \(\#B<\lambda\). Every
transcendence basis of \(C/B\) has cardinal \(\lambda\).
No regularity of \(\lambda\) is assumed. Also, for every valued
field \(L\), \(\#\widetilde L\le\#L\). Hence the residue images
of two isometric embeddings of a field of cardinal less than
\(\lambda\) have cardinal less than \(\lambda\).
\end{lemma}
\begin{proof}
Choose a transcendence basis \(T\) of \(C/B\), which exists by
the Stacks Project~\cite[Tag~\StackTag{030F}]{Stacks}. Since \(C\) is
algebraic over \(B(T)\), counting rational expressions over
\(B\) and then nonzero polynomials over \(B(T)\) gives
\[
 \#C\le \max(\#B,\#T,\aleph_0).
\]
Each such polynomial has only finitely many roots.
Conversely \(\#T\le\#C=\lambda\).
If \(\#T<\lambda\), all three cardinals on the right
are strictly less than \(\lambda\), so their finite maximum is
also strictly less than \(\lambda\). This contradicts the displayed inequality.
Thus \(\#T=\lambda\). The finite maximum is the reason the argument
also works for singular \(\lambda\).

The residue map is a surjection from \(L^\circ\subseteq L\) onto
\(\widetilde L\), whence \(\#\widetilde L\le\#L\). An
isometric field embedding sends the valuation ring and its maximal
ideal to the corresponding sets in its image and induces an
injective map on residue fields. Its residue image therefore has
the same cardinal as \(\widetilde L\), proving the last clause.
\end{proof}

\begin{theorem}[A large ambient field]\leavevmode\label{PFF-BIG}\BookResult{A large ambient field}
Let \(E\) be a real-valued nonarchimedean field containing a
trivially valued field \(k\). For any cardinal \(c\) there is an
isometric extension \(E\hookrightarrow P\) with \(P\)
algebraically closed and spherically complete,
\(\Gamma_P=\mathbb R_{>0}\), and \(\#\widetilde P>c\).
The norm stays trivial on \(k\). There is an uncountable set of
units in \(P\) on which every nonzero polynomial in finitely
many distinct members with coefficients in \(k\) has norm one.
\end{theorem}
\begin{proof}
Choose an index set \(T\) of cardinality greater than
\(\max(\aleph_0,c,\#E)\). Adjoin indeterminates \(X_t\) to \(E\)
and use the Gauss extension of the absolute value%
~\cite[Ch.~VI, \S10.1, Proposition~2]{BouAC}%
~\cite[\S5.1.2, Proposition~1]{BGR84},
\[
  \left|\sum_I a_I X^I\right|_{\rm G}=\max_I|a_I| .
\]
Here and below each polynomial uses only finitely many variables.
To see multiplicativity, divide each of two nonzero polynomials
by a coefficient of largest norm. The reductions are nonzero in
the domain \(\widetilde E[X_t:t\in T]\), hence so is their
product. Its Gauss norm is one. Rescaling gives multiplicativity,
and the triangle inequality holds coefficientwise. Division
therefore gives an absolute value on \(E(X_t:t\in T)\).

The residues of the \(X_t\) are algebraically independent
over \(\widetilde E\). A nonzero relation would lift to a
polynomial of Gauss norm one with value of norm less than one.
Apply Theorem~\ref{PFF-MAX} to this rational function field.
The embedding preserves both norms and residues. Thus
\(\#\widetilde P\ge\#T>c\), and a nonzero polynomial with
coefficients in \(k\) has norm one on the images of the \(X_t\)
since its nonzero coefficients have norm one.
\end{proof}

\subsection*{Embedding a small field over a given subfield}

A metric completion can increase the cardinality of a field.
It cannot increase the cardinality of its residue field, since
each element of the completed valuation ring can be approximated
with error less than one. This distinction lets us work with a
complete algebraically closed source in the extension theorem.

\begin{proposition}[Embedding a small extension]\leavevmode\label{PFF-SMALL}\BookResult{Embedding a small extension} Let \(P\) be algebraically closed and spherically
complete with norm onto \(\mathbb R_{\geq0}\). Let
\(i:M\hookrightarrow P\) and \(j:M\hookrightarrow E\) be isometric field
embeddings, where \(E\) is a nonarchimedean real-valued field. Suppose

\[
 \aleph_0<\#\widetilde P,
 \qquad \#E<\#\widetilde P.
\]

Then there is an isometric embedding \(\iota:E\hookrightarrow P\)
satisfying \(\iota\circ j=i\).
\end{proposition}
\begin{proof}
Write \(\lambda=\#\widetilde P\). Since \(\#M\le\#E\),
Lemma~\ref{lem:hahn-residual-cardinal} gives
\[
 \operatorname{trdeg}_{\widetilde{j(M)}}\widetilde E
   \le \#\widetilde E\le\#E<\lambda
   =\operatorname{trdeg}_{\widetilde{i(M)}}\widetilde P .
\]
All values of \(E\) occur in \(P\).
Corollary~\ref{cor:residue-extension-arbitrary} extends
\(j(m)\mapsto i(m)\) to the desired embedding of \(E\).

There is a stronger observation about the choice of a graph.
Use \(F,D\) from the proof of that corollary with \(N=E\).
Counting the finitely many roots of each nonzero polynomial
over \(E\) gives
\[
  \#\widetilde D=\#\widetilde F\le\#F
       \le\max(\#E,\aleph_0)<\lambda .
\]
In fact \emph{any} maximal partial isometry inside \(D\times P\)
extending the given map has domain \(D\). Indeed, for
\(\phi:A\to B\) maximal, \(\#\widetilde B=\#\widetilde A
\le\#\widetilde D<\lambda\). We can choose a unit \(y\in P\)
with residue outside \(\widetilde B\). If a unit \(u\in D\)
had residue outside \(\widetilde A\), then for every \(a\in A\)
\[
      |u-a|=\max(1,|a|)=|y-\phi(a)|.
\]
For \(|a|\le1\) this follows by reduction, and for \(|a|>1\)
by the ultrametric inequality with unequal norms. The distance
test would put \((u,y)\) in the graph. Thus \(\widetilde A=
\widetilde D\), and Lemma~\ref{lem:hahn-maximal-surjective}
gives \(A=D\). The strict size bound here rules out exhaustion
of the target residues.
\end{proof}

\subsection*{Extending embeddings to automorphisms}

\begin{theorem}[Extension from a small subfield]\leavevmode\label{PFF-ISO}\BookResult{Extension from a small subfield}\label{lem:hahn-small-isometry-extension}
Let \(P\) be a spherically complete algebraically closed
ultrametric field with \(\Gamma_P=\mathbb R_{>0}\).
Let \(M\subseteq P\) satisfy
\(\max(\#M,\aleph_0)<\lambda=\#\widetilde P\).
Every isometric embedding \(\sigma:M\to P\) extends to a field
automorphism \(g:P\to P\) with \(|g(x)|=|x|\) for all \(x\in P\),
including when \(\sigma(M)\ne M\).
\end{theorem}
\begin{proof}
Each residue image of \(M\) has cardinal at most \(\#M\), so
Lemma~\ref{lem:hahn-residual-cardinal} gives
\[
   \operatorname{trdeg}_{\widetilde M}\widetilde P
       =\lambda
       =\operatorname{trdeg}_{\widetilde{\sigma(M)}}\widetilde P .
\]
The two value groups are identical. The surjective case of
Theorem~\ref{thm:residue-extension-criterion} gives \(g\).
Only the initial field \(M\) was required to be small. Neither
finite transcendence degree of \(M\), regularity of \(\lambda\),
nor a bound on \(\#P\) enters the argument.
\end{proof}

\begin{proposition}[Extension of an isometry onto its own domain]\leavevmode\label{PFF-SELF}\BookResult{Extension of an isometry onto its own domain} Let \(P\) be algebraically closed and spherically
complete, and suppose every \(r\in\mathbb R_{\geq0}\) occurs as \(|a|\)
for some \(a\in P\). Let \(M\subseteq P\) be a subfield, and let
\(\sigma:M\longrightarrow P\) be an isometric field embedding with
\(\sigma(M)=M\). Then there is an isometric field automorphism
\(g:P\longrightarrow P\) such that \(g|_M=\sigma\).
\end{proposition}
\begin{proof}
The two residue images of \(M\) are the same subfield of
\(\widetilde P\), even if \(\sigma\) acts nontrivially on it.
In Theorem~\ref{thm:residue-extension-criterion} pair each lift
of a complementary residue basis with itself. This gives
the extension with no assumption on cardinality or on the
completeness of \(M\).
\end{proof}

\subsection*{Choosing radii for a chart}

Choose \(P\) by Theorem~\ref{PFF-BIG} with
\(\#\widetilde P>\max(\#k,\aleph_0)\). For every subfield
\(L\subseteq P\) of finite transcendence degree over \(k\),
counting polynomials over a rational function field gives
\(\#L\le\max(\#k,\aleph_0)\). Consequently
Theorem~\ref{PFF-ISO} extends every isometric \(k\)-embedding
\(L\to P\) to an isometric \(k\)-automorphism.

For positive radii \(r_1,\ldots,r_n\) choose \(a_i\in P\) with
\(|a_i|=r_i\). Put \(L'=L(a_1,\ldots,a_n)\), still of cardinality
at most \(\max(\#k,\aleph_0)\). By
Lemma~\ref{lem:hahn-residual-cardinal} choose units \(u_i\) with
algebraically independent residues over \(\widetilde{L'}\).
Apply Lemma~\ref{lem:hahn-residue-gauss} to
\(\sum_I(c_I a^I)X^I\) over \(L'\). For \(b_i=a_i u_i\) it gives
\[
  \left|\sum_I c_I b^I\right|
       =\max_I |c_I|\prod_i r_i^{I_i}
      \qquad(c_I\in L).
\]
Using \(L'\) matters because the coefficients in the Gauss
calculation include the factors \(a^I\). The formula includes
the empty tuple. For the precise number of independent residues
needed when the radii satisfy relations, see
Theorem~\ref{thm:c7-gauss-values}.

\section{Nearly orthogonal \(p\)-bases and the Taylor coefficient estimate}
\label{sec:c6-tower}

Let \(K\) be a field of characteristic \(p>0\) with a real-valued
nonarchimedean absolute value. An \emph{absolute \(p\)-basis} of length
\(n\) is a tuple \(\tau\) whose monomials \(\tau^I=\prod_i\tau_i^{I_i}\),
\(0\le I_i<p\), form a basis of \(K\) over the field \(K^p\) of
\(p\)-th powers. Thus \([K:K^p]=p^n\). Such a basis is
\emph{nearly orthogonal with constant \(c\)} if, in every expansion
\(g=\sum_I b_I^p\tau^I\), each term has norm at most \(c|g|\).
Teichm\"uller defined the algebraic \(p\)-basis in his
\emph{\(p\)-Algebren}~\hypertarget{use-1-464}{}\cite{Tei36}. His
\href{https://doi.org/10.1515/crll.1937.176.141}{\emph{Diskret bewertete
perfekte K\"orper}, Hilfss\"atze~9--11, pp.~145--146} gives both the
degree criterion and the monomial basis over every \(K^{p^r}\).
Near orthogonality controls cancellation among these monomials. We shall first
compute the cost of extracting a term at one adjunction and then choose
generators that make the total cost as close to one as desired.

\subsection*{Distance from a purely inseparable element}

\begin{lemma}[Distance to elements of smaller degree]\leavevmode\label{PFF-DIST}\BookResult{Distance to elements of smaller degree}
Let \(E\) be a subfield of an algebraically closed valued field of
characteristic \(p>0\). Suppose \(z\notin E\), \(z^p\in E\), and
\(\alpha\) has degree less than \(p\) over \(E\). Then
\[
  \delta:=\inf_{a\in E}|z-a|\ \le\ |z-\alpha|.             \tag{1.1}
\]
If no \(a\in E\) attains the infimum, the inequality is strict.
\end{lemma}

\begin{proof}
The normalized trace proof in the anonymous development, given in
the accompanying \emph{Local uniformization}, Lemma~5.1,
p.~20~\cite{work:anonymous-resolution-2026}, uses the fact
that a nonzero element of the prime field has norm one: its
\((p-1)\)-st power is one. A precedent for
averaging conjugates in a distance estimate is Ax's proof of
Proposition~2, case~2, p.~425~\hypertarget{use-1-43}{}\cite{Ax70}. Van der Put uses the
normalized trace in residue characteristic zero in the proof of
Theorem~8.4(2c), p.~111~\hypertarget{use-1-399}{}\cite{vdP73}. Here the bound on the degree
makes division by the trace degree isometric, and tracing over the
completion lets us track equality.

The minimal polynomial of \(z\) over \(E\) is \(X^p-z^p\), since a
\(p\)-th root of an element of \(E\) has degree one or \(p\). Hence
\(z\ne\alpha\), which proves the strict assertion if \(\delta=0\).
Suppose \(\delta>0\). Inside a complete algebraically closed valued
overfield (Theorem~\ref{PFF-MAX}), let \(\widehat E\) be the closure of
\(E\). Density gives \(\inf_{a\in\widehat E}|z-a|=\delta\). The degree
\(m=[\widehat E(\alpha):\widehat E]\) is at most \([E(\alpha):E]<p\),
so this extension is separable. Write \(\alpha_1,\dots,\alpha_m\) for
the conjugates. Each embedding extends to the compositum with \(z\) and
fixes \(z\), the unique root of \(X^p-z^p\). An algebraic extension of
a complete valued field has at most one absolute value extending the
given one~\cite[Lemma~6.1, p.~10]{ConAV}. Pulling back the ambient
absolute value gives
\[
 |z-\alpha_i|=|z-\alpha|\qquad(1\le i\le m).              \tag{1.2}
\]
The mean \(a_0=m^{-1}\sum_i\alpha_i\) lies in \(\widehat E\).
Since \(|m|=1\), we have
\[
 \delta\le |z-a_0|
       =\left|m^{-1}\sum_i(z-\alpha_i)\right|\le |z-\alpha|.
\]
If the two ends are equal, choose \(a\in E\) with
\(|a-a_0|<\delta\). The ultrametric inequality then gives
\(|z-a|=|z-a_0|=\delta\), proving the attainment assertion.
\end{proof}

There is also a valuation-theoretic explanation for strictness.
Blaszczok and Kuhlmann show that a uniquely valued extension of prime
degree with a generator admitting no best approximation is strongly
immediate~\hypertarget{use-1-64}{}\cite[Lemma~11, p.~6]{BK18}. Here the valuation on \(E(z)\) is
unique over \(E\), since \(|x|^p=|x^p|\) for \(x\in E(z)\). Their
conclusion says that for a nonzero \(f\in E[X]\) of degree \(<p\),
\(|f(a)|\) eventually stays constant as \(a\in E\) approaches the
infimum distance to \(z\). To see its implication, choose \(a\)'s with
\(|a-z|\) decreasing strictly to \(\delta\) and factor \(f\). A root
\(\beta\) with \(|z-\beta|>\delta\) contributes the constant factor
norm \(|z-\beta|\) eventually. Each remaining root contributes
\(|a-z|\). Even one such root would force \(|f(a)|\) to keep
decreasing. Applying this to the minimal polynomial of \(\alpha\)
gives the strict inequality in the lemma.

\subsection*{The cost of one adjunction}

Let \(\tau^p\in E\) and \(\delta=\inf_{a\in E}|\tau-a|>0\).
For \(c'\ge1\) satisfying \(|\tau|\le c'\delta\), every polynomial
\(Q(X)=\sum_{j=0}^{p-1}q_j X^j\) in \(E[X]\) satisfies
\begin{equation}
 |q_j|\,|\tau|^j\le(c')^{p-1}|Q(\tau)|\qquad(0\le j<p).
 \tag{2.1}\label{eq:one-var-distance}
\end{equation}
The least uniform factor is \((|\tau|/\delta)^{p-1}\).
If the infimum is not attained, \eqref{eq:one-var-distance} is
strict for every \(j\) and every nonzero \(Q\), even at this least
factor.

Indeed, a nonzero \(Q\) of degree \(d<p\) factors as
\(a\prod_{\ell=1}^d(X-\alpha_\ell)\) in an algebraic closure with an extension of the absolute value.
It cannot vanish at \(\tau\), of degree \(p\) over \(E\). Each root
has degree at most \(d\) over \(E\), so Lemma~\ref{PFF-DIST} gives
\(\delta\le|\tau-\alpha_\ell|\). In particular
\[
 |\tau|\le c'|\tau-\alpha_\ell|,\qquad
 |\alpha_\ell|\le\max(|\tau|,|\tau-\alpha_\ell|)
                        \le c'|\tau-\alpha_\ell|.
\]
A summand of \(q_j\), for \(j\le d\), contains \(a\) and \(d-j\)
roots. Supply the \(j\) missing factors as copies of \(\tau\).
The resulting product has norm at most \((c')^d|Q(\tau)|\). Taking
the sum proves \eqref{eq:one-var-distance}, also for \(d=0\).
The other coefficients and the zero polynomial satisfy the same bound.

For sharpness take \(Q=(X-a)^{p-1}\), \(a\in E\). Its leading
coefficient gives the ratio \((|\tau|/|\tau-a|)^{p-1}\), whose
supremum is the claimed factor. In the nonattained case
\(|\tau|>\delta\), since zero is an allowed approximant. Thus \(c'>1\)
and Lemma~\ref{PFF-DIST} gives \(|\tau-\alpha_\ell|>\delta\).
Both \(|\tau|\) and \(|\alpha_\ell|\) are now strictly below
\(c'|\tau-\alpha_\ell|\). Every product for \(d>0\) is strictly
bounded, and there are only finitely many of them. A nonzero constant
also satisfies the strict bound since \((c')^{p-1}>1\). This is the strict form used in the GPT-6 Astra proof of
Corollary~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1068}{147.7} \href{https://hexagonmath.org/abs/2612.01849}{(Paper~6)}, where the tower can start at any
intermediate field \(K^p\subseteq F\subseteq K\).

\subsection*{Choosing the basis}

\begin{theorem}[Nearly orthogonal bases]\leavevmode\label{PFF-ORTHO}\BookResult{Nearly orthogonal bases}
Let \(K\) have a finite absolute \(p\)-basis. Suppose every derivation
\(D:K\to K\) is bounded, in the sense that
\[
              |Dg|\le C_D|g|\quad(g\in K)                 \tag{3.1}
\]
for some \(C_D<\infty\). For each \(c>1\), \(K\) has an absolute
\(p\)-basis \(\tau\) such that
\(\lvert b_I^p\tau^I\rvert\le c|g|\) for every term of the expansion
of every \(g\in K\). It suffices to assume (3.1) for the
\(k\)-derivations if \(k\subseteq K^p\), in particular if \(k\) is a
perfect subfield.
\end{theorem}

\begin{proof}
Every derivation kills \(K^p\) by the power rule. Start with an
absolute \(p\)-basis \(\sigma_1,\ldots,\sigma_n\), and put
\(E_i=K^p(\sigma_1,\dots,\sigma_i)\). The evaluation map gives a
presentation
\[
 K=K^p[U_1,\dots,U_n]/(U_1^p-\sigma_1^p,\ldots,U_n^p-\sigma_n^p).
\]
Indeed, the digit monomials on both sides are bases. Ordinary partial
differentiation descends through these relations, giving derivations
\(\partial_i\) with \(\partial_i\sigma_j=\delta_{ij}\).
These derivations are dual to the basis \(d\sigma_1,\ldots,d\sigma_n\)
of \(\Omega_{K/K^p}\) associated with the \(p\)-basis
\cite[Lemma~15.47.2, Tag~\StackTag{07P2}]{Stacks}. Since \(\partial_i\)
kills \(E_{i-1}\), (3.1) gives \(1\le C_i|\sigma_i-a|\) for all
\(a\in E_{i-1}\), where \(C_i>0\) is a bound for \(\partial_i\). Hence
\[
 \delta_i:=\inf_{a\in E_{i-1}}|\sigma_i-a|\ge C_i^{-1}>0. \tag{3.2}
\]

The triangular construction is that of \emph{Local uniformization},
Proposition~6.9, p.~31~\cite{work:anonymous-resolution-2026}.
The empty basis has constant one. For \(n>0\) choose \(c'>1\) with
\[
                         (c')^{n(p-1)}\le c.               \tag{4.1}
\]
Pick \(h_i\in E_{i-1}\) with \(|\sigma_i-h_i|<c'\delta_i\), and put
\(\tau_i=\sigma_i-h_i\). Translation by \(h_i\) preserves the
distance to \(E_{i-1}\). Also \(\tau_i^p\in K^p\) and
\(E_i=E_{i-1}(\tau_i)\) has degree \(p\) over \(E_{i-1}\).
For \(g=\sum_{j=0}^{p-1}a_j\tau_i^j\in E_i\), \(a_j\in E_{i-1}\),
\eqref{eq:one-var-distance} gives
\[
                   |a_j\tau_i^j|\le(c')^{p-1}|g|.         \tag{4.2}
\]
Expand successively from \(E_n\) down to \(E_0=K^p\). At each step
multiply the bound for a coefficient by the norm of the monomial
already extracted. After \(n\) steps this gives
\[
 g=\sum_{0\le I_i<p}b_I^p\tau^I,\qquad
                 |b_I^p\tau^I|\le(c')^{n(p-1)}|g|\le c|g|. \tag{4.3}
\]
Uniqueness follows from the basis at each degree-\(p\) step and
the injectivity of Frobenius.
\end{proof}

There is a second way to choose the generator at each step. It
explains the connection with nearly orthogonal bases of valued
extensions. Over a complete base \(F\) of characteristic \(p\), Kiehl constructs a
\(\vartheta\)-\(p\)-basis of valuation rings for countably generated
intermediate fields \(F\subseteq L\subseteq F^{1/p}\)~\hypertarget{use-1-263}{}\cite[Definition~1.1 and Satz~1.2,
pp.~89--91]{Kie69}. The finite argument with bounded derivations takes
the following form, using van der Put's interpolation in the proof of
Proposition~7.1, p.~106~\cite{vdP73}. Choose \(0<\eta<1\) with
\(\eta^{-n(p-1)}\le c\). On \(E_i\) the restriction \(\partial\) of
\(\partial_i\) has a positive finite operator norm
\(N=\sup_{u\ne0}|\partial u|/|u|\). Choose \(u\in E_i^\times\) with
\(|\partial u|/|u|\ge\eta N\). Then \(u\notin E_{i-1}\) and
\(E_i=E_{i-1}(u)\). The \(E_{i-1}\)-linear operator
\(L=(u/\partial u)\partial\) has norm at most \(\eta^{-1}\) and acts
on \(E_{i-1}u^j\) by the scalar \(j\). Consequently
\[
                     \prod_{\substack{0\le d<p\\d\ne j}}
                              \frac{L-d}{j-d}
\]
projects onto \(E_{i-1}u^j\) along the other summands. Each
denominator has norm one and each numerator has operator norm at most
\(\eta^{-1}\). Extracting successively with these projections bounds
every term by \(\eta^{-n(p-1)}|g|\). This proof requires no
completion. The triangular choice above also controls the norm of a
translate of each \emph{prescribed} generator by its distance to the
preceding field.

In the function-field case of \emph{Local uniformization}, Proposition~6.9, \(K/k\) is finitely
generated and \(k\) is perfect. Here \(\tau\) is also a
\emph{separating transcendence basis}: its elements are algebraically
independent and \(K/k(\tau)\) is finite separable. Mac Lane studies
separating bases over general ground fields in \emph{Modular fields,
I}~\hypertarget{use-1-320}{}\cite{Mac39}. To check the assertion here, take any transcendence
basis \(t\). Frobenius identifies the
finite extensions \(K/k(t)\) and \(K^p/k(t)^p\). The degree formula
then gives \([K:K^p]=[k(t):k(t)^p]=p^{\#t}\), so \(\#t=n\).
The \(\tau_i\) are algebraically independent over \(k\): a nonzero
relation of least total degree would, on applying their coordinate
derivations, give smaller relations from its formal partial derivatives.
Thus those derivatives are all zero polynomials. Since \(k\) is
perfect the relation is a \(p\)-th power, again giving a smaller
relation. It follows that \(K/k(\tau)\) is finite. It is separable:
\(K=K^p k(\tau)\) implies \(\Omega_{K/k(\tau)}=0\), the separability
criterion for finite field extensions. The construction of (4.3)
itself uses only finite \(p\)-degree and bounded derivations.

The condition on the ground field in the derivation hypothesis
matters. For example, give the countable perfect field
\(F=\bigcup_{r\ge0}\mathbf F_p(t^{1/p^r})\) its \(t\)-adic absolute
value and choose \(u\) transcendental over \(F\) in its completion.
Such a \(u\) exists since the completion contains the uncountable
ring \(\mathbf F_p[[t]]\). In \(K=F(u)\) the subfield \(K^p=F(u^p)\)
contains the dense subfield \(F\). We have \([K:K^p]=p\), yet for
any \(p\)-basis element \(s\) the term \(s\) in \(s-a\), \(a\in K^p\),
has fixed positive norm while \(|s-a|\) can be arbitrarily small.
There is no finite orthogonality constant for any \(p\)-basis.
Taking \(k=K\) makes every \(k\)-derivation zero. Boundedness of
these relative derivations alone would therefore be insufficient.

\subsection*{Taylor expansion along a \(p\)-basis}

For any finite absolute \(p\)-basis \(\tau\) and \(q=p^r\),
\(r\ge1\), every \(g\in K\) has a unique expression
\[
                   g=\sum_{0\le J_i<q}a_J^q\tau^J .       \tag{5.1}
\]
To see this, expand first over \(K^p\), then expand the \(p\)-th
root of each coefficient the same way. After \(r\) steps the
successive digits form the base-\(p\) expansion of each \(J_i\).
Injectivity of Frobenius gives uniqueness at every step.

In one variable Hasse constructed the higher derivatives after a
communication from F.~K.~Schmidt~\hypertarget{use-1-430}{}\cite[p.~215 and \S2, pp.~217--219]{HS37}.
Schmidt's homomorphism description~\hypertarget{use-1-429}{}\cite[Zusatz, \S4,
S\"atze~1--3, p.~226]{Schmidt37} identifies the higher product rule with
multiplicativity of the Taylor series. For several variables Abad gives
the coefficient on
each \(p\)-basis monomial by the binomial formula, using the
presentation over \(K^{p^r}\)~\hypertarget{use-1-1}{}\cite[Proposition~6.3, (3),
pp.~14--15]{Abad18v1}. We need the compatible homomorphisms at all
orders. By (5.1),
\(K=K^q[U_1,\ldots,U_n]/(U_i^q-\tau_i^q:1\le i\le n)\).
In \(R_q=K[X_1,\dots,X_n]/(X_1^q,\dots,X_n^q)\) the elements
\(\tau_i+X_i\) satisfy these relations. Substitution gives
\[
 T_q:K\longrightarrow R_q,\qquad
            T_q(g)=\sum_{0\le J_i<q} a_J^q(\tau+X)^J.     \tag{5.2}
\]
This homomorphism fixes \(K^q\) and its constant term is \(g\).
For \(q'\ge q\) a power of \(p\), the reduction of \(T_{q'}\) to
\(R_q\) fixes \(K^q\): the \(q\)-th power of any element of \(R_q\)
is its constant term raised to that power. It also has the prescribed
values on the \(\tau_i\), so equals \(T_q\). The compatible
truncations specify every coefficient of a formal power series. They
give the unique ring homomorphism
\[
 T:K\longrightarrow K[[X_1,\dots,X_n]],\qquad
              T(g)(0)=g,\quad T(\tau_i)=\tau_i+X_i.       \tag{5.3}
\]
In fact any homomorphism with these properties reduces to (5.2) for
each \(q\). This construction works for imperfect and incomplete
\(K\). Its fixed constants are exactly \(\bigcap_{r\ge1}K^{p^r}\).
Indeed, if \(g\notin K^q\), choose a componentwise maximal nonzero
index \(J\) with \(a_J\ne0\) in (5.1). The coefficient of \(X^J\)
in (5.2) is \(a_J^q\ne0\). Conversely, \(T_q\) fixes \(K^q\) for
every \(q\). Thus \(T\) is a \(k\)-algebra map for every perfect
subfield \(k\subseteq K\). The weaker condition \(k\subseteq K^p\)
suffices for the derivations in Theorem~\ref{PFF-ORTHO}, but need
not make \(T\) fix \(k\): for \(K=\mathbf F_p(t)\) with basis \(t\),
\(T(t^p)=t^p+X^p\). All these assertions concern formal series.

\begin{theorem}[Taylor coefficient bound]\leavevmode\label{PFF-TAYLOR}\BookResult{Taylor coefficient bound}
Suppose \(\tau\) is nearly orthogonal with constant \(c\ge1\) and
write \(T(g)=\sum_I D_I(g)X^I\). Then, for every \(g\in K\) and every
multi-index \(I\) of total degree \(|I|=\sum_i I_i\),
\[
            |D_I(g)|\prod_i|\tau_i|^{I_i}
                        \le c^{2|I|}|g|.                   \tag{6.1}
\]
\end{theorem}

\begin{proof}
The quantitative step is the Frobenius iteration in \emph{Local
uniformization}, Proposition~6.10,
p.~31~\cite{work:anonymous-resolution-2026}. In (5.1) one has
\[
       |a_J^{p^r}\tau^J|\le c^{\,1+p+\cdots+p^{r-1}}|g|. \tag{6.2}
\]
For \(r=1\) this is the hypothesis. If a coefficient root \(a_J\)
is expanded once more, its individual term bounds are raised to
the \(p^r\)-th power. Multiplying by \(|\tau^J|\) therefore adds
\(p^r\) to the exponent of \(c\), which proves (6.2) inductively.
For \(I_i<q=p^r\), the coefficient of \(X^I\) in (5.2) gives
\[
 D_I(g)=\sum_{\substack{0\le J_i<q\\J_i\ge I_i\ \mathrm{for\ all}\ i}}
               \binom JI\,\tau^{J-I}a_J^q,\qquad
                 \binom JI=\prod_i\binom{J_i}{I_i}.        \tag{6.3}
\]
Each binomial coefficient whose image in the prime field is nonzero
has norm one.
On multiplying by \(\prod_i|\tau_i|^{I_i}\), each summand is
therefore bounded by the right side of (6.2). The ultrametric
inequality gives the same bound for the sum.

For \(I=0\), \(D_0(g)=g\). This also covers the empty basis. For
\(I\ne0\), take the smallest \(r\) with \(\max_i I_i<p^r\). Then
\(p^{r-1}\le\max_i I_i\le|I|\), and
\[
              1+p+\cdots+p^{r-1}\le2p^{r-1}\le2|I|.
\]
Since \(c\ge1\), (6.2) implies (6.1).
\end{proof}

\endgroup

\chapter{The field of coefficients and the supremum norm}\label{chapter:2}
\label{credit-6b23f1536b1242}
A bounded power series over a nondiscretely valued field can have
coefficient norms increasing to a supremum that none attains. The
series used in a frame belong to the \(P\)-span of the image of a
field \(L\) under a contracting Taylor homomorphism \(\Psi\).
Theorem~\ref{PFF-SUPNORM-ATTAINED} gives a maximal coefficient
for every series in that span. Two inputs control the conclusion:
a finite \(p\)-basis for a ground field, moving by a uniformly small
amount under \(\Psi\), and \(m\) elements of the span that remain
algebraically independent after coefficientwise reduction.

The first input yields a dense finite separable model and bounds the
transcendence degree of its residue field. The second detects the
nonzero residue of a series of norm one in its coefficients. Between
these arguments we construct the universal substitution attached to
virtual coordinates. A frame uses its Jacobian to compare coordinate
systems and the residue bound to control restrictions of the Taylor
map (Lemma~\ref{lem:pff-o-dimension}). These constructions come
from the anonymous \emph{Resolution} formalization
\hypertarget{use-2-39}{}\cite{work:anonymous-resolution-2026}.
The proof of attainment by coefficientwise reduction and its
extension to arbitrary real value groups are due to Codex (OpenAI).

\begingroup
\section{A separable approximation and a residue relation}

In characteristic \(p\) an absolute \(p\)-basis \(\tau\) of a domain
\(A\) is a tuple whose monomials \(\tau^I\), \(0\le I_j<p\),
form a basis of \(A\) over \(A^p\). This is
Grothendieck and Dieudonn\'e's ring definition
\hypertarget{use-2-197}{}\cite[\(0_{\mathrm{IV}}\), Definition~21.1.9, p.~156]{EGA4},
with prime ground field. When the domain is a finitely generated
field extension we shall need a finite-type ring in which the
coefficients of these expansions still have their \(p\)-th roots.
The localization below is the conductor step in the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf}{anonymous paper on \(F\)-finite fields}, Lemma~11.5(a), pp.~65--66, and the proof
of Proposition~13.3.

\begin{proposition}[A finitely generated algebra with the prescribed ring \(p\)-basis]
\leavevmode\label{PFF-RING-PBASIS}\BookResult{A finitely generated algebra with the prescribed ring p-basis}
Let \(L/k\) be a finitely generated field extension of characteristic \(p>0\). Suppose that \(k\) has a finite \(p\)-basis and that \(\tau=(\tau_1,\ldots,\tau_N)\) is a \(p\)-basis of \(L\). For any finite subset \(S\subset L\), we can find finitely many elements \(h_1,\ldots,h_M\in L\), including every element of \(S\) and every \(\tau_i\), such that
\[
 A=k[h_1,\ldots,h_M],\qquad \operatorname{Frac}(A)=L,\qquad
 A=\bigoplus_{I\in\{0,\ldots,p-1\}^{N}}\tau^I A^p.
\]
The direct-sum assertion means that each element of \(A\) has a unique expression \(\sum_I\tau^I a_I^p\), with all \(a_I\in A\).
\end{proposition}
\begin{proof}
Start with a finitely generated \(k\)-algebra \(B\subset L\) containing
\(S,\tau\) and field generators of \(L/k\). The monomials of exponents
\(<p\) in these algebra generators and a \(p\)-basis of \(k\) span
\(B\) over \(B^p\). Expand this finite list in the \(L^p\)-basis
\(\tau^I\) and choose one \(0\ne d\in B\) clearing the denominators
of the coefficient roots. For \(A=B[1/d]\) we then have
\[
 B\subseteq C:=\sum_{I<p}\tau^I A^p\subseteq A.
\]
Carrying exponents modulo \(p\) shows that \(C\) is a ring.
It contains \(d^{-1}=d^{p-1}(d^{-1})^p\), so \(A=C\). Independence
holds in \(L\). Use the original generators together with \(d^{-1}\).
\end{proof}

The following construction uses the Frobenius iteration of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=79}{Proposition~13.3 of the \(F\)-finite paper, pp.~79--80}.
There the coefficients of the \(p\)-monomials need only be in the
closure of the new ground field and are approximated as well. Here
they are given in \(K_0\). This permits a bounded map \(a\) to supply
the starting approximations even when it does not preserve sums or
products. The second iteration below explains how one finite
extension suffices at every subsequent precision.

\begin{theorem}[A separable approximation that retains a dense field]
\leavevmode\label{PFF-SEPARABLE-APPROX}\BookResult{A separable approximation that retains a dense field}
Let \(E\) be a complete real-valued nonarchimedean field of characteristic \(p>0\), and let \(K_0\subset E\) be a subfield. Let \(k\) be a field with finite \(p\)-basis \(s=(s_0,s_1)\), and let \(\chi:k\hookrightarrow E\) be a field embedding. We assume:

\par\smallskip\noindent(1)\enspace The entries \(\chi(s_{0,i})\) lie in \(K_0\).
\par\smallskip\noindent(2)\enspace There is a map \(a:k\to K_0\) and a number \(0\leq\rho<1\) such that, for every \(c\in k\),
   \[
   |a(c)|\leq1,\qquad |\chi(c)-a(c)|\leq\rho.
   \]
   Only these two bounds on \(a\) are used.
\par\smallskip\noindent(3)\enspace There are a finite tuple \(g=(g_1,\ldots,g_r)\in E^r\), a finite set \(J\), coefficients \(T_I\in K_0\), and polynomials \(P_{jI}\in k[X_1,\ldots,X_r]\), indexed by the coordinates of \(v_0=(g,\chi(s_1))\), such that
   \[
   (v_0)_j=\sum_{I\in J}T_I\,P_{jI}^{\chi}(g)^p.
   \tag{1}
   \]

Let \(R_0\subset E\) be a subring containing \(g\), \(\chi(k)\), \(a(k)\), and every \(T_I\). For every \(\delta>0\), there are tuples \(h'\) and \(z'\) such that
\[
 |h'_i-g_i|<\delta,\qquad
 |z'_b-(\chi(s_{1,b})-a(s_{1,b}))|<\delta;
 \tag{2}
\]
all their entries lie in \(\overline{R_0}\) and are separable algebraic over \(K_0\); and, for the single finite separable extension
\[
 K_1=K_0(h',z')\subset E,
\]
we have
\[
 g_i\in\overline{K_1}\quad\text{for every }i,\qquad
 \chi(k)\subset\overline{K_1}.
 \tag{3}
\]
All closures are taken in \(E\). In particular, we do not assume that \(K_0\) is complete or perfect.
\end{theorem}
\begin{proof}
\par\smallskip\noindent\textit{1. Polynomial approximations to all coefficient-field elements.}\enspace

For every \(c\in k\), we use its unique \(p\)-basis expansion
\[
 c=\sum_{I\in\{0,\ldots,p-1\}^{|s|}}s_0^{I_0}s_1^{I_1}c_I^p.
\]
We define polynomials \(A_{n,c}(U)\in K_0[U_1,\ldots,U_{|s_1|}]\) by
\[
 A_{0,c}=a(c),\qquad
 A_{n+1,c}(U)=\sum_I\chi(s_0)^{I_0}U^{I_1}A_{n,c_I}(U)^p.
 \tag{4}
\]
Our assumptions give \(|\chi(c)|\leq1\) for every \(c\), by the ultrametric inequality. In fact \(|\chi(c)|=1\) for \(c\ne0\), by applying the same bound to
\(c^{-1}\). Every coefficient in (4) has norm at most one. Hence, on the closed unit polydisc,
\[
 |A_{n,c}(U)|\leq1,\qquad
 |A_{n,c}(U)-A_{n,c}(U')|\leq\max_b|U_b-U'_b|.
 \tag{5}
\]
The second assertion follows by telescoping each monomial; the norm of an integer is at most one. Substituting \(U_0=\chi(s_1)\) in (4), characteristic \(p\) and induction give
\[
 |A_{n,c}(U_0)-\chi(c)|\leq\rho^{p^n}\leq\rho^{n+1}.
 \tag{6}
\]
The first inequality is also valid when \(\rho=0\). The estimate is uniform over all \(c\in k\), although the polynomials themselves depend on \(c\).

\par\smallskip\noindent\textit{2. A uniformly contracting family of polynomial maps.}\enspace

We replace each coefficient \(c\) of each \(P_{jI}(X)\) by \(A_{n,c}(U)\). Let the resulting polynomial be \(Q_{n,jI}(X,U)\in K_0[X,U]\), and set
\[
 F_{n,j}(X,U)=\sum_{I\in J}T_IQ_{n,jI}(X,U)^p.
 \tag{7}
\]
Write \(d(V,V')=\max_j|V_j-V'_j|\), and choose
\[
 B=\max(1,\max_i|g_i|),\quad
 D=\max_{j,I}\deg P_{jI},\quad L=B^D,\quad
 T=\max(1,\max_I|T_I|),
\]
\[
 r_0=\min\left(1,\frac1{2TL^p}\right)>0.
\]
We interpret maxima over empty sets as zero and choose \(D=0\) if all polynomials vanish. In the closed ball \(d(V,v_0)\leq r_0\), the \(X\)-coordinates have norm at most \(B\), and the \(U\)-coordinates have norm at most one. By (5) and the monomial telescoping identity,
\[
 |Q_{n,jI}(V)-Q_{n,jI}(V')|\leq Ld(V,V').
\]
As \(p\geq2\) and \(d(V,V')\leq r_0\leq1\), we obtain
\[
 d(F_n(V),F_n(V'))\leq T(Ld(V,V'))^p
 \leq\tfrac12d(V,V').
 \tag{8}
\]
Indeed, \(d^p\leq dr_0\), and \(TL^pr_0\leq1/2\). At the centre, (1) and (6) give
\[
 d(F_n(v_0),v_0)\leq\varepsilon_n,\qquad
 \varepsilon_n=T(L\rho^{p^n})^p\le T(L\rho^{n+1})^p\longrightarrow0.
 \tag{9}
\]
The radius \(r_0\) and contraction factor \(1/2\) are independent of \(n\).

\par\smallskip\noindent\textit{3. Complete-field iteration, including its closure assertion.}\enspace

We use Banach's
\href{https://kielich.amu.edu.pl/Stefan_Banach/pdf/oeuvres2/305.pdf\#page=26}{contraction argument, \S2, Theorem~6, \emph{Oeuvres}~II, pp.~330--331}.
On our complete ultrametric ball it gives a sharper error estimate,
which we will use twice. Suppose \(F\) satisfies (8) on the radius-\(r_0\) ball and \(d(F(v_0),v_0)\leq\varepsilon\leq r_0\). For any starting point \(V_0\) in that ball, its iterates \(V_{q+1}=F(V_q)\) stay in the ball, since
\[
 d(F(V),v_0)\leq
 \max\bigl(\tfrac12d(V,v_0),\varepsilon\bigr).
\]
Their successive distances are at most \(r_0/2^q\); the ultrametric inequality gives the same bound between \(V_q\) and any later iterate. Completeness gives a limit \(Y\), and (8) gives \(F(Y)=Y\). Moreover
\[
 d(Y,v_0)\leq
 \max\bigl(\tfrac12d(Y,v_0),\varepsilon\bigr)
 \quad\Longrightarrow\quad d(Y,v_0)\leq\varepsilon.
 \tag{10}
\]
If the starting point has coordinates in a subring \(R\) containing the coefficients of \(F\), every iterate lies in \(R\), so every coordinate of \(Y\) lies in \(\overline R\). We also obtain uniqueness of a fixed point in the ball from (8). Thus ordinary metric completeness suffices.

\par\smallskip\noindent\textit{4. Separability of the chosen fixed point.}\enspace

We choose \(N\) with \(\varepsilon_N<\min(\delta,r_0)\), and iterate \(F_N\) starting from \(v_0\in R_0^{r+|s_1|}\). Its coefficients lie in \(R_0\), by construction. We obtain a fixed point \(Y\in\overline{R_0}^{\,r+|s_1|}\) satisfying \(d(Y,v_0)\leq\varepsilon_N<\delta\).

Every entry of \(F_N\) is a sum of scalar multiples of \(p\)-th powers. Consequently, the Jacobian of the polynomial system \(V-F_N(V)\) is the identity matrix. Let \(K_Y=K_0(Y)\). Differentiating the equations \(Y-F_N(Y)=0\) in \(\Omega_{K_Y/K_0}\) gives \(dY_j=0\) for every coordinate. As these coordinates generate \(K_Y\) as a field, \(\Omega_{K_Y/K_0}=0\). The extension \(K_Y/K_0\) is finitely generated, so the differential criterion
for fields gives that it is finite separable
(\href{https://stacks.math.columbia.edu/tag/090W}{Stacks Project,
Lemma~10.158.1}).

We define \(h'_i=Y_i\) on the \(g\)-coordinates and \(z'_b=Y_b-a(s_{1,b})\) on the remaining coordinates. The estimates (2) and the closure assertions follow. We also have
\[
 K_0(h',z')=K_0(Y)=K_Y,
\]
because all the subtracted entries \(a(s_{1,b})\) belong to \(K_0\). This proves the asserted separable algebraicity.

\par\smallskip\noindent\textit{5. Why the same finite field is dense in the original data.}\enspace

We fix the preceding \(N\) and the resulting field \(K_1=K_0(Y)\). We do not enlarge \(K_1\) when improving the accuracy. Given any \(\eta>0\), choose \(N'\) with \(\varepsilon_{N'}<\min(\eta,r_0)\). We iterate \(F_{N'}\), this time starting from the fixed point \(Y\) chosen above. This start lies in the same radius-\(r_0\) ball, and all its coordinates lie in \(K_1\). Since \(F_{N'}\) has coefficients in \(K_0\subset K_1\), its limit \(Y_{N'}\) lies in \(\overline{K_1}\). Equation (10), with the original centre \(v_0\), gives
\[
 d(Y_{N'},v_0)\leq\varepsilon_{N'}<\eta.
\]
Because \(\overline{K_1}\) is closed, all the coordinates of \(v_0=(g,\chi(s_1))\) belong to it. Finally, the evaluations \(A_{n,c}(\chi(s_1))\) lie in \(\overline{K_1}\) and converge to \(\chi(c)\) by (6). This proves (3).
\end{proof}

\begin{corollary}[The separable dense model]
\leavevmode\label{PFF-DENSE-MODEL}\BookResult{The separable dense model}
Let \(E\) be as in Theorem~\ref{PFF-SEPARABLE-APPROX}, let \(K'\subset E\) be a subfield, and let \(L/k\) be finitely generated. We assume that \(k\) has a finite \(p\)-basis \(s=(s_0,s_1)\), that \((t_1,\ldots,t_l,y_1,\ldots,y_m)\) is a \(p\)-basis of \(L\), and that every \(s_{0,i}\) occurs among the \(t_j\). Let \(x:L\hookrightarrow E\) be a field embedding, with \(x(t_j)\in K'\). Suppose a map \(\alpha:k\to K'\) satisfies
\[
 |\alpha(c)|\leq1,\qquad |x(c)-\alpha(c)|\leq\rho<1
 \quad(c\in k).
\]
Suppose that \(h=(h_1,\ldots,h_M)\) generates a ring \(A=k[h]\subset L\) with fraction field \(L\), includes all \(t_j,y_j\), and has \((t,y)\) as a ring \(p\)-basis. Put
\[
 K_0=K'(x(y_1),\ldots,x(y_m)),\qquad
 C_R=\overline{K'[x(L)]}.
\]
For every \(\delta>0\), there are \(h'_i,z'_b\in C_R\), separable algebraic over \(K_0\), with
\[
 |h'_i-x(h_i)|<\delta,\qquad
 |z'_b-(x(s_{1,b})-\alpha(s_{1,b}))|<\delta,
 \qquad x(L)\subset\overline{K_0(h',z')}.
\]
\end{corollary}
\begin{proof}
Every element \(h_i\) and every \(s_{1,b}\in k\subset A\) has a ring \(p\)-basis expansion
\[
 a=\sum_{I\in\{0,\ldots,p-1\}^{l+m}}(t,y)^I a_I^{\,p},
 \qquad a_I\in A.
\]
We write each of these finitely many coefficients \(a_I\) as a polynomial in \(h\) over \(k\). Applying \(x\), these are precisely the relations (1), with \(g=x(h)\) and \(T_I=x(t,y)^I\in K_0\). We apply Theorem~\ref{PFF-SEPARABLE-APPROX} to \(a=\alpha\) and \(R_0=K'[x(L)]\). All its coefficients and starting points lie in \(R_0\). It gives the required approximation and places \(x(h)\) and \(x(k)\) in \(\overline{K_0(h',z')}\). The closure of a subfield in a normed field is a subfield: addition and multiplication are continuous, and if a convergent sequence tends to a nonzero element, its inverses converge to the inverse. Since \(L=\operatorname{Frac}(k[h])\), the final density assertion follows.

Proposition~\ref{PFF-RING-PBASIS} supplies \(h\) with any prescribed
finite subset included. Also \(K_0\subset K'(x(L))\) and
\(h',z'\in C_R\subset\overline{K'(x(L))}\). The reverse inclusion
from the density assertion therefore gives
\[
             \overline{K_1}=\overline{K'(x(L))},
             \qquad K_1=K_0(h',z').
\]
This equality uses neither completeness of \(K'\) nor multiplicativity
of \(\alpha\).

\end{proof}

\begin{corollary}[A nontrivial residue relation on \(m+1\) integral elements]
\leavevmode\label{PFF-REDUCTION-RELATION}\BookResult{A nontrivial residue relation on m+1 integral elements}
Under the data of Corollary~\ref{PFF-DENSE-MODEL}, put
\[
 C=\overline{K'(x(L))}\subset E.
\]
For any \(a_0,\ldots,a_m\in C\) of norm at most one, there is a polynomial \(G\in K'[Z_0,\ldots,Z_m]\) such that all its coefficients have norm at most one, at least one coefficient has norm exactly one, and
\[
 |G(a_0,\ldots,a_m)|<1.
\]
\end{corollary}
\begin{proof}
Write \(\widetilde F=\mathcal O_F/\mathfrak m_F\) for the residue
field of a valued field \(F\). By Corollary~\ref{PFF-DENSE-MODEL},
\(C=\overline{K_1}\) with \(K_1\) finite separable over
\(K_0=K'(x(y_1),\ldots,x(y_m))\). Thus
\(\operatorname{trdeg}_{K'}K_1\le m\). The residue-field part of
Abhyankar's inequality gives
\(\operatorname{trdeg}_{\widetilde {K'}}\widetilde K_1\le m\)
(Bourbaki, \hypertarget{use-2-82}{}\cite[Ch.~VI, \S10, no.~3, Corollary~1]{BouAC}).
Here is the argument for this part. If \(m+1\) integral lifts
in \(K_1\) had independent residues, any polynomial relation on
the lifts over \(K'\), divided by a coefficient of largest norm,
would give a nonzero polynomial relation on those residues.
Such a relation on the lifts exists by the transcendence-degree bound.

The embedding \(K_1\subset C\) induces an isomorphism on residue
fields: approximate an integral \(a\in C\) by \(b\in K_1\) with
\(|a-b|<1\). Then \(b\) is integral and has the same residue.
Apply the bound to the residues of \(a_0,\ldots,a_m\). Lift the
coefficients of their nonzero polynomial relation from
\(\widetilde {K'}\) to \(\mathcal O_{K'}\). A nonzero residue
coefficient lifts to a unit, and the evaluation of the resulting
polynomial has zero residue. This also covers \(m=0\).

\end{proof}

\section{Virtual coordinates and the Jacobian}

To compare Taylor maps of a frame, one must recover a substitution
from its values on field elements, even after extending the valued
coefficient field. Formal inversion first recovers the substitution
over the field. The defining estimates for virtual coordinates
then put all its coefficients in the valuation ring. These two
requirements enter separately in the equality case of
Theorem~\ref{PFF-FIBER-VOLUME}.

We fix fields \(k\subset L\) of characteristic \(p>0\), a real-valued nonarchimedean field \(P\) with a \(k\)-algebra structure, and a \(k\)-embedding \(\eta:L\to P\). An intermediate field \(B\) lies between \(k\) and \(L\). A tuple \(y=(y_1,\ldots,y_m)\) is a relative \(p\)-basis for \(B\) if there is a finite tuple \(t\) with
\[
 B=k(t),\qquad (t,y)\text{ an absolute }p\text{-basis of }L.
\]
We say that a \(k\)-homomorphism \(\Psi:L\to P[[X_1,\ldots,X_m]]\) is a contracting polydisc over \(B\), centred at \(\eta\), if
\[
 [X^0]\Psi(h)=\eta(h),\qquad
 |[X^I]\Psi(h)|\leq|\eta(h)|\quad(h\in L,I\in\mathbf N^m),
 \qquad \Psi(b)=\eta(b)\quad(b\in B).
\]
In particular \(\|\Psi(h)\|=|\eta(h)|\) because the constant term
attains the bound. A linear combination of these series can lose
that coefficient by cancellation. We regard elements of \(P\) as constant series. Put
\[
 J_y(\Psi)=\det\bigl([X_j]\Psi(y_i)\bigr)_{1\leq i,j\leq m}.
\]

A \emph{fibre system} for \((B,y,\eta)\) is a contracting polydisc \(\Psi\) with \(J_y(\Psi)\ne0\) and the following universal property. For every isometric \(k\)-embedding \(i:P\to Q\) into any nonarchimedean field, every finite set of variables \(Z\), and every contracting polydisc \(\Psi':L\to Q[[Z]]\) over \(B\) centred at \(i\eta\), we have
\[
 \Psi'(h)=i_*\Psi(h)(\tau)\quad(h\in L)
 \tag{1}
\]
for a tuple \(\tau\in Q[[Z]]^m\) with zero constant terms and every coefficient of norm at most one. Here \(i_*\) means applying \(i\) coefficientwise. The tuple is unique:
the images of \(y\), after subtracting their constants, have invertible
linear matrix and hence admit formal inversion. We use the empty
determinant \(1\) in dimension zero.
We say that a \(k\)-algebra homomorphism \(\Phi:L\to P[[X_1,\ldots,X_m]]\) gives \emph{virtual coordinates} at \(\eta\) if it has the stated constant terms and coefficient bounds, and for every \(N\geq0\), coordinate \(j\), and real \(c>1\), there are finitely many \(a_s\in P\), \(h_s\in L\) such that
\[
 |a_s|\,|\eta(h_s)|\leq c
 \quad\text{for every }s,
 \qquad
 [X^I]\left(X_j-\sum_s a_s\Phi(h_s)\right)=0
 \quad\text{whenever }0\leq I_l<p^N\text{ for all }l.
 \tag{2}
\]
We call \(c\) the bound of this particular finite combination. For any total-degree cutoff \(D\), choosing \(N\) with \(p^N\geq D\) in (2) also gives an approximation modulo \((X)^D\) with the same bound.

\begin{lemma}[Formal uniqueness, inversion and coefficient bounds]
\leavevmode\label{PFF-FORMAL-PBASIS}\BookResult{Formal uniqueness, inversion and coefficient bounds}
Homomorphisms to a formal power series ring in characteristic \(p\)
with equal constant terms are determined by their values on a finite
\(p\)-basis. A tuple with zero constant term and invertible linear
part has a unique two-sided compositional inverse. Finally, suppose
\(\Phi\) gives virtual coordinates and \(i\) is an isometric field
extension. If a zero-constant tuple \(\tau\) makes \(i_*\Phi(\tau)\)
contracting at the extended point, its coefficients are integral.
\end{lemma}
\begin{proof}
\textbf{Uniqueness on a \(p\)-basis.}
Hasse's Taylor expansion in a separating variable
\hypertarget{use-2-430}{}\cite[\S2, pp.~217--219]{HS37} is the classical one-variable case.
Schmidt identifies higher derivations with power-series
homomorphisms having the prescribed constant term
\hypertarget{use-2-429}{}\cite[Zusatz, S\"atze~1--2, p.~226]{Schmidt37}. For several variables
and a ring \(R\) of characteristic \(p\) with finite absolute
\(p\)-basis \(\tau\), compare ring maps \(R\to Q[[Z]]\)
\(\phi,\psi\) agreeing on \(\tau\) and on constant terms.
Every difference has order at least one. If all have order at least
\(r\), expanding \(h=\sum_{I<p}\tau^I c_I^p\) gives
\[
 \phi(h)-\psi(h)
   =\sum_I\phi(\tau)^I\bigl(\phi(c_I)-\psi(c_I)\bigr)^p
   \in (Z)^{pr}.
\]
Iteration gives order at least \(p^q\) for all \(q\), hence equality.

\textbf{Formal inversion.}
Bourbaki's formal inverse theorem works over any commutative
coefficient ring \(A\) \cite[Ch.~III, \S4, no.~4, Proposition~5]{BouAC}.
For \(F(X)=MX+O((X)^2)\) with \(M\in\mathrm{GL}_m(A)\) it gives
a unique zero-constant \(G\in A[[X]]^m\) with \(F(G)=X=G(F)\).
Its linear part is \(M^{-1}\), and the correction at degree \(d>1\)
satisfies \(M G_d=-[F(G_{<d})]_d\).
For the field case and the Jacobian homomorphism see
Sambale's \hypertarget{use-2-424}{}\cite[Theorem~9.7, pp.~51--52]{Sam26}
(\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2781}{ordering the corrections} and
\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2782}{matrix indices in the proof}).
For an integral tuple over a valued field and a unit determinant,
take \(A\) to be its valuation ring. The adjugate formula puts
\(M^{-1}\) in that ring, so the inverse supplied by the theorem
has integral coefficients in every degree.

\textbf{A coefficient bound from virtual generation.} Suppose \(\Phi\) gives virtual coordinates, and a zero-constant tuple \(\tau\) over an isometric extension \(Q/P\) satisfies \(\Psi'(h)=i_*\Phi(h)(\tau)\), where \(\Psi'\) is contracting at \(i\eta\). Then every coefficient of every \(\tau_j\) has norm at most one.

To prove this, fix a multi-index \(I\) in the target variables and \(c>1\). Choose a finite combination in (2) with error of total order greater than \(|I|\). Coefficient mapping and substitution by a zero-constant tuple preserve that order. We therefore have
\[
 [Z^I]\tau_j=\sum_s i(a_s)[Z^I]\Psi'(h_s).
\]
Its norm is at most \(\max_s|a_s||\eta(h_s)|\leq c\). This holds for every real \(c>1\), so the coefficient norm is at most one. Only the vanishing constant terms of \(\tau\) were used to preserve order.
\end{proof}

For a field of characteristic \(p\), the differentials of an
absolute \(p\)-basis form a basis of its absolute differential
module, by Grothendieck--Dieudonn\'e
\cite[\(0_{\mathrm{IV}}\), Theorem~21.4.5, pp.~163--164]{EGA4}
(or the \href{https://stacks.math.columbia.edu/tag/07P2}{Stacks
Project, Lemma~15.47.2}). In particular a derivation into \(P\),
with \(L\) acting through \(\eta\), is determined by its values
on such a basis. For our relative data the entries \(t\) are
constant on \(B\), so only \(y\) has to be tested.

\begin{proposition}[Virtual coordinates have the universal fibre property]
\leavevmode\label{PFF-VC-FIBER}\BookResult{Virtual coordinates have the universal fibre property}
Suppose \(y\) is a relative \(p\)-basis for \(B=k\), and \(\Phi\) gives virtual coordinates at \(\eta\) in \(m\) variables. Then \(\Phi\) is a fibre system for \((k,y,\eta)\).
\end{proposition}
\begin{proof}
\par\smallskip\noindent\textit{Proof of the nonzero Jacobian.}\enspace

We choose \(t\subset k\) such that \((t,y)\) is an absolute \(p\)-basis of \(L\). If the Jacobian matrix were singular, there would be a nonzero column \(v=(v_j)\in P^m\) with
\[
 \sum_j v_j[X_j]\Phi(y_i)=0\quad\text{for every }i.
\]
Define
\[
 D(h)=\sum_jv_j[X_j]\Phi(h).
\]
The product formula for linear coefficients gives the twisted Leibniz rule
\[
 D(hh')=\eta(h)D(h')+D(h)\eta(h').
\]
Thus \(D\) is the linear functional on the absolute differential module
with values in the \(L\)-module \(P\) just described. It kills \(t\)
because \(\Phi\) is constant on \(k\), and it kills \(y\) by choice
of \(v\). The basis theorem gives \(D=0\). On the other hand, (2) at any cutoff including all linear monomials expresses each coordinate row as a finite linear combination of the linear coefficient rows of \(\Phi(h)\). Applying that combination to \(v\) gives \(v_j=0\) for every \(j\), a contradiction. Thus \(J_y(\Phi)\ne0\).

\par\smallskip\noindent\textit{Proof of universality.}\enspace

Let \(\Psi'\) be any contracting polydisc over \(k\), centred at \(i\eta\), in any finite number of variables over an isometric extension \(i:P\to Q\). The tuple
\[
 F(X)=\bigl(i_*\Phi(y_j)(X)-i\eta(y_j)\bigr)_j
\]
has zero constant term and invertible linear matrix. Its formal inverse gives a unique zero-constant tuple \(\tau\) such that
\[
 F(\tau)=\bigl(\Psi'(y_j)-i\eta(y_j)\bigr)_j.
\]
The maps \(\Psi'\) and \(h\mapsto i_*\Phi(h)(\tau)\) agree on \(y\), on \(t\subset k\), and on all constant terms. Lemma~\ref{PFF-FORMAL-PBASIS}'s \(p\)-basis uniqueness proves their equality on \(L\). Its final coefficient-bound argument proves that \(\tau\) is integral coefficientwise. The other contracting-polydisc axioms follow directly from the definition of virtual coordinates and \(k\)-linearity. This proves the proposition, including all target fields and all finite target variable sets.
\end{proof}

\begin{theorem}[Base change, relative bases, maximal volume and virtuality]
\leavevmode\label{PFF-FIBER-VOLUME}\BookResult{Base change, relative bases, maximal volume and virtuality}
Let \(y\) be a relative \(p\)-basis for \(B\), and let \(\Psi\) be a fibre system for \((B,y,\eta)\). Then:

\par\smallskip\noindent(1)\enspace For every isometric \(k\)-embedding \(i:P\to Q\), the coefficientwise map \(i_*\Psi\) is a fibre system for \((B,y,i\eta)\).
\par\smallskip\noindent(2)\enspace If \(y'\) is any other relative \(p\)-basis for \(B\) with \(m\) entries, the same \(\Psi\) is a fibre system for \((B,y',\eta)\).
\par\smallskip\noindent(3)\enspace For every contracting polydisc \(\Psi':L\to P[[X_1,\ldots,X_m]]\) over \(B\) at \(\eta\),
   \[
   |J_y(\Psi')|\leq|J_y(\Psi)|.
   \tag{3}
   \]
   If the reverse inequality also holds, then \(\Psi'\) is itself a fibre system for \((B,y,\eta)\).
\par\smallskip\noindent(4)\enspace If \(B=k\) and at least one virtual-coordinate system \(\Phi\) in \(m\) variables exists at \(\eta\), then \(\Psi\) also gives virtual coordinates at \(\eta\).
\end{theorem}
\begin{proof}
\par\smallskip\noindent\textit{1. Coefficientwise base change.}\enspace

Isometry preserves all coefficient inequalities and constant terms. The Jacobian maps to \(i(J_y(\Psi))\), which is nonzero. To check the universal property after base change, we compose a further isometric embedding \(Q\to Q'\) with \(P\to Q\) and apply the original universal property of \(\Psi\). The resulting factorization is exactly the required factorization of \(i_*\Psi\), because coefficientwise mappings compose. This proves the first assertion.

\par\smallskip\noindent\textit{2. A change of relative \(p\)-basis.}\enspace

Only the Jacobian axiom depends on the chosen tuple \(y\). If the Jacobian for \(y'\) were singular, we would obtain a nonzero vector \(v\) and a twisted derivation
\[
 D(h)=\sum_jv_j[X_j]\Psi(h)
\]
vanishing on \(y'\). It vanishes on \(B\), since \(\Psi\) is constant there. Choosing \(t'\) with \(B=k(t')\) and \((t',y')\) a \(p\)-basis, the differential-basis argument of Proposition~\ref{PFF-VC-FIBER} gives \(D=0\) on \(L\). In particular, the original invertible Jacobian for \(y\) kills \(v\), a contradiction.

\par\smallskip\noindent\textit{3. The volume inequality and its equality case.}\enspace

Universality gives \(\Psi'(h)=\Psi(h)(\tau)\), where \(\tau\) has zero constant terms and integral coefficients. The formal chain rule at the origin gives
\[
 J_y(\Psi')=J_y(\Psi)\det A_\tau,\qquad
 A_\tau=([X_j]\tau_i)_{i,j}.
 \tag{4}
\]
Every entry of \(A_\tau\) has norm at most one, so \(|\det A_\tau|\leq1\). This proves (3). If the reverse inequality holds, the nonzero number \(|J_y(\Psi)|\) cancels from (4), yielding \(|\det A_\tau|=1\). Lemma~\ref{PFF-FORMAL-PBASIS} gives an integral formal inverse \(\tau^{-1}\).

It remains to show that every competing polydisc factors through \(\Psi'\). Let any other contracting polydisc over any isometric extension factor as \(i_*\Psi(\rho)\), using the universality of \(\Psi\). Since \(\Psi'= \Psi(\tau)\), we can rewrite it as
\[
 i_*\Psi' \bigl((i_*\tau)^{-1}(\rho)\bigr).
\]
The new substitution tuple has zero constant terms and integral coefficients. This proves the universal property for \(\Psi'\), while (4) proves its nonzero Jacobian.

\par\smallskip\noindent\textit{4. Transfer of the exact virtual-coordinate generation estimates.}\enspace

By Proposition~\ref{PFF-VC-FIBER}, the given virtual-coordinate system \(\Phi\) is a fibre system for the same data. The two universal properties give integral zero-constant tuples \(\tau,\tau'\) with
\[
 \Psi(h)=\Phi(h)(\tau),\qquad
 \Phi(h)=\Psi(h)(\tau')\quad(h\in L).
 \tag{5}
\]
Composing these equalities on the entries of \(y\) and subtracting the constant terms shows that the invertible formal coordinate tuple
\[
 \bigl(\Psi(y_j)-\eta(y_j)\bigr)_j
\]
is unchanged by substitution with \(\tau'(\tau)\). Formal inversion therefore gives
\[
 \tau'(\tau)=X.
 \tag{6}
\]

Fix the requested cutoff \(q=p^N\) and a bound \(c>1\).
The \(q\)-box records precisely the quotient by
\(\mathfrak a_q=(X_1^q,\ldots,X_m^q)\). Every substitution by a
zero-constant tuple \(\sigma\) preserves \(\mathfrak a_q\):
in characteristic \(p\) each monomial of \(\sigma_i^q\) is
divisible by some \(X_l^q\). If \(m=0\) there is no coordinate
to recover, and if \(q=1\) the zero combination has the required
constant term. Otherwise let \(D=m(q-1)>0\) and \(c_1=c^{1/D}\).
Choose for each \(X_l\) an approximation by \(\sum_s a_s\Phi(h_s)\)
modulo \(\mathfrak a_q\), with \(|a_s||\eta(h_s)|\le c_1\).
Multiplying the lists approximates \(X^I\) with bound
\(c_1^{|I|}\), since \(\Phi(h)\Phi(h')=\Phi(hh')\) and
\(|\eta(hh')|=|\eta(h)||\eta(h')|\). This is at most \(c\)
for every monomial surviving in the box. A constant is represented
by its multiple of \(\Phi(1)\).

In this quotient \(\tau'_j\) is a polynomial with integral
coefficients. Multiplying the preceding lists by those coefficients
and taking their union gives \(W=\sum_s a_s\Phi(h_s)\) of bound
\(c\) with \(W\equiv\tau'_j\pmod{\mathfrak a_q}\).
Substitute \(\tau\). By (5)--(6) the resulting combination
\(\sum_s a_s\Psi(h_s)\) agrees with \(X_j\) on the entire
\(q\)-box. The estimate holds for every \(c>1\), as required.

\end{proof}

\section{Where a coefficient supremum is attained}

Return to the span \(V=\operatorname{span}_P\Psi(L)\). We first
put bounded series in a valued field where the residue relation
can be applied. For radii below one the coefficients acquire a
decaying weight and the ordinary Gauss norm suffices. Passing to
radius one is the step that allows bounded series whose coefficients
do not tend to zero.

\begin{lemma}[The norm on bounded formal series is multiplicative]
\leavevmode\label{PFF-BOUNDED-GAUSS}\BookResult{The norm on bounded formal series is multiplicative}
Let \(P\) be any real-valued nonarchimedean field and let
\[
 \mathcal B_m(P)=
 \left\{\sum_{I\in\mathbf N^m}a_IX^I:
       \sup_I|a_I|<\infty\right\},\qquad
 \|f\|=\sup_I|[X^I]f|.
\]
Then \(\mathcal B_m(P)\) is a \(P\)-algebra, this norm is multiplicative, and its fraction field embeds in a complete nonarchimedean field \(E\) so that each bounded series has norm exactly its coefficient supremum. The embedded constant field \(P\) is closed in \(E\) if \(P\) is complete.
\end{lemma}
\begin{proof}
The coefficientwise ultrametric inequality and the finite convolution formula show
\[
 \|f+g\|\leq\max(\|f\|,\|g\|),\qquad
 \|fg\|\leq\|f\|\|g\|.
\]
For \(0<r<1\) put \(\|f\|_r=\sup_I|f_I|r^{|I|}\).
If \(f\ne0\) this is a maximum attained at finitely many indices,
since \(r^{|I|}\to0\) with total degree. We can obtain
multiplicativity at every real \(r\) from the Tate algebra theorem
of Bosch, G\"untzer and Remmert
\hypertarget{use-2-73}{}\cite[\S5.1.2, Proposition~1, p.~193]{BGR84}. To apply their
unit-radius result, give \(\widehat P[U]\) the \(r\)-Gauss norm
\(\left|\sum_i b_iU^i\right|_r=\max_i|b_i|r^i\).
Kedlaya's polynomial Gauss lemma
\hypertarget{use-2-261}{}\cite[\S2.1, Proposition~2.1.2(a)]{Ked10} gives multiplicativity
for every positive real weight. In the proof one chooses the
largest maximizing exponent in each factor: in the coefficient
at their sum, only the product of those two terms has full
weighted norm. This is the extremal-coefficient argument of
Lazard \hypertarget{use-2-325}{}\cite[\S2, Proposition~1(1)--(3), pp.~50--51]{Laz62}.
Extend this norm to the fraction field and complete. In the
resulting complete field \(F\) the image \(u\) of \(U\) has norm
\(r\). The substitution \(X_i\mapsto uX_i\) takes bounded series
to \(F\langle X_1,\ldots,X_m\rangle\), since their coefficients
now tend to zero. Their Gauss norm there is exactly \(\|f\|_r\).
The cited theorem proves \(\|fg\|_r=\|f\|_r\|g\|_r\).
This also works for trivial \(|P^\times|\) or \(m=0\).

Finally \(\lim_{r\uparrow1}\|f\|_r=\|f\|\). Indeed the left
side is bounded above by \(\|f\|\) and below by each \(|f_I|\)
on taking the limit with \(I\) fixed. Multiplicativity passes
to the limit, including zero factors.

The norm is zero only on the zero series, so the algebra is a domain and the formula \(|f/g|=\|f\|/\|g\|\) defines a multiplicative absolute value on its fraction field. We take its metric completion. The field operations extend; inversion extends near every nonzero point since
\[
 |u^{-1}-v^{-1}|=\frac{|u-v|}{|u||v|},
\]
and the norms of a sequence converging to a nonzero point are eventually equal to the limit norm. Hence the completion is a valued field and the inclusion is isometric. The constants embed isometrically; a complete metric subspace is closed. This proves every assertion.
\end{proof}

\begin{theorem}[Attainment in a contracting span over a field with finite \(p\)-basis]
\leavevmode\label{PFF-SUPNORM-ATTAINED}\BookResult{Attainment in a contracting span over a field with finite p-basis}
Let \(k\subset L\) be fields of characteristic \(p>0\), let \(P\) be a real-valued nonarchimedean field, and let \(\eta:L\to P\) be a \(k\)-embedding. Let \((t,y)\), with \(y\) of length \(m\), be a finite \(p\)-basis of \(L\). Put \(B=k(t)\), and let
\[
 \Psi:L\longrightarrow P[[X_1,\ldots,X_m]]
\]
be a contracting polydisc over \(B\), centred at \(\eta\). Write
\[
 V=\operatorname{span}_P\Psi(L).
\]
Suppose there is a subfield \(\kappa\subset L\) such that:

\par\smallskip\noindent\textbullet\enspace \(L/\kappa\) is finitely generated;
\par\smallskip\noindent\textbullet\enspace \(\kappa\) has a finite \(p\)-basis \(s=(s_0,s_1)\), with \(s_0\subset B\);
\par\smallskip\noindent\textbullet\enspace \(|\eta(c)|=1\) for every \(0\ne c\in\kappa\);
\par\smallskip\noindent\textbullet\enspace for some \(0\leq\rho<1\),
  \[
  \|\Psi(s_{1,b})-\eta(s_{1,b})\|\leq\rho
  \quad\text{for every }b.
  \tag{1}
  \]

Suppose also that there are \(\xi_1,\ldots,\xi_m\in V\), each with integral coefficients, for which
\[
 \forall H\in P[Z_1,\ldots,Z_m]\ \forall I\
 \exists J:\quad |H_I|\leq|[X^J]H(\xi)|.
 \tag{2}
\]
Then every \(f\in V\) attains its coefficient supremum:
\[
 \exists I:\quad |[X^I]f|=\|f\|.
 \tag{3}
\]

Condition (2) has a residue-field interpretation. Write
\(\widetilde P=\mathcal O_P/\mathfrak m_P\) and reduce the
coefficients of \(\xi_i\) to obtain
\(\xi_i^{\mathrm{red}}\in\widetilde P[[X]]\). Then (2) is
equivalent to algebraic independence of these \(m\) series
over \(\widetilde P\). Indeed, divide a nonzero polynomial by a
coefficient of largest norm. The resulting polynomial reduces
to a nonzero polynomial, and (2) says exactly that some coefficient
of its evaluation is a unit. Conversely every polynomial over
\(\widetilde P\) lifts coefficientwise to \(\mathcal O_P\).
For example \(uX\), with \(0<|u|<1\), is transcendental over \(P\)
and has zero coefficientwise reduction. Virtual generation alone
gives bounds \(c>1\) at finite orders; here the integral tuple
with independent reductions is part of the hypothesis.
\end{theorem}
\begin{proof}
\par\smallskip\noindent\textit{1. Uniform control of the whole coefficient field.}\enspace

We first show
\[
 \|\Psi(c)-\eta(c)\|\leq\rho\qquad(c\in\kappa).
 \tag{4}
\]
Every coefficient of \(\Psi(c)\) has norm at most one by contraction and triviality of the norm on \(\eta(\kappa)\). The same is true of its constant value. For each basis entry, its difference from its constant value has coefficient norms at most \(\rho\): this is (1) for \(s_1\) and constancy on \(B\) for \(s_0\). The identity
\[
 \Psi(ab)-\eta(ab)
 =(\Psi(a)-\eta(a))\Psi(b)
   +\eta(a)(\Psi(b)-\eta(b))
\]
extends this bound to every monomial in the entries of \(s\).

Fix a coefficient index \(J\), and choose \(N\) with \(p^N>|J|\). Iterated \(p\)-basis expansion expresses any \(c\in\kappa\) as a finite sum of terms \(s^I b_I^{p^N}\), with \(b_I\in\kappa\). For each term,
\[
 \Psi(s^Ib_I^{p^N})-\eta(s^Ib_I^{p^N})
 =
 (\Psi(s^I)-\eta(s^I))\eta(b_I)^{p^N}
 +\Psi(s^I)(\Psi(b_I)-\eta(b_I))^{p^N}.
\]
The second summand has order at least \(p^N\), so contributes nothing at \(J\). The first has coefficient norm at most \(\rho\). The finite sum has the same bound. As \(J\) was arbitrary, we obtain (4).

\par\smallskip\noindent\textit{2. The residue relation in a complete field of series.}\enspace

We apply Lemma~\ref{PFF-BOUNDED-GAUSS} and embed \(\mathcal B_m(P)\) in its completed fraction field \(E\). Identify \(P\) with the constant subfield of \(E\). This is an isometric
embedding, which is all that Corollary~\ref{PFF-DENSE-MODEL} requires. Write \(x(h)=\Psi(h)\), now considered as an element of \(E\), and \(\alpha(c)=\eta(c)\) for \(c\in\kappa\). These are field embeddings: each is a nonzero homomorphism from a field. Constancy on \(B\) gives \(x(t)\subset P\). Equation (4) gives the uniform bound
\[
 |x(c)-\alpha(c)|\leq\rho<1\qquad(c\in\kappa).
\]
Apply Proposition~\ref{PFF-RING-PBASIS} and
Corollary~\ref{PFF-REDUCTION-RELATION} with \(K'=P\), ground
field \(\kappa\), and absolute \(p\)-basis \((t,y)\) of \(L\).
In the corollary assign \emph{all} of \(s\) to the moving tuple.
Equation (4) supplies the bound on all of \(\kappa\), and the
fixed tuple is empty. This matters because \(s_0\subset B\)
does not require the entries of \(s_0\) to occur in \(t\).
Thus the residue field of \(C=\overline{P(x(L))}\) inside \(E\)
has transcendence degree at most \(m\) over \(\widetilde P\).

Every element of \(V\) lies in \(P(x(L))\). In particular any
\(m+1\) integral elements of \(V\) satisfy a polynomial relation
modulo norm \(<1\) with integral coefficients in \(P\), one of them
a unit. There is also a direct way to obtain this conclusion in
the frame over a valued field of constants. If \(x\) sends that
field and \(t\) to constant series and \(L\) is algebraic over the
subfield they generate together with \(y\), then \(P(x(L))\) is
algebraic over \(P(x(y))\). Its transcendence degree over \(P\)
is at most \(m\), and the same residue argument applies immediately,
also after isometric extension of \(P\). This alternative requires
no absolute-value restriction on that field of constants.

\par\smallskip\noindent\textit{3. Excluding a nonattained norm.}\enspace

The zero series satisfies (3). Suppose a nonzero \(f\in V\) does not. We may make the norm \(\|f\|\) the value of a scalar, even when
the value group of \(P\) is a proper subgroup of \(\mathbb R_{>0}\).
If necessary, embed \(P\) isometrically in the completed rational
function field with an indeterminate \(a\) of Gauss norm
\(|a|=\|f\|>0\). The polynomial construction in
Lemma~\ref{PFF-BOUNDED-GAUSS} works for any positive real weight.
Under this coefficient extension the \(p\)-basis data and (1)
persist, and \(\xi_i\) remain in the enlarged span. Their
coefficientwise reductions remain algebraically independent.
Indeed, expand the finitely many coefficients of a proposed
relation over the new residue field in a basis of their span
over \(\widetilde P\). Since the series
\(\xi_i^{\mathrm{red}}\) have coefficients in \(\widetilde P\),
comparing each coefficient gives a relation for each basis entry
over \(\widetilde P\). All its polynomial coefficients vanish.
Thus Steps~1 and~2 hold over the enlarged coefficient field.
The norms of the original coefficients and their supremum are
unchanged. Retaining the notation \(P\) for the field now used,
choose \(|a|=\|f\|\) and put \(w=a^{-1}f\). Then
\[
 \|w\|=1,\qquad |[X^I]w|<1\quad\text{for every }I.
 \tag{5}
\]
There are two reductions at issue. In the integral bounded-series
algebra let
\[
  \mathcal B^\circ=\{g:\|g\|\le1\},\qquad
  \mathcal B^{\circ\circ}=\{g:\|g\|<1\},\qquad
  D=\mathcal B^\circ/\mathcal B^{\circ\circ}.
\]
The complete-field embedding puts \(D\) inside \(\widetilde E\).
Coefficientwise reduction gives a homomorphism
\(d:D\to\widetilde P[[X]]\), since each coefficient of a product
is a finite sum. For the class \(\bar w\) of \(w\), (5) says
precisely that \(\bar w\ne0\) in \(D\) while \(d(\bar w)=0\).

Now \(\bar w,\bar\xi_1,\ldots,\bar\xi_m\) belong to
\(\widetilde C\) as well as to \(D\). By Step~2 they satisfy a
nonzero polynomial relation over \(\widetilde P\).
Write this polynomial as \(\sum_j H_j(Z)Y^j\) and choose the
least exponent \(j_0\) with \(H_{j_0}\ne0\). Since \(D\) is a
subring of a field and \(\bar w\ne0\), cancel
\(\bar w^{j_0}\) from the relation. Applying \(d\) now gives
\[
             H_{j_0}(\xi_1^{\mathrm{red}},\ldots,
                         \xi_m^{\mathrm{red}})=0 .
\]
This contradicts (2). For \(m=0\) the last nonzero polynomial
is a constant and gives the same contradiction. The index of the
coefficient found after rescaling is an index of the original
series, so the equality in (3) holds over the original \(P\).

\end{proof}
\endgroup

\chapter{The real Hahn field}\label{chapter:3}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

% GPT-6 Astra (OpenAI), ChatGPT Pro mode.
%
\section{Series with real exponents}\label{sec:c6-hahn}

The field used for valued coordinates in this book has a monomial of
every positive norm. Its residue field can be chosen in advance. We
shall construct it over an arbitrary coefficient field \(\kappa\) and
prove completeness and spherical completeness. When \(\kappa\) is
algebraically closed, so is the series field. The additional choice
of an uncountable \(\kappa\) in positive characteristic enters in
Theorem~\ref{thm:hahn-standing-large}, where one needs automorphisms
over small subfields and coordinates of prescribed Gauss norms.

An element of the \emph{real Hahn field} is a formal sum
\[
  f=\sum_{\alpha\in\mathbb R} f_\alpha t^\alpha,\qquad
  f_\alpha\in\kappa,\qquad
  \operatorname{supp}(f)=\{\alpha:f_\alpha\ne0\}
       \text{ well ordered in the usual order of }\mathbb R.
\]
Write \(\Omega_\kappa=\kappa((t^{\mathbb R}))\). Well ordered means
that every nonempty subset has a least member. It allows finite
accumulation points. For example, \(\sum_{n\ge2}t^{1-1/n}\) is a
Hahn series. Its finite partial sums do not converge for the norm
defined below, since the norms of successive terms tend to \(e^{-1}\).

Hans Hahn constructed ordered series with real coefficients and proved
the support assertions needed for their multiplication, using the
opposite order convention on his indices
\hypertarget{use-3-206}{}\cite[pp.~648--651]{work:hans-hahn-ber-die-nichtarchimedischen-gr-ensysteme}
(\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2776}{historical note}). Krull records that
F.~K.~Schmidt had introduced and studied the general power-series
fields with real exponents in unpublished work
\hypertarget{use-3-289}{}\cite[p.~190, note~55]{work:wolfgang-krull-allgemeine-bewertungstheorie}.
In the field-coefficient
form used here, see Bjorn Poonen
\hypertarget{use-3-395}{}\cite[\S3, Lemmas~1--2 and Corollaries~1--2, pp.~3--4 of the author's text]{work:poonen-1993}.
We give the support arguments because the same well-ordering condition
will allow us to piece together elements from a family of balls.

For well-ordered subsets \(A,B\subset\mathbb R\), their union and their
sum \(A+B=\{a+b:a\in A,\ b\in B\}\) are well ordered. For the union,
take the smaller of the available least members. If a sequence of sums
\(a_j+b_j\) were strictly decreasing, first extract an infinite
subsequence with \(a_j\) nondecreasing, then one with \(b_j\)
nondecreasing. To make either extraction, repeatedly choose a least
value in the remaining tail and continue past its index. The resulting
sums cannot decrease. A subset of a linear order with no least element
would give a strictly decreasing sequence by successive choices. Also
each \(\lambda\) admits only finitely many decompositions
\(\lambda=a+b\) of this kind. Infinitely many would give strictly
increasing \(a\)'s and hence strictly decreasing \(b=\lambda-a\)'s.

Consequently addition is coefficientwise, and
\[
 (fg)_\lambda=\sum_{\alpha+\beta=\lambda} f_\alpha g_\beta
\]
has only finitely many nonzero summands. For three factors the same
argument applied twice makes the sum over triples finite, which
justifies regrouping and proves associativity. The other ring laws
follow coefficientwise. The product of two nonzero series has as its
least term the product of their least terms: only the two least
exponents can contribute to their sum. Thus
\[
 v(0)=+\infty,\quad v(f)=\min\operatorname{supp}(f)\quad(f\ne0),
 \qquad |0|=0,\quad |f|=e^{-v(f)}\quad(f\ne0)
\]
give \(v(fg)=v(f)+v(g)\). Addition cannot introduce a term below
the smaller least exponent, so \(|f+g|\le\max(|f|,|g|)\).
To invert \(f\ne0\), factor off its least term and write
\(f=c t^\lambda(1-h)\), where \(c\in\kappa^\times\) and every exponent
of \(h\) is positive. If \(h\ne0\), put
\(\delta=\min\operatorname{supp}(h)>0\). The powers \(h^n\) start in
degree \(n\delta\). Below any fixed real bound only finitely many of
these powers can contribute; each has well-ordered support. Their
union is well ordered, since to find the least element of a nonempty
subset one may first restrict to exponents at most any chosen member.
The series \(\sum_{n\ge0} h^n\) therefore exists, and multiplication
by \(1-h\) gives \(1\) by coefficientwise cancellation. The same
formula gives \(1\) if \(h=0\). Multiplying by \(c^{-1}t^{-\lambda}\)
now gives \(f^{-1}\). The embedding \(\kappa\to\Omega_\kappa\)
sends \(c\) to \(ct^0\).

For a nonarchimedean valued field \(F\), write \(F^\circ=\{x:|x|\le1\}\)
for its valuation ring, \(F^{\circ\circ}=\{x:|x|<1\}\) for its
maximal ideal, and \(\widetilde F=F^\circ/F^{\circ\circ}\) for its
residue field. Given a fixed ground-field embedding \(k\to F\), a
\emph{small} intermediate \(k\)-field \(L\subset F\) is one satisfying
\(\max(\#L,\aleph_0)<\#\widetilde F\).

\begin{lemma}[Values and residue (A2)]\leavevmode\label{lem:hahn-values-residue}\BookResult{Values and residue (A2)}
For every field \(\kappa\), the nonzero norms in \(\Omega_\kappa\)
are exactly \(\mathbb R_{>0}\), and taking the constant coefficient
on \(\Omega_\kappa^\circ\) identifies \(\widetilde{\Omega_\kappa}\)
with \(\kappa\). The inverse sends \(c\) to the residue of \(ct^0\).
For any ground field \(k\to\kappa\), every nonzero element of \(k\)
has norm one. If \(\#\kappa>\aleph_0\), an intermediate \(k\)-field
\(L\) is small precisely when \(\#L<\#\kappa\).
\end{lemma}
\begin{proof}
These are the value group and the residue map in the Hahn construction
\cite[\S3, paragraph following Corollary~2, p.~4]{work:poonen-1993}.
Explicitly, the monomial \(t^{-\log r}\) has norm \(r\) for every
\(r>0\). An integral series has no negative exponent in its support.
The only pair contributing in degree zero to a product of two such
series is \((0,0)\), so the constant coefficient is a ring
homomorphism. Constants show that it is onto. A nonzero integral series
with zero constant coefficient has a strictly positive least exponent,
so its norm is less than one. This proves the kernel assertion and
identifies the residue. A nonzero constant has least exponent zero.
Finally, substituting \(\#\widetilde{\Omega_\kappa}=\#\kappa\) in
the definition of smallness gives the last assertion.
\end{proof}

In the standing application \(k\) is its own prime subfield and
has positive characteristic \(p\). Thus \(k\cong\mathbf F_p\)
and is perfect. Take an algebraically closed \(k\)-field
\(\kappa\) of cardinality \(>\aleph_0\), with
\(k\to\Omega_\kappa\) given by constants. Isometries over \(k\)
fix the specified copy of \(k\); the elements of \(\kappa\) outside
that copy may move. The small fields in
Theorem~\ref{lem:hahn-small-isometry-extension} may have infinite
transcendence degree. For each such \(L\) and each finite list
\(r_1,\ldots,r_n>0\), Lemma~\ref{lem:hahn-arbitrary-radii}
will give \(b_i\) with \(|b_i|=r_i\) such that, for every polynomial
\(P=\sum_d a_d X^d\in L[X_1,\ldots,X_n]\),
\[
  |P(b)|=\max_{a_d\ne0}|a_d|\prod_{i=1}^{n}r_i^{d_i}.
\]
The right side is zero for \(P=0\). Requiring it to be at most
\(|P(b)|\) says exactly that each individual weighted coefficient is
at most \(|P(b)|\); the reverse bound is the ultrametric inequality.
For the empty tuple this is the norm of the constant polynomial.
The companion \emph{Resolution of Singularities over F-finite Fields},
\S7.4, Theorem~7.7, p.~40, states the completeness, algebraic
closedness, extension and Gauss assertions together. The ground-field
conditions and the smallness convention above are those of the
anonymous \emph{Resolution} formalization
\hypertarget{use-3-39}{}\cite{work:anonymous-resolution-2026}. 

\section{Spherical completeness and algebraic closure}

A closed ball in a real-valued field is \(B(a,r)=\{x:|x-a|\le r\}\),
where \(r\ge0\). A field is \emph{spherically complete} if every
nonempty chain of such balls has a common point. In a Hahn field a ball
of positive radius \(r=e^{-\gamma}\) specifies precisely the
coefficients of its centre in exponents \(<\gamma\). The coefficient
at \(\gamma\) remains free. It is the compatibility of these prescribed
coefficients that gives spherical completeness.

\begin{lemma}[Spherical completeness (A1)]\leavevmode\label{lem:hahn-spherical}\BookResult{Spherical completeness (A1)}
For every field \(\kappa\), a nonempty pairwise intersecting family of
closed balls in \(\Omega_\kappa\) has nonempty intersection. In
particular \(\Omega_\kappa\) is spherically complete. The family may
have arbitrary cardinality and may contain a ball of radius zero.
\end{lemma}
\begin{proof}
We use the coefficient construction of Poonen
\cite[\S5, Lemma~4(2), pp.~8--9]{work:poonen-1993}.
For any two members of the family, a point common to them gives
\[
            |a-a'|\le\max(r,r').                         \tag{A1.1}
\]
For \(\alpha\in\mathbb R\), choose the coefficient at \(\alpha\)
of any centre \(a\) whose radius satisfies \(r<e^{-\alpha}\);
if there is no such ball, choose zero. Denote the result by
\(c_\alpha\). For two eligible centres the displayed inequality
gives \(|a-a'|<e^{-\alpha}\), so their coefficients agree at
\(\alpha\).

To see why these coefficients form a Hahn series, take a nonempty
subset \(S\) of their nonzero exponents and choose \(\alpha_0\in S\).
A ball qualifying at \(\alpha_0\) qualifies also at every
\(\beta\le\alpha_0\). Its centre thus agrees with \(c_\beta\) on
this whole initial segment. The nonempty set
\(S\cap(-\infty,\alpha_0]\) has a least member in that centre's
well-ordered support, and this member is least in \(S\). Set
\(c=\sum c_\alpha t^\alpha\). For each \(B(a,r)\), \(c\) agrees with
\(a\) at every exponent with \(e^{-\alpha}>r\). If \(|c-a|>r\),
the least exponent of \(c-a\) would be one of these, a contradiction.
For \(r=0\) all coefficients are prescribed, so the construction
then gives the centre itself. A chain is pairwise intersecting.
\end{proof}

\begin{theorem}[Metric completeness (H1)]\leavevmode\label{thm:hahn-standing-complete}\BookResult{Metric completeness (H1)}
For every field \(\kappa\), the norm metric on \(\Omega_\kappa\) is
complete.
\end{theorem}
\begin{proof}
Choose \(N_n\) increasing so that the \(N_n\)-th tail of a Cauchy
sequence has diameter at most \(2^{-n}\). By
Lemma~\ref{lem:hahn-spherical} the nested balls \(B(x_{N_n},2^{-n})\)
have a common point, which is the limit. See also Poonen
\cite[\S5, Proposition~6(1) and Corollary~4, pp.~8, 10]{work:poonen-1993}.
\end{proof}

Open balls lead to a useful variant in arbitrary rank. In a Hahn field
with exponents in any ordered abelian group \(\Gamma\), the ball
\(v(x-a)>\gamma\) prescribes the coefficients at all exponents
\(\le\gamma\), including the endpoint. For a nested family, the
prescribed coefficients agree because two intersecting balls have
centres agreeing wherever both prescribe a coefficient. Set the
remaining coefficients equal to zero. The initial-segment argument
of Lemma~\ref{lem:hahn-spherical} proves well-ordering in \(\Gamma\)
and gives a point in every ball. This is the open-ball assertion of
David Marker \hypertarget{use-3-343}{}\cite[\S2.4, Definition~2.43 and Lemma~2.44, p.~25]{work:marker-2018}
(\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2763}{source note}).

For example, this variant proves the simple-root form of Hensel's
lemma for a Hahn field of any rank, as in Marker
\cite[\S2.4, Lemma~2.40, p.~24]{work:marker-2018}
(\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2763}{source note}). Let \(f\) have coefficients in
the valuation ring, and let \(a_0\) be integral with \(v(f(a_0))>0\)
and \(v(f'(a_0))=0\). We seek a root with the residue of \(a_0\).
Stop if \(f(a_\beta)=0\). Otherwise put
\(\gamma_\beta=v(f(a_\beta))\) and
\(a_{\beta+1}=a_\beta-f(a_\beta)/f'(a_\beta)\). The correction has
valuation \(\gamma_\beta>0\), so the residue is unchanged and the
derivative remains a unit. Taylor expansion with integral coefficients
gives \(v(f(a_{\beta+1}))\ge2\gamma_\beta\). At a limit ordinal
\(\lambda\) take \(a_\lambda\) in all the open balls
\(v(x-a_{\beta+1})>\gamma_\beta\) for \(\beta<\lambda\).
These balls are nested: later corrections lie strictly above each
earlier bound, and the same bounds were imposed at previous limits.
The point is integral, with the original residue and unit derivative.
Since \(f(x)-f(y)\) is divisible by \(x-y\) over the valuation ring,
\(v(f(a_\lambda))>\gamma_\beta\) for every \(\beta<\lambda\).
Unless a root has been reached this would give distinct elements of
\(\Gamma\) at every stage of an ordinal of cardinality \(>\#\Gamma\).
Hence a root occurs.

An isometric extension \(F\subseteq E\) is \emph{immediate} if the
inclusion induces equality of value groups and an isomorphism of
residue fields. Wolfgang Krull proved that a Hahn field has no proper
immediate extension \cite[\S13, Satz~26, pp.~193--194]{work:wolfgang-krull-allgemeine-bewertungstheorie}.
Poonen's proof finds a best approximation in the smaller field, then
improves it by matching the leading residue
\cite[\S5, proof of Theorem~1, p.~9]{work:poonen-1993}. In the
real-valued case the ball argument gives a nearest element in any
spherically complete subfield, a conclusion also used on its own.

\begin{lemma}[Best approximation and immediate extensions (A3)]\leavevmode\label{lem:hahn-best-approximation}\BookResult{Best approximation and immediate extensions (A3)}
If \(F\subseteq E\) is an isometric inclusion of nonarchimedean
valued fields and \(F\) is spherically complete, then every \(x\in E\)
has a best approximation \(c_0\in F\), that is,
\(|x-c_0|\le|x-c|\) for all \(c\in F\). If the extension is
immediate, \(E=F\).
\end{lemma}
\begin{proof}
In \(F\), form the balls \(B_c=B(c,|x-c|)\) for \(c\in F\).
If \(|x-c|\le|x-d|\), then \(|c-d|\le|x-d|\), so \(B_c\subseteq B_d\).
A point \(c_0\) in their common intersection satisfies
\(|x-c_0|\le\max(|x-c|,|c-c_0|)\le|x-c|\) for every \(c\).
Now suppose the extension is immediate and \(x\notin F\). Choose
\(e\in F^\times\) with \(|e|=|x-c_0|>0\). The element
\(z=(x-c_0)/e\) has norm one in \(E\). Choose \(d\in F^\circ\)
lifting its residue. Then \(|z-d|<1\), and
\[
             |x-(c_0+ed)|=|e|\,|z-d|<|x-c_0|,
\]
contradicting minimality. The matching of first values and then
residues also occurs in the Hahn-field argument of
Marker \cite[\S2.4, Lemma~2.46, p.~25]{work:marker-2018}
(\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2765}{source note}).
\end{proof}

\begin{lemma}[Residues of algebraic extensions (A4)]\leavevmode\label{lem:hahn-algebraic-residue}\BookResult{Residues of algebraic extensions (A4)}
For an algebraic extension of valued fields \(E/F\), the residue
extension \(\widetilde E/\widetilde F\) is algebraic. An algebraically
closed valued field \(A\) has divisible value group and algebraically
closed residue field. Both assertions include trivial valuations and
arbitrary characteristics.
\end{lemma}
\begin{proof}
These implications appear in Marker
\cite[Exercises~1.7(a), 1.8(b), p.~5]{work:marker-2018}
(\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2764}{source note}). Engler and Prestel deduce the
first from the finite-extension inequality
\hypertarget{use-3-173}{}\cite[Corollary~3.2.3 and Theorem~3.2.4, pp.~62--63]{work:engler-prestel-2005}
(\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2725}{source note}). Here one can see the required
relation directly. For \(y\in E^\circ\), choose a nonzero polynomial
over \(F\) vanishing at \(y\). Divide by a coefficient of largest
absolute value. All coefficients are now integral and one is \(1\).
The reduction is consequently a nonzero polynomial over \(\widetilde F\)
vanishing at \(\bar y\).

For \(a\in A^\times\) and \(n\ge1\), an \(n\)-th root \(b\in A\)
has \(|b|^n=|a|\). For the residue assertion, lift a monic polynomial
over \(\widetilde A\) to a monic polynomial over \(A^\circ\) and
split it in \(A\). Every root is integral: at an element of norm
\(>1\) the leading term has strictly larger norm than each lower
term. Reducing the factorization gives a full linear factorization
in \(\widetilde A\). This is also the algebraically closed case in
the proof of Engler and Prestel's Theorem~3.2.11
\cite[p.~67, first paragraph]{work:engler-prestel-2005}
(\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2726}{source note}).
\end{proof}

\begin{theorem}[Algebraic closedness (H2)]\leavevmode\label{thm:hahn-standing-algclosed}\BookResult{Algebraic closedness (H2)}
For every algebraically closed field \(\kappa\), the real Hahn field
\(\Omega_\kappa\) is algebraically closed.
\end{theorem}
\begin{proof}
Saunders Mac Lane proved this for every divisible ordered abelian
exponent group and every algebraically closed coefficient field
\hypertarget{use-3-321}{}\cite[Theorem~1, pp.~889--890]{work:saunders-mac-lane-the-universality-of-formal-power-series}.
Here \(\mathbb R\) is divisible since \(\alpha/n\in\mathbb R\)
for every \(\alpha\in\mathbb R\) and \(n\ge1\).
The mechanism is Poonen's maximality criterion
\cite[\S5, Proposition~6(2) and Corollary~4, pp.~8, 10]{work:poonen-1993}.

Indeed \(\Omega=\Omega_\kappa\) is complete by
Theorem~\ref{thm:hahn-standing-complete} and \(|t|=e^{-1}\).
Extend its norm to an algebraic closure \(E\) by Conrad's theorem
\hypertarget{use-3-114}{}\cite[Lemma~6.1 and Theorem~6.4, pp.~10--11]{work:conrad-b-ostrowski}.
The extension is ultrametric since the integers still have norm
at most one. By Lemma~\ref{lem:hahn-values-residue} the value group is
already \(\mathbb R_{>0}\). By Lemma~\ref{lem:hahn-algebraic-residue}
the residue field of \(E\) is algebraic over \(\kappa\), hence equal
to it. Thus \(E/\Omega\) is immediate, so \(E=\Omega\) by
Lemmas~\ref{lem:hahn-spherical} and~\ref{lem:hahn-best-approximation}.
\end{proof}

\section{When can one prescribe the values of a Gauss tuple?}
\label{sec:hahn-weight-tests}

A Gauss tuple makes the triangle inequality for a polynomial
an equality with the largest of the term norms. Only terms of
the same norm can cancel at the maximum. Which terms can tie
depends on the requested radii and on the value group of the
coefficient field. For instance, over a trivially valued field
a single element of norm different from one automatically gives
Gauss evaluation, whereas a unit needs transcendental residue.
For two elements of the same norm their quotient is a unit.
It is the residue of that quotient that distinguishes the
monomials of any one total degree.

We use additive valuations in this section. The Gauss equality
is Kuhlmann's algebraic valuation independence%
~\hypertarget{use-3-308}{}\cite[\S6.4, (6.5), p.~150]{work:franz-viktor-kuhlmann-valuation-theory-chapter-6}.
For one nonzero element \(x\) the criterion of his
Lemma~6.38, p.~156, says that either no positive multiple of
\(v(x)\) belongs to the old value group, or some \(x^m/a\)
of value zero has transcendental residue, where \(m>0\) and
\(a\) lies in the old field. The nonzero condition matters.
Taking \(x=0\) would make (6.5) just evaluation of the
constant term. For \(x\ne0\) the finite upper bound in this
test is the value of a whole nonzero term, including the
monomial.

For several variables the right monomials to normalize come
from the integral relations among the values modulo the old
group. Kuhlmann uses such relations in Lemma~6.33,
\((3)\Rightarrow(1)\), p.~153, and asks for a criterion in
Exercise~6.5, p.~157. The following argument of GPT-6 Astra gives the test on any rational basis of
the relations. It also determines exactly when the tuple can
be chosen in a \emph{given} extension. This last restriction
distinguishes the question from constructing a new field
realizing a seminorm as in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=12}{the paper on mixed characteristic, Proposition~4.1}.

\begin{theorem}[Prescribed values for Gauss evaluation]\leavevmode\label{thm:c7-gauss-values}\BookResult{Prescribed values for Gauss evaluation}
Let \(L\subseteq E\) be valued fields with additive valuation \(v\)
and value groups \(\Gamma_L\subseteq\Gamma_E\) of arbitrary rank.
Fix any set \(I\) and values \(\gamma_i\in\Gamma_E\) for \(i\in I\).
Put
\[
 H=\{u\in\mathbf Z^{(I)}:u\cdot\gamma\in\Gamma_L\},
 \qquad H_{\mathbf Q}=\mathbf Q\otimes_{\mathbf Z}H.
\]
Choose \(h_j\in H\), \(j\in J\), forming a rational basis of
\(H_{\mathbf Q}\), and \(a_j\in L^\times\) with
\(v(a_j)=h_j\cdot\gamma\).
For \(b_i\in E^\times\) with \(v(b_i)=\gamma_i\), the equality
\[
 v\left(\sum_d c_db^d\right)
    =\min_{c_d\ne0}\{v(c_d)+d\cdot\gamma\}
\]
holds for every nonzero polynomial over \(L\) if and only if
the residues \(\overline{b^{h_j}/a_j}\), \(j\in J\), are
algebraically independent over \(\widetilde L\).
Such a tuple \(b\) exists if and only if
\[
 \dim_{\mathbf Q}H_{\mathbf Q}
       \le \operatorname{trdeg}_{\widetilde L}\widetilde E .
\]
Neither field needs to be complete or algebraically closed.
\end{theorem}
\begin{proof}
Clear a monomial denominator to extend Gauss equality to Laurent
polynomials. Lift any nonzero residue relation coefficientwise,
using units for the nonzero coefficients. Substitution of
\(b^{h_j}/a_j\) gives distinct exponents by rational independence
of the \(h_j\). Every nonzero term has value zero, so the Gauss
identity contradicts vanishing of the reduction.

Conversely, choose a term \(c_{d_0}b^{d_0}\) of least value.
For all terms tied with it, \(d-d_0\in H\). Choose \(s\) of
the \(h_j\) spanning these differences over \(\mathbf Q\).
Together they generate a free abelian subgroup of rank \(s\),
being supported on finitely many coordinates with rational span
of dimension \(s\). Choose an integral basis \(u_\ell\) of it
and \(e_\ell\in L^\times\) of value \(u_\ell\cdot\gamma\).
Set \(z_\ell=\overline{b^{u_\ell}/e_\ell}\).

The selected independent residues are Laurent monomials in the
\(z_\ell\) up to scalar factors in \(\widetilde L^\times\), by
canceling powers of \(b\). Thus \(\widetilde L(z_\ell)\) has
transcendence degree \(s\), and the \(z_\ell\) are independent.
For \(s=0\) there is a unique term of least value.
After division by the chosen term and reduction, the terms of
greater value vanish and the others give distinct Laurent
monomials in the \(z_\ell\) with nonzero coefficients in
\(\widetilde L\). Their sum is nonzero. This proves the equality.

An independent family indexed by \(J\) requires residue
transcendence degree at least \(\#J=\dim_{\mathbf Q}H_{\mathbf Q}\).
For the converse we now construct a tuple under this dimension
bound.
Choose \(S\subseteq I\) so that the classes of the \(\gamma_i\)
for \(i\in S\) form a basis of the span of all these classes in
\(\mathbf Q\otimes_{\mathbf Z}(\Gamma_E/\Gamma_L)\).
For each \(j\in I\setminus S\) we obtain
\[
 h_j=m_j\mathbf e_j+\sum_{i\in S}n_{ji}\mathbf e_i\in H,
 \qquad m_j>0 ,
\]
where the \(\mathbf e_i\) are coordinate vectors and only finitely
many integers \(n_{ji}\) are nonzero. Clear denominators and
multiply further to kill the torsion of the individual relation
in \(\Gamma_E/\Gamma_L\). Projection away from \(S\) identifies
\(H_{\mathbf Q}\) with \(\mathbf Q^{(I\setminus S)}\), by
independence on \(S\) and the displayed relations. Thus these
\(h_j\) give a rational basis and we may use the test with them.

Choose arbitrary elements of the prescribed values on \(S\).
Well-order \(I\setminus S\) with order type its initial ordinal.
At stage \(j\), let \(D\) be the field generated over
\(\widetilde L\) by the earlier normalized residues.
Its transcendence degree is strictly less than
\(\#(I\setminus S)\), even for singular cardinals.
Start with any element of value \(\gamma_j\) and let
\(c\ne0\) be its normalized monomial residue for \(h_j\).
If \(c\) is transcendental over \(D\), keep this element.
Otherwise choose \(t\in\widetilde E\) transcendental over \(D\),
possible by the dimension bound, and multiply the element
by a unit lifting \(t\). Its normalized residue becomes
\(ct^{m_j}\), transcendental over \(D\), since algebraicity
would force \(t\) to be algebraic. No earlier residue is changed.
The required independence follows, since every polynomial
relation involves only finitely many indices. The construction
also covers an empty set of relations.
\end{proof}

\paragraph{Example with two tied weights.}
Let \(L\) be trivially valued, \(I=\{1,2\}\) and
\(\gamma_1=\gamma_2=\gamma\ne0\). Then \(H\) is generated by
\((1,-1)\). A pair of elements of value \(\gamma\) gives
Gauss evaluation exactly when \(\overline{b_1/b_2}\) is
transcendental over \(L\). Thus in \(L((t^{\mathbb R}))\)
the two coordinates can each be Gauss on their own, yet no
such pair is Gauss. Over \(\kappa((t^{\mathbb R}))\) one
transcendental constant \(\alpha\) over \(L\) suffices.
Take \(b_1=\alpha t^\gamma\) and \(b_2=t^\gamma\).
In contrast, if the two classes of values are rationally
independent, \(H=0\) and no extra residue is needed.

\subsection*{One choice for every system of weights}

For a small subfield of a Hahn field we can do more. The
following construction of GPT-6 Astra
makes the constants independent of the requested weights.
A coefficient in the ground field can itself be a series
of nonzero value. We must therefore keep track of the leading
coefficients of \emph{all} ground-field elements.

\begin{corollary}[One choice of coefficients for all weights]\leavevmode\label{cor:c7-gauss-all}\BookResult{One choice of coefficients for all weights}
Let \(\Gamma\) be an ordered abelian group, \(\kappa\) any
uncountable field and \(L\subseteq\kappa((t^\Gamma))\)
a subfield of cardinality less than \(\#\kappa\).
There exist \(\alpha_i\in\kappa^\times\), \(i\in I\),
such that \((\alpha_i t^{\gamma_i})_{i\in I}\) gives Gauss
evaluation over \(L\) for every assignment of the
\(\gamma_i\in\Gamma\) if and only if \(\#I\le\#\kappa\).
\end{corollary}
\begin{proof}
For necessity take all \(\gamma_i=0\) in
Theorem~\ref{thm:c7-gauss-values}. For sufficiency, the subfield
of \(\kappa\) generated by the leading coefficients of
\(L^\times\) has cardinality at most \(\max(\#L,\aleph_0)\).
This cardinal is strictly less than \(\#\kappa\). By
Lemma~\ref{lem:hahn-residual-cardinal} a transcendence basis over
that subfield has cardinal \(\#\kappa\), so we can take distinct
members \(\alpha_i\) for all \(i\in I\). At the least of the
term values of a nonzero
polynomial, the coefficient is the sum of the corresponding
leading coefficients times distinct monomials in the \(\alpha_i\).
It cannot vanish, for any assignment of the weights.
\end{proof}

Returning to the absolute value \(|t^\gamma|=e^{-\gamma}\),
we obtain the following form used for charts.

\begin{lemma}[Arbitrary finite Gauss radii]\leavevmode\label{lem:hahn-arbitrary-radii}\BookResult{Arbitrary finite Gauss radii}
Let \(\kappa\) be algebraically closed with
\(\aleph_0<\#\kappa\), and let \(L\subseteq\Omega_\kappa\)
be any subfield with \(\#L<\#\kappa\). For every finite
\(n\ge0\) and every tuple \(r_i>0\), there exists
a tuple \(b\in\Omega_\kappa^n\) with \(|b_i|=r_i\) and
\[
   |P(b)|=\max_d |a_d|\prod_i r_i^{d_i}
   \qquad\left(P=\sum_d a_dX^d\in L[X_1,\ldots,X_n]\right).
\]
Here \(L\) need not lie in the constant field.
\end{lemma}
\begin{proof}
Take \(\Gamma=\mathbb R\) and \(\gamma_i=-\log r_i\) in
Corollary~\ref{cor:c7-gauss-all}. Its cardinal hypothesis holds
since \(n\) is finite. Thus \(b_i=\alpha_i t^{-\log r_i}\)
gives the equality, and \(|b_i|=e^{\log r_i}=r_i\). Each
individual coefficient bound follows, including the zero
coefficients outside the support. For \(n=0\) this is the
identity on constants.
\end{proof}

\section{Isometries and Gauss coordinates over small subfields}

The
\href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=99}{paper on varieties, Proposition~12.5},
treats fields of finite transcendence degree. The
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=40}{paper on \(F\)-finite fields, Theorem~7.7},
needs every subfield of cardinality less than the residue
cardinal. We give both the assertion over the prime field used
in the anonymous proof~\cite{work:anonymous-resolution-2026}
and the associated embedding assertion over a given field.

\begin{theorem}[The large real Hahn field]\leavevmode\label{thm:hahn-standing-large}\BookResult{The large real Hahn field}
Let \(p\) be any prime, \(k=\mathbf F_p\) and \(\kappa\)
an uncountable algebraically closed \(k\)-field. Put
\(\Omega=\kappa((t^{\mathbb R}))\), with the constant
embedding of \(k\) and \(|t|=e^{-1}\). Then \(\Omega\)
is complete and algebraically closed, and has the following
four properties.
\begin{enumerate}
\item Every nonzero element of \(k\) has norm one.
\item For every intermediate field \(L\) with
\(\max(\#L,\aleph_0)<\#\widetilde\Omega\) and every isometric
\(k\)-embedding \(\sigma:L\to\Omega\), there is a
\(k\)-automorphism \(j\) of \(\Omega\) satisfying
\[
 j(z)=\sigma(z)\quad(z\in L),\qquad |j(x)|=|x|\quad(x\in\Omega).
\]
\item For each such \(L\), each \(n\ge0\), and all positive
real \(r_1,\ldots,r_n\) there exist \(b_i\in\Omega\)
with \(|b_i|=r_i\) such that, for every polynomial over \(L\),
\[
 \left|\sum_d a_db^d\right|
       =\max_d |a_d|\prod_i r_i^{d_i}.
\]
\item The image of \(k\) itself is small, that is,
\(\max(\#k,\aleph_0)<\#\widetilde\Omega\).
\end{enumerate}
\end{theorem}
\begin{proof}
By Lemmas~\ref{lem:hahn-spherical} and~\ref{lem:hahn-values-residue}
and Theorems~\ref{thm:hahn-standing-complete}
and~\ref{thm:hahn-standing-algclosed}, \(\Omega\) is spherically
complete, complete and algebraically closed, has all positive
real values and has residue field \(\kappa\). The leading
exponent of a nonzero constant is zero. This proves the first
assertion, and the last follows from
\(\max(\#k,\aleph_0)=\aleph_0<\#\kappa\).

Now \(\#L<\#\kappa\), so Theorem~\ref{PFF-ISO} gives an
isometric automorphism extending \(\sigma\). It fixes \(k\)
because \(k\subseteq L\) and \(\sigma\) fixes \(k\).
Lemma~\ref{lem:hahn-arbitrary-radii} gives the third assertion,
including the empty tuple. Its equality implies the bound for
each coefficient, and conversely those bounds imply the
equality by the ultrametric inequality. No finiteness of
\(\operatorname{trdeg}_k L\) occurs in either step.
\end{proof}

\paragraph{A common target over an arbitrary ground field.}
Given a field \(k_0\) and a cardinal \(c\), take
\(\kappa=\overline{k_0(U)}\) for independent variables indexed
by a set \(U\) of cardinality greater than
\(\max(c,\#k_0,\aleph_0)\). This choice is made once. For
every real-valued ultrametric field \(E/k_0\) of cardinality
less than \(\#\kappa\), trivially valued on \(k_0\), the
constant embedding \(k_0\to\Omega_\kappa\) and the given
embedding \(k_0\to E\) are isometric.
Proposition~\ref{PFF-SMALL} supplies an isometric
\(k_0\)-embedding \(E\to\Omega_\kappa\).
Here the spherical completeness, value group and algebraic
closedness of the Hahn field hold in the characteristic of
\(k_0\). The prime-field assumption in the theorem serves
to specify its ground field and ensure smallness.

\section{Examples and limits of the hypotheses}

\paragraph{Small subfields and the two extension questions.}
If the base field is \(L=\Omega\), any proposed single Gauss
coordinate \(b\) of radius one is a root of the polynomial
\(X-b\in L[X]\). The coefficient of \(X\) contributes one
to the required inequality, while the evaluated norm is zero.
Thus this base cannot satisfy the asserted Gauss condition.
Indeed \(\#L\ge\#\widetilde\Omega\).

\phantomsection\label{ex:hahn-shift}
The same choice of \(L\) can obstruct extension of an isometry.
Choose an uncountable set \(J\), let
\[
 \kappa=\overline{\mathbb F_p(z_j:j\in J)(x_0,x_1,x_2,\ldots)},
\]
with all displayed variables algebraically independent, and choose
an algebraic closure inside a fixed ambient algebraic closure.
The shift \(x_n\mapsto x_{n+1}\), fixing all \(z_j\), extends
to a field isomorphism from \(\kappa\) onto the algebraic closure
\(\kappa'\) of \(\mathbb F_p(z_j:j\in J)(x_1,x_2,\ldots)\)
inside \(\kappa\). Here we use the extension theorem for algebraic closures~\hypertarget{use-3-40}{}\cite[Tag~\StackTag{09GV}]{Stacks}. The subfield \(\kappa'\) is
proper since \(x_0\) is transcendental over it.
Apply this map coefficientwise to Hahn series. Supports and least
exponents are unchanged, so the resulting endomorphism of
\(\Omega_\kappa\) is an isometric \(\mathbb F_p\)-embedding.
Its image consists of series with coefficients in \(\kappa'\),
so it misses the constant \(x_0\). For \(L=\Omega_\kappa\),
an extending automorphism would have to equal this proper
embedding on its entire domain, which is impossible.

On the other hand, in this very example
\(L=\mathbf F_p(x_0,x_1,\ldots)\) is countable and has
infinite transcendence degree. It is small since \(\kappa\)
is uncountable. The same shift on this smaller field
\emph{does} extend to an isometric automorphism. The unused
independent \(z_j\) allow the two residue bases to be matched.

\paragraph{An embedding that changes the norm.}
The subfield \(L=\mathbf F_p(t)\) is small. The embedding
\(t\mapsto t^2\) cannot be the restriction of any isometric
automorphism because \(e^{-2}\ne e^{-1}\).

\paragraph{The coefficient field.}
In \(\mathbf F_3((t^{\mathbb R}))\) a root of \(X^2+1\)
would have norm one and would reduce to a root in
\(\mathbf F_3\), where the only squares are \(0,1\).
Thus spherical completeness alone does not give algebraic
closedness. With \(\kappa=\overline{\mathbf F_p}\) the
Hahn field is algebraically closed, but
\(\#\widetilde\Omega_\kappa=\aleph_0\). Even the prime field
then fails the strict inequality defining smallness.

\paragraph{The exponent group.}
The Laurent series field \(\kappa((t))\), with \(|t|=e^{-1}\),
is complete and has nonzero values \(e^{-n}\), \(n\in\mathbf Z\).
There is no element of radius \(e^{-\sqrt2}\). The extension
criterion uses the actual value groups. For Gauss coordinates
of every real radius, the value group must contain all those radii.

\paragraph{A well-ordered support with an accumulation point.}
Consider the expansion attributed to Abhyankar%
~\hypertarget{use-3-3}{}\cite{work:shreeram-abhyankar-two-notes-on-formal-power-series}
by Kuhlmann~\hypertarget{use-3-302}{}\cite[Example~3.12, (3.1), pp.~11--12]{work:arxiv-1004-2135}.
In characteristic \(p\), put
\[
    y=\sum_{j\ge1}t^{-1/p^j},\qquad
    y_n=\sum_{j=1}^n t^{-1/p^j}.
\]
The exponents increase to zero and form a well-ordered set.
In the Hahn field \(y^p-y=t^{-1}\), since Frobenius shifts the
exponents by one place. This identity is coefficientwise.
Indeed in the convolution for the \(p\)-th power every
nondiagonal tuple lies in an orbit of size \(p\) under cyclic
permutation, and its orbit contributes zero. The finite sums
satisfy
\[
     y_n^p-y_n=t^{-1}-t^{-1/p^n}.
\]
The last term has norm \(e^{1/p^n}\), tending to one.
Likewise \(|y_{n+1}-y_n|=e^{1/p^{n+1}}\), so the finite
sums are not Cauchy. Summability of the Hahn family is
essential to the displayed identity.

\endgroup
\chapter{Auxiliary factors for adjoining roots}\label{chapter:4}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\expandafter\def\csname mm\endcsname{\mathfrak m}
\expandafter\def\csname HH\endcsname{\widehat R}
\expandafter\def\csname CC\endcsname{\mathcal C}
\expandafter\def\csname abs\endcsname#1{\lvert#1\rvert}
\section*{A scale for Newton approximation}\addcontentsline{toc}{section}{A scale for Newton approximation}

Let \(U\) be the parameter of a uniformization state in characteristic
\(p>0\). A root adjunction puts a simple root \(a\) of a polynomial
\(f\) into the next chart. We know \(U^q\), where \(q=p^j\), and want
to approximate \(a\) by fractions in the old chart. The first Newton
error is \(\Delta=U^q-a\). We seek a nonzero scale \(\beta_b\) in
the ambient field such that, in the completed target ring \(\HH\),
\[
 \Delta/\beta_b\in\HH,\qquad
 \varepsilon_m=\beta_b^{m-1}f^{[m]}(a)/f'(a)\in\mu\HH
 \quad(m\ge2).
\]
Here \(f^{[m]}(a)\) is the coefficient of \(Z^m\) in \(f(a+Z)\), and \(\mu\) is the product of \emph{all} target boundary coordinates.
The first inclusion puts the normalized initial error in the target. The second
gives a fresh factor of \(\mu\) at each correction. The calculation
after Theorem~\ref{thm:ffa-consumer} explains how this puts the
adjoined root in the monomial-fraction closure.

We construct the scale using the step after the adjunction. A ramified
successor gives a toric leading term whose removal leaves a small element of
the completed successor centre. An exchange successor gives a Taylor
expansion whose linear term measures the error. Both use the same
separation bound on the other roots of \(f\), but the former can meet
its endpoint. We will need to divide the centre ideal by the entire
boundary product in that case.

The paired-step assertion is Proposition~14.14(A) of the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=96}{anonymous exposition on \(F\)-finite fields},
\S14.4, pp.~94--96 (7~December 2026), and comes from the
anonymous formal proof~\hypertarget{use-4-39}{}\cite{work:anonymous-resolution-2026}.
GPT-6 Astra supplied the written reconstruction,
including the filtered division theorem for arbitrary ideals of small
elements and the endpoint calculation for roots of any multiplicity.

Throughout, \(\Omega\) is a complete field with a real-valued
nonarchimedean absolute value. A subring is \emph{bounded} when all its
elements have absolute value at most one. For a bounded subring \(S\),
put \(I_S=\{s\in S:\abs{s}<1\}\). This is an ideal: the ultrametric
inequality proves closure under addition and boundedness proves closure
under multiplication by \(S\). Define its \emph{evaluated completion} by
\[
 \widehat S=\left\{\lim_{n\to\infty}s_n\in\Omega:
 s_n\in S,\quad s_{n+1}-s_n\in I_S^n\ \text{for every }n\geq0\right\}.
 \tag{0.1}\label{eq:ffa-completion}
\]
We use the absolute value on \(\Omega\) for the limit in this
definition. Each sequence must satisfy both the congruences and
convergence in \(\Omega\).

Our target ring \(R\) is bounded and \(I_R\) is finitely generated.
In the application, \(R\) is the regular local ring of the chart. Its maximal ideal is generated by
the boundary coordinates \(x_1,\ldots,x_r\) and the remaining regular
parameters. All these generators have absolute value less than one,
the boundary coordinates are nonzero, and \(r>0\). We retain
\[
 \mu=\prod_{i=1}^{r}x_i\ne0,\qquad \mu\in I_R.
 \tag{0.2}\label{eq:ffa-boundary}
\]
All products and quotients are computed in \(\Omega\).

\section{Controlled operations in the completed target}

To divide a limit by \(\mu\), we must know the ideal powers in
which its approximants and their differences lie. Write
\(\CC_d=\CC_d(R)\) for the set of limits in
\eqref{eq:ffa-completion} admitting representatives entirely in
\(I_R^d\), with \(I_R^0=R\).

\begin{lemma}[Filtration and diagonal approximation]\leavevmode\label{lem:ffa-filtration}\BookResult{Filtration and diagonal approximation}
There is \(c\) with \(0<c<1\) such that \(\abs z\leq c^n\) for
every \(z\in I_R^n\). The set \(\CC_0=\HH\) is a bounded subring,
\(\CC_n\) is an additive subgroup, \(\CC_n\CC_m\subset\CC_{n+m}\),
and every element of \(\CC_n\) has absolute value at most \(c^n\).
Every \(z\in\HH\) with \(\abs z<1\) belongs to \(\CC_1\).
More generally, for any bounded \(R\), if
\(s_0\in\CC_d\), \(s_{n+1}-s_n\in\CC_{d+n}\), and \(s_n\to f\),
then \(f\in\CC_d\).
\end{lemma}

\begin{proof}
Choose a finite generating tuple of \(I_R\), and take \(c\in(0,1)\)
at least the maximum of its absolute values. In the zero-ideal case
any \(c\in(0,1)\) works. Each element of \(I_R^n\) is a finite sum
of products of \(n\) generators with bounded coefficients. The
ultrametric inequality gives the asserted estimate.

For addition and negation, use termwise operations on the defining
sequences. For products, if \(a_k\to a\) and \(b_k\to b\), then
\[
 a_{k+1}b_{k+1}-a_kb_k
 =(a_{k+1}-a_k)b_{k+1}+a_k(b_{k+1}-b_k)\in I_R^k.
\]
If the two sequences lie in \(I_R^n\) and \(I_R^m\), their product
lies in \(I_R^{n+m}\). The estimates survive passage to the limit.
Constant sequences embed \(R\) in \(\CC_0\), including its identity.
For \(\abs z<1\), all sufficiently late terms of a sequence for \(z\)
have absolute value less than one, hence belong to \(I_R\). Shifting
the sequence preserves the required increment condition since
\(I_R^{k+N}\subset I_R^k\). This proves the assertion about \(\CC_1\).

For the last assertion choose \(a_j\in I_R^d\) representing \(s_0\)
and \(e_{i,j}\in I_R^{d+i}\) representing \(s_{i+1}-s_i\),
with successive differences in \(I_R^j\) in both cases.
Choose strictly increasing \(j_k\ge k\) such that \(a_{j_k}\) and
the \(k\) entries \(e_{i,j_k}\), \(i<k\), are each within
\(2^{-k}\) of their limits. Set
\[
 r_k=a_{j_k}+\sum_{i<k}e_{i,j_k}\in I_R^d .
 \tag{1.1}\label{eq:ffa-diagonal}
\]
The ultrametric inequality gives \(\abs{r_k-s_k}\le2^{-k}\).
When \(k\) increases by one, the old summands change by elements of
\(I_R^k\), by telescoping from \(j_k\) to \(j_{k+1}\). The new
summand belongs to \(I_R^{d+k}\subset I_R^k\). Thus \(r_k\to f\)
with the required differences. This argument uses convergence of
the chosen representatives at each fixed \(i\).
\end{proof}

For a finitely generated \(I_R\), evaluation takes the abstract
completion \(\varprojlim R/I_R^n\) onto \(\HH\). Indeed, lifts of a
compatible family are Cauchy by the bound \(c^n\), and two such lifts
have the same limit. Conversely a sequence in \eqref{eq:ffa-completion}
has eventually constant residue in each \(R/I_R^n\).
The kernel of the projection of the abstract completion to \(R/I_R^d\)
for \(d\ge1\) is \(I_R^d\) times that completion
(\href{https://stacks.math.columbia.edu/tag/05GG}{Stacks Project, Lemma~10.96.3},
citing E.~Matlis, Theorem~15, with a proof by B.~Poonen).
Its image in \(\HH\) is exactly \(\CC_d\): shift a representative
of a kernel element until all entries lie in \(I_R^d\); the converse
follows by reducing such entries modulo \(I_R^d\).
The diagonal construction above also applies when arbitrary adic
representatives need not converge.

\begin{proposition}[Nested completions, series, and scaled ideals]\leavevmode\label{prop:ffa-calculus}\BookResult{Nested completions, series, and scaled ideals}
Let \(S\) be a bounded subring of \(\HH\).
\begin{enumerate}[label=(\roman*)]
\item We have \(\widehat S\subset\HH\).
\item If \(v,g_0,g_1,\ldots\in\HH\), then
\(\sum_{n\geq0}g_n(\mu v)^n\) converges and belongs to \(\HH\).
In particular, \((1+\mu v)^{-1}\in\HH\).
\item If \(I_S/\mu\subset\HH\), then every \(g\in\widehat S\)
with \(\abs g<1\) satisfies \(g/\mu\in\HH\).
\end{enumerate}
\end{proposition}

\begin{proof}
Every element of \(I_S\) belongs to \(\CC_1\) by
Lemma~\ref{lem:ffa-filtration}. Finite products and sums therefore
give \(I_S^n\subset\CC_n\). A defining sequence for an element
of \(\widehat S\) has initial term in \(\HH\) and increments
in \(\CC_n\). The diagonal assertion proves (i).

The \(n\)-th term in (ii) belongs to \(\CC_n\), because
\(\mu^n\in I_R^n\), and has absolute value at most \(c^n\).
The partial sums are Cauchy, so completeness of \(\Omega\) supplies
their limit. The diagonal assertion puts it in \(\HH\).
Apply this to the geometric series \(\sum_{n\geq0}(-\mu v)^n\).
Multiplication of its partial sums by \(1+\mu v\) and passage to
the limit gives one. Since \(\abs{\mu v}<1\), the denominator
is nonzero.

For (iii), shift a defining sequence \(u_n\) for \(g\) so that
all \(u_n\in I_S\), retaining \(u_{n+1}-u_n\in I_S^n\).
Put \(s_n=u_{n+1}/\mu\in\HH\). Every element of
\(I_S^{n+1}/\mu\) is a finite sum of products of \(n\) elements
of \(I_S\) and one element of \(I_S/\mu\), with bounded
coefficients from \(S\). Thus it belongs to \(\CC_n\).
It follows that \(s_{n+1}-s_n\in\CC_n\), whereas
\(s_n\to g/\mu\). The diagonal assertion applies again.
\end{proof}

The next state adjoins a small parameter and localizes at the
elements of absolute value one. In the fraction description of
localization (\href{https://stacks.math.columbia.edu/tag/00CM}{Stacks Project,
Definition~10.9.2}), the numerator detects smallness because each
allowed denominator has norm one.

\begin{lemma}[The next center and its full boundary quotient]\leavevmode\label{lem:ffa-center}\BookResult{The next center and its full boundary quotient}
Let \(S\subset\Omega\) be bounded with
\(I_S=(z_1,\ldots,z_t)\), and let \(\abs u<1\). Form
\[
 C=\{g/h:g,h\in S[u],\ \abs h=1\}.
\]
Then \(C\) is a bounded local ring and
\(I_C=(z_1,\ldots,z_t,u)C\). Suppose that \(C\subset\HH\),
that \(z_i/\mu\in\HH\) for every \(i\), and that a nonzero
\(\beta\) satisfies \(u/\beta,\beta/\mu\in\HH\).
Then \(I_C/\mu\subset\HH\), and every \(Q\in\widehat C\)
of absolute value less than one satisfies \(Q/\mu\in\HH\).
\end{lemma}

\begin{proof}
The localization is bounded. A fraction \(g/h\) is a unit precisely
when \(\abs g=1\), since then \(h/g\in C\). Writing \(g=s_0+ug_1\)
with \(s_0\in S\) and \(g_1\in S[u]\), we have \(\abs{ug_1}<1\).
Thus \(g/h\) is small precisely when \(s_0\in I_S\), giving
\(I_C=(I_S,u)C\) and locality.
Now \(u/\mu=(u/\beta)(\beta/\mu)\in\HH\). Since \(C\subset\HH\)
and every generator divided by \(\mu\) lies in \(\HH\), so does
\(I_C/\mu\).
Proposition~\ref{prop:ffa-calculus}(iii) proves the last assertion.
\end{proof}

\subsection{Division in each filtered degree}

We now let \(R\) be an arbitrary bounded subring of \(\Omega\).
Use the same sequence definition of \(\CC_d(R)\) and, for another
bounded subring \(S\), write \(\CC_d(S)\) for the corresponding
filtration. A single division on elements of \(I_S^a\) then
controls repeated divisions on limits in every higher degree.

\begin{theorem}[Filtered division and iteration]\leavevmode\label{thm:c7-filtered-division}\BookResult{Filtered division and iteration}
Let \(S\subseteq\widehat R\) be a subring, let
\(\lambda\in\Omega^\times\), and let \(a,b\ge0\) be integers.
Then
\[
 \lambda^{-1}I_S^a\subseteq\mathcal C_b(R)
 \quad\Longleftrightarrow\quad
 \lambda^{-m}\mathcal C_{ma+n}(S)
      \subseteq\mathcal C_{mb+n}(R)
       \quad\text{for all integers }m,n\ge0.
\]
In particular \(\mathcal C_n(\widehat R)=\mathcal C_n(R)\)
for all \(n\), including \(n=0\).
If \(R/I_R\) is a field then \(\widehat R\) is a henselian
local ring with residue field \(R/I_R\) and maximal ideal
\(\mathcal C_1(R)\).
\end{theorem}

\begin{proof}
Termwise addition and multiplication give
\(\mathcal C_i(R)\mathcal C_j(R)\subseteq\mathcal C_{i+j}(R)\)
just as in Lemma~\ref{lem:ffa-filtration}, for any bounded \(R\).
Also \(I_{\widehat R}=\mathcal C_1(R)\): a sequence converging
to a small element is eventually small, whereas a sequence
converging to a norm-one element eventually has norm one.

Suppose the left side of the displayed equivalence holds.
Since \(I_S\subseteq\mathcal C_1(R)\), multiplication first gives
\(\lambda^{-m}I_S^{ma+j}\subseteq\mathcal C_{mb+j}(R)\)
for every \(m,j\ge0\). Take \(x\in\mathcal C_{ma+n}(S)\) and
a defining sequence \(x_i\in I_S^{ma+n}\).
The terms of \(s_i=\lambda^{-m}x_{ma+n+i}\) belong to
\(\mathcal C_{mb+n}(R)\), and its increments to
\(\mathcal C_{mb+n+i}(R)\). The diagonal construction
\eqref{eq:ffa-diagonal} in degree \(d=mb+n\) puts
\(\lambda^{-m}x\) in \(\mathcal C_{mb+n}(R)\).
The converse follows from constant sequences with \(m=1,n=0\).
Taking \(S=\widehat R,\ \lambda=1,\ a=b=0\) gives one inclusion
for iteration. The other follows from \(R\subseteq\widehat R\).

For the local assertion, every element of \(\widehat R\) has
the residue of an approximant in \(R\), so reduction identifies
\(\widehat R/I_{\widehat R}\) with \(R/I_R\).
For \(z\in I_{\widehat R}\), the sum \(\sum_{k\ge0}z^k\)
converges in \(\Omega\), and its partial sums have successive
differences \(z^k\in\CC_k(R)\). The degree-zero diagonal puts
the sum in \(\widehat R\), where it inverts \(1-z\).
When \(R/I_R\) is a field, lifting an
inverse modulo \(I_{\widehat R}\) now shows that every norm-one
element is a unit. Let \(P\in\widehat R[T]\) be monic with a simple
residue root and choose a lift \(x_0\). Its derivative is a unit, so
\(\abs{P(x_0)}<1=\abs{P'(x_0)}^2\). The coefficients are integral
in the complete field \(\Omega\), exactly the situation of the
scalar Hensel estimate in K.~Conrad's \emph{Hensel's Lemma},
\hypertarget{use-4-119}{}\cite[Theorem~9.1, p.~18]{work:keith-conrad-hensel-s-lemma}.
To keep the root in \(\widehat R\), follow its Newton sequence in the
evaluated filtration:
\[
 x_{i+1}=x_i-P(x_i)/P'(x_i).
\]
All derivatives \(P'(x_i)\) here are units since the residue stays
fixed. Polynomial expansion gives \(P(x_{i+1})\in
P(x_i)^2\widehat R\). Hence \(|x_{i+1}-x_i|\le
\abs{P(x_0)}^{2^i}\), and the increments lie in
\(\mathcal C_{2^i}(R)\subseteq\mathcal C_i(R)\), since
\(P(x_0)\in\mathcal C_1(R)\). Completeness of \(\Omega\) gives
a limit, the degree-zero diagonal puts it in \(\widehat R\), and
polynomial continuity makes it a root with the prescribed
residue. This is the simple-root criterion of the Stacks Project,
Definition~10.153.1, \href{https://stacks.math.columbia.edu/tag/04GF}{Tag~04GF}.
\end{proof}

For the centre in Lemma~\ref{lem:ffa-center} the resulting estimate
is \(\mathcal C_{m+n}(C)\subseteq\mu^m\mathcal C_n(R)\),
by taking \(a=1,b=0,\lambda=\mu\).
Thus approximants of higher order carry corresponding powers
of the full boundary product.

The distinction between completions matters here. In characteristic
\(p>0\), take \(\Omega\) to be the completion of the union of
\(\mathbf F_p((t^{1/p^j}))\) for \(j\ge0\) with \(0<|t|<1\),
and \(R\) the union of their valuation rings.
Then \(I_R^2=I_R\), since every small element has a small
\(p\)-th root in \(R\). The abstract inverse limit of
\(R/I_R^n\) is \(\mathbf F_p\). The sequence image is the whole
valuation ring of \(\Omega\). Indeed each integral element can be
approximated by elements of \(R\) with its same residue. Their
increments belong to every positive power of \(I_R\).

\section{Root separation and the ramified alternative}

We return to the target \(R,\mu\) of \eqref{eq:ffa-boundary},
with \(I_R\) finitely generated. From now on \(\Omega\) is algebraically closed of characteristic
\(p>0\), \(q=p^j\) with \(j\geq1\), and \(a\) is a simple root of
\(f\in\Omega[T]\), except in the multiple-root calculation below.
Write \(f(a+Z)=\sum_{m\geq0}f^{[m]}(a)Z^m\).
These coefficients require no division by \(m!\). They are the
polynomial case of F.~K.~Schmidt's higher differential quotients,
as developed by H.~Hasse: Taylor coefficients in a separating
variable, with their product and power rules
\hypertarget{use-4-430}{}\cite[\S2, pp.~217--219, especially (3)--(4)]{work:hasse-schmidt-1937}.
The separation estimate of the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=16}{local uniformization paper},
\S4.3, p.~16, comes from the elementary symmetric coefficient
formula for a split polynomial
\hypertarget{use-4-307}{}\cite[\S5.2, after (5.5), p.~124]{work:franz-viktor-kuhlmann-valuation-theory-chapter-5-polynomials-o}.
Dividing out the simple factor identifies the individual quantities
whose norms must be small.

\begin{lemma}[Hasse quotients from separated roots]\leavevmode\label{lem:ffa-hasse}\BookResult{Hasse quotients from separated roots}
Suppose that every root \(\alpha\ne a\) of \(f\), counted with
its multiplicity, satisfies \(\abs{a-\alpha}\geq r>0\).
If \(\abs t\leq r\), then
\[
 \abs{t^{m-1}f^{[m]}(a)}\leq\abs{f'(a)}\qquad(m\geq1).
\]
If \(\abs t<r\), the inequality is strict for every \(m\geq2\).
\end{lemma}

\begin{proof}
Factoring the polynomial and using the simple root gives
\[
 f(a+Z)=f'(a)Z\prod_{\alpha\ne a}
       \left(1+\frac{Z}{a-\alpha}\right).
\]
Thus \(t^{m-1}f^{[m]}(a)/f'(a)\) is the elementary symmetric
sum of degree \(m-1\) in the \(t/(a-\alpha)\). Each factor has
norm at most one. If \(\abs t<r\) and \(m\ge2\), every product
has norm strictly below one, as does the sum, including an empty sum.
\end{proof}

\subsection{The exact Hasse threshold}

F.-V.~Kuhlmann's Lemma~5.6(b),(c)
\cite[\S5.2, pp.~124--125]{work:franz-viktor-kuhlmann-valuation-theory-chapter-5-polynomials-o}
counts roots of nonnegative value and recovers the minimum root
value from coefficients. At \(a\), the reciprocal of the normalized polynomial below
has roots \(1/(\alpha-a)\), with \(\alpha\ne a\). Working with its individual linear factors gives
both endpoint counts for every real radius \(s>0\), even when
\(s\) is outside the value group.

\begin{proposition}[The radii determined by the Hasse coefficients]
\leavevmode\label{prop:c7-hasse-radii}\BookResult{The radii determined by the Hasse coefficients}
Let \(f\) be a nonzero polynomial split over \(\Omega\), with
a root \(a\) of multiplicity \(d\ge1\), and write
\(b_i=f^{[d+i]}(a)/f^{[d]}(a)\).
For every real \(s>0\),
\[
 \max_i |b_i|s^i
     =\prod_{\alpha\ne a}\max\{1,s/|a-\alpha|\}.
\]
Here and below the other roots are counted with multiplicity.
The least and greatest maximizing indices are respectively the
numbers of other roots at distance \(<s\) and \(\le s\) from \(a\).
In particular
\[
 \min_{\alpha\ne a}|a-\alpha|
      =\min_{\substack{i\ge1\\ b_i\ne0}} |b_i|^{-1/i},
\]
where an empty minimum is \(+\infty\).
\end{proposition}

\begin{proof}
Cancellation of the factor at \(a\) gives
\[
 \sum_i b_iZ^i
   =\frac{f(a+Z)}{f^{[d]}(a)Z^d}
   =\prod_{\alpha\ne a}\left(1+\frac{Z}{a-\alpha}\right).
\]
For two nonzero polynomials, the coefficient at the sum of their
least maximizing indices has a unique summand of maximal weighted
norm. Any other pair with that sum has at least one index below
its own least maximizer. All earlier coefficients are strictly
smaller in weighted norm. The same argument with greatest indices
and later coefficients gives the other endpoint. Thus the weighted
norm multiplies and both extremal indices add. Applying this to the
linear factors gives the stated product and counts. Since \(b_0=1\),
the norm stays one exactly up to the first distance, equivalently
while \(s\le |b_i|^{-1/i}\) for every nonzero positive-index
coefficient. This proves the formula, including the constant product.
\end{proof}

At a simple root with at least one other root, the nearest other
root distance is therefore the largest admissible weak scale. For example, take
\(f(T)=(T-a)(T-a-d)\) with \(d\ne0\). Then \(f^{[2]}(a)=1\)
and \(f'(a)=-d\), so at \(\abs t=\abs d\) the second-order
inequality is an equality. More generally, the largest positive
index attaining equality at the first distance counts all the
nearest other roots with multiplicity.\footnote{Further textual details of Kuhlmann's chapter concern
\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2758}{a nonzero-root hypothesis},
\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2758}{the constant coefficient} and
\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2757}{normalization by the leading coefficient}.}

The ramified step supplies monomial expressions from the Perron
coordinate change (\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=21}{local uniformization paper, Lemma~5.5, p.~21};
see Lemma~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=696}{110.2} \href{https://hexagonmath.org/abs/2612.01837}{(Paper~4)} for the choice of
coordinates). Once they have been chosen, equality of absolute
values determines the exponent difference in the independent
coordinates. The norm-one coordinate remains in the quotient.

\begin{lemma}[Cancellation of the toric exponents]\leavevmode\label{lem:ffa-toric}\BookResult{Cancellation of the toric exponents}
Let \(\xi_1,\ldots,\xi_s\ne0\) have multiplicatively independent
absolute values, and let \(\abs\zeta=1\). Suppose that
\[
 b_i=\prod_k\xi_k^{A_{ik}}\zeta^{B_i},\qquad
 V=\prod_k\xi_k^{A_k}\zeta^B,
\]
where the exponents are integers. If \(\alpha_i\in\mathbb Z\)
and \(\abs{\prod_i b_i^{\alpha_i}}=\abs{V^q}\), then, for an
integer \(N\),
\[
 \frac{\prod_i b_i^{\alpha_i}}{V^q}=\zeta^N.
\]
\end{lemma}

\begin{proof}
The quotient equals
\(\prod_k\xi_k^{E_k}\zeta^N\), where
\(E_k=\sum_i\alpha_iA_{ik}-qA_k\) and
\(N=\sum_i\alpha_iB_i-qB\). Its absolute value is one.
Multiplicative independence forces every \(E_k=0\).
All denominators are nonzero by the hypotheses.
\end{proof}

In the ramified chart write \(V=U-c\). Its \(q\)-th power has the
same absolute value as \(a-c^q\); equality of values cancels the
independent exponents in their quotient. To extract another factor
\(\mu\) from the resulting small difference we must locate it in
the completed \emph{next centre}.

\begin{proposition}[The ramified auxiliary factor]\leavevmode\label{prop:ffa-ramified}\BookResult{The ramified auxiliary factor}
Put \(\Delta=U^q-a\). Suppose the other roots of \(f\) are at
distance at least \(\rho^q>0\) from \(a\). Assume the following
ramified data.
\begin{enumerate}[label=(R\arabic*)]
\item \(V=U-c\ne0\), \(\abs\Delta<\abs{V^q}\), and
\(\abs V\leq\rho\).
\item A bounded ring \(S'\) and a next center \(C\) satisfy
\(S'\subset\widehat C\subset\HH\). The center and its parameters
satisfy Lemma~\ref{lem:ffa-center}, including its scaled-generator
hypotheses for the full product \(\mu\).
\item For a unit \(e\in S'^{\times}\) and boundary elements
\(b_i\in S'\), we have
\(a-c^q=e\prod_i b_i^{\alpha_i}\), with integer exponents.
The \(b_i,V\) admit the representations of
Lemma~\ref{lem:ffa-toric}, and \(\zeta,\zeta^{-1}\in C\).
\item For every \(m\geq2\), the supplied quotient rule applies
to the pair
\((V^{q(m-1)}f^{[m]}(a),f'(a))\): whenever the numerator's
absolute value is at most the denominator's, their quotient is
in \(\HH\).
\end{enumerate}
Then the nonzero factor \(\beta_b=V^q\mu\) satisfies
\[
 \frac{\Delta}{\beta_b}\in\HH,\qquad
 \frac{\beta_b^{m-1}f^{[m]}(a)}{f'(a)\mu}\in\HH\quad(m\geq2).
 \tag{2.1}\label{eq:ffa-ramified-conclusion}
\]
\end{proposition}

\begin{proof}
The characteristic gives \(V^q=U^q-c^q\), hence
\(a-c^q=V^q-\Delta\). By (R1),
\(\abs{a-c^q}=\abs{V^q}\). Both \(e\) and \(e^{-1}\) belong
to the bounded ring \(S'\), so \(\abs e=1\).
Lemma~\ref{lem:ffa-toric} therefore gives
\((a-c^q)/V^q=e\zeta^N\) for an integer \(N\). Consequently
\[
 Q=\frac{\Delta}{V^q}=1-e\zeta^N\in\widehat C,
 \qquad \abs Q<1.
\]
Here \(\widehat C\) is a subring: the elementary termwise
addition and multiplication argument in
Lemma~\ref{lem:ffa-filtration} applies to any bounded base ring,
without finite generation. Lemma~\ref{lem:ffa-center} now gives
\(Q/\mu\in\HH\). This is the first assertion of
\eqref{eq:ffa-ramified-conclusion}.

Apply Lemma~\ref{lem:ffa-hasse} with \(t=V^q\) and
\(r=\rho^q\). By (R4),
\(H_m=V^{q(m-1)}f^{[m]}(a)/f'(a)\in\HH\) for every
\(m\geq2\). The required second quotient is exactly
\(\mu^{m-2}H_m\), which belongs to \(\HH\).
Finally \(V\mu\ne0\). In order \(m=2\) no spare power of \(\mu\)
remains in \(\mu^{m-2}H_m\). This is precisely where a choice of
\(V^q\) alone would demand a strict Hasse estimate at a possible
endpoint.
\end{proof}

\section{The exchange alternative}

An exchange expresses the scaled error as a difference between two
evaluations of \(a'\). Write \(h=D_1(a')\) for its linear Taylor
coefficient before the exchange. The available quotient in the
successor involves \(\phi(h)\). We need both Taylor remainders in
the same completed ring to pass from \(h\) to \(\phi(h)\).

\begin{lemma}[Completed Taylor tails and the transported derivative]\leavevmode\label{lem:ffa-exchange-tails}\BookResult{Completed Taylor tails and the transported derivative}
Let \(S'\subset\HH\) be bounded. Let maps \(D_i\) preserve
\(\widehat{S'}\), with \(D_0g=g\), and suppose that a map
\(\phi:S'\to\Omega\) is given on every \(g\in S'\) by the
convergent sum \(\sum_{i\geq0}D_i(g)\delta^i\).
Let \(a',h\in S'\), with \(D_1(a')=h\ne0\), and suppose that
\(\abs\delta<\abs h\). Choose \(w\in S'\) such that
\(D_i(w)=0\) for \(i\geq2\), and either
\[
 D_1(w)=1,\quad u=w-\phi(w),
 \qquad\text{or}\qquad
 w\ne0,\quad D_1(w)=w,\quad u=w/\phi(w)-1.
\]
If \(\beta\ne0\), \(\abs\beta=\abs u\), and
\(u/\beta,\beta/\mu\in\HH\), then
\(\delta/\beta\in\HH\), \(\delta\in\mu\HH\), and
\(\abs\delta=\abs\beta\). Moreover
\[
 \begin{aligned}
 Y_1&=\sum_{i\geq0}D_{i+2}(a')\delta^i\in\HH,\\
 Y_2&=\sum_{i\geq0}D_{i+1}(h)\delta^i\in\HH,\\
 \phi(a')&=a'+h\delta+\delta^2Y_1,\qquad
 \phi(h)=h+\delta Y_2,\qquad
 \abs{\phi(h)}=\abs h>0.
 \end{aligned}
 \tag{3.1}\label{eq:ffa-exchange-tails}
\]
\end{lemma}

\begin{proof}
Since \(\abs h\leq1\), we have \(\abs\delta<1\).
In the ordinary case the prescribed finite expansion of \(w\)
gives \(u=-\delta\). In the logarithmic case it gives
\(\phi(w)=w(1+\delta)\), which is nonzero, and
\(u=-\delta/(1+\delta)\). Thus in both cases \(\abs u=\abs\delta\).
We have \(u=\mu(\beta/\mu)(u/\beta)\in\mu\HH\).
In the logarithmic case Proposition~\ref{prop:ffa-calculus}(ii)
gives \((1+u)^{-1}\in\HH\), so
\(\delta=-u/(1+u)\in\mu\HH\) and
\(\delta/\beta=-(u/\beta)/(1+u)\in\HH\).
The ordinary case follows directly from \(\delta=-u\).

Proposition~\ref{prop:ffa-calculus}(i) gives
\(\widehat{S'}\subset\HH\). All coefficients in the two tails
therefore belong to \(\HH\); part (ii), with
\(\delta\in\mu\HH\), proves convergence and membership.
Splitting off finitely many terms in the stipulated convergent
series gives the identities in \eqref{eq:ffa-exchange-tails}.
Because \(Y_2\in\HH\) is bounded,
\(\abs{\phi(h)-h}\leq\abs\delta<\abs h\).
The ultrametric inequality now gives \(\abs{\phi(h)}=\abs h\).
\end{proof}

For the logarithmic Hasse derivation take \(a'=1+w\). The rule \(D_1w=w\) gives \(h=w\), whereas
\(\phi(h)=w(1+\delta)\). They have the same absolute value but
are distinct if \(w\delta\ne0\).
Thus the successor entries denoted by \(h,h_1\) in the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=87}{\(F\)-finite paper, Definition~14.5, p.~87},
are the corresponding transported elements \(\phi_0(h),\phi_1(h_1)\),
as in its quotient lists (q3)--(q5), p.~95
(\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=2694}{source note on the two twists}).

\begin{proposition}[The exchange auxiliary factor]\leavevmode\label{prop:ffa-exchange}\BookResult{The exchange auxiliary factor}
Put \(\Delta=U^q-a\), and assume the other roots of \(f\) are
at distance at least \(\rho^q>0\) from \(a\), with
\(\abs\Delta<\rho^q\). Suppose the data of
Lemma~\ref{lem:ffa-exchange-tails} hold. For \(b\ne0\) put
\(T=(U-c)/b\), and assume \(a'=(a-c^q)/b^q\in S'\) and
\(\phi(a')=T^q\). Then
\[
 T^q-a'=\delta(h+\delta Y_1),\qquad \abs{T^q-a'}=\abs\delta\,\abs h.
 \tag{3.2}\label{eq:ffa-exchange-data}
\]
The first equality is \eqref{eq:ffa-exchange-tails}; the second follows
from \(\abs{\delta Y_1}<\abs h\). Assume the following quotient rules.
\begin{enumerate}[label=(E\arabic*)]
\item The pair \((\beta,\phi(h))\) has its quotient in \(\HH\)
when the numerator's absolute value is at most the denominator's.
\item For every \(m\geq2\), the pair
\(((b^q\phi(h)\beta)^{m-1}f^{[m]}(a),f'(a))\) has its
quotient divided by \(\mu\) in \(\HH\) when the numerator's
absolute value is strictly less than the denominator's.
\end{enumerate}
Then \(\beta_b=b^q\phi(h)\beta\ne0\), and
\[
 \frac{\Delta}{\beta_b}\in\HH,\qquad
 \frac{\beta_b^{m-1}f^{[m]}(a)}{f'(a)\mu}\in\HH\quad(m\geq2).
 \tag{3.3}\label{eq:ffa-exchange-conclusion}
\]
\end{proposition}

\begin{proof}
Lemma~\ref{lem:ffa-exchange-tails} gives
\(\abs\beta=\abs\delta<\abs{\phi(h)}\), so (E1) supplies
\(\beta/\phi(h)\in\HH\). In characteristic \(p\),
\(\Delta=b^q(T^q-a')\). The two Taylor identities give the
following exact identity in the field:
\[
 \frac{\Delta}{b^q\phi(h)\beta}
 =\frac{\delta}{\beta}
  \left[1+\frac{\delta}{\beta}\frac{\beta}{\phi(h)}(Y_1-Y_2)\right].
 \tag{3.4}\label{eq:ffa-exchange-identity}
\]
Indeed, the bracket equals
\((\phi(h)+\delta(Y_1-Y_2))/\phi(h)
 =(h+\delta Y_1)/\phi(h)\).
The factors \(\delta/\beta,\beta/\phi(h),Y_1,Y_2\) all lie in
\(\HH\). This proves the first inclusion even when \(\phi(h)\)
has norm less than one and cannot be inverted in \(\HH\).

All three factors of \(\beta_b\) are nonzero. From
\eqref{eq:ffa-exchange-data} and the preceding lemma,
\[
 \abs{\beta_b}=\abs b^q\abs h\abs\delta
 =\abs b^q\abs{T^q-a'}=\abs\Delta<\rho^q.
\]
The strict part of Lemma~\ref{lem:ffa-hasse}, with
\(t=\beta_b\), applies to every \(m\geq2\).
Rule (E2) then gives the second membership.
\end{proof}

\paragraph{Taking the exchange error itself as scale.}
By \eqref{eq:ffa-exchange-identity} the element
\(\Delta/\beta_b\) belongs to \(\HH\) and has norm one.
In particular \(\Delta\ne0\). It too can serve as the exchange
factor. Its first quotient is \(1\), and for \(m\ge2\)
\[
 \frac{\Delta^{m-1}f^{[m]}(a)}{f'(a)\mu}
 =\left(\frac{\Delta}{\beta_b}\right)^{m-1}
  \frac{\beta_b^{m-1}f^{[m]}(a)}{f'(a)\mu},
\]
which lies in \(\HH\). For the local chart \(R/I_R\) is
a field, so Theorem~\ref{thm:c7-filtered-division} makes
\(\Delta/\beta_b\) a unit of \(\HH\). In this case the two
factors generate the same \(\HH\)-submodule of \(\Omega\),
and membership of their scaled Hasse quotients is equivalent.
The explicitly transported factor remains the one for which
the chart supplies the lists (E1) and (E2).

\section{Adjoining a root before ramification or exchange}

We apply the preceding propositions to three thick uniformization states
\(\sigma,\sigma_n,\sigma_{nn}\), an adjoin-root step
\(\sigma\to\sigma_n\), and a full ramified or exchange step
\(\sigma_n\to\sigma_{nn}\). Their exponents \(j\) and constants
\(a\) agree. Write \(q=p^j\), \(U=U_\sigma=U_{\sigma_n}\),
\(\rho=\inf_{c\in l_\sigma}\abs{U-c}\), and
\(\rho_n=\inf_{c\in l_{\sigma_n}}\abs{U-c}\).
The adjoin-root step gives
\[
 l_\sigma\subset l_{\sigma_n}=l_\sigma(a),\qquad
 \rho_n\leq\rho,\qquad
 f(a)=0,\quad f'(a)\ne0,\quad
 \abs{U^q-a}<\rho^q,
 \tag{4.1}\label{eq:ffa-adjoin-data}
\]
and every different root of \(f\) is at distance at least
\(\rho^q\) from \(a\). These facts imply \(\rho>0\).
In the full adjunction \(f\) is a nonzero scalar multiple of the
minimal polynomial of \(a\) over the closure of \(l_\sigma\).
For the calculation with this fixed polynomial we use its simple
root and the separation in \eqref{eq:ffa-adjoin-data}.

Fix a regular local target chart \(d\) with ring \(R\). Its completion
\(\HH\) contains the two later completed centres, and their boundary
coordinates are Laurent monomials in \(x_1,\ldots,x_r\) times
units of \(\HH\). For \(i=n,nn\) one is given such a monomial
\(\beta_i\), with \(\abs{\beta_i}=\abs{U_{\sigma_i}}<1\) and
\(U_{\sigma_i}/\beta_i\in\HH\). Each \(x_j\) is nonzero and
small. These monomials are nonzero. If \(r=0\) they would be units of the bounded
ring \(\HH\) and hence have norm one. Thus \(r>0\), and we have
\(\mu=\prod_j x_j\) as in \eqref{eq:ffa-boundary}.

The second step contributes its pairs with factors
\(\beta_n,\beta_{nn}\). The root adjunction contributes an additional
list formed from its \(f,a,q\) using that same second step. The
remaining two lists consist of the coordinate pairs of the last
chart and the singleton \(\{(\beta_{nn},1)\}\). For each listed \((g,h)\) with \(h\ne0\)
the target chart supplies
\[
 \abs g\leq\abs h\Longrightarrow g/h\in\HH,
 \qquad
 \abs g<\abs h\Longrightarrow g/(h\mu)\in\HH.
 \tag{4.2}\label{eq:ffa-pair-rules}
\]
These are tests for the specified numerators and denominators.
A field inequality by itself gives neither inclusion in the target.
The proof identifies the pairs that supply each use of division.

\begin{theorem}[Auxiliary factor for every matching pair of full steps]\leavevmode\label{thm:ffa-consumer}\BookResult{Auxiliary factor for every matching pair of full steps}
For every set of paired-step and target-chart data just specified,
there is \(\beta_b\ne0\) such that
\[
 \frac{U_\sigma^{p^j}-a}{\beta_b}\in\HH,
 \qquad
 \frac{\beta_b^{m-1}f^{[m]}(a)}{f'(a)\mu}\in\HH
 \quad\text{for every }m\geq2.
 \tag{4.3}\label{eq:ffa-consumer-conclusion}
\]
The scale lies in \(\Omega^\times\). Its two displayed
quotients are the assertions about \(\HH\).
\end{theorem}

\begin{proof}
Let \(S_{nn}\) be the next state's coordinate ring and let
\(u=U_{\sigma_{nn}}\). Its centre is the localization \(C\)
of \(S_{nn}[u]\) at denominators of norm one. The maximal ideal
of the bounded chart ring \(S_{nn}\) is generated by its boundary
and remaining regular coordinates \(z_i\), each of norm less
than one. The last chart contributes \((z_i,1)\) for every \(i\);
thus \(z_i/\mu\in\HH\) by \eqref{eq:ffa-pair-rules}.
Similarly \(\abs{\beta_{nn}}=\abs u<1\), and its explicitly
supplied pair with one gives \(\beta_{nn}/\mu\in\HH\).
We already have \(u/\beta_{nn}\in\HH\).
Refinement of the next state's center gives
\(C\subset\widehat C\subset\HH\).
All the hypotheses for the scaled-center conclusion of
Lemma~\ref{lem:ffa-center} are therefore verified.

\emph{Ramified successor.} Let \(V=U-c\), where \(c\) comes
from the second step. It realizes \(\abs V=\rho_n\), and the
step gives \(\abs\Delta<\rho_n^q\); in particular \(V\ne0\).
In its refined ring \(S'\) the step expresses \(a-c^q\) as
a unit times a boundary monomial. It expresses those boundary
elements and \(V\) in the same independent coordinates and
norm-one element \(\zeta\) as in Lemma~\ref{lem:ffa-toric}.
It also gives \(S'\subset\widehat C\).
In the unfolded branch it gives \(u=\zeta-c_2\) with
\(c_2\in S_{nn}\), so \(\zeta=u+c_2\in C\).
In the folded branch it gives \(\zeta\in S_{nn}\subset C\).
In either branch \(\abs\zeta=1\), so \(\zeta^{-1}\in C\)
by its localization definition.
For every \(m\geq2\) the additional pair formed from the
adjoin-root polynomial in this branch is
\((V^{q(m-1)}f^{[m]}(a),f'(a))\). Its weak inequality rule is
(R4); \(\rho_n\leq\rho\) gives the last bound in (R1).
Proposition~\ref{prop:ffa-ramified} now gives
\eqref{eq:ffa-consumer-conclusion} with \(\beta_b=V^q\mu\).

\emph{Exchange successor.} Let \(S'\) be the refined ring
of the second step and take its \(b,c,a',h,D_i,\delta,\phi,w\).
The step gives \(S'\subset\widehat C\subset\HH\),
\(b\ne0\), \(a'=(a-c^q)/b^q\in S'\), and \(h=D_1(a')\ne0\)
with \(h\in S'\), so \(\phi(h)\) is defined. The Hasse operators
preserve \(\widehat{S'}\), have \(D_0=\mathrm{id}\), and act on
\(w\) by the ordinary or logarithmic rule in
Lemma~\ref{lem:ffa-exchange-tails}. In the logarithmic case \(w\)
is a nonzero boundary coordinate. The twisting formula is the
convergent Taylor sum, with \(\abs\delta<\abs h\) and
\(\phi(a')=((U-c)/b)^q\). Thus \eqref{eq:ffa-exchange-data}
holds. Take \(\beta=\beta_{nn}\). The second step contributes
\((\beta_{nn},\phi(h))\), giving (E1). The additional pair for
each \(m\ge2\) is the numerator and denominator of (E2). Its
strict inequality rule gives division by the full \(\mu\).
The root-distance bound in both branches comes from the
\emph{first} step's polynomial \(f\). The second step need only
share its \(j,a\); its own polynomial need not equal \(f\).
Proposition~\ref{prop:ffa-exchange} now gives
\eqref{eq:ffa-consumer-conclusion} with
\(\beta_b=b^q\phi(h)\beta_{nn}\).

Both choices are made on the given target chart. The ambient
subfield \(K_0\), the nonzero element \(\psi\), and the
lower-dimensional uniformization hypotheses enter in supplying
the states and chart; the factor calculation adds no condition
on them.
\end{proof}

\paragraph{Use of the scale in the adjunction.}
In Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=775}{116.12} \href{https://hexagonmath.org/abs/2612.01837}{(Paper~4)} the old chart data lie in the
monomial-fraction closure \(D\subset\HH\), and one must prove
\(a\in D\). In particular \(f\in D[T]\) and \(Z_0=U^q\in D\).
The new chart already puts \(a\) in \(\HH\) and makes \(s=f'(a)\)
a unit times a Laurent boundary monomial. Put
\(\xi_0=(Z_0-a)/\beta_b\in\HH\). With the \(\varepsilon_m\)
from the opening of this chapter the polynomial identities are
\[
 \begin{aligned}
 A(\xi)&=1+\sum_{m\ge2}\varepsilon_m\xi^{m-1},&
 f(a+\beta_b\xi)&=s\beta_b\xi A(\xi),\\
 B(\xi)&=1+\sum_{m\ge2}m\varepsilon_m\xi^{m-1},&
 f'(a+\beta_b\xi)&=s B(\xi).
 \end{aligned}
\]
For \(\xi\in\HH\) both \(A(\xi)\) and \(B(\xi)\) lie in
\(1+\mu\HH\) and have inverses there by
Proposition~\ref{prop:ffa-calculus}(ii). Fix
\(v=f'(Z_0)=sB(\xi_0)\). This is a boundary monomial times
a unit and lies in \(D\). Whenever \(Z_k=a+\beta_b\xi_k\),
\(\xi_k\in\HH\), the correction with this fixed denominator satisfies
\[
 Z_{k+1}-a
   =(Z_k-a)\frac{B(\xi_0)-A(\xi_k)}{B(\xi_0)}
   \in (Z_k-a)\mu\HH,\qquad
 Z_{k+1}=Z_k-f(Z_k)/v .
\]
Thus \(\xi_k\in\mu^k\HH\) and \(Z_k-a\in\Delta\mu^k\HH\).
Here \(\Delta=Z_0-a\in\HH\), so the corrections \(f(Z_k)/v\)
are in \(\HH\) too, since they are differences of two errors in \(\HH\). Their numerators and the fixed monomial denominator
are in \(D\) inductively; the division rule of
Proposition~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=771}{116.4} \href{https://hexagonmath.org/abs/2612.01837}{(Paper~4)} puts every \(Z_k\) in \(D\).
Closure under these \(\mu\)-adic approximations (Lemma~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=771}{116.3} \href{https://hexagonmath.org/abs/2612.01837}{(Paper~4)}) gives \(a\in D\),
as in Proposition~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=773}{116.9} \href{https://hexagonmath.org/abs/2612.01837}{(Paper~4)}. This is why the scale itself need
only be nonzero in the field.

In Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1873}{185.4} \href{https://hexagonmath.org/abs/2612.01875}{(Paper~11)} a single target refinement
supplies the four pair lists for every root adjunction in a finite
chain. Each adjunction has its own following ramified or exchange
step with the same \(j,a\), even if the intermediate potential has
already reached zero. Theorem~\ref{thm:ffa-consumer} supplies its
factor independently; Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1871}{185.2} \href{https://hexagonmath.org/abs/2612.01875}{(Paper~11)} can then carry
the fraction-closure assertion through the chain.
\endgroup

\chapter{Henselian values and divisibility}\label{chapter:5}
\label{credit-ffe61e30afe976}

A point of a valuation chart takes its coefficients into a local ring \(H\)
inside a complete valued field \(\Omega\). To extend the point to a
function given implicitly, one first solves its equations in \(\Omega\).
Two questions remain. Does the solution belong to \(H\)? If the initial
error lies in an ideal \(I\) of the coefficient ring \(A\), in which
ideal of \(H\) does the correction lie? We shall prove
\[
 F(\pi)\in H,\qquad F(\pi)-\pi(a_0)\in I H,\qquad
 I H=(\pi(z):z\in I)H.
\]
Here \(\pi:A\to\Omega\) is the point and \(a_0\) the prescribed residue.
In particular, any common divisor of \(\pi(I)\) with quotients in \(H\)
also divides the correction with quotient in \(H\). This last assertion
is needed when the divisor is a chart coordinate of positive valuation. The chart theorem of the anonymous \emph{Resolution} gives the
common-divisor assertion
\hypertarget{use-5-39}{}\cite{work:anonymous-resolution-2026}. We prove it by following the residue ideal through the implicit equations.

\section{Implicit equations and the chart theorem}

Write \(\Omega^\circ=\{a:|a|\leq1\}\) and
\(\Omega^{\circ\circ}=\{a:|a|<1\}\). The norm of a tuple or a matrix
is the maximum of the norms of its entries, with the empty maximum zero.
All ring homomorphisms preserve the identity. A map \(\pi:A\to\Omega\)
is \emph{admissible} for an ideal \(I\subseteq A\) if
\(\pi(A)\subseteq\Omega^\circ\) and \(\pi(I)\subseteq\Omega^{\circ\circ}\).

\paragraph{A presentation and its residue.}
Let \(A\) be a commutative algebra over a field \(\kappa\).
Choose \(m\) unknowns \(Y_a\), a starting point \(y_0\in A^m\) and
\(q\) series \(\phi_l\in\kappa[[T_1,\ldots,T_{n_l}]]\).
For each \(l\) fix a list \(\alpha_l(1),\ldots,\alpha_l(n_l)\) of indices
of the unknowns. Write \(Y_{\alpha_l}\) for the corresponding tuple.
An index may occur more than once. Introduce variables \(V_l\) for the
series values and choose \(m\) polynomials \(G_j\in A[Y,V]\).
Write \(c_{l,d}\) for the coefficient of \(T^d\) in \(\phi_l\),
and \(c_0=(c_{l,0})_l\). In expressions over \(A\) we use its given
coefficient map from \(\kappa\). The three conditions on these data are
\[
 y_{0,\alpha_l(i)}\in I,\qquad G_j(y_0,c_0)\in I,\qquad
 u\det J-1\in I\quad\text{for some }u\in A,
\]
where the matrix to be inverted modulo \(I\) is
\[
 J_{ja}=(\partial_{Y_a}G_j)(y_0,c_0)+
 \sum_l(\partial_{V_l}G_j)(y_0,c_0)
            \sum_{\alpha_l(i)=a}c_{l,e_i}.
\]
Thus the residue Jacobian includes the linear term in each selected
series argument. A polynomial output \(z\in A[Y,V]\) has prescribed
residue \(a_0\in A\) if \(z(y_0,c_0)-a_0\in I\).

At an admissible \(\pi\), write \(\chi:\kappa\to\Omega\) for its
coefficient map and \(\phi_l^\chi(t)=\sum_d\chi(c_{l,d})t^d\).
A solution is a tuple \(y\in\Omega^m\) with
\[
 \|y-\pi(y_0)\|<1,\qquad
 G_j^\pi\bigl(y,(\phi_l^\chi(y_{\alpha_l}))_l\bigr)=0\quad(1\leq j\leq m).
\]
Here a superscript \(\pi\) applies the map to polynomial coefficients.
A function \(F\) from all ring maps \(A\to\Omega\) to \(\Omega\) is
\emph{presented with residue \(a_0\)} if one such system and output \(z\)
give \(F(\pi)=z^\pi(y,(\phi_l^\chi(y_{\alpha_l}))_l)\) at every admissible
\(\pi\) and every solution \(y\) there. Values at other maps are free.
Existence and uniqueness at admissible maps will be proved below.

All lists may be empty. In particular, with no series the equations,
Jacobian and output are ordinary polynomials over \(A\) and require
no field action on \(A\). When a subring \(g_A\subseteq A\) is specified,
the convention is the following. If \(g_A\) is an \(F\)-finite field
of positive characteristic (a \emph{ground}), a presentation over
\(g_A\) may use its series. In every other case a presentation relative
to \(g_A\) means an ordinary polynomial presentation. Here \(F\)-finite
for a field of characteristic \(p\) means finite over its \(p\)-th powers.

\paragraph{The local sharp henselization.}
For a bounded subring \(B\subseteq\Omega^\circ\) put
\[
 R_B=B_{\mathfrak p},\qquad \mathfrak p=B\cap\Omega^{\circ\circ},\qquad
 \mathfrak m_B=R_B\cap\Omega^{\circ\circ}.
\]
This is localization at the centre of the valuation: the denominators
are precisely the elements of \(B\) of norm one
\hypertarget{use-5-518}{}\cite[vol.~II, Ch.~VI, \S8, p.~38]{ZS58}. Their fractions already form a
subring, and the small elements of this subring already form an ideal.
If a specified subfield \(\kappa_g\subseteq\Omega\) lies in
\(R_B\), define \(H(\kappa_g,B)\) to consist of all values at the
inclusion \(R_B\hookrightarrow\Omega\) of functions presented over
\((\kappa_g,R_B,\mathfrak m_B)\), with some residue in \(R_B\).
If \(\kappa_g\not\subseteq R_B\), the convention is \(H(\kappa_g,B)=\varnothing\).
For a general subring \(B\subseteq\Omega\) the same definition uses
the subring generated by the fractions \(b/d\) with \(b,d\in B,\ |d|=1\)
and the ideal generated there by all elements of norm less than one.
For the bounded rings used below these are precisely \(R_B,\mathfrak m_B\).
Each individual value must have a single finite system of equations,
though the series in it can have infinitely many coefficients.
This is the local sharp henselization of the anonymous
\emph{Resolution over \(F\)-finite fields}, Definition~7.4 and the
argument following it, pp.~37--38 \cite{work:anonymous-resolution-2026}.
In that definition the initial equations and derivatives are evaluated
at the actual small initial arguments. Reduction modulo the small elements replaces
those series by their constant terms and their derivatives by their
linear coefficients. This gives exactly the matrix \(J\) above.

\paragraph{The charts to which the theorem applies.}
Let \(k\) be the prime field of characteristic \(p>0\), let
\(\Omega\) be an algebraically closed complete nonarchimedean normed
extension of \(k\), with \(|k^\times|=1\), and let \(k\subseteq K\subseteq\Omega\).
An affine model of \(K\) over an \(F\)-finite field \(\kappa\subseteq K\)
is a bounded subring \(B=\kappa[b_1,\ldots,b_n]\) with fraction field \(K\).
A \(p\)-basis chart \(C=(R;x,y,W)\) has \(R=R_B\) for such a model.
Its tuples \(x,y,W\) have lengths \(r,c,s\), respectively. The entries
of \(x,y\) lie in and generate the maximal ideal of \(R\), and \(W\in R^s\).
The values of the \(x_i\) are multiplicatively independent and \(r\)
is the rational rank of the valuation on \(K\). The residues of \(W\)
are a \(p\)-basis of the residue field of \(R\). Explicitly their
monomials \(W^I\), \(0\le I_l<p\), span modulo the maximal ideal
with coefficients \(a_I^p\), \(a_I\in R\), and
\(\big|\sum_I W^I a_I^p\big|<1\) forces every \(|a_I|<1\).
Every bounded \(f\in K\) satisfies \(|G(f)|<1\) for some monic \(G\in R[T]\),
so the residue field of the valuation on \(K\) is integral over that
of \(R\). Finally \((x,y,W)\) is a \(p\)-basis of \(K\), meaning that
its monomials with exponents less than \(p\) form a basis over \(K^p\).
The chart has \emph{centre of finite type over \(\kappa_g\)} if its
affine model can be chosen over this specified field
\cite[Definition~7.5(1)--(2)]{work:anonymous-resolution-2026}.

\begin{theorem}[Henselian values in a chart]
\leavevmode\label{thm:scf-henselian-values-mem-henselization}\BookResult{Henselian values in a chart}
Let \(C\) be such a chart with centre of finite type over \(\kappa_g\),
and put \(H=H(\kappa_g,R)\). Let \(A\) be a commutative ring,
\(g_A\subseteq A\) a subring, \(I\) an ideal of \(A\), and \(F\)
a function presented relative to \(g_A\) with residue \(a_0\in A\).
Suppose \(\pi:A\to\Omega\) maps \(A\) into \(H\) and sends each element
of \(I\) to an element of norm less than one. In the case where
\(g_A\) is a ground, suppose in addition that a surjective unital map
\(\iota:g_A\to\kappa_g\) and a real number \(\rho<1\) satisfy
\[
 |\pi(c)-\iota(c)|\leq\rho\qquad(c\in g_A).
\]
Then \(F(\pi)\in H\) and \(F(\pi)-\pi(a_0)\in\pi(I)H\).
In particular, for every \(\mu\in\Omega^\times\),
\[
 \left(\ \pi(z)/\mu\in H\quad\hbox{for all }z\in I\ \right)
 \quad\Longrightarrow\quad (F(\pi)-\pi(a_0))/\mu\in H .
\]
\end{theorem}

We first solve the equations in the valued field, then realize their
solutions in the local ring by finite presentations. The last step takes
place entirely in that ring and keeps the ideal generated by \(\pi(I)\).
Only the description of \(R\) as a centre over \(\kappa_g\) will be
needed from the chart.

\section{Solving the equations in the valued field}

\begin{lemma}[H1. A unique solution in the residue ball]
\leavevmode\label{lem:scf-hv-analytic-hensel}\BookResult{H1. A unique solution in the residue ball}
Let \(\Omega\) be any complete nonarchimedean normed field and let \(\pi\)
be admissible for \(I\). Each presentation over \((\kappa,A,I)\),
and each ordinary polynomial presentation over \((A,I)\), has a unique
solution \(y\) with \(\|y-\pi(y_0)\|<1\). Its coordinates are bounded,
its series arguments have norm less than one, and its series converge.
If \(b\) is the vector of actual equation values at \(\pi(y_0)\),
then \(\|y-\pi(y_0)\|\leq\|b\|\). For any presented output with residue \(a_0\),
\[
 |F(\pi)-\pi(a_0)|<1,\qquad |F(\pi)|\leq1 .
\]
\end{lemma}

For one monic polynomial over \(\Omega^\circ\), this is the simple-root
form of Hensel's lemma, obtained by lifting a coprime factorization in
the residue field \hypertarget{use-5-114}{}\cite[Thm.~6.5 and Cor.~6.6, pp.~12--13]{ConAV}.
With several equations and series, the derivative must include the
argument maps of those series.

\begin{proof}
Put \(\beta=\pi(y_0)\), and write \(\chi\) for the map
\(\kappa\to\Omega\) induced by \(\pi\). Every nonzero
\(c\in\kappa\) has \(|\chi(c)|=1\): admissibility bounds both
\(\chi(c)\) and \(\chi(c^{-1})\) by one. Thus all coefficients
of each transported formal series have norm at most one. Every
selected argument of \(\beta\) has norm less than one, because
its original coordinate belongs to \(I\).

Let
\[
 \mathcal G(Y)=
 \bigl(G_j^\pi(Y,\phi_l^\chi(Y_{\alpha_l}))\bigr)_j.
\]
All series here converge whenever \(|Y_a-\beta_a|<1\) for every
\(a\). On every closed ball of radius less than one around
\(\beta\), expansion gives
\[
 \mathcal G(\beta+T)=b+DT+Q(T),
 \tag{H1.1}\label{eq:hv-expansion}
\]
where all coefficients have norm at most one and every monomial
in \(Q\) has degree at least two. Here and below a vector or
matrix has its maximum norm. To justify the expansion directly,
the coefficient of \(T^J\) in a series expanded at a small tuple
\(\beta'\) is
\(\sum_{E\geq J}\binom EJ c_E(\beta')^{E-J}\).
Before any repeated variables are identified, the terms are bounded by
\(\|\beta'\|^{|E|-|J|}\) when \(\beta'\ne0\), and at
\(\beta'=0\) only \(E=J\) contributes. The coefficient therefore has
norm at most one. For \(\|T\|\leq r<1\), every term of the binomial
expansion of a monomial of original degree \(n\) is bounded by
\(\max(r,\|\beta'\|)^n\). This justifies rearrangement by total degree
and identification of repeated variables. Polynomial substitution therefore
preserves the stated coefficient bounds. Coordinates of \(\beta\)
which are not series arguments may have norm one; only polynomial
substitution uses those coordinates.

The norm of \(b\) is less than one. Indeed,
\(G_j^\pi(\beta,\chi(c_0))\) is small by the initial
congruence, and replacing each constant series value by its value
at the small argument changes it by a small amount. Let \(J_0\)
be the image under \(\pi\) of the chain-rule matrix in the
presentation. Each entry of \(J_0\) is bounded by one, and
\(|\pi(u)\det J_0-1|<1\). Hence \(|\det J_0|=1\).
The expansion just described also shows that
\(\|D-J_0\|<1\): every change of a series value or of its first
derivative from its constant or linear coefficient is small.
Consequently \(|\det D|=1\), and the adjugate formula gives
\(\|D^{-1}\|\leq1\).

Bourbaki's formal inversion theorem
\hypertarget{use-5-82}{}\cite[Ch.~III, \S4, no.~5, Prop.~7]{BouAC}
already gives bijectivity of \(DT+Q(T)\) on the open residue ball.
Indeed \(\Omega^\circ\) is complete and Hausdorff for the linear
topology of norm balls, the ideal \(\Omega^{\circ\circ}\) is open,
closed and consists of topologically nilpotent elements, and the
linear part is invertible over \(\Omega^\circ\). We use contraction
to obtain the displacement bound as well.

If \(b=0\), the tuple \(\beta\) is already a solution.
Otherwise put \(r=\|b\|\), so \(0<r<1\), and consider
\[
 T\longmapsto -D^{-1}b-D^{-1}Q(T)
 \quad\text{on}\quad \|T\|\leq r.
\]
For such tuples, the coefficient estimates in
\eqref{eq:hv-expansion} give
\[
 \|Q(T)\|\leq\|T\|^2,\qquad
 \|Q(T)-Q(T')\|\leq r\|T-T'\|.
\]
The difference estimate follows by telescoping each monomial,
then taking uniform limits. The contraction mapping theorem now
gives a fixed point and a solution \(y=\beta+T\).

The construction gives \(\|y-\beta\|\leq\|b\|\). For uniqueness on
the entire open residue ball, take two roots with corrections
\(T,T'\) and put \(s=\max(\|T\|,\|T'\|)<1\). Their difference
in \eqref{eq:hv-expansion}, followed by \(D^{-1}\), implies
\(\|T-T'\|\leq s\|T-T'\|\), so \(T=T'\).
The same argument covers \(b=0\). For an empty unknown tuple the
empty tuple is the unique solution and the matrix assertions use
the determinant convention \(\det(0\times0)=1\).

All coordinates of \(y\) have norm at most one, and its selected
series arguments have norm less than one. A polynomial output at
these values differs by less than one from its value at
\((\beta,\chi(c_0))\). The residue congruence for the output
then gives \(|F(\pi)-\pi(a_0)|<1\), and admissibility gives
\(|F(\pi)|\leq1\). Ordinary presentations use the identical
argument with no formal-series slots; it requires no field action
on \(A\).
\end{proof}
\par\smallskip
\noindent\emph{Over a complete normed algebra.}
We will also apply the lemma with \(\Omega\) replaced by a complete
commutative algebra with a submultiplicative ultrametric norm,
\(\|1\|=1\), under the same norm bounds on \(\pi(A)\) and \(\pi(I)\).
Only the inversion of \(D\) needs care. The expansion still gives
\(\|D-J_0\|<1\), so \(w=1-\pi(u)\det D\) has norm less than one.
Thus
\[
 (\det D)^{-1}=\pi(u)\sum_{n\ge0} w^n
\]
has norm at most one, as does \(D^{-1}\) by the adjugate formula.
The contraction and the estimates for the output apply unchanged.\par
\section{The local ring and changes of coefficient field}

For this section assume \(\operatorname{char}\Omega=p>0\). Fix
\(R\subseteq\Omega^\circ\) containing an \(F\)-finite field \(\kappa\)
such that \(r^{-1}\in R\) for each \(r\in R\) of norm one.
Write \(\mathfrak m_R=R\cap\Omega^{\circ\circ}\). Then \(R\) is local,
with maximal ideal \(\mathfrak m_R\), and \(\kappa\) is trivially valued:
both \(c\) and \(c^{-1}\) are bounded for \(c\in\kappa^\times\).
Let \(H\) be the set of presented values at \(R\hookrightarrow\Omega\)
over \((\kappa,R,\mathfrak m_R)\).

\begin{lemma}[H2. The local value ring and substitution]
\leavevmode\label{lem:scf-hv-local-value-ring}\BookResult{H2. The local value ring and substitution}
The set \(H\) is a henselian local subring of \(\Omega^\circ\) containing \(R\).
Its maximal ideal is \(\mathfrak m_H=H\cap\Omega^{\circ\circ}\), and
\(R/\mathfrak m_R\to H/\mathfrak m_H\) is an isomorphism.

Let \(\pi:A\to\Omega\) map a commutative ring \(A\) into \(H\) and
send an ideal \(I\) into \(\mathfrak m_H\). For any ordinary
presentation over \((A,I)\), the coordinates of the unique
residue-ball solution and all its polynomial outputs lie in \(H\).
The same holds for a presentation with series over a \(\kappa\)-algebra
\(A\) if its coefficient map \(\chi:\kappa\to H\) satisfies
\(|\chi(c)-c|\leq\rho<1\) for all \(c\in\kappa\), with one common \(\rho\).
For any such field map \(\chi\) and any finite tuple
\(z\in\mathfrak m_H^N\), evaluation
\[
 e_{\chi,z}:\kappa[[T_1,\ldots,T_N]]\longrightarrow H,\qquad
 \sum_d c_d T^d\longmapsto\sum_d\chi(c_d)z^d
\]
is a unital ring homomorphism. In this last assertion it even suffices
to know \(\chi:\kappa\to\Omega\) satisfies the uniform bound and that
\(\chi(s_i)-s_i\in H\) for the elements of a \(p\)-basis of \(\kappa\).
\end{lemma}

\begin{proof}
\emph{Residues, arithmetic and units.}
By Lemma~\ref{lem:scf-hv-analytic-hensel} a presentation determines
a function on all admissible points. Extend it by zero elsewhere.
Constant outputs give \(R\subseteq H\). Concatenating finitely
many systems gives a block diagonal residue Jacobian, so any polynomial
in their outputs again represents an element of \(H\).

By the residue estimate in Lemma~\ref{lem:scf-hv-analytic-hensel},
every \(h\in H\) is bounded and congruent to some \(a\in R\)
modulo elements of norm less than one. If \(|h|=1\), append
\(Vz-1=0\) to a presentation with output \(z\) for \(h\).
The starting value \(a^{-1}\in R\) is valid, and the new diagonal
Jacobian entry reduces to the unit \(a\). Thus \(h^{-1}\in H\).
No smaller element has a bounded inverse. Hence \(H\) is local,
and the residue map from \(R\) is onto by approximation and
injective by \(\mathfrak m_H\cap R=\mathfrak m_R\).

There is one more finite operation we shall need. To make outputs
\(z_j\) into independent coordinates of a new presentation, append
equations \(V_j-z_j=0\). Start \(V_j\) at any \(a_j\in R\) congruent
to the actual value modulo \(\Omega^{\circ\circ}\). This changes the
initial output condition by a small element and adds an identity block
to the Jacobian. In particular, if the actual value is small, we may
start its coordinate at zero.

\emph{Expressing a change of ground by finitely many small arguments.}
In one variable the coefficients of a Taylor homomorphism are the
higher differential quotients introduced for a separating function by
F.~K.~Schmidt and H.~Hasse \hypertarget{use-5-430}{}\cite[\S2, pp.~217--218]{HS37}.
Schmidt's supplement, \S4, S\"atze~1--2, p.~226 in the same paper,
identifies a higher derivation on a domain with the corresponding
homomorphism into one-variable power series with identity constant term.
For our \(F\)-finite field we require a simultaneous Taylor map in
all its \(p\)-basis elements and an identity after evaluation. We use
the Frobenius expansion in the anonymous \(F\)-finite exposition,
Lemmas~2.2(a) and~8.5(b), with the substitution from the proof of
Lemma~8.5(d) \cite{work:anonymous-resolution-2026}.

Choose a \(p\)-basis \(s_1,\ldots,s_e\) of \(\kappa\). To see that
one exists and is finite, adjoin elements of \(\kappa\) to \(\kappa^p\),
each time choosing an element outside the intermediate field.
Its \(p\)-th power is already there, so each adjunction has degree \(p\).
The finite degree \([\kappa:\kappa^p]\) bounds the number of steps.
Iterating the basis expansion and applying Frobenius gives, for every
\(q=p^n\), a unique expression \(c=\sum_{0\le I_i<q}s^I c_{I,q}^{\,q}\)
with \(c_{I,q}\in\kappa\). Set
\[
 P_{q,c}(U)=\sum_{0\le I_i<q}(s+U)^I c_{I,q}^{\,q},\qquad
 \Theta_q(c)=P_{q,c}(U)\pmod{(U_1^q,\ldots,U_e^q)}.
 \tag{H2.1}\label{eq:hv-taylor-box}
\]
Over \(\kappa^q\) the presentation with generators \(X_i\) and
relations \(X_i^q=s_i^q\) maps isomorphically to \(\kappa\) by
\(X_i\mapsto s_i\): the displayed monomials form a basis on each side.
The images \(s_i+U_i\) satisfy these relations in the indicated
quotient, so \(\Theta_q\) is a ring map. Reducing the map for a larger
power \(q'\) modulo \((U_i^q)_i\) fixes every \(q\)-th power, since its
constant term is the identity and the \(q\)-th power of any series with zero constant term
lies in \((U_i^q)_i\). It also has the prescribed images on the
\(s_i\). Hence it agrees with \(\Theta_q\).
The ideals \((U_i^q)_i\) are cofinal with the powers of \((U_1,\ldots,U_e)\);
passing to the limit gives a ring homomorphism
\(\Theta:\kappa\to\kappa[[U_1,\ldots,U_e]]\) with constant term the
identity and \(\Theta(s_i)=s_i+U_i\). The same reductions show that
these requirements determine it uniquely.

For the next identity let \(\chi:\kappa\to\Omega\) satisfy the uniform
bound, and put \(\sigma_i=\chi(s_i)-s_i\). Then
\(\|\sigma\|\leq\rho<1\) and \(|\chi(c)|\leq1\) for every \(c\).
Membership in \(H\) will only be needed when the identity is
used for substitution. The polynomial representative
\(P_{q,c}\) can be evaluated at this tuple. Comparing its value with
the image under \(\chi\) of the \(q\)-power expansion gives
\[
 |\chi(c)-P_{q,c}(\sigma)|\leq\rho^q .
 \tag{H2.2}\label{eq:hv-taylor-error}
\]
Indeed \(|\chi(s_i)|\leq1\) and
\(|\chi(c_{I,q})^q-c_{I,q}^{\,q}|=|\chi(c_{I,q})-c_{I,q}|^q\leq\rho^q\)
for \emph{every} coefficient, even as the coefficients change with \(q\).
The difference \(\Theta(c)-P_{q,c}\) consists of monomials with some
exponent at least \(q\). Its coefficients have norm at most one, so
its evaluated tail has the same bound \(\rho^q\). Letting \(q\) increase gives
\[
 \chi(c)=\Theta(c)(\sigma).
 \tag{H2.3}\label{eq:hv-ground-identity}
\]
For \(e=0\) the same estimate gives \(\chi=\mathrm{id}\) on the perfect
ground. Now for any \(\phi(Z)=\sum_d c_d Z^d\) make one new formal series
over the original \(\kappa\),
\[
 \Psi(U,Z)=\sum_{J,d}[U^J]\Theta(c_d)\,U^J Z^d .
 \tag{H2.4}\label{eq:hv-ground-series}
\]
For a small tuple \(t\), put \(a=\max(\|\sigma\|,\|t\|)<1\).
Every term of total degree \(n\) has norm at most \(a^n\) and there
are only finitely many terms of bounded degree. We may sum first in \(J\);
\eqref{eq:hv-ground-identity} gives \(\Psi(\sigma,t)=\sum_d\chi(c_d)t^d\).
Thus the same finite tuple \(\sigma\) accounts for all the coefficients
of every series in the given system.

\emph{Substitution into a single presentation.}
The map \(\pi\) is admissible since its image lies in \(H\subseteq\Omega^\circ\).
Let \(y\) be the solution of the given system and \(\beta=\pi(y_0)\).
Represent all images of coefficients of the polynomials \(G_j,z\)
and all displacements \(\sigma_i\) by distinguished coordinates of
one system over \((\kappa,R,\mathfrak m_R)\), using the finite
construction above. Start each displacement coordinate at zero.
Choose \(b_a\in R\) with \(|b_a-\beta_a|<1\), taking \(b_a=0\) for
a series argument since \(\beta_a\in\pi(I)\). Also choose \(v\in R\)
with \(|v-\pi(u)|<1\), where \(u\) is the original determinant witness.

Append the outer unknowns \(Y\) with initial values \(b\). In their
polynomials replace the coefficients by the distinguished coordinates.
Replace each series \(\phi_l^\chi(Y_{\alpha_l})\) by the single series
\(\Psi_l(U,Y_{\alpha_l})\) from \eqref{eq:hv-ground-series}, with \(U\)
the displacement coordinates. The initial arguments of these new series
are small. Modulo the small elements, the initial outer coefficients
equal the actual \(\pi\)-images, \(b\) equals \(\beta\), and the constant
and the \(Y\)-linear coefficients of \(\Psi_l\) at the origin are
\(c_{l,0}\) and \(c_{l,e_i}\), which reduce to \(\chi(c_{l,0})\) and
\(\chi(c_{l,e_i})\). Consequently the outer initial equations vanish
modulo \(\mathfrak m_R\). The Jacobian of the combined equations is
block lower triangular: the inner equations are independent of \(Y\),
and the outer diagonal block reduces to the image of \(J\).
Its determinant has inverse \(v\) modulo \(\mathfrak m_R\). The inner
diagonal block was already invertible there. This verifies all the
conditions for one presentation over \(R\). In the ordinary polynomial
case omit the displacement coordinates and outer series entirely.
The same construction works for any \(A\) because only the finitely
many polynomial coefficients, their residues and the determinant
condition enter it.

At the inclusion of \(R\), the actual inner solution followed by \(y\)
solves this larger system. Equation~\eqref{eq:hv-ground-series} and
its evaluation give exactly the original outer equations, and
\(\|y-b\|<1\). By uniqueness these are its solution coordinates.
Taking a coordinate or the substituted polynomial \(z\) as output
therefore puts every required value in \(H\). In particular one may
take \(A=H\), \(I=\mathfrak m_H\), and \(\pi\) the inclusion.
A monic polynomial over \(H\) with a simple residue root has an initial
lift in \(H\) with invertible residue derivative, so the ordinary
one-equation case lifts that root to \(H\). This is the simple-root
criterion for a henselian local ring \hypertarget{use-5-40}{}\cite[Lemma~10.153.3, Tag~\StackTag{04GG}]{Stacks}.

For the last assertion of the lemma, assume only that \(z\) and
\(\sigma\) are small tuples in \(H\). Represent both as coordinates
starting at zero. Append \(\Psi(U,Z)\) as a series
used only in the output, so the old equations and Jacobian are
unchanged. Its output realizes \(e_{\chi,z}(\phi)\) in \(H\).
The convergence estimate above also justifies addition and the
Cauchy product at \(z\); constants map by \(\chi\). This proves the
ring-homomorphism assertion, including \(\chi(\kappa)\subseteq H\)
by applying it to constant series.
\end{proof}

\paragraph{Comparison with ordinary henselization.}
The ordinary henselization is the filtered direct limit of pointed essentially \'etale neighbourhoods
with unchanged residue field \hypertarget{use-5-197}{}\cite[IV$_4$, (18.6.4)--(18.6.6)]{EGA4}.
The extra power series in a sharp henselization can already be seen
for \(R=\mathbf F_p[t]_{(t)}\subset\mathbf F_p((t))\) and
\(\kappa=\mathbf F_p\). Given \(\phi\in\mathbf F_p[[T]]\), use the
equation \(Y-t=0\) with \(y_0=0\) and output \(\phi(Y)\). Hence
\(H=\mathbf F_p[[t]]\), since this is the whole unit ball of the
ambient field. This ring contains elements transcendental over the
countable field \(\mathbf F_p(t)\): there are uncountably many series
and only countably many algebraic elements. The ordinary henselization
has algebraic generic fibre, as the generic fibres of its \'etale
neighbourhoods are algebraic. Even in this example the choice of
presentations thus changes the ring in which divisibility is asserted.

\section{The ideal of the correction}

\begin{lemma}[H3. Exact divisibility]
\leavevmode\label{lem:scf-hv-divisibility}\BookResult{H3. Exact divisibility}
In the local setting of Lemma~\ref{lem:scf-hv-local-value-ring},
let \(A,I,\pi\) satisfy its hypotheses, including the uniform bound
on the coefficient map for a presentation with series.
Write \(M=\pi(I)H\). For the solution \(y\) of either kind of
presentation and any presented output with residue \(a_0\),
\[
 y_a-\pi(y_{0,a})\in M\quad(1\leq a\leq m),\qquad
 F(\pi)-\pi(a_0)\in M .
\]
In particular, if \(\mu\in\Omega^\times\) and \(\pi(z)/\mu\in H\)
for every \(z\in I\), then \((F(\pi)-\pi(a_0))/\mu\in H\).
\end{lemma}

\begin{proof}
All solution coordinates and all coefficients of the polynomial
equations lie in \(H\) after evaluation. Put
\[
 \beta=\pi(y_0),\qquad w=y-\beta,\qquad
 W=(w_1,\ldots,w_m)H,\qquad D=M+W.
\]
The two ideals \(M,W\) are contained in \(\mathfrak m_H\): the
generators of the first are small by hypothesis, those of the second
by the residue-ball condition. Each selected \(y_{\alpha_l(i)}\)
belongs to \(D\), since its initial value is already in \(M\).

The passage from smallness to membership in an arbitrary ideal uses
the evaluation homomorphism in Lemma~\ref{lem:scf-hv-local-value-ring}.
For a series in finitely many variables we have algebraic ideal memberships
\[
 \phi-\phi(0)\in(T),\qquad
 \phi-\phi(0)-\sum_i c_{e_i}T_i\in(T)^2 .
 \tag{H3.1}\label{eq:hv-series-ideals}
\]
To see this, group the monomials of positive degree by their first
variable and factor it out. For degree at least two also factor the next
variable, allowing repetition. This writes the remainder as a
\emph{finite} sum of variables, or pairs of variables, times formal
series. Evaluate the latter series in \(H\) at the small selected
solution coordinates. With \(v_l=\phi_l^\chi(y_{\alpha_l})\) we get
\(v_l-\chi(c_{l,0})\in D\), and
\[
 v_l-\chi(c_{l,0})\equiv
 \sum_i\chi(c_{l,e_i})w_{\alpha_l(i)}\pmod{M+D^2}.
 \tag{H3.2}\label{eq:hv-series-linear}
\]
Here the terms with \(\beta_{\alpha_l(i)}\) were absorbed in \(M\).
The finite factorizations make these assertions valid even when \(M\)
is not closed in the norm topology.

Expand the polynomials \(G_j^\pi\) about \((\beta,\chi(c_0))\).
The initial values belong to \(M\). Terms of order at least two in the
increments belong to \(D^2\), and the actual equation values are zero.
Substituting \eqref{eq:hv-series-linear} into the linear terms gives
\[
 J_0 w\in(M+D^2)^m,\qquad J_0=\pi(J).
 \tag{H3.3}\label{eq:hv-jacobian-congruence}
\]
Indeed each occurrence of an argument in a series contributes its
linear coefficient multiplied by the corresponding derivative
\(\partial_{V_l}G_j^\pi\), exactly as in the definition of \(J\).
For ordinary presentations there are only the \(Y\)-derivatives.
Now \(\pi(u)\det J_0\equiv1\bmod M\) and \(M\subseteq\mathfrak m_H\).
Thus \(\det J_0\) is a unit \emph{in \(H\)}, and multiplication by
the inverse matrix gives
\[
 W\subseteq M+D^2=M+W^2 .
 \tag{H3.4}\label{eq:hv-finite-ideal}
\]
Only the finitely generated ideal \(W\) has to be eliminated. This
is the determinant argument of Nakayama's lemma
\cite[Lemma~10.20.1(2), Tag~\StackTag{00DV}]{Stacks}. For each generator write
\(w_i=m_i+\sum_j b_{ij}w_j\) with \(m_i\in M,\ b_{ij}\in W\).
Since \(W\subseteq\mathfrak m_H\), the determinant of \(1-(b_{ij})\)
reduces to one. Inverting the matrix in \(H\) proves \(w_i\in M\)
for all \(i\). For an empty tuple \(W=0\) from the start.

Every series argument now belongs to \(M\), initial value and
correction alike. The first formula of \eqref{eq:hv-series-ideals}
gives \(v_l-\chi(c_{l,0})\in M\). Polynomial evaluation hence gives
\[
 F(\pi)=z^\pi(y,v)\equiv
 z^\pi(\beta,\chi(c_0))\equiv\pi(a_0)\pmod M .
\]
If \(\pi(I)\subseteq\mu H\), then \(M=H\pi(I)\subseteq\mu H\).
For \(\mu\ne0\) division in \(\Omega\) proves the quotient formula.
Only finite sums enter ideal membership, even for infinitely generated
ideals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:scf-henselian-values-mem-henselization}]
For a chart model \(B\), the ring \(R=R_B\) is bounded. Every
norm-one fraction \(b/d\) has inverse \(d/b\in R\), so localization
at the centre leaves \(R\) unchanged. Since \(\kappa_g\subseteq R\),
Lemma~\ref{lem:scf-hv-local-value-ring} applies to \(H(\kappa_g,R)\).

In the ordinary polynomial case that lemma puts the function value
in \(H\), and Lemma~\ref{lem:scf-hv-divisibility} puts the correction in \(M\).
In the other case the given surjective map \(\iota:g_A\to\kappa_g\)
is also injective since its source is a field. Give \(A\) the
\(\kappa_g\)-algebra structure \(\kappa_g\xrightarrow{\iota^{-1}}g_A
\hookrightarrow A\). Apply \(\iota\) to each coefficient of each
formal series. Its subsequent image in \(A\) is the original
coefficient. The initial equations, the matrix \(J\), the series
evaluations at every admissible map from \(A\), and the polynomial
output with its residue are consequently unchanged. For the map
\(\pi\) the coefficient map is now \(\chi(c)=\pi(\iota^{-1}c)\);
the hypothesis on \(\iota\) gives \(|\chi(c)-c|\leq\rho<1\)
for all \(c\in\kappa_g\). The same two lemmas apply. This proves
both assertions at the chart and the quotient formula for every
allowed \(\mu\).
\end{proof}

\section{Examples at the limits of the hypotheses}

\paragraph{The Jacobian and the complete field.}
In \(\mathbf F_5((t))\), let \(A=\mathbf F_5[t]_{(t)}\), \(I=(t)\)
and use the inclusion and \(y_0=0\). The equation \(Y^2-t^dY=0\)
has two distinct small roots \(0,t^d\) for every \(d\geq1\);
the residue derivative vanishes. For a different obstruction, keep
\(A,I,y_0\) and consider \(Y^2-Y+t=0\) in the incomplete field
\(\mathbf F_5(t)\). Its derivative at zero is a unit. A rational root
would make \(1-4t\) a square, although its order at its linear prime
is one. Thus the residue root need not lift in the given ambient field.

\paragraph{Coefficients and common divisors.}
Keep \(R=\mathbf F_5[t]_{(t)}\subset\mathbf F_5((t))\).
For \(A=\mathbf F_5[X]\), \(I=(X)\), \(\pi(X)=t\),
the output \(F(\pi)=\pi(X)\) has residue zero, even with no unknowns.
Its correction belongs to \((t)H\). Taking \(\mu=t^2\) would give
the quotient \(t^{-1}\), which is outside the unit ball: this
\(\mu\) fails the divisibility condition already on \(X\).
The image condition on \(A\) also matters. Take
\(A=\mathbf F_5[T,T^{-1}]\), \(I=0\), \(\pi(T)=t\), and the constant
polynomial output \(T^{-1}\) with residue \(T^{-1}\). At this map the
coefficient itself has norm greater than one. Its value lies outside
\(H\) even though the ground \(\mathbf F_5\) is fixed.

\paragraph{The radius of the Taylor expansion.}
Trivially value \(\kappa=\mathbf F_5(s)\) inside \(\kappa((t))\).
For \(\chi(s)=s+1\), the displacement \(U=1\) has norm one.
The formal identity
\[
 \Theta(1/s)=(s+U)^{-1}=\sum_{n\geq0}(-1)^ns^{-n-1}U^n
\]
cannot be evaluated there because the terms all have norm one, although the field value
\(1/(s+1)\) exists.

Even agreement on the entire residue field does not imply the
\emph{uniform} bound in the theorem. Let
\(\kappa=\bigcup_{n\geq0}\mathbf F_p(s^{1/p^n})\) and take for \(\Omega\)
the completion of an algebraic closure of \(\kappa((t))\), with the
\(t\)-adic norm. The assignments
\[
 s^{1/p^n}\longmapsto s^{1/p^n}+t^{1/p^n}
\]
define compatible embeddings of the rational function fields into
\(\Omega\). Indeed their images reduce to the same transcendental
elements as their arguments, so every nonzero polynomial denominator
remains a unit, and taking \(p\)-th powers commutes with the assignments.
The resulting map \(\chi\) agrees with inclusion modulo the maximal
ideal on each element of \(\kappa\), yet the displayed displacements
have norms \(|t|^{1/p^n}\) tending to one. Here the ground is perfect,
and its \(p\)-basis is empty. The conclusion \(\chi=\mathrm{id}\) of
the uniform Taylor identity fails for this pointwise approximation.
\chapter{Finite-parameter series and their zero sets}\label{chapter:6}
\label{credit-6c3fd7b3affb36}
In the proof of polynomiality on a \(p\)-basis one encounters equations
on the \emph{open} unit polydisc. A zero isolated in a small ball must
be one of finitely many isolated zeros of the same equations on the whole
polydisc (Lemma~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1053}{146.2} \href{https://hexagonmath.org/abs/2612.01849}{(Paper~6)}). A second argument fixes
one coordinate and asks how fast another can approach the boundary.
We prove the two facts for the finite-parameter series of the anonymous
\emph{Resolution}~\hypertarget{use-6-39}{}\cite{work:anonymous-resolution-2026}. The link between
them is a finite projection. Over a point its fibre is finite; over a
one-dimensional base its coordinate functions satisfy monic equations in
one parameter.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Weierstrass division in the finite-parameter substitution ring}
\label{sec:subst-ring}

Let \(\Omega\) be complete and algebraically closed, with a nontrivial
real-valued nonarchimedean absolute value. Write \(\Omega^\circ=\{|x|\le1\}\)
and \(\Omega^{\circ\circ}=\{|x|<1\}\). A \emph{coefficient field} is a
subfield \(F\subset\Omega^\circ\) mapping isomorphically to
\(\Omega^\circ/\Omega^{\circ\circ}\). Its nonzero elements have absolute
value one. It is algebraically closed: a monic polynomial of positive
degree over \(F\) has a root in \(\Omega\), and every such root is integral
(the leading term would dominate at a point of norm greater than one).
The representative in \(F\) of its residue is a root, since the polynomial
value belongs to \(F\cap\Omega^{\circ\circ}=\{0\}\). In particular \(F\) is
infinite.

For $a\geq0$, let $S_a^\circ$ be the set of series of the form
\[
 f(X)=G(y,X),\qquad
 G\in F[[Y_1,\ldots,Y_k,X_1,\ldots,X_a]],\qquad
 y\in\Omega^k,\quad |y_i|<1,
\]
where $k$ is finite and substitution in $Y$ is performed coefficient
by coefficient. Put $S_a=\Omega S_a^\circ$, meaning the set of scalar
multiples of members of $S_a^\circ$. We write
$\|f\|_{\mathrm G}=\sup_m|[X^m]f|$ when the coefficients are bounded.
The same tuple \(y\) must work for \emph{all} the coefficients of \(f\).
For instance, an arbitrary \(H\in F[[X]]\) is allowed, even if its
coefficients do not tend to zero. This last distinction matters for
division. The Tate algebra on the closed polydisc consists of restricted
series, whose coefficients tend to zero~\hypertarget{use-6-73}{}\cite[\S5.1.1]{BGR84};
Chapter~\ref{credit-b9e7b44073f065} compares \(S_a\) with the separated
series algebra on the open polydisc.

\begin{lemma}[Evaluation and the Lipschitz bound]\leavevmode\label{lem:subst-basic}\BookResult{Evaluation and the Lipschitz bound}
The sets $S_a^\circ$ and $S_a$ are subrings of $\Omega[[X]]$.
The first contains every constant of absolute value at most one and
every series over $F$; the second contains every constant in $\Omega$.
Every member of $S_a$ converges at every point of the open unit
polydisc, where evaluation is a ring homomorphism. If $f\in S_a^\circ$,
then $\|f\|_{\mathrm G}\leq1$, and
\[
 |f(z)|\leq1,\qquad
 |f(z')-f(z)|\leq\max_i|z'_i-z_i|
\]
for $z,z'$ in that polydisc.
\end{lemma}

\begin{proof}
For a fixed finite parameter tuple choose $\rho<1$ bounding all
$|y_i|$. Each summand defining a coefficient of $G(y,X)$ has absolute
value at most $\rho^{|\nu|}$. There are finitely many multi-indices
of any bounded total degree, so these coefficient sums converge and
have absolute value at most one. Two substitutions can be represented
using the union of their parameter tuples. Addition, multiplication and
negation of their formal series then give those operations after
substitution: the double sums in the product converge unconditionally
by the same total-degree bound. This proves the integral ring assertion.

If $|c|\leq1$, choose $\lambda\in F$ with $|c-\lambda|<1$. The formal
polynomial $\lambda+Y$ evaluated at $Y=c-\lambda$ represents $c$.
Series over $F$ use no parameters. To add $cf$ and $dg$ with integral
$f,g$, suppose first that $c\ne0$ and $|d|\leq|c|$. The constant
$d/c$ is integral, so $cf+dg=c(f+(d/c)g)$ belongs to $S_a$.
Interchanging the summands handles the other case, and zero scalars
cause no difficulty. Multiplication and negation are immediate. All
constants are scalar multiples of the integral constant one.

For an open-polydisc point $z$, choose $\sigma<1$ bounding its coordinate
values. Each monomial term of an integral series has value at most
$\sigma^{|m|}$, so evaluation converges. For a representation $G(y,X)$,
the combined substitution converges by the bound
$\max(\rho,\sigma)^{|\nu|+|m|}$. Regrouping proves the ring identities.
On the closed unit polydisc a monomial satisfies
$|z'^m-z^m|\leq\max_i|z_i'-z_i|$, by the difference-of-powers identity
and a telescoping product. Apply this inequality to the partial sums.
At the two open-polydisc points both sums converge, so the bound passes
to \(f(z')-f(z)\). Multiplication by a scalar preserves convergence.
\end{proof}

\begin{lemma}[A uniform gap below norm one]\leavevmode\label{lem:subst-uniform-reduction}\BookResult{A uniform gap below norm one}
If $f=G(y,X)\in S_a^\circ$ and $H(X)=G(0,X)\in F[[X]]$, then some
$0\leq\rho<1$ satisfies
\[
 |[X^m](f-H)|\leq\rho\quad\hbox{for every }m.
\]
Thus coefficientwise reduction of an integral substitution series has
a uniform gap below one.
\end{lemma}

\begin{proof}
Take $\rho$ bounding the finitely many parameter values, with $\rho=0$
for an empty tuple. The difference contains only terms of positive
parameter degree. Each has value at most $\rho$, and the convergent
sum has the same bound. The bound does not depend on $m$.
\end{proof}

\begin{lemma}[Attainment of the coefficient norm]\leavevmode\label{lem:subst-normalize}\BookResult{Attainment of the coefficient norm}
For every nonzero $f\in S_a$ there is $\mu\in\Omega^\times$ such that
$f/\mu\in S_a^\circ$ has nonzero reduction in $F[[X]]$. In particular
the coefficient norm of $f$ is attained and equals $|\mu|$.
\end{lemma}

\begin{proof}
It suffices first to treat $f=G(y,X)$ integral, since an initial scalar
can be included in $\mu$. Write
$G(Y,X)=\sum_m g_m(Y)X^m$. Since \(F\) is a field and \(Y\) is finite,
the formal series ring \(F[[Y]]\) is Noetherian~\hypertarget{use-6-40}{}\cite[Lemma~10.31.2,
Tag~\StackTag{0306}]{Stacks}. The ideal of all the \(g_m\) thus has generators
\(g_{m_1},\dots,g_{m_s}\) from this family. Choose \(b_{mj}\in F[[Y]]\) with
\[
 g_m=\sum_{j=1}^s b_{mj}g_{m_j}.
\]
Evaluation at $y$ bounds every $|b_{mj}(y)|$ by one. Therefore the
largest of the finitely many values $|g_{m_j}(y)|$ bounds every
coefficient of $f$. It is positive because $f\ne0$. Let
$\mu=g_{m_{j_0}}(y)$ attain this largest value, and put
$u_j=g_{m_j}(y)/\mu$. Each $u_j$ is integral. Write
$u_j=\lambda_j+w_j$ with $\lambda_j\in F$ and $|w_j|<1$.

Consider the formal series in the original parameters and these finitely
many new parameters,
\[
 G'(Y,W,X)=\sum_m\sum_{j=1}^s
              b_{mj}(Y)(\lambda_j+W_j)X^m.
\]
This is a well-defined formal series: the sum in $j$ is finite and
each coefficient of $X^m$ is a formal series in $(Y,W)$. Its value at
$(y,w)$ is $f/\mu$, coefficient by coefficient. Thus $f/\mu$ is an
integral substitution series. Its $m_{j_0}$-coefficient is one, so its
reduction is nonzero. All its coefficients have value at most one.
This proves both conclusions.
\end{proof}

\begin{lemma}[Linear preparation over the residue field]\leavevmode\label{lem:subst-linear-prepare}\BookResult{Linear preparation over the residue field}
For nonzero $f\in S_a$, $a>0$, there are $A\in\operatorname{GL}_a(F)$,
$\mu\in\Omega^\times$ and $D\geq0$ such that
$\mu^{-1}f(AX)$ is integral and its reduction $H$ satisfies
\[
 H(0,\ldots,0,X_a)=X_a^D U(X_a),\qquad U(0)\ne0.
\]
Linear substitutions by $\operatorname{GL}_a(F)$ preserve both rings
and the open unit polydisc.
\end{lemma}

\begin{proof}
We use the formal change-of-variables argument of Zariski and Samuel
\hypertarget{use-6-518}{}\cite[Vol.~II, Ch.~VII, \S1, pp.~145--147]{ZS58} on the reduction over \(F\).
Apply Lemma~\ref{lem:subst-normalize}. In its nonzero reduction take
the first nonzero homogeneous part $P$ of total degree $D$. Since
$F$ is infinite, choose $v\in F^a$ with $P(v)\ne0$ and $v_a\ne0$;
the nonzero polynomial $P(X)X_a$ cannot vanish at all $F$-points.
Take $A$ to have its first $a-1$ columns the corresponding standard
basis vectors and its last column $v$. Its determinant is $v_a\ne0$.
The first nonzero coefficient of $H(AX)$ on the last coordinate axis
is $P(v)$ in degree $D$, as required.

Replacing the formal $X$ variables in a representation $G(Y,X)$ by
$AX$ is legitimate because the substituted linear forms have zero
constant term. It gives the same evaluated series. This proves
preservation; the inverse matrix gives equality of the rings.
All matrix entries, and all entries of its inverse, have absolute
value at most one, so both maps preserve the open unit polydisc.
\end{proof}

\begin{proposition}[Division with integral coefficients]\leavevmode\label{prop:subst-division}\BookResult{Division with integral coefficients}
Let $f,g\in S_{a+1}^\circ$. Suppose the reduction $H$ of $f$ is regular
in $X_{a+1}$ of order $D$, as in Lemma~\ref{lem:subst-linear-prepare}.
There are unique $q\in S_{a+1}$ and $r\in S_a[X_{a+1}]$ with
$\deg_{X_{a+1}}r<D$ such that $g=qf+r$. The constructed $q$ and the
coefficients of $r$ belong to the integral substitution rings.
\end{proposition}

\begin{proof}
Put \(X'=(X_1,\ldots,X_a)\) and \(T=X_{a+1}\). Represent both
series with one tuple \(y\), writing \(G_f(Y,X',T)\) and \(G_g(Y,X',T)\)
for their formal lifts. Lemma~\ref{lem:subst-uniform-reduction} identifies
\(G_f(0,X',T)\) with \(H\). Modulo the maximal ideal \((Y,X')\) of the
complete local ring \(C=F[[Y,X']]\), the divisor is \(T^D U(T)\) with
\(U(0)\ne0\). Formal Weierstrass division in \(C[[T]]\) therefore gives
\[
 G_g=QG_f+R,\qquad Q\in C[[T]],\quad R\in C[T],\quad \deg_T R<D.
\]
We use Bourbaki's formal division theorem in the formulation of Hauser
and Rond~\hypertarget{use-6-82}{}\cite[Ch.~VII, \S3, no.~8]{BouAC}\hypertarget{use-6-211}{}\cite[Appendix~A,
Definitions~A.1--A.2, Remark~A.4 and Theorem~A.6(i), p.~58]{HR13}.
Evaluating \(Y=y\) represents the quotient and every coefficient of
the remainder with precisely the given finite tuple. For \(D=0\) the
remainder is zero. Bosch, G\"untzer and Remmert give division for a
distinguished restricted divisor on a closed polydisc~\cite[\S5.2.1,
Theorem~2, pp.~200--201]{BGR84}. Lipshitz and Robinson give the
open-variable form for their separated rings~\hypertarget{use-6-331}{}\cite[Theorem~2.3.2(ii),
p.~20]{LR00}. Working before evaluation here keeps \(q,r\) in the
smaller rings of the statement.

The parameters may satisfy relations over \(F\), so uniqueness of the
formal lifts does not settle uniqueness of the evaluated quotient.
We use the gap below one from Lemma~\ref{lem:subst-uniform-reduction}.
Suppose $qf+r=0$, with $q\in S_{a+1}$
and the prescribed degree bound on $r$. Write $f=H+h$, where all
coefficients of $h$ have values at most some $\rho<1$ by
Lemma~\ref{lem:subst-uniform-reduction}. Choose $C$ bounding the
coefficients of $q$.

We first record a coefficient fact. If all coefficients of $QH+R$
have values at most $s$, and $\deg_{X_{a+1}}R<D$, then every
coefficient of $Q$ has value at most $s$. Order a monomial by the
pair consisting of its total degree in the first $a$ variables and
then its degree in $X_{a+1}$. In the coefficient at
$X^mX_{a+1}^D$ of $QH+R$, the desired coefficient $Q_m$ is
multiplied by the nonzero degree-$D$ axis coefficient of $H$, whose
value is one. Every other nonzero summand contains a coefficient of
$Q$ earlier in this order: either the $H$ term has positive first
degree, or it is an axis term of degree greater than $D$.
The axis terms of degree less than $D$ vanish. The remainder makes
no contribution. Induction and the ultrametric inequality therefore
give $|Q_m|\leq s$. Each predecessor sum in a fixed coefficient is
finite, so the induction is valid.

Now $qH+r=-qh$. If the coefficients of $q$ are bounded by
$C\rho^n$, those of the right side are bounded by $C\rho^{n+1}$.
The coefficient fact improves the bound on $q$ to $C\rho^{n+1}$.
Starting at $n=0$, we obtain this bound for all $n$, hence $q=0$.
Then $r=0$. Subtracting two divisions proves uniqueness.
\end{proof}

\begin{theorem}[Noetherianity and finite normalization]\leavevmode\label{thm:subst-noetherian}\BookResult{Noetherianity and finite normalization}
The ring $S_a$ is Noetherian for every $a$. For each prime ideal
$\mathfrak q\subset S_a$ there are $d\leq a$ and an invertible linear
change of coordinates over $F$ such that the induced map
$S_d\longrightarrow S_a/\mathfrak q$ is injective and finite.
\end{theorem}

\begin{proof}
For the closed polydisc this induction is the Weierstrass argument for
Noether normalization~\hypertarget{use-6-463}{}\cite[Theorem~4.4, pp.~261--262]{Tat71}\cite[\S6.1.2, Theorem~1]{BGR84}. For separated
series in open-disc variables Lipshitz and Robinson obtain a finite
injection from a smaller separated series algebra after Weierstrass
coordinate changes~\cite[Remark~2.3.6, p.~21]{LR00}. Here the preceding
linear change and division both preserve the finite-parameter rings.
Induct from \(S_0=\Omega\). For any \(0\ne f\in S_{a+1}\),
Lemma~\ref{lem:subst-linear-prepare} and division make
\(S_{a+1}/(f)\) finite over \(S_a\) after a linear change. Indeed
the powers of the last variable below the preparation degree span
the quotient, since an arbitrary dividend can be scaled to be
integral before division.

For a nonzero ideal \(I\) choose \(0\ne f\in I\).
By induction \(S_a\) is Noetherian. Lift finite module generators
of \(I/(f)\) and adjoin \(f\) to generate \(I\).
If \(I=\mathfrak q\) is prime, contract it to \(\mathfrak p\) in
the new \(S_a\). The injection \(S_a/\mathfrak p\to S_{a+1}/\mathfrak q\)
is finite, so compose it with the finite injection from \(S_d\)
given by induction. Extending the change on the first \(a\)
coordinates by the identity on the last gives a single matrix in
\(\operatorname{GL}_{a+1}(F)\) after composition. For the zero prime
the identity suffices.
\end{proof}

\section{Points, dimension and normality of the substitution ring}
\label{sec:subst-points-normality}

Finite normalization converts algebraic questions about a prime quotient
into questions about a polydisc of smaller dimension. To use it at a
specified zero we must identify the maximal ideals with points and show
that the base of the finite map is normal. We deduce normality here from
regularity of the local rings. The anonymous proof obtains it by
factorization in \(S_a\).

\subsection{Translation and evaluation ideals}

\begin{lemma}[Translation and the kernel of evaluation]\leavevmode\label{lem:subst-translate-difference}\BookResult{Translation and the kernel of evaluation}
For $z\in\Omega^a$ with $|z_i|<1$, translation
$T_zf(X)=f(X+z)$ defines an $\Omega$-algebra automorphism of $S_a$,
with inverse $T_{-z}$. Evaluation at $z$ is surjective onto $\Omega$,
and
\[
 \ker(\operatorname{ev}_z)=(X_1-z_1,\ldots,X_a-z_a).
\]
More generally, substituting fixed small values in the first $j$
variables is a surjection $S_a\longrightarrow S_{a-j}$ with kernel
generated by those $j$ coordinate differences.
\end{lemma}

\begin{proof}
For an integral representation $f(X)=G(y,X)$, the formal series
$G(Y,X+Z)$ belongs to $F[[Y,X,Z]]$: every substituted variable has
zero constant term. Substituting $(y,z)$ into $(Y,Z)$ is allowed by
their strict norm bounds and gives an integral representation of
$T_zf$. Scalar multiples give the assertion for all $f\in S_a$.
The formal composition identities, followed by small-parameter
substitution, give $T_zT_w=T_{z+w}$ whenever $z,w$ are small. Their
sum is small by the ultrametric inequality. This proves the claimed
inverse and the algebra identities.

We also give the divisibility argument, so that no continuity of an
unknown algebra character is needed later. For a formal series
$G(Y,X)$ we have
\[
 G(Y,X)-G(Y,Z)=\sum_{i=1}^{a}(X_i-Z_i)H_i(Y,X,Z)
\]
with $H_i\in F[[Y,X,Z]]$. To construct it, replace one variable at a
time and use $(U^n-V^n)/(U-V)=\sum_{k=0}^{n-1}U^{n-1-k}V^k$
for each monomial. Every coefficient in a fixed total degree receives
only finitely many contributions; the resulting formal series are
therefore well defined. Substitution of $(y,z)$ shows that
$f-f(z)$ lies in the displayed coordinate ideal. The reverse
inclusion follows by evaluation, and constants make evaluation
surjective. The same telescoping argument applied only to the first
$j$ variables proves the more general kernel assertion. Surjectivity
there follows by embedding series in the remaining variables.
\end{proof}

\begin{lemma}[Inversion of a linear factor]\leavevmode\label{lem:subst-unit-linear}\BookResult{Inversion of a linear factor}
If $c\in\Omega$ and $|c|\leq1$, then $1-cX_i$ is a unit of
$S_a^\circ$.
\end{lemma}

\begin{proof}
Write $c=\lambda+y$ with $\lambda\in F$ and $|y|<1$. The formal
series
\[
 H(Y,X)=\sum_{n\geq0}(\lambda+Y)^nX_i^n
       =\bigl(1-(\lambda+Y)X_i\bigr)^{-1}
 \quad\text{in }F[[Y,X]]
\]
is well defined. Substituting $Y=y$ gives its inverse identity with
$1-cX_i$. Both series are integral substitutions.
\end{proof}

\begin{theorem}[All maximal ideals are evaluation ideals]
\leavevmode\label{thm:subst-maximal-points}\BookResult{All maximal ideals are evaluation ideals}
The assignment
\[
 z\longmapsto\mathfrak m_z=(X_1-z_1,\ldots,X_a-z_a)
\]
is a bijection from the open unit polydisc to the maximal ideals of
$S_a$. Every residue field at a maximal ideal is canonically $\Omega$ as an
$\Omega$-algebra.
\end{theorem}

\begin{proof}
Each displayed ideal is maximal by
Lemma~\ref{lem:subst-translate-difference}, with quotient $\Omega$.
Distinct points give distinct ideals, because their evaluations of a
coordinate differ.

Conversely, let $\mathfrak m$ be maximal. Finite normalization gives
an injective finite map $S_d\hookrightarrow S_a/\mathfrak m$ after
an invertible linear change over $F$. Its target is a field, so
$S_d$ must be a field. Here is the elementary integral-extension
argument. For nonzero $b\in S_d$, the element $b^{-1}$ in the target
is integral. Multiplying its monic equation by a suitable power of
$b$ expresses $b^{-1}$ as a polynomial in $b$ with coefficients in
$S_d$. Thus every nonzero $b$ is invertible in $S_d$.
If $d>0$, however, $X_1$ is not a unit of $S_d$, since its image in
$\Omega[[X_1,\ldots,X_d]]$ has zero constant coefficient. Hence
$d=0$. The target field is finite over $S_0=\Omega$, so algebraic
closedness identifies it with $\Omega$ compatibly with constants.
We obtain an $\Omega$-algebra character $\chi:S_a\to\Omega$ with
kernel $\mathfrak m$.

Set $z_i=\chi(X_i)$. If $|z_i|\geq1$, then $z_i\ne0$ and
$|z_i^{-1}|\leq1$. Lemma~\ref{lem:subst-unit-linear} makes
$1-z_i^{-1}X_i$ a unit, whereas its image under $\chi$ is zero,
which is impossible. Thus $|z_i|<1$ for every $i$.
The coordinate-difference identity in
Lemma~\ref{lem:subst-translate-difference} now gives
$\chi(f)=f(z)$ for every $f\in S_a$. Thus $\mathfrak m=\mathfrak m_z$.
This also explains the strict boundary condition: \(1-z_i^{-1}X_i\)
has a geometric inverse even when \(|z_i|=1\). For the separated series
rings the corresponding point theorem is due to Lipshitz and Robinson
\cite[Theorem~4.1.1(ii)--(iii), p.~61]{LR00}.
\end{proof}

\subsection{The local rings and the normalization dimension}

\begin{theorem}[Regularity and dimension of a prime quotient]\leavevmode\label{thm:subst-regular-dimension}\BookResult{Regularity and dimension of a prime quotient}
For every point $z$ of the open unit polydisc, the Noetherian local
ring $(S_a)_{\mathfrak m_z}$ is regular of dimension $a$, with
regular parameters $X_1-z_1,\ldots,X_a-z_a$. Consequently
$\dim S_a=a$. If a prime quotient $S_a/\mathfrak q$ admits one
of the finite injective normalization maps $S_d\hookrightarrow
S_a/\mathfrak q$, then
\[
 \dim(S_a/\mathfrak q)=d.
\]
In particular the integer in that normalization is uniquely
determined by the prime quotient.
\end{theorem}

\begin{proof}
For $0\leq j\leq a$ put
$I_j=(X_1-z_1,\ldots,X_j-z_j)$. By
Lemma~\ref{lem:subst-translate-difference}, $S_a/I_j\simeq S_{a-j}$.
This is a domain, and the next coordinate difference is nonzero
in it. Thus the \(I_j\) give a strict chain of primes of length
\(a\) ending at \(\mathfrak m_z\), still strict after localization.

The maximal ideal of the Noetherian localization is generated by the
\(a\) displayed elements. Krull's height theorem bounds its height by
\(a\)~\cite[Lemma~10.60.12(1), Tag~\StackTag{0BBZ}]{Stacks}. Hence its dimension and
its minimal number of maximal-ideal generators both equal \(a\), so the
ring is regular and these generators form a regular system of parameters.
The case $a=0$ says that the field $\Omega$ is regular of dimension
zero and uses the empty chain and empty parameter list.

Every maximal ideal is one of the $\mathfrak m_z$. The dimension
of a ring is the supremum of its maximal-prime heights: every finite
prime chain can be extended to a maximal ideal. Hence $\dim S_a=a$.
The finite injection \(S_d\hookrightarrow S_a/\mathfrak q\) is integral.
Lying over, going up and incomparability give equality of dimensions in
an injective integral extension~\cite[Lemma~10.112.4, Tag~\StackTag{00OK}]{Stacks}.
Thus \(\dim(S_a/\mathfrak q)=\dim S_d=d\).
\end{proof}

\begin{corollary}[Normality of the substitution ring]\leavevmode\label{cor:subst-normal}\BookResult{Normality of the substitution ring}
Each $S_a$ is integrally closed in its fraction field.
\end{corollary}

\begin{proof}
Every localization at a maximal ideal is a regular local ring by
Theorem~\ref{thm:subst-regular-dimension}. By the theorem of Auslander
and Buchsbaum it is a unique factorization domain~\hypertarget{use-6-38}{}\cite[Theorem~5,
p.~734]{AB59}. See also Matsumura~\hypertarget{use-6-350}{}\cite[Theorem~20.3]{Mat86} and the proof
in~\cite[Lemma~15.123.2, Tag~\StackTag{0AG0}]{Stacks}.
Thus each localization is integrally closed. An element \(u\)
integral over \(S_a\) belongs to all of them, so its denominator ideal
\(\{s\in S_a:su\in S_a\}\) lies in no maximal ideal. It contains
\(1\), proving \(u\in S_a\).
\end{proof}

\section{Nearby zeros and hypersurface cuts}
\label{sec:subst-zero-loci}

Write \(V(I)\subset(\Omega^{\circ\circ})^a\) for the common zero set
of an ideal \(I\subset S_a\), with the topology from the maximum of
the coordinate distances. To approach a prescribed point on a
positive-dimensional prime zero set, we shall vary the base point of
a finite projection and lift a root of a single polynomial. The lift
must approach the prescribed point among the finitely many points of
its fibre. This is the role of the separating function below.
For the classical local analytic setting see Abhyankar
\hypertarget{use-6-452}{}\cite[Chs.~III--IV]{Abh64}. We present the finite-neighbourhood argument of the anonymous
\emph{Resolution} in terms of a sequence: each coordinate approaches
a finite set of roots, so one tuple of roots can be selected on a
subsequence without assuming that balls in \(\Omega\) are compact.

\subsection{Specialized roots and lifting to points}

\begin{lemma}[Lifting a specialized root]\leavevmode\label{lem:subst-specialized-root-lift}\BookResult{Lifting a specialized root}
Let $B=S_d\hookrightarrow A=S_a/\mathfrak q$ be a finite injective
normalization, where $\mathfrak q$ is prime. For $f\in S_a$ let
$M_f(T)$ be the monic minimal polynomial of its class over
$\operatorname{Frac}(B)$. Then $M_f\in B[T]$ and has positive degree.
For a point $\tau$ of the open unit $d$-polydisc, every root
$\rho\in\Omega$ of $M_f(\tau,T)$ is realized by a point
$z\in V(\mathfrak q)$ over $\tau$, with $f(z)=\rho$.
Here ``over $\tau$'' means that evaluation at $z$ on the embedded
copy of $B$ equals evaluation at $\tau$.
\end{lemma}

\begin{proof}
The class $\bar f$ is integral over $B$. Its minimal polynomial
over the fraction field divides a monic polynomial in $B[T]$.
In a splitting field all roots of the latter polynomial are
integral over $B$. The coefficients of the minimal polynomial are
elementary symmetric expressions in a submultiset of these roots,
so they are integral over $B$. They also belong to
$\operatorname{Frac}(B)$, and the proved normality of $B$ puts them
in \(B\)~\cite[Lemma~10.38.6, Tag~\StackTag{00H7}]{Stacks}. This applies also
to \(\bar f=0\), whose minimal polynomial is \(T\).

Monic division shows that $B[\bar f]\simeq B[T]/(M_f)$. Indeed,
division is possible over $B$, and a vanishing remainder of degree
below the minimal degree is zero over its fraction field and
therefore over $B$. Sending coefficients to their values at $\tau$
and $\bar f$ to $\rho$ defines a surjective map
$B[\bar f]\to\Omega$. Its kernel is maximal. The integral
inclusion \(B[\bar f]\subset A\) has a prime lying over this kernel
by the lying-over theorem~\cite[Lemma~10.36.17, Tag~\StackTag{00GQ}]{Stacks}.
Indeed, localize away from the kernel and choose a maximal ideal in
the resulting nonzero overring. Modulo it, a field is integral over
the contracted residue domain. The inverse-element argument in
Theorem~\ref{thm:subst-maximal-points} makes that domain a field.
The contraction is therefore the unique maximal ideal of the local
base. Contract back to \(A\).
The resulting residue domain of $A$ is integral over $\Omega$,
hence algebraic over it, and algebraic closedness makes it
$\Omega$. We thus obtain a maximal ideal of $S_a$ containing
$\mathfrak q$. The point theorem identifies it with evaluation at
some $z$ in the open unit polydisc. The prescribed values on $B$
and $f$ give exactly the asserted identities.
\end{proof}

\begin{lemma}[A root estimate]\leavevmode\label{lem:subst-root-estimate}\BookResult{A root estimate}
If $P\in\Omega[T]$ is monic of degree $D>0$, then for each
$u\in\Omega$ some root $r$ satisfies
\[
 |u-r|^D\leq|P(u)|.
\]
Consequently, if monic polynomials $P_n$ of fixed degree converge
coefficientwise to a monic $P$, and $P(u)=0$, one can choose roots
$r_n$ of $P_n$ with $r_n\to u$.
\end{lemma}

\begin{proof}
Factor $P(T)=\prod_{j=1}^D(T-r_j)$, with multiplicities. Choose a
root with least distance to $u$. Its distance to the $D$th power
is at most the product of all distances, which is $|P(u)|$.
Apply this bound to $P_n$; coefficient convergence implies
$P_n(u)\to0$. This proof does not require distinct roots.
\end{proof}

\subsection{Positive dimension prevents isolation}

\begin{theorem}[No isolated point on a positive-dimensional component]\leavevmode\label{thm:subst-positive-not-isolated}\BookResult{No isolated point on a positive-dimensional component}
If $\mathfrak q\subset S_a$ is prime and
$\dim(S_a/\mathfrak q)>0$, then $V(\mathfrak q)$ has no isolated
point.
\end{theorem}

\begin{proof}
Choose a finite injective normalization $B=S_d\hookrightarrow
A=S_a/\mathfrak q$. The preceding dimension theorem gives $d>0$.
Let $z_0\in V(\mathfrak q)$. Its restriction to $B$ is a
surjective $\Omega$-algebra character, hence evaluation at a point
$\tau_0$ of the open unit $d$-polydisc.

The fibre $E$ over $\tau_0$ is finite. Each coordinate of a point
in it is a root of the corresponding specialized monic polynomial
$M_{X_i}(\tau_0,T)$, so only finitely many coordinate tuples are
possible. It contains $z_0$. For each $w\in E\setminus\{z_0\}$
choose an index $i(w)$ with $w_{i(w)}\ne(z_0)_{i(w)}$, and set
\[
 g(X)=\prod_{w\in E\setminus\{z_0\}}
            (X_{i(w)}-w_{i(w)})\in S_a.
\]
The empty product is one. We have $g(z_0)\ne0$ and $g(w)=0$ at
every other point of $E$.

Choose $e\in\Omega$ with $0<|e|<1$, and form $\tau_n$ by adding
$e^{n+1}$ to the first coordinate of $\tau_0$. Then
$\tau_n\ne\tau_0$, every $\tau_n$ is in the open polydisc, and
$\tau_n\to\tau_0$. Every coefficient of $M_g$ is a member of
$S_d$ and is continuous on that polydisc by the proved Lipschitz
bound, up to its scalar factor. Thus
$M_g(\tau_n,T)$ converges coefficientwise to
$M_g(\tau_0,T)$. The number $g(z_0)$ is a root of the latter.
Lemma~\ref{lem:subst-root-estimate} gives roots $\rho_n$ of the
former such that $\rho_n\to g(z_0)$.
Lemma~\ref{lem:subst-specialized-root-lift} gives
$z_n\in V(\mathfrak q)$ over $\tau_n$ with $g(z_n)=\rho_n$.
In particular $z_n\ne z_0$.

We now obtain a convergent subsequence without assuming
compactness of any ball in $\Omega$. Put
\[
 T_i=\{r\in\Omega:M_{X_i}(\tau_0,r)=0\},
 \qquad T=\prod_{i=1}^{a}T_i.
\]
These are finite nonempty sets. Every root in each $T_i$ has norm
strictly below one: the root-lifting lemma realizes it as a
coordinate of an open-polydisc point over $\tau_0$.

For every $i$, coefficient convergence and $|(z_n)_i|<1$ imply
\[
 M_{X_i}(\tau_0,(z_n)_i)\longrightarrow0,
\]
since the same value with $\tau_n$ in place of $\tau_0$ is zero,
and finitely many coefficient differences uniformly bound the
difference on the closed unit disc. The root estimate therefore
gives $t_n\in T$ with
$\max_i|(z_n)_i-(t_n)_i|\to0$. Some element $t\in T$ occurs
along an infinite subsequence. Along that subsequence $z_n\to t$.
The point $t$ is in the open unit polydisc by the preceding root
bound.

Continuity of every member of $S_a$ now gives $t\in V(\mathfrak q)$.
For every $b\in B$, the identities $b(z_n)=b(\tau_n)$ pass to the
limit and give $b(t)=b(\tau_0)$. Thus $t\in E$. Also
$g(t)=\lim g(z_n)=g(z_0)\ne0$, so the separating product forces
$t=z_0$. We have found points different from $z_0$ converging to
$z_0$. Hence $z_0$ is not isolated.
\end{proof}

\subsection{One equation and finitely many isolated points}

\begin{theorem}[Isolation after a hypersurface section]\leavevmode\label{thm:subst-cut-not-isolated}\BookResult{Isolation after a hypersurface section}
Let $\mathfrak q\subset S_a$ be prime, let
$\dim(S_a/\mathfrak q)=d\geq2$, and let $h\in S_a$.
If $z\in V(\mathfrak q)$ and $h(z)=0$, then $z$ is not isolated
in $V(\mathfrak q+(h))$.
\end{theorem}

\begin{proof}
Put $A=S_a/\mathfrak q$ and let $\mathfrak m$ be the evaluation
maximal ideal of $A$ at $z$. A finite injective normalization
$B=S_d\hookrightarrow A$ has normal domain $B$ by the preceding
section. The contraction $\mathfrak n=\mathfrak m\cap B$ is an
evaluation maximal ideal and has height $d$.

Going down applies to \(B\subset A\): these are domains, \(B\) is
integrally closed, and \(A\) is finite, hence integral, over \(B\)
\cite[Proposition~10.38.7, Tag~\StackTag{00H8}]{Stacks}. The length-\(d\) chain
of coordinate primes below \(\mathfrak n\) lifts downwards from this
\emph{chosen} \(\mathfrak m\). Its contractions are distinct, so
\(\operatorname{ht}\mathfrak m\ge d\ge2\).

Choose a prime $\mathfrak p\subseteq\mathfrak m$ minimal over
the image of \((h)\) in \(A\). Krull's principal ideal theorem gives
\(\operatorname{ht}\mathfrak p\le1\), since \(A\) is Noetherian
\cite[Lemma~10.60.12(1), Tag~\StackTag{0BBZ}]{Stacks}. This includes the case
where \(h\) has zero image. Thus \(\mathfrak p\ne\mathfrak m\), and
$\mathfrak p$ is not maximal. Its inverse image
$\mathfrak q'\subset S_a$ is prime and not maximal, so its
normalization dimension is positive: dimension zero would make
$S_a/\mathfrak q'$ a finite domain over the algebraically closed
field $\Omega$, hence a field. We have $z\in V(\mathfrak q')$
and $V(\mathfrak q')\subseteq V(\mathfrak q+(h))$.
Theorem~\ref{thm:subst-positive-not-isolated} now supplies
distinct points of this smaller set arbitrarily near $z$.
\end{proof}

\begin{theorem}[Finiteness of the isolated points]\leavevmode\label{thm:subst-isolated-finite}\BookResult{Finiteness of the isolated points}
For every ideal $I\subset S_a$, the isolated points of $V(I)$
are finite. More precisely, they correspond exactly to the maximal
ideals among the minimal primes over $I$.
\end{theorem}

\begin{proof}
There are finitely many minimal primes over $I$ by Noetherianity;
we use Stacks Project, Lemma 10.31.6, Tag
\href{https://stacks.math.columbia.edu/tag/00FR}{00FR}, p.~64, applied to
$S_a/I$. Each evaluation maximal ideal containing $I$ contains at
least one of those minimal primes.

Suppose $z$ is isolated and choose such a minimal prime
$\mathfrak p\subseteq\mathfrak m_z$. If it is not maximal, its
normalization dimension is positive, as in the previous proof.
Then $z$ is not isolated in $V(\mathfrak p)\subseteq V(I)$, a
contradiction. Thus $\mathfrak p=\mathfrak m_z$.

Conversely, suppose $\mathfrak m_z$ is minimal over $I$. For each
other minimal prime $\mathfrak p$ choose
$f_{\mathfrak p}\in\mathfrak p\setminus\mathfrak m_z$; distinct
minimal primes are incomparable. The values
$f_{\mathfrak p}(z)$ are nonzero. Their continuity gives one
neighbourhood of $z$ on which they all remain nonzero. A point of
$V(I)$ in that neighbourhood lies on a minimal-prime zero set and
cannot lie on any of these other sets. It must lie on
$V(\mathfrak m_z)=\{z\}$. This proves isolation, and the finite
minimal-prime list proves finiteness.
\end{proof}

For comparison, Lipshitz proved a uniform bound on the number of isolated
points in the fibres of a finite system of restricted power series on
closed polydiscs (Theorem~1, p.~208, \emph{J. reine angew. Math.}
\textbf{384} (1988), 208--220). In positive characteristic he assumes
\([K:K^p]<\infty\). Here the equations may be unrestricted series in
the open-disc coordinates. The proof gives the isolated points of each
fixed zero set explicitly as its zero-dimensional minimal components.

\section{Boundary growth on a one-dimensional zero set}
\label{sec:subst-log-ratio}

Let \(L,L'\) be linear forms over \(F\). On a one-dimensional prime
zero set they are integral over the same \(S_1\). We shall compare their
norms by first computing the possible rates for a root of one monic
equation over \(S_1\). The root-lifting result is needed even for this
estimate: it puts \emph{every} root of a specialization in the open
unit disc, and hence bounds the coefficients of the equation.

\subsection{The coefficient norm is detected by values}

\begin{lemma}[The supremum on the open polydisc]\leavevmode\label{lem:subst-value-supremum}\BookResult{The supremum on the open polydisc}
For every $f\in S_a$,
\[
 \sup_{z\in\Omega^a,\ |z_i|<1}|f(z)|=\|f\|_{\mathrm G}.
\]
Consequently, if every such value has norm at most one, then
$f\in S_a^\circ$.
\end{lemma}

\begin{proof}
The zero series causes no difficulty. For nonzero $f$, the proved
norm-attainment lemma supplies a coefficient $\mu\ne0$ such that
$g=f/\mu\in S_a^\circ$ has coefficient norm one and nonzero
reduction $H\in F[[X]]$. Its finite-parameter representation gives
one $\rho<1$ bounding every coefficient of $g-H$.

If the constant coefficient of $H$ is nonzero, then $|g(0)|=1$.
Otherwise let $D>0$ be the first degree of a nonzero homogeneous
part $H_D$. Since $F$ is infinite, choose $v\in F^a$ with
$H_D(v)\ne0$. All its coordinate norms are at most one and
$|H_D(v)|=1$. The one-variable series $g(tv)$ has coefficient of
degree $D$ of norm one, coefficients of smaller degree bounded
by $\rho$, and all higher coefficients bounded by one. For
$0<|t|<1$ with $|t|^D>\rho$, its degree-$D$ term strictly
dominates every other term: the latter together have norm at most
$\max(\rho,|t|^{D+1})<|t|^D$. Thus
\[
 |g(tv)|=|t|^D.
\]
Choose a fixed $e$ with $0<|e|<1$ and roots $t_n^n=e$ in
$\Omega$. Their norms tend to one from below. The displayed
values therefore tend to one. The bound $|g(z)|\leq1$ gives the
reverse inequality for the supremum. When $a=0$, only the
constant-coefficient case occurs.

Scaling by $\mu$ proves the equality for $f$. If all values are
bounded by one, then $|\mu|\leq1$. Constants of this norm belong
to $S_a^\circ$, so $f=\mu g$ is integral as well.
\end{proof}

\begin{lemma}[One-variable values near the boundary]\leavevmode\label{lem:subst-unary-boundary}\BookResult{One-variable values near the boundary}
Let $b\in S_1^\circ$ satisfy $|b(\tau)|<1$ for every
$|\tau|<1$. Then there is a number $0\leq\rho<1$ such that
one of the following alternatives holds:
\begin{enumerate}
\item $|b(\tau)|\leq\rho$ throughout the open unit disc;
\item for some integer $\kappa\geq1$,
\[
 |b(\tau)|=|\tau|^\kappa
 \quad\text{whenever }|\tau|<1\text{ and }|\tau|^\kappa>\rho.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Write $b=G(y,T)$ and $H(T)=G(0,T)\in F[[T]]$. One
$\rho<1$ bounds every coefficient of $b-H$. If $H=0$, the
ultrametric bound on its convergent evaluation gives the first
alternative. Otherwise let $\kappa$ be the first nonzero degree
of $H$. Its coefficient in $b$ has norm one. The constant term
of $b$ has norm less than one by hypothesis, so $\kappa\geq1$.
All earlier coefficients have norm at most $\rho$ and all later
ones have norm at most one. For the indicated $\tau$, the
$\kappa$th term dominates; the remaining sum has norm at most
$\max(\rho,|\tau|^{\kappa+1})<|\tau|^\kappa$. This proves the
second alternative.
\end{proof}

\subsection{Monic equations near the boundary}

\begin{lemma}[A monic relation near the boundary]\leavevmode\label{lem:subst-monic-boundary}\BookResult{A monic relation near the boundary}
Suppose $n\geq1$, $b_0,\ldots,b_{n-1}\in S_1^\circ$, and
$|b_j(\tau)|<1$ for every $|\tau|<1$. Consider
\begin{equation}\label{eq:subst-monic-boundary}
 x^n+\sum_{j=0}^{n-1}b_j(\tau)x^j=0,
 \qquad |x|<1,\quad |\tau|<1.
\end{equation}
For each $0\leq r_0<1$ there is $B<1$ such that
$|\tau|\leq r_0$ in this equation implies $|x|^n\leq B$.
Moreover, there are $K\geq1$ and $0<\gamma<1$ such that every
solution with $x\ne0$ and $|x|,|\tau|>\gamma$ satisfies
\[
 |x|^m=|\tau|^p
 \quad\text{for some }1\leq m\leq n,\quad1\leq p\leq K.
\]
\end{lemma}

\begin{proof}
The integral Lipschitz bound gives
\[
 |b_j(\tau)|\leq\max(|b_j(0)|,|\tau|).
\]
Take $B=\max(r_0,|b_0(0)|,\ldots,|b_{n-1}(0)|)<1$.
Equation~\eqref{eq:subst-monic-boundary} and $|x|<1$ yield
$|x|^n\leq B$, proving the first assertion.

Apply Lemma~\ref{lem:subst-unary-boundary} to the finitely many
$b_j$. Let $R<1$ be the largest of the resulting bounds
$\rho_j$, and let $K$ be the maximum of one and all the
exponents occurring in the second alternative. Put
$N=\max(n,K)$. Choose $0<\gamma<1$ with $\gamma^N>R$.
If $|x|,|\tau|>\gamma$, every second-alternative coefficient
has exactly the norm $|\tau|^{\kappa_j}$, while every
first-alternative term $b_j(\tau)x^j$ has norm at most
$R<|x|^n$.

In Lazard's Newton polygon notation these are the indices minimizing
the weighted valuation~\hypertarget{use-6-325}{}\cite[\S1, (1.5)--(1.7), p.~49]{Laz62}. See also~\hypertarget{use-6-261}{}\cite[\S8.2]{Ked10}.
At a root the largest term norm must be attained twice: a unique
largest term cannot cancel. Choose two maximizing terms
with indices $i<k\leq n$. They cannot be among the uniformly
small terms. Put $\kappa_n=0$ for the monic term. We have
\[
 |\tau|^{\kappa_i}|x|^i
   =|\tau|^{\kappa_k}|x|^k,
 \qquad
 |x|^{k-i}=|\tau|^{\kappa_i-\kappa_k}.
\]
Because $0<|x|,|\tau|<1$ and $k-i>0$, the exponent
$\kappa_i-\kappa_k$ is positive. It is at most
$\kappa_i\leq K$, and $k-i\leq n$. This proves the assertion.
If all coefficients have the first alternative, the monic term
would be uniquely largest, so no such solution exists; the
argument includes that case.
\end{proof}

\begin{lemma}[A monic equation for a linear form]\leavevmode\label{lem:subst-linear-monic}\BookResult{A monic equation for a linear form}
Let $\mathfrak q\subset S_a$ be prime of dimension one, and choose
a finite normalization $S_1\hookrightarrow S_a/\mathfrak q$
given by the linear change of Theorem~\ref{thm:subst-noetherian}.
Its coordinate is an $F$-linear form $\tau(X)$. For every
$F$-linear form $L(X)$ there are $n\geq1$ and
$b_0,\ldots,b_{n-1}\in S_1^\circ$ such that
\[
 |b_j(t)|<1\quad(|t|<1),\qquad
 L(z)^n+\sum_{j<n}b_j(\tau(z))L(z)^j=0
 \quad(z\in V(\mathfrak q)).
\]
\end{lemma}

\begin{proof}
Take the minimal polynomial of the class of $L$ over
$\operatorname{Frac}(S_1)$. By
Lemma~\ref{lem:subst-specialized-root-lift}, it is monic with
coefficients in $S_1$, and every root of its specialization at
$t$ is $L(z)$ for a point $z$ over $t$. Such a root has norm
strictly below one, since $L$ has finitely many coefficients in
the trivially valued field $F$ and every coordinate of $z$ has
norm below one. Factoring the specialized polynomial shows that
each coefficient below the leading one has norm less than one:
it is a finite sum of products containing at least one of these
roots. By Lemma~\ref{lem:subst-value-supremum}, the coefficient
series belong to $S_1^\circ$. The minimal-polynomial identity in
the quotient gives the asserted equation at every zero of
$\mathfrak q$. The normalized coordinate $\tau$ is an
$F$-linear form because the normalization used an invertible
linear change over $F$.
\end{proof}

\begin{theorem}[The boundary logarithmic-ratio bound]
\leavevmode\label{thm:subst-log-ratio}\BookResult{The boundary logarithmic-ratio bound}
Let $\mathfrak q\subset S_a$ be prime with
$\dim(S_a/\mathfrak q)=1$. Let $L,L'$ be linear forms with
coefficients in $F$, and let $z_\nu\in V(\mathfrak q)$ satisfy
\[
 L(z_\nu)\ne0,\quad L'(z_\nu)\ne0,\qquad
 |L(z_\nu)|\longrightarrow1,\quad
 |L'(z_\nu)|\longrightarrow1.
\]
There is a real constant $C$ such that eventually
\[
 \frac{\log|L'(z_\nu)|}{\log|L(z_\nu)|}\leq C.
\]
\end{theorem}

\begin{proof}
Use the common normalized coordinate $\tau$ and the two monic
equations of Lemma~\ref{lem:subst-linear-monic}. Write their
degrees as $n,n'$ and their constants from
Lemma~\ref{lem:subst-monic-boundary} as $K,\gamma$ and
$K',\gamma'$. Put
$x_\nu=L(z_\nu)$, $x'_\nu=L'(z_\nu)$ and
$t_\nu=\tau(z_\nu)$. All three norms are below one.

Set $r_0=\max(\gamma,\gamma')<1$. The first monic equation
has a bound $B<1$ such that $|t_\nu|\leq r_0$ implies
$|x_\nu|^n\leq B$. Since $|x_\nu|\to1$, this implication
forces $|t_\nu|>r_0$ eventually. The two assumed norm limits
also give $|x_\nu|>\gamma$ and $|x'_\nu|>\gamma'$ eventually.
Thus, for all sufficiently large $\nu$, the monic-equation lemma
gives integers
\[
 1\leq m\leq n,\quad1\leq p\leq K,\qquad
 1\leq m'\leq n',\quad1\leq p'\leq K'
\]
with
\[
 |x_\nu|^m=|t_\nu|^p,\qquad
 |x'_\nu|^{m'}=|t_\nu|^{p'}.
\]
The integers may depend on $\nu$, but their bounds do not.
All involved norms are strictly between zero and one, so their
logarithms are negative and nonzero. Taking logarithms and
dividing gives
\[
 \frac{\log|x'_\nu|}{\log|x_\nu|}
       =\frac{p'm}{m'p}\leq K'n.
\]
The asserted bound follows with \(C=K'n\).
\end{proof}

\section{Scaling and isolated fibres}
\label{sec:subst-interfaces}

The last two operations needed for isolated fibres are to scale
coordinates before imposing equations and to pass to a single prime
component along a subsequence.

\begin{lemma}[Bounded scaling]\leavevmode\label{lem:subst-bounded-scaling}\BookResult{Bounded scaling}
Let $\lambda=(\lambda_1,\ldots,\lambda_a)\in\Omega^a$, with
$|\lambda_i|\leq1$. For every $f\in S_a^\circ$, the coefficientwise
substitution $f(\lambda_1X_1,\ldots,\lambda_aX_a)$ belongs to
$S_a^\circ$. In particular this holds for every $H\in F[[X]]$.
For every open-polydisc point $z$, its value is $f(\lambda z)$.
\end{lemma}

\begin{proof}
Choose $c_i\in F$ with $\epsilon_i=\lambda_i-c_i$ of absolute
value strictly below one. Write $f(X)=G(y,X)$ with $G\in F[[Y,X]]$
and the finite parameter tuple $y$ small. The substitution
\[
 G\bigl(Y,(c_1+Z_1)X_1,\ldots,(c_a+Z_a)X_a\bigr)
 \in F[[Y,Z,X]]
\]
is well defined because all substituted arguments have zero
constant term. Substituting $(y,\epsilon)$ in $(Y,Z)$ gives the
required integral representation. Each coefficient of $X^I$ is
multiplied by $\lambda^I$, as is seen by fixing $I$ before the
small-parameter substitution. Evaluation at $z$ is justified by
the convergent combined substitution from Lemma~\ref{lem:subst-basic};
the coordinates $\lambda_i z_i$ are still small. The case $a=0$
is the identity on constants.
\end{proof}

\begin{lemma}[A finite union of prime zero sets]
\leavevmode\label{lem:subst-finite-prime-union}\BookResult{A finite union of prime zero sets}
For every ideal $I\subset S_a$, its zero set on the open unit
polydisc is a finite union
\[
 V(I)=\bigcup_{\mathfrak q\in\operatorname{Min}(I)}V(\mathfrak q).
\]
If $I=S_a$, both sides are empty.
\end{lemma}

\begin{proof}
The minimal primes over \(I\) correspond to the minimal primes of the
Noetherian quotient \(S_a/I\), hence are finite~\cite[Lemma~10.31.6,
Tag~\StackTag{00FR}]{Stacks}.
A point $z$ belongs to $V(I)$ exactly when its evaluation maximal
ideal contains $I$. Every prime containing $I$ contains a minimal
prime over $I$. Indeed, consider primes containing $I$ and contained
in that prime. The intersection of any descending chain is prime:
if two elements are absent from the intersection, one member of
the chain omits both, so their product is also absent. The
intersection still contains $I$. Zorn's lemma therefore gives a
minimal member. Thus this condition is
equivalent to membership in one of the displayed prime zero sets.
The reverse inclusion also follows directly from
$I\subseteq\mathfrak q$. The unit ideal has no containing prime
and no zero.
\end{proof}

\paragraph{Two applications.}
In Lemma~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1053}{146.2} \href{https://hexagonmath.org/abs/2612.01849}{(Paper~6)} the equations are finite
\(\Omega\)-linear combinations of series over \(F\). They therefore
belong to \(S_a\). A finite nonempty intersection of their common zero
set with a ball of positive radius supplies an isolated zero: around
any point of that intersection, take a smaller ball omitting its finitely
many neighbours. Theorem~\ref{thm:subst-isolated-finite} says there are
only finitely many such zeros in the entire polydisc. This is how one
zero serves infinitely many of the indexed balls in that lemma.

In the ground-field argument of the anonymous \emph{Resolution},
bounded scaling allows a coordinate to vary while other coordinates
are fixed or suppressed. Slicing by \(B-B(z)\) then holds a chosen
coordinate \(B\) fixed at the point \(z\). On a prime component of
dimension at least two such a slice cannot isolate \(z\), by
Theorem~\ref{thm:subst-cut-not-isolated}. On a one-dimensional component
Theorem~\ref{thm:subst-log-ratio} instead bounds the relative boundary
rates of two coordinate functions. The finite union above allows one
component to be used along a subsequence. Lemma~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1308}{165.102} \href{https://hexagonmath.org/abs/2612.01850}{(Paper~7)}
gives the corresponding rate estimate for the closed algebra of bounded
series introduced there.

\endgroup

\chapter{Power series rings and analytic substitution}\label{chapter:7}
\label{credit-b9e7b44073f065}
The separated series rings of Lipshitz and Robinson allow a null sequence
of coefficients where \(S_a\) allows finitely many parameters. We compare
the two constructions here. Proposition~\ref{prop:finite-substitution-lipshitz-inclusion}
places \(S_a\) in the separated ring with open-disc variables. The
example in Theorem~\ref{thm:strict-comparison-and-noncompletion} explains
why the inclusion can be strict even for a series that converges on
the closed polydisc.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section*{Separated series in open-disc variables}\addcontentsline{toc}{section}{Separated series in open-disc variables}

Let $\Omega$ be a complete field with a nontrivial, nonarchimedean
absolute value in $\mathbf R_{\geq0}$. Put
\[
 \Omega^\circ=\{z:|z|\leq1\},\qquad
 \Omega^{\circ\circ}=\{z:|z|<1\}.
\]
Let \(F\subset\Omega^\circ\) be a coefficient field. Retain the
definition in Section~\ref{sec:subst-ring}: an element of \(S_a\) has
the form \(\lambda G(y,X)\) with \(\lambda\in\Omega\),
\(G\in F[[Y,X]]\) and a single finite tuple \(y\in(\Omega^{\circ\circ})^r\).
Completeness ensures convergence of each coefficient sum; terms of
parameter degree \(d\) have norm at most \(\rho^d\), where
\(\rho=\max_i|y_i|<1\) (take \(\rho=0\) for the empty tuple).
The comparison in this chapter allows \(\Omega\) to be any such complete
field, without an algebraic closedness hypothesis.

Grauert and Remmert used quasi-Noetherian coefficient rings generated
by null sequences in nonarchimedean analysis~\hypertarget{use-7-189}{}\cite[p.~87 and \S1]{GrauertRemmert66}.
Lipshitz introduced mixed open- and closed-disc series
(\emph{Isolated points on fibers of affinoid varieties}, \S3, p.~214).
Bartenwerfer described the mixed algebra by a union over complete
coefficient rings generated by null sequences (\emph{Die Beschr\"anktheit
der St\"uckzahl der Fasern \(K\)-analytischer Abbildungen},
\S1, nos.~1--3, pp.~50--51). We use the relative construction of
Lipshitz and Robinson~\hypertarget{use-7-331}{}\cite[Definition~2.1.1, pp.~9--10]{LR00}, who
credit Bartenwerfer for this description. Given a complete
quasi-Noetherian \(E\subset\Omega^\circ\), required to be a discrete
valuation ring in positive characteristic, form the directed family of rings
\[
 B=\widehat{E[a_0,a_1,\ldots]_{\{b\in E[a_0,a_1,\ldots]:|b|=1\}}},
 \qquad a_i\in\Omega^\circ,\quad a_i\longrightarrow0.
\]
where the subscript means inversion of all elements of norm one and the
hat means completion in the inherited absolute value. With no restricted
variables and \(a\) open-disc variables, the separated series ring is
\[
 S^{\mathrm{Lip}}_{0,a}(E,\Omega)
 =\Omega\otimes_{\Omega^\circ}
        \varinjlim_{B\in\mathcal B}B[[X_1,\ldots,X_a]]
 \ \subset\ \Omega[[X_1,\ldots,X_a]].
\]
For this relative coefficient ring \(E\) the direct limit is the union
inside \(\Omega^\circ[[X]]\). It is an
\(\Omega^\circ\)-algebra: one can adjoin each scalar of norm at most one
as the first term of a null sequence. Tensoring localizes at nonzero
scalars. In particular all coefficients of one integral representative
must lie in a common \(B\).

\section*{Coefficient ratios and finite substitution}\addcontentsline{toc}{section}{Coefficient ratios and finite substitution}

\begin{lemma}[Finite rational rank of coefficient ratios]\leavevmode\label{lem:finite-coefficient-value-rank}\BookResult{Finite rational rank of coefficient ratios}
Let $0\ne f=\lambda G(y,X)\in S_a$, using $r$ parameters, and let
$c_\mu\ne0$ be one of its coefficients. Put
$K=F(y_1,\ldots,y_r)$ and let $L$ be the closure of $K$ in $\Omega$.
Then $L$ is a field, $|L^\times|=|K^\times|$, and every coefficient
ratio $c_\nu/c_\mu$ belongs to $L$. Moreover
\[
 \dim_{\mathbf Q}\bigl(\mathbf Q\otimes_{\mathbf Z}
      \log|L^\times|\bigr)
 \leq \operatorname{trdeg}_F K\leq r.
\]
Thus the multiplicative values of all nonzero coefficient ratios
of $f$ have finite rational rank.
\end{lemma}

\begin{proof}
Continuity of the field operations, including inversion away from
zero, makes \(L\) a field. For \(0\ne z\in L\) choose \(a\in K\)
with \(|z-a|<|z|\). Then \(|z|=|a|\), giving \(|L^\times|=|K^\times|\).

Write $G(Y,X)=\sum_\nu g_\nu(Y)X^\nu$. The total-degree polynomial
truncations of $g_\nu(y)$ lie in $F[y_1,\ldots,y_r]$ and converge
to $g_\nu(y)$ by the bound just given. Hence $g_\nu(y)\in L$.
Since $\lambda\ne0$ and $g_\mu(y)\ne0$, we have
$c_\nu/c_\mu=g_\nu(y)/g_\mu(y)\in L$.

This bound is the trivial-base-valuation case of Abhyankar's inequality:
the rational rank of the value group plus the transcendence degree of
the residue extension is at most \(\operatorname{trdeg}_F K\)
\hypertarget{use-7-454}{}\cite[\S1, Corollary~1(1), p.~327]{Abh56}\hypertarget{use-7-173}{}\cite[Theorem~3.4.3,
p.~80]{EP05}. See also Bourbaki~\hypertarget{use-7-82}{}\cite[Ch.~VI, \S10, no.~3, Corollary~1]{BouAC}. Here the residue field of \(K\) is \(F\), since \(K\)
contains \(F\) and embeds in \(\Omega\) with residue field \(F\).
The following argument gives the value-group part directly.
Suppose $x_1,\ldots,x_s\in K^\times$ have values whose
logarithms are linearly independent over $\mathbf Q$. Distinct
monomials in the $x_i$ have distinct absolute values. In a nonzero
polynomial over $F$, every nonzero scalar coefficient has absolute
value one, so the finitely many nonzero evaluated terms have a unique
term of largest absolute value. A finite sum with such a term cannot
vanish: subtracting the remaining terms, whose sum has strictly
smaller absolute value, preserves the largest absolute value.
Thus the $x_i$ are algebraically independent over $F$. It follows that
$s\leq\operatorname{trdeg}_F K\leq r$. Every finite independent
subset of the logarithmic value group has this bound, so its rational
rank is at most $r$. The equality of value groups transfers the bound
from $K$ to $L$. The group of values of the coefficient ratios is a
subgroup and has no larger rank.
\end{proof}

\begin{proposition}[Comparison with the Lipschitz substitution ring]\leavevmode\label{prop:finite-substitution-lipshitz-inclusion}\BookResult{Comparison with the Lipschitz substitution ring}
Choose $t\in\Omega$ with $0<|t|<1$ and let $E$ be the image of
$F[[T]]$ under substitution $T\mapsto t$. Then $E$ is a complete
discrete valuation subring of \(\Omega^\circ\), and is an admissible
coefficient ring for separated series in every characteristic.
For every \(a\ge0\), inside \(\Omega[[X]]\) one has
\[
 S_a\subset S^{\mathrm{Lip}}_{0,a}(E,\Omega).
\]
\end{proposition}

\begin{proof}
The convergent substitution \(T\mapsto t\) respects sums and
products by finite convolution in each degree. If the initial term
of \(h\ne0\) is \(b_nT^n\), it strictly dominates the tail at \(t\),
so \(|h(t)|=|t|^n\). This identifies \(E\) isometrically with the
complete discrete valuation ring \(F[[T]]\), taking \(T\) to the
uniformizer \(t\).
Its ideals are principal, so it is quasi-Noetherian (as observed
in~\cite[\S2.1, p.~7]{LR00}).

Take a representation \(G(y,X)\). Append zeros to
\(y_1,\ldots,y_r\) to obtain a null sequence and take the corresponding
\(B\), the completion of \(E[y_1,\ldots,y_r]\) localized at its
elements of norm one. Each coefficient of \(G(y,X)\) is a limit of
polynomials in \(F[y_1,\ldots,y_r]\subset B\).
This completion embeds isometrically in \(\Omega\) by completeness.
Thus \(G(y,X)\in B[[X]]\), with the same \(B\) for all coefficients.
Passing to the union and allowing the scalar \(\lambda\) proves
the asserted inclusion. When \(a=0\) both sides are \(\Omega\).
\end{proof}

\begin{theorem}[Strict inclusion and failure of completeness]\leavevmode\label{thm:strict-comparison-and-noncompletion}\BookResult{Strict inclusion and failure of completeness}
Assume the additive subgroup $-\log|\Omega^\times|\subset\mathbf R$
has infinite rational rank. For every $a\geq1$ the inclusion in
Proposition~\ref{prop:finite-substitution-lipshitz-inclusion} is
strict. More precisely, there is a restricted series
\[
 f(X)=1+\sum_{n\geq1}a_nX_1^n
 \in\Omega\langle X_1,\ldots,X_a\rangle
 \cap S^{\mathrm{Lip}}_{0,a}(E,\Omega)
 \quad\hbox{with}\quad f\notin S_a.
\]
The ring $S_a$, equipped with $\|\cdot\|_{\mathrm G}$, is not
complete under these hypotheses.
\end{theorem}

\begin{proof}
Inductively choose values $v_n\in-\log|\Omega^\times|$ with
$v_n>n$ and with the $v_n$ linearly independent over $\mathbf Q$.
At each finite stage the group contains an element outside the
rational span of the values already chosen. Replacing it by its
negative if necessary makes it positive, and multiplying it by a
positive integer makes it exceed $n$ without entering that span.
Choose $a_n\in\Omega^\times$ with $|a_n|=e^{-v_n}$.
Then $a_n\to0$, so the displayed series is restricted.
The null sequence \((a_n)_{n\ge1}\) defines one of the rings \(B\)
above, containing \(1\) and every \(a_n\),
so $f\in B[[X]]\subset S^{\mathrm{Lip}}_{0,a}(E,\Omega)$.

If $f$ belonged to $S_a$, apply
Lemma~\ref{lem:finite-coefficient-value-rank} to any finite-parameter
representation, choosing its nonzero constant coefficient $1$ as
the denominator coefficient. All $a_n$ would then have values in a
group of finite rational rank. This contradicts the independence of
the $v_n$. Thus the inclusion is strict.

For completeness of the last assertion, every polynomial over
$\Omega$ belongs to $S_a$. Indeed, given its finitely many
coefficients, divide by a nonzero scalar of largest coefficient
value. Each normalized coefficient $b$ has $|b|\leq1$ and can be
written $b=\bar b+y_b$, where $\bar b\in F$ and $|y_b|<1$,
because $F$ is a coefficient field. The finitely many $y_b$ can
be used as substitution parameters in the polynomial with those
coefficients. The zero polynomial requires no parameters.
Consequently each truncation
$f_N=1+\sum_{n=1}^Na_nX_1^n$ belongs to $S_a$, and
\[
 \|f-f_N\|_{\mathrm G}
   =\sup_{n>N}e^{-v_n}\leq e^{-(N+1)}\longrightarrow0.
\]
The sequence $(f_N)$ is Cauchy in $S_a$. If it had a limit $g\in S_a$,
each coefficient of $g$ would equal the corresponding coefficient
of $f$, because the coefficient difference is bounded by the Gauss
norm difference. Hence $g=f$, contradicting $f\notin S_a$.
Therefore $S_a$ is not complete for this norm.
\end{proof}

\section*{Two kinds of substitution}\addcontentsline{toc}{section}{Two kinds of substitution}

The restricted series in Theorem~\ref{thm:strict-comparison-and-noncompletion}
has coefficient norm one, attained at its constant term. Its coefficients
nevertheless have values of infinite rational rank. This can occur, for
example, when \(|\Omega^\times|=\mathbf R_{>0}\). In contrast,
\[
 1+\sum_{n\ge1}t^nX_1^n=G(t,X),\qquad
 G(Y,X)=\sum_{n\ge0}Y^nX_1^n\in F[[Y,X]],
\]
has just one substitution parameter. Both examples have infinitely
many nonzero coefficients, and every finite truncation belongs
to \(S_a\). The argument leaves open the general comparison in
finite rational rank. For the algebraically closed field of
Chapter~\ref{credit-6c3fd7b3affb36}, Noetherianity of \(S_a\) came
from division within that ring.

Chapter~\ref{credit-9c99dadfec8285} uses a different operation on
series. Instead of specializing \(Y\) to small \emph{scalars} \(y\),
it substitutes a tuple \(c(X)\) of integral series with zero constant
term into a Taylor series \(\tau(x)(Z)\). The zero constant terms
make \(\tau(x)(c(X))\) a formal composition: a coefficient of total
degree \(d\) sees only terms of \(\tau(x)\) of degree at most \(d\).
Theorem~\ref{thm:pff-next-restriction-isometric} proves that this series
is bounded with constant coefficient \(x\) and Gauss norm \(|x|\).
On the closed subring generated by the field \(E\) and the image
\(\eta(K)\) specified there it proves the stronger assertion of
restrictedness: the coefficients tend to zero. This last assertion is
what permits evaluation on the closed unit polydisc.
\endgroup

\chapter{Taylor restriction and prescribed orthonormal bases}\label{chapter:8}
\label{credit-9c99dadfec8285}
\begingroup

An orthonormal flag starts with an ordered list in \(K\). We want
to normalize a triangular combination of its images under
\(\eta:K\hookrightarrow P\), and then use its Taylor expansions
on a polydisc. Two facts make this possible. Restriction to a fibre
gives constants on the coefficient field and preserves the norm.
A best approximation to each new vector by its predecessors
then gives an orthonormal basis respecting the order of the list.
The construction of a full frame uses these two facts in
Theorem~\ref{thm:pff-orthonormal-frame-extension}.
The setting, the fibre restriction and the prescribed diagonal come
from the anonymous resolution development posted by Bhatt and
Koll\'ar~\hypertarget{use-8-39}{}\cite{work:anonymous-resolution-2026}. The written proofs
are due to GPT-6 Astra.

\section{Restriction to a fibre}
Fix a perfect scalar field \(k\) of prime characteristic \(p\),
a field extension \(K/k\), an ultrametric normed \(k\)-field \(P\), and a
\(k\)-embedding \(\eta:K\hookrightarrow P\). Take \(P\) large in the following sense. It is algebraically closed,
spherically complete, realizes every nonnegative real norm, is
trivially valued on \(k\), and has an uncountable family of units
whose residues are algebraically independent over \(k\).
Consider any Taylor setting with hull as in the resolution construction, in dimensions \(n,n',j,m\), all allowed to be
zero. We use the notation \(P_0\subseteq N\subseteq L\subseteq P\)
for its distinguished subfields throughout both chapters.
The image of \(K\) lies in \(L\). The field \(L\) is closed in \(P\),
\(N\) is spherically complete, and the perfect subfield \(P_0\) realizes
every positive real norm. Put \(d=n+n'\). There is an orthonormal
absolute \(p\)-basis \(u=(u_1,\ldots,u_j)\) of \(N\):
\[
 x=\sum_{0\le I_i<p}u^Ia_I^p,\qquad
 \max_I|a_I|^p=|x| \qquad(x\in N),
\]
with unique \(a_I\in N\) and \(|u_i|\le1\).
Here and below monomials on an empty index set equal \(1\).
For the normed \(p\)-basis convention compare van~der~Put,
\S7, pp.~106--107~\hypertarget{use-8-399}{}\cite{vdP73}; the displayed equality is part of
our hypothesis.

\phantomsection\label{term-aa5f7e18b92bc50}For a finite variable set \(J\), \(\mathcal B_J(P)\) consists of all
formal series with finite coefficient supremum
\(\|f\|_{\rm G}=\sup_A|f_A|\). A series is \emph{restricted} if for
each \(\varepsilon>0\) only finitely many coefficients have absolute
value at least \(\varepsilon\), and \emph{integral} if every coefficient
has absolute value at most one. Write \(C(x)\) for a constant series.
Our Taylor homomorphism
\[
  \tau:L\longrightarrow P[[Z_1,\ldots,Z_d]]
\]
has constant term \(x\) on \(x\), and each coefficient of \(\tau(x)\)
has norm at most \(|x|\). Put \(s_i=\tau(u_i)-C(u_i)\). The hull
has a lift \(c=(c_1,\ldots,c_d)\) of integral series in \(m\) variables
with zero constant terms, and a \(k\)-algebra map \(H\) from \(K\) to
the restricted series in those variables, with
\[
     s_i\circ c=0,\qquad \tau(\eta h)\circ c=H(h)\quad (h\in K).
\]
Thus the lift stays in the fibre where all base displacements vanish.
Set
\[
 R_T(x)=\tau(x)\circ c,\qquad
 C_0=\overline{N[\eta(K)]}\subset P ,
\]
where the closure is that of the generated \emph{ring}, taken in \(P\).
The fraction field of that ring will play a separate role.

\begin{theorem}[Isometry and restrictedness of the fibre Taylor map]
\leavevmode\label{thm:pff-next-restriction-isometric}\BookResult{Isometry and restrictedness of the fibre Taylor map}
For every such Taylor setting with hull the following hold.
\begin{enumerate}
\item \(R_T\) is a unital ring homomorphism on \(L\).
\item For every \(x\in L\), \(R_T(x)\) is bounded, has constant term
\(x\), and \(\|R_T(x)\|_{\rm G}=|x|\).
\item For every \(x\in N\), \(R_T(x)=C(x)\).
\item \(C_0\subseteq L\).
\item For every \(x\in C_0\), \(R_T(x)\) is restricted.
\end{enumerate}
\end{theorem}

\begin{proof}
For bounded \(f\), substitution into the integral tuple \(c\)
only uses finite sums to determine any one coefficient.
For a fixed output monomial \(X^B\), only input monomials \(Z^A\) with
\(|A|\le |B|\) can contribute to its coefficient in \(f\circ c\).
There are finitely many of them.  Every coefficient of \(c^A\) has norm
at most one, so the ultrametric inequality gives
\begin{equation}\label{eq:pff-next-subst-bound}
 |[X^B](f\circ c)|\le\|f\|_{\rm G},\qquad
 \|f\circ c\|_{\rm G}\le\|f\|_{\rm G}.
\end{equation}
These finite calculations give the ring laws even when polynomial
truncations fail to converge in the coefficient norm. The constant
coefficient is that of \(f\), since \(c(0)=0\).
Apply this to \(f=\tau(x)\).  The given Taylor coefficient bound and
constant term imply
\[
 \|R_T(x)\|_{\rm G}\le|x|,
 \qquad [X^0]R_T(x)=x.
\]
The constant coefficient gives the reverse norm inequality, hence equality.
In particular this identity for \(x-y\) gives
\begin{equation}\label{eq:pff-next-restriction-difference}
 \|R_T(x)-R_T(y)\|_{\rm G}=|x-y|\qquad(x,y\in L).
\end{equation}

To see that \(R_T\) fixes \(N\), observe that \(s_i\circ c=0\)
gives \(R_T(u_i)=C(u_i)\). We can now apply the uniqueness in
Lemma~\ref{PFF-FORMAL-PBASIS}. In the notation of higher Taylor
expansions (Hasse and Schmidt, \S2~\hypertarget{use-8-430}{}\cite{HS37}),
for \(q=p^e\) iteration gives
\begin{equation}\label{eq:pff-next-pbox}
 x=\sum_{0\le I_l<q}u^I a_I^q\quad(a_I\in N),\qquad x\in N.
\end{equation}
Applying \(R_T\) to \eqref{eq:pff-next-pbox} leaves only exponents
divisible coordinatewise by \(q\). As \(e\) is arbitrary, only the
constant term \(x\) survives. This also holds for an empty basis or
no output variables.

The generated ring \(\Gamma=N[\eta(K)]\) lies in \(L\). Since \(L\)
is closed in \(P\), \(C_0=\overline\Gamma\) also lies in \(L\).

For restricted series we use the Gauss-norm description of the
Tate algebra (Tate, \S2~\hypertarget{use-8-463}{}\cite{Tat71}; Bosch--G\"untzer--Remmert,
\S5.1.1~\hypertarget{use-8-73}{}\cite{BGR84}). We need both the subring property and closure
in the coefficient norm. This is also the coordinate algebra of the closed
polydisc in Gruson's study of finite modules (Introduction,
pp.~45--46~\hypertarget{use-8-200}{}\cite{Gru68}).
For sums this follows from the ultrametric inequality and the union of
the two finite exceptional coefficient sets.  For products, fix
\(\varepsilon>0\).  Choose finite sets \(I_0,J_0\) such that
\[
 |f_I|<\frac{\varepsilon}{\max(1,\|g\|_{\rm G})}
      \quad(I\notin I_0),\qquad
 |g_J|<\frac{\varepsilon}{\max(1,\|f\|_{\rm G})}
      \quad(J\notin J_0).
\]
For an exponent outside the finite sumset \(I_0+J_0\), every term of
its convolution coefficient has norm less than \(\varepsilon\).
The coefficient is a finite sum, so its norm is also less than
\(\varepsilon\).  Negatives and constants cause no difficulty.
The restriction of \(R_T\) to \(N\) consists of constant series, and
\(R_T(\eta h)=H(h)\) is restricted by the hypothesis on the hull.  The ring-map
property consequently proves that \(R_T(z)\) is restricted for every
\(z\in\Gamma\).

Let now \(x\in C_0\) and \(\varepsilon>0\).  Choose \(z\in\Gamma\)
with \(|x-z|<\varepsilon\).  By
\eqref{eq:pff-next-restriction-difference}, every coefficient of
\(R_T(x)-R_T(z)\) has norm less than \(\varepsilon\).  Outside a finite
set, every coefficient of the restricted series \(R_T(z)\) has norm
less than \(\varepsilon\).  The ultrametric inequality gives the same
strict bound for \(R_T(x)\) outside that set.  This proves that
\(R_T(x)\) is restricted.
\end{proof}

\section{An orthonormal basis respecting the prescribed flag}
We now use the Taylor setting before a hull is chosen. The field \(P\) is still large. The orthogonalization itself uses spherical completeness
of \(N\) and norm surjectivity of \(P_0\).

\begin{theorem}[A prescribed list and diagonal normalization]
\leavevmode\label{thm:pff-next-flag-basis}\BookResult{A prescribed list and diagonal normalization}\phantomsection\label{term-0c326cba02e6002}
For every such setting, let \(h^{(0)}=(h^{(0)}_0,\dots,h^{(0)}_{r-1})\)
in \(K\) have \(N\)-linearly independent images under \(\eta\),
and let \(S\subset K\) be finite. There exist an integer \(M\ge r\),
a tuple \(h\in K^M\) beginning with \(h^{(0)}\), and a lower triangular
matrix \(A\in M_M(N)\), with \(A_{aa}\in P_0^\times\), such that
\(\eta(S)\) lies in the \(N\)-span of the \(\eta(h_a)\).
Its rows give \(x_a=\sum_l A_{al}\eta(h_l)\) of norm at most one with
\[
  \Big|\sum_a d_ax_a\Big|=\max_a|d_a| \qquad(d\in N^M).
\]
In particular every \(d_a\) is bounded by the norm of the sum.
The empty maximum is zero. Both the prescribed list and \(S\) may
be empty.
\end{theorem}

\begin{proof}
The orthonormality convention is that of Bosch--G\"untzer--Remmert,
\S2.5~\cite{BGR84}. The best approximation used below is the spherical-completeness
argument of Bosch--G\"untzer--Remmert, \S2.4.4, Lemma~3 and
Proposition~2, pp.~102--103~\cite{BGR84}. The equivalent
finite-dimensional diagonalizability criterion is given by
Boucksom--Eriksson, Lemma~1.12 in the authors' preprint,
p.~11~\hypertarget{use-8-79}{}\cite{BE21}. Here the new vector must respect a prescribed
flag and the normalizing scalar must lie in \(P_0\).
Start with the prescribed independent list \(\eta(h_s^{(0)})\).
Enumerate the finite set \(S\), and append \(g\in S\) to the current
list exactly when \(\eta(g)\) is outside the \(N\)-span of the preceding
entries.  This finite procedure gives a tuple \(h\) whose images
\(v_a=\eta(h_a)\) are independent, whose first \(r\) entries are
unchanged, and whose span contains \(\eta(S)\).  In particular
\(r\le M\le r+|S|\).  It remains to produce the required lower
triangular normalization without changing this list.

We give the spherical-completeness argument explicitly.  Suppose
\(x_0,\ldots,x_{a-1}\) are already orthonormal over \(N\), and let
\(V_a\) be their span, assumed equal to
\(\operatorname{span}_N(v_0,\ldots,v_{a-1})\).  The coordinate map
\(N^a\to V_a\) is an isometry for the maximum norm.  Consequently
\(V_a\) is spherically complete: every nonempty closed ball is a
Cartesian product of closed coordinate balls, and a nested family of
such balls has a common point by spherical completeness of \(N\),
coordinate by coordinate.  For \(a=0\), \(V_a=\{0\}\) and this
assertion is immediate.

For each \(w\in V_a\), consider
\[
 C_w=\{z\in V_a:|v_a-z|\le|v_a-w|\}.
\]
It is nonempty and is exactly the closed ball in \(V_a\) with centre
\(w\) and radius \(|v_a-w|\).  The equivalence follows in both
directions from the ultrametric inequality.  These balls are nested,
because the defining distance thresholds are linearly ordered.
Their common intersection contains \(w_a\), and it satisfies
\[
 |v_a-w_a|\le|v_a-w|\qquad(w\in V_a).
\]
Put \(u_a=v_a-w_a\), \(r_a=|u_a|\).  Independence of the list gives
\(v_a\notin V_a\), so \(r_a>0\).  Minimality gives
\(|u_a-z|\ge r_a\) for every \(z\in V_a\).
For \(b\in N\setminus\{0\}\) and \(z\in V_a\), division by \(b\)
therefore yields \(|z+bu_a|\ge|b|r_a\).  If \(|z|>|b|r_a\), the
strict ultrametric equality instead gives \(|z+bu_a|=|z|\).
Combining these cases with the upper ultrametric bound proves
\begin{equation}\label{eq:pff-next-spherical-step}
 |z+bu_a|=\max\{|z|,|b|r_a\}
             \qquad(z\in V_a,\ b\in N),
\end{equation}
including \(b=0\).

The specified field \(P_0\) represents every positive real norm.  Choose
\(d_a\in P_0\) with \(|d_a|=r_a^{-1}\), and set \(x_a=d_au_a\).
This element has norm one.  Equation
\eqref{eq:pff-next-spherical-step}, together with the old orthonormality,
shows that the enlarged tuple is orthonormal:
\[
 \left|\sum_{b\le a}c_bx_b\right|=\max_{b\le a}|c_b|
                         \qquad(c_b\in N).
\]
Its span is \(V_a+Nv_a\), since \(d_a\ne0\) and \(w_a\in V_a\).
This proves the induction hypothesis for the next step.

At step \(a\), the vector \(w_a\) is an \(N\)-linear combination of
the earlier \(x_b\).  Inductively each such \(x_b\) is an
\(N\)-linear combination of \(v_0,\ldots,v_b\).  Thus
\[
 x_a=\sum_{l<a}A_{al}v_l+d_av_a,
 \qquad A_{al}\in N.
\]
Set \(A_{aa}=d_a\) and \(A_{al}=0\) for \(l>a\).  Earlier rows are
extended by zeros as the matrix grows.  The resulting matrix has entries
in \(N\), diagonal entries in \(P_0\setminus\{0\}\), and the exact
lower-triangular zero pattern. Its row vectors satisfy the asserted
coefficient bounds by orthonormality. This change of basis preserves
the chosen \(h_a\), their prescribed prefix, and the inclusion of
\(\eta(S)\) in their span.

If the resulting list is empty, the matrix has no rows or columns
and its span is zero. This also covers the empty initial list and
the empty finite set. A full frame will require, in addition, a
presentation of the algebra, finite relations and a Frobenius frame;
these appear in Theorem~\ref{thm:pff-orthonormal-frame-extension}.
\end{proof}
\endgroup

\chapter{Orthonormality at every radius}\label{chapter:9}
\label{credit-45bb643e8f37c4}
\begingroup
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname B\endcsname{\mathcal B}
\expandafter\def\csname sn\endcsname#1{\left\lVert #1\right\rVert}
\expandafter\def\csname res\endcsname#1{\overline{#1}}

\section{The coefficient norm on the unit polydisc}
If a finite tuple \(y_b\) in the unit ball of \(C_0\) is orthonormal
over \(N\), then its Taylor expansions remain orthonormal when the
scalars are replaced by \emph{bounded series in the base displacements}.
This is the assertion needed to extend an orthonormal flag and to
take finite reduction over a hull
(Theorems~\ref{thm:pff-orthonormal-frame-extension}
and~\ref{thm:pff-finite-over-hull}).
There are two sources of dependence to rule out. A series in the base
variables could shrink after substitution; the hull variables will
test its full coefficient norm. After substitution, distinct
Taylor vectors could acquire a linear relation; we will separate
their residues from those of the coefficients. Together these steps
give Theorem~\ref{thm:pff-forall-orthonormal}.

Retain a perfect \(k\) of characteristic \(p>0\), \(K/k\), the
embedding \(\eta:K\to P\) and a Taylor setting with hull in any
dimensions \(n,n',j,m\), as in
Theorem~\ref{thm:pff-next-restriction-isometric}. Thus
\(P_0\subseteq N\subseteq L\subseteq P\), and \(\eta(K)\subseteq L\).
Write
\[
 R_0=N[\eta(K)],\qquad C_0=\overline{R_0}\subseteq P,\qquad
 M=\operatorname{Frac}R_0=N(\eta(K))\subseteq L .
\]
Besides the orthonormal \(p\)-basis \(u\) of \(N\) there is one
\(\epsilon=(\epsilon_1,\ldots,\epsilon_d)\) of \(L\), \(d=n+n'\).
Its entries are integral and, for either basis \(b\), the unique
expansion \(x=\sum b^I a_I^p\) has \(\max_I|a_I|^p=|x|\).
The Taylor map \(\tau\) sends \(\epsilon_i\) to \(\epsilon_i+X_i\).
The field \(P\) is large as in the preceding chapter and
\(\max(|L|,\aleph_0)<|\widetilde P|\).
This size condition will allow a Taylor evaluation on \(L\) to be
extended to an automorphism of the auxiliary field.

Let \(i:P\hookrightarrow Q\) be any large isometric \(k\)-extension,
that is, an isometric \(k\)-embedding into a large ultrametric
\(k\)-field \(Q\). Write \(i_*\) for applying \(i\) to coefficients,
\(\tau_Q=i_*\tau\), and \(s=i_*(\tau(u)-u)\) for the displacement
tuple. For \(j\)-variable series put \(S(c)=c(s)\). A hypothesis
of the Taylor setting gives
\begin{equation}\label{eq:st-surj}
 \forall z\in Q^j,\quad \max_i|z_i|<1
 \ \Longrightarrow\ \exists a\in Q^d,\quad
     \max_i|a_i|<1,\quad s(a)=z .
\end{equation}
The empty maximum is zero. Write \(R=R_T\) for restriction to
the hull and \(R_Q=i_*R\). By
Theorem~\ref{thm:pff-next-restriction-isometric},
\begin{equation}\label{eq:restriction}
  R\text{ is a ring map},\quad R(x)_0=x,\quad
  \|R(x)\|=|x|\ (x\in L),\quad R(a)=a\ (a\in N),
  \quad C_0\subseteq L .
\end{equation}
Moreover \(R(x)\) is restricted for \(x\in C_0\).
The norm in this chapter, unless marked by an interior radius,
is the supremum of the unweighted coefficients. In particular,
for bounded series, evaluation will only be needed at points of
the \emph{open} unit polydisc.

\begin{definition}[Bounded series and their residue domain]\leavevmode\label{def:pff-o-bounded}\BookResult{Bounded series and their residue domain}\phantomsection\label{term-1602cd8cf4ea9ec}\phantomsection\label{term-10cea7f2e09f8e6}
For a complete valued field \(Q\) and \(h\) variables, let
\(\B_h(Q)\) be the ring of bounded formal series with
\(\|f\|=\sup_I|f_I|\). Its unit ball and the ideal used for
reduction are
\[
 \B_h(Q)^\circ=\{f:\|f\|\le1\},\qquad
 \B_h(Q)^{\circ\circ}=\{f:\|f\|<1\}.
\]
An integral series has nonzero class precisely when its coefficient
supremum is one. That supremum may be one even when every individual
coefficient has norm strictly below one.
\end{definition}

This unit-ball convention is used by Bosch--G\"untzer--Remmert,
\S6.2.1~\hypertarget{use-9-73}{}\cite{BGR84}, and Berkovich, \S1.3~\hypertarget{use-9-496}{}\cite{Ber90}. In
Definition~\ref{def:pff-o-bounded} reduction uses the norm on the
entire series.
For bounded analytic series see also Kedlaya, \S8.2~\hypertarget{use-9-261}{}\cite{Ked10}.

\begin{theorem}[Orthonormality with bounded coefficient series]
\leavevmode\label{thm:pff-forall-orthonormal}\BookResult{Orthonormality with bounded coefficient series}
For every perfect \(k\) of prime characteristic \(p\), every Taylor
setting with hull as above, and every integer \(r\ge0\), let
\(y_1,\ldots,y_r\in C_0\) have norm at most one and satisfy
\begin{equation}\label{eq:original-orth}
 |a_s|\leq\left|\sum_b a_by_b\right|
 \qquad(a_b\in N,\ 1\leq s\leq r).
\end{equation}
For every large isometric extension \(i:P\hookrightarrow Q\) and
every tuple \(c_1,\ldots,c_r\in\B_j(Q)\),
\begin{equation}\label{eq:final}
 \sn{c_s}\leq\left\lVert\sum_{b=1}^r S(c_b)\tau_Q(y_b)\right\rVert
 \qquad(1\leq s\leq r).
\end{equation}
This includes \(r=0\), \(j=0\), \(m=0\), and bounded series whose
supremum is never attained by a coefficient.
\end{theorem}

The Taylor substitution and this assertion with bounded coefficients
come from the anonymous resolution development~\hypertarget{use-9-39}{}\cite{work:anonymous-resolution-2026}.
The joint evaluation and residue-field argument below is the written
reconstruction by GPT-6 Astra. It first
detects norms using points of open polydiscs
(Lemma~\ref{lem:pff-o-bounded}), then tests coefficients and hull
coordinates together (Lemma~\ref{lem:pff-o-joint}). The resulting
independence in a residue field is what allows us to return to the
arbitrary \(y_b\) in \eqref{eq:original-orth}
(Lemma~\ref{lem:pff-o-orth-residue}).

\section{Testing a coefficient norm by Taylor evaluations}
\begin{lemma}[Norm, evaluation, and reduction]\leavevmode\label{lem:pff-o-bounded}\BookResult{Norm, evaluation, and reduction}
Let $Q$ be complete, with surjective norm and infinite residue field.
For bounded formal series in finitely many variables,
$\sn{fg}=\sn f\sn g$. Evaluation on the open unit polydisc converges,
is a ring homomorphism, and satisfies $|f(z)|\leq\sn f$.
For every real $a<\sn f$, some such $z$ satisfies $|f(z)|>a$.
The quotient $\B_h(Q)^\circ/\B_h(Q)^{\circ\circ}$ is a domain.
Substitution by a zero-constant integral tuple is a norm-nonincreasing
ring homomorphism on bounded series, and commutes with evaluation on the
open unit polydisc.
\end{lemma}

\begin{proof}
On a smaller closed polydisc a bounded series becomes restricted:
the weights \(r^{|I|}\) force its coefficients to tend to zero.
There one can select a coefficient of largest norm and use reduction
to detect it. The passage back to the open unit polydisc must allow
that the largest unweighted coefficient does not exist. This is the
radial Gauss-norm argument of Lazard in one variable
(\S1, pp.~48--52~\hypertarget{use-9-325}{}\cite{Laz62}); for the restricted-series
multiplicativity and maximum principle see Bosch--G\"untzer--Remmert,
\S5.1.2, Proposition~1, and \S5.1.4, Proposition~3~\cite{BGR84}.
For a restricted nonzero series its coefficient norm is attained. Divide
by a coefficient of maximum norm. The resulting integral restricted series
has a nonzero polynomial reduction over $\widetilde Q$. The product of two
such reductions is nonzero. Rescaling proves multiplicativity of the
restricted-series norm.

For \(0<r<1\), choose \(b\in Q\) with \(|b|=r\). If \(f\) is bounded,
the series \(f(bZ)\) is restricted, with norm
\(\|f\|_r=\sup_I |f_I|r^{|I|}\). Applying the preceding paragraph
to \(f(bZ)g(bZ)\) gives \(\|fg\|_r=\|f\|_r\|g\|_r\).
As \(r\) increases to one, \(\|f\|_r\) increases to \(\|f\|\):
the upper bound is immediate and each
fixed coefficient approaches its unweighted norm. Taking limits proves
multiplicativity without assuming an attained supremum. The zero-variable
case is the field norm itself.

At a point $z$ with $r=\max|z_i|<1$, the terms of total degree at least $N$
have norms at most $\sn f r^N$. Finite truncations are therefore Cauchy,
and their limits respect sums and products. They have norm at most $\sn f$.
For norm detection, it suffices to treat $0\leq a<\sn f$; a negative $a$
is handled by any point. Choose $r<1$ with $\|f\|_r>a$. After division by
a largest coefficient, $f(bZ)$ has a nonzero polynomial reduction. A nonzero
polynomial over an infinite field does not vanish at every point: induction
on the number of variables proves this by the one-variable root bound.
Lift a residue point where that polynomial is nonzero to an integral tuple
$w$. Then $|f(bw)|=\|f\|_r>a$, and $bw$ is an open-unit point.

The sets of norm at most one and of norm below one are respectively a ring
and an ideal, by the ultrametric inequality. Multiplicativity implies that
the latter ideal is prime, proving the domain assertion. For substitution,
each coefficient of the substituted series is a finite sum: zero constant
terms force every contributing input degree to be bounded by the output
degree. Integral substituted coefficients give the norm bound. Formal
coefficient identities give the ring laws. At an open-unit point $a$ the
values of the substituted tuple have norms at most $\max|a_i|<1$.
Truncating in total degree and using the geometric tail bounds on both
sides proves compatibility of evaluation and substitution.
\end{proof}

\begin{lemma}[Restricted Gauss families after base change]\leavevmode\label{lem:pff-o-gauss-base}\BookResult{Restricted Gauss families after base change}
Suppose integral restricted series $v_1,\ldots,v_m$ over $P$ satisfy
$|G_I|\leq\sn{G(v)}$ for every polynomial $G$ over $P$ and every $I$.
For every isometric extension $P\hookrightarrow Q$ and every polynomial
$G$ over $Q$,
\[
 \sn{G(i_*v)}=\max_I|G_I|.
\]
\end{lemma}

\begin{proof}
Isometric extension preserves the residue field embedding
(compare Bourbaki, Ch.~VI, \S10.1, Proposition~2~\hypertarget{use-9-82}{}\cite{BouAC}).
The inequality over \(P\) makes the substitution
\(\widetilde P[T]\to\widetilde P[W]\), \(T_l\mapsto\res{v_l}\),
injective. Indeed, a nonzero relation lifts to a polynomial of norm
one whose value reduces to zero. Tensoring with \(\widetilde Q\)
preserves this injection. Dividing any nonzero \(G\) over \(Q\)
by a largest coefficient now gives a polynomial with nonzero reduction
whose value at \(i_*v\) still has nonzero reduction, hence norm one.
Rescaling proves the formula.
\end{proof}

\begin{lemma}[Taylor factorization and uniformly near points]\leavevmode\label{lem:pff-o-points}\BookResult{Taylor factorization and uniformly near points}
For a field $F$ with a finite orthonormal $p$-basis $b$, its canonical Taylor
map $\tau_b:F\to F[[Z]]$ has constant coefficient $x$, sends $b_i$ to
$b_i+Z_i$, bounds every coefficient on $x$ by $|x|$, and fixes every perfect
subfield. Two maps from a field with finite absolute $p$-basis into a
finite-variable formal series ring are equal if their constant maps and
their images of that basis agree. In the present setting,
\begin{equation}\label{eq:factor-n}
 \tau_Q(x)=S(i_*\tau_u(x))\qquad(x\in N).
\end{equation}
Every open-unit $a\in Q^d$ gives an isometric $k$-embedding
$x\mapsto\tau_Q(x)(a)$ of $L$ into $Q$, and this embedding extends to an
isometric $k$-automorphism of $Q$. Finally, if $\phi:L\to Q$ is a field
homomorphism with
\[
 |\phi(x)-i(x)|\leq\rho|x|\quad(x\in L),\qquad 0\leq\rho<1,
\]
then, for $b_i=\phi(\epsilon_i)-i(\epsilon_i)$, all $|b_i|<1$ and
$\phi(x)=\tau_Q(x)(b)$ for every $x\in L$.
\end{lemma}

\begin{proof}
Hasse and Schmidt express the higher product rule by a Taylor
homomorphism (\S2~\hypertarget{use-9-430}{}\cite{HS37}; Schmidt, Zusatz, S\"atze~1--3,
p.~226~\hypertarget{use-9-429}{}\cite{Schmidt37}). Here the absolute \(p\)-basis determines
that homomorphism degree by degree and its orthonormality gives a
uniform bound on the Taylor coefficients.
Iterating the unique orthonormal $p$-expansion gives, for $q=p^e$,
\begin{equation}\label{eq:qexp}
 x=\sum_{0\leq I_i<q} b^I a_I^q,
 \qquad \max_I |a_I|^q=|x|.
\end{equation}
Indeed substitute a $p$-expansion for each coefficient successively; uniqueness
and the maximum norm formula persist at each finite step. Modulo the ideal
$(Z_1^q,\ldots,Z_h^q)$ define the image of $x$ by
$\sum_I(b+Z)^I a_I^q$. This is a ring homomorphism: the presentation of
$F$ over $F^q$ by the basis monomials has relations $b_i^q$ equal to their
constants, and $(b_i+Z_i)^q=b_i^q$ in this quotient. The maps for increasing
$q$ are compatible. Their inverse limit defines a homomorphism into
$F[[Z]]$, with the stated constant and generator values. Formula
\eqref{eq:qexp} and $|b_i|\leq1$ bound all its coefficients by $|x|$.

For uniqueness, apply a $q$-expansion to two maps with the same constants
and basis images. The difference of their images of any $a_I$ has zero
constant term. Its $q$th power has no nonzero term of total degree below
$q$. Thus the maps agree in every degree below $q$, for every $q=p^e$,
and agree completely. If $x$ belongs to a perfect subfield, write
$x=a_e^{p^e}$ for all $e$. Its image has no nonconstant coefficient in a
degree below $p^e$, so it is constant. These arguments also prove the
uniqueness assertion with an arbitrary target coefficient field. Applying
it on $N$ proves \eqref{eq:factor-n}, since the two maps have the same
constant and send $u_i$ to $i(u_i)+s_i$.

Let $a$ be open-unit and set $r=\max|a_i|<1$. The coefficient bound yields
\begin{equation}\label{eq:taylor-near}
 |\tau_Q(x)(a)-i(x)|\leq r|x|\qquad(x\in L).
\end{equation}
Evaluation is a unital ring map by Lemma~\ref{lem:pff-o-bounded}, and
\eqref{eq:taylor-near} implies that it is isometric. It fixes $k$ by
perfection. Its domain $i(L)$ has cardinality smaller than
$|\widetilde Q|$, since $\widetilde P\hookrightarrow\widetilde Q$.
The ordinary isometry-extension theorem,
Theorem~\ref{PFF-ISO}, therefore applies to this embedding
of \(i(L)\). The resulting automorphism fixes \(k\) because it
agrees there with the embedding. For the maximal-field extension
method compare Kaplansky, Theorem~5~\hypertarget{use-9-254}{}\cite{Kap42}, and Poonen,
Theorem~2 and Corollary~5~\hypertarget{use-9-395}{}\cite{Poo93}.
For the last assertion, $|b_i|\leq\rho|\epsilon_i|\leq\rho<1$.
Let $\theta(x)=\tau_Q(x)(b)$. It is a field map, agrees with $\phi$ on
every $\epsilon_i$, and both maps are uniformly within factor $\rho$ of
$i$. In particular $|\phi(x)-\theta(x)|\leq\rho|x|$ and both are
isometries. Use \eqref{eq:qexp} for the orthonormal basis $\epsilon$ of
$L$. The agreement on $\epsilon$ and characteristic $p$ give
\[
 |\phi(x)-\theta(x)|
 \leq\max_I |\phi(\epsilon)^I|
                  |\phi(a_I)-\theta(a_I)|^q
 \leq\rho^q\max_I|a_I|^q=\rho^q|x|.
\]
Letting \(q=p^e\) tend to infinity proves equality.
\end{proof}

\section{Testing the base and hull variables together}
For \eqref{eq:final} it will be necessary to vary the hull
coordinates while holding the base displacements fixed. The following
representatives identify which Taylor series detect those coordinates.
\begin{lemma}[Representatives of the hull family]\leavevmode\label{lem:pff-o-representatives}\BookResult{Representatives of the hull family}
Let \(v=(v_1,\ldots,v_m)\) be any integral tuple in the
\(N\)-span of the \(H(h)\), \(h\in K\), such that
\(\|G(v)\|\ge |G_I|\) for every polynomial \(G\) over \(P\)
and every coefficient \(G_I\). The hull hypothesis supplies such
a tuple.
Its entries are restricted. There are $Y_l\in R_0\subseteq M\subseteq L$
with $R(Y_l)=v_l$ and $|Y_l|\leq1$.
\end{lemma}

\begin{proof}
Each $v_l$ is a finite $N$-linear combination of restricted hull series
$H(h)$. It is therefore restricted. If
$v_l=\sum_b a_bH(h_b)$ with $a_b\in N$, put
$Y_l=\sum_b a_b\eta(h_b)$. The hull identity identifies $R(\eta(h_b))$ with
$H(h_b)$, and \eqref{eq:restriction} gives $R(a_b)=a_b$. Hence
$R(Y_l)=v_l$, and $|Y_l|=\sn{R(Y_l)}\leq1$.
\end{proof}

Fix such $Y_l$ and write $V_l=\tau_Q(Y_l)$.

\begin{lemma}[Joint Gauss equality]\leavevmode\label{lem:pff-o-joint}\BookResult{Joint Gauss equality}
For every finite set $E\subseteq\mathbb N^m$ and every family
$c_I\in\B_j(Q)$,
\begin{equation}\label{eq:joint}
 \left\lVert\sum_{I\in E}S(c_I)V^I\right\rVert
 =\max_{I\in E}\sn{c_I}.
\end{equation}
In particular $S$ is isometric over every allowed $Q$.
\end{lemma}

\begin{proof}
The two evaluations in the lower bound serve different purposes:
one detects a coefficient on the base, and the other detects a
polynomial on the hull. The Taylor automorphism will put the two
values at a single point.
The upper bound follows from $\sn{V_l}\leq1$ and the substitution bound.
For the lower bound fix $I_0\in E$ and $0\leq a<\sn{c_{I_0}}$.
By Lemma~\ref{lem:pff-o-bounded} choose an open-unit tuple $z$ with
$|c_{I_0}(z)|>a$. Use \eqref{eq:st-surj} to choose an open-unit $b$ with
$s(b)=z$. Lemma~\ref{lem:pff-o-points} gives an isometric automorphism
$g$ of $Q$ satisfying $g(i(x))=\tau_Q(x)(b)$ for all $x\in L$.
Set $d_I=g^{-1}(c_I(z))$. Lemma~\ref{lem:pff-o-gauss-base}, applied to this family of scalar
coefficients, gives
\[
 \left\lVert\sum_{I\in E}d_I(i_*v)^I\right\rVert
 \geq |d_{I_0}|=|c_{I_0}(z)|>a.
\]
Choose an open-unit tuple $\zeta\in Q^m$ at which this polynomial in
the restricted series has value of norm greater than $a$.

The map $\psi:L\to Q$ defined by $\psi(x)=R_Q(x)(\zeta)$ is a field
homomorphism by \eqref{eq:restriction} and evaluation. It fixes $i(N)$
in the sense $\psi(x)=i(x)$ for $x\in N$. For
$r=\max|\zeta_l|<1$, its constant term and norm bound give
$|\psi(x)-i(x)|\leq r|x|$. Write $r_b=\max|b_i|<1$.
The isometry of $g$ and \eqref{eq:taylor-near} show that
$\phi=g\circ\psi$ satisfies
\[
 |\phi(x)-i(x)|
 \leq\max\bigl(|g(\psi(x))-g(i(x))|,|g(i(x))-i(x)|\bigr)
 \leq\max(r,r_b)|x|.
\]
Put $a'_i=\phi(\epsilon_i)-i(\epsilon_i)$. The last part of
Lemma~\ref{lem:pff-o-points} makes $a'$ open-unit and gives
$\tau_Q(x)(a')=\phi(x)$ for every $x\in L$. Since $\psi$ fixes $N$,
\[
 s_i(a')=g(i(u_i))-i(u_i)=s_i(b)=z_i,
 \qquad V_l(a')=g\bigl((i_*v_l)(\zeta)\bigr).
\]
Evaluation and substitution therefore give
\[
 \left(\sum_{I\in E}S(c_I)V^I\right)(a')
 =g\left(\sum_{I\in E}d_I(i_*v)(\zeta)^I\right).
\]
This has norm greater than $a$. The evaluation bound proves the required
lower bound by letting $a$ increase to $\sn{c_{I_0}}$. A coefficient of
norm zero needs no argument. Empty $E$ gives zero on both sides. Finally
take \(E=\{0\}\) to obtain the isometry of \(S\). Only the action
of \(g\) on the specified embedded field and its isometry enter
the argument.
\end{proof}

\section{The residue fields of the family and of the coefficients}
A linear combination of unit vectors can have norm below one only
if it vanishes after reduction. The two sets of residues here come
from different sources: \(M\) supplies the vectors, and substitution
of the base variables supplies the coefficients. To compare them,
put them in one field.
\begin{definition}[The comparison fields]\leavevmode\label{def:pff-o-fields}\BookResult{The comparison fields}\phantomsection\label{term-6b816f826528ea3}
Put
\[
 D=\Frac\bigl(\B_d(Q)^\circ/\B_d(Q)^{\circ\circ}\bigr).
\]
Write a bar for the quotient map followed by inclusion in $D$.
The Taylor map induces a residue embedding $\widetilde L\to D$.
Let $k_0$ and $A$ be the images of $\widetilde N$ and $\widetilde M$.
Let $B\subseteq D$ be the fraction field of the image of
$\B_j(Q)^\circ\to D$, $c\mapsto\res{S(c)}$, and set
$t_l=\res{V_l}$. These assertions of well-definedness are verified next.
\end{definition}

\begin{lemma}[Residue comparison]\leavevmode\label{lem:pff-o-residue}\BookResult{Residue comparison}
The residue map \(\widetilde L\to D\) in
Definition~\ref{def:pff-o-fields} is well-defined and injective.
The field $k_0$ is contained in both $A$ and $B$, and the tuple
$t=(t_1,\ldots,t_m)$ is algebraically independent over $B$.
\end{lemma}

\begin{proof}
The Taylor coefficient bound and constant term show
$\sn{\tau_Q(x)}=|x|$. Consequently its residue kernel on $L^\circ$ is
exactly $L^{\circ\circ}$. The induced map from the residue field is
injective, and Lemma~\ref{lem:pff-o-bounded} makes $D$ a field.
The inclusion $k_0\subseteq A$ follows from $N\subseteq M$.
If $x\in N$ is integral, every coefficient of $\tau_u(x)$ is integral;
\eqref{eq:factor-n} shows that its residue lies in the ring generating
$B$. Thus $k_0\subseteq B$.

In a finite polynomial relation $\sum_I\beta_I t^I=0$ over $B$, clear
a common nonzero denominator in the image ring defining $B$. Each
numerator has the form $\res{S(c_I)}$ with $c_I\in\B_j(Q)^\circ$.
The resulting relation says
$\res{\sum_I S(c_I)V^I}=0$, whence its series norm is below one.
By \eqref{eq:joint}, every $\sn{c_I}<1$, so every numerator is zero.
The common denominator was nonzero, and all $\beta_I$ vanish. This proves
the claimed algebraic independence, including the empty-tuple case.
\end{proof}

\begin{lemma}[The residue dimension bound]\leavevmode\label{lem:pff-o-dimension}\BookResult{The residue dimension bound}
Every $m+1$ elements of $A$ are algebraically dependent over $k_0$.
In particular $\trdeg_{k_0}A\leq m$ and $A$ is algebraic over $k_0(t)$.
\end{lemma}

\begin{proof}
We apply the finite \(p\)-basis ring construction of
Proposition~\ref{PFF-RING-PBASIS} and the dense model of
Corollary~\ref{PFF-DENSE-MODEL} to obtain the relation in
Corollary~\ref{PFF-REDUCTION-RELATION}. The complete ambient
field is \(L\), closed in the complete field \(P\); the coefficient
field is \(N\). The ground field \(\kappa_*\) of the approximation
has a finite \(p\)-basis \((s_0,s_1)\), and \(K\) is finitely
generated over \(\kappa_*\). We use \(\eta:K\to L\).
The chosen \(p\)-basis of \(K\) has the form \((t_b,w)\) with
\(m\) entries in \(w\). Every element of \(s_0\) occurs among
\(t_b\), and \(\eta(t_{b,i})\in N\) for each \(i\).
The ground-field approximation \(\alpha:\kappa_*\to N\)
satisfies
\[
  |\alpha(c)|\leq1,\qquad
  |\eta(c)-\alpha(c)|\leq\rho_0<1\qquad (c\in\kappa_*).
\]
These data supply the finite algebra containing the prescribed
basis elements in the dense model.

For $m+1$ elements of $A$, choose representatives
$a_0,\ldots,a_m\in M$ with norm at most one. They lie in the completed
compositum in $L$. The relation gives a polynomial $G$ over $N$
with all coefficients integral, one coefficient of norm one, and
$|G(a)|<1$. Apply $\tau_Q$ and reduce. Its coefficient residues lie in
$k_0$, at least one is nonzero by the isometry of $\tau_Q$, and its value
at the chosen elements of $A$ is zero. This is a nontrivial algebraic
relation. Thus the transcendence degree is at most $m$. The $m$ elements
$t_l$ are already algebraically independent over $k_0$ and belong to $A$
because $Y_l\in M$. They form a transcendence basis, so $A/k_0(t)$ is
algebraic. The same proof applies when $m=0$.
\end{proof}

\begin{lemma}[Primary residue extension]\leavevmode\label{lem:pff-o-primary}\BookResult{Primary residue extension}
Every element of $A$ separable algebraic over $k_0$ belongs to $k_0$.
\end{lemma}

\begin{proof}
Represent such an element $\alpha$ by integral $x\in M$. Lift the
coefficients of its monic separable minimal polynomial over $k_0$ to
integral elements of $N$, obtaining $G\in N[T]$. Its residue satisfies
$\res G(\alpha)=0$ and $\res{G'}(\alpha)\ne0$. Since the residue
map from $M$ is isometric on units, $|G(x)|<1$ and $|G'(x)|=1$.
This is the simple-residue-root test familiar from Hensel's lemma
(Engler--Prestel, \S4.1, Theorem~4.1.3~\hypertarget{use-9-173}{}\cite{EP05};
Endler, \S16~\hypertarget{use-9-172}{}\cite{End72}). Here the ground approximation
hypothesis gives the required field of definition: for an integral
\(x\in M\) and a polynomial over the valuation ring of \(N\) with
\(|G(x)|<1\) and \(|G'(x)|=1\), it supplies \(c\in N\) with
\(|x-c|<1\). This \(c\) is integral and has residue \(\alpha\).
Thus \(\alpha\in k_0\).
\end{proof}

The remaining condition concerns the coefficient field \(B\).
Its elements are quotients of reductions of series in the base
variables. To test separability we must express those series in
\(p\)-monomials compatible with \(S(i(u_i)+Z_i)=\tau_Q(u_i)\).
\begin{lemma}[Shifted Frobenius expansion]\leavevmode\label{lem:pff-o-frobenius}\BookResult{Shifted Frobenius expansion}
Let $Q$ be a perfect nonarchimedean field of characteristic $p$ and let
$u_1,\ldots,u_j\in Q$ have norm at most one. Every bounded series $c$
has a unique expansion
\begin{equation}\label{eq:shift-frob}
 c(Z)=\sum_{I\in\{0,\ldots,p-1\}^j}(u+Z)^I d_I(Z)^p,
 \qquad \sn c=\max_I\sn{d_I}^{p},
\end{equation}
where all $d_I$ are bounded series.
\end{lemma}

\begin{proof}
For the Frobenius description in characteristic \(p\), compare
Matsumura, \S26~\hypertarget{use-9-350}{}\cite{Mat86}, and Kunz~\hypertarget{use-9-318}{}\cite{Kun69}. The norm
control after shifting the variables follows directly from the
binomial coefficients.
Group the exponent of each coefficient of $c$ by its componentwise
remainder modulo $p$. Taking the unique $p$th root of each coefficient in
the perfect field $Q$ gives the unique unshifted expansion
$c=\sum_I Z^I e_I^p$, with
$\sn c=\max_I\sn{e_I}^p$. There are finitely many indices $I$, and the
formula is valid even if no coefficient attains the supremum.

The finite families of monomials $Z^I$ and $(u+Z)^I$, $0\leq I_i<p$,
are related by an upper triangular coefficient matrix with diagonal one.
The inverse is the binomial expansion of $Z^I=((u+Z)-u)^I$. All entries
of both matrices have norm at most one. Because $Q$ is perfect, all these
entries are $p$th powers of scalars of norm at most one. Thus the finite
change of basis carries the vector $(e_I^p)$ bijectively to a vector
$(d_I^p)$ of bounded series, without increasing its maximum norm in either
direction. This proves existence, uniqueness, and the exact norm equality.
Only a finite polynomial basis change has been used; no substitution of
a nonzero constant into an infinite formal series is involved.
\end{proof}

\begin{lemma}[Separability of the coefficient residue field]\leavevmode\label{lem:pff-o-separable}\BookResult{Separability of the coefficient residue field}
The tuple $U_i=\res{\tau_Q(u_i)}$ is a $p$-basis of $k_0$.
Its $p$-monomials form a basis over $k_0^p$
and are linearly independent over $B^p$. For every finite family in $B$
linearly independent over $k_0$, its componentwise $p$th powers are still
linearly independent over $k_0$. Consequently $B/k_0$ is separable.
\end{lemma}

\begin{proof}
Suppose $\sum_I U^I\beta_I^p=0$ with $\beta_I\in B$ and
$0\leq I_i<p$. Write each $\beta_I$ with a common nonzero denominator
in the image ring defining $B$, and lift its numerator to
$c_I\in\B_j(Q)^\circ$. Multiplying by the $p$th power of that
denominator gives
\[
 \res{S\left(\sum_I(i(u)+Z)^I c_I^p\right)}=0.
\]
Here $S(i(u_i)+Z_i)=\tau_Q(u_i)$. Lemmas
\ref{lem:pff-o-joint} and \ref{lem:pff-o-frobenius} imply
$\max_I\sn{c_I}^p<1$. Every numerator is therefore zero in the residue
domain, so all $\beta_I=0$. This proves independence over $B^p$.

For any integral $x\in N$, the orthonormal $p$-expansion
$x=\sum_Iu^I a_I^p$ has integral $a_I$. Reducing its Taylor image shows
that the $U^I$ span $k_0$ over $k_0^p$. Their already established
independence proves the $p$-basis assertion.

Let $b_1,\ldots,b_r\in B$ be independent over $k_0$ and suppose
$\sum_s a_s b_s^p=0$ with $a_s\in k_0$. Expand uniquely
$a_s=\sum_I U^I a_{Is}^p$ with $a_{Is}\in k_0$. Then
\[
 \sum_I U^I\left(\sum_s a_{Is}b_s\right)^p=0.
\]
Independence over \(B^p\) makes every inner sum zero.
The independence of the \(b_s\) makes every \(a_{Is}\) zero,
and hence every \(a_s\) is zero. This is Mac~Lane's criterion
for separability, with no finite-generation assumption on \(B\)
(Theorems~7, 10 and 16, pp.~377, 379 and 385~\hypertarget{use-9-320}{}\cite{Mac39};
Bourbaki, Ch.~V, \S15.4~\hypertarget{use-9-84}{}\cite{BouAlg}; Stacks Project,
Lemma~10.44.2, Tag~\StackTag{030W}~\hypertarget{use-9-40}{}\cite{Stacks}).
\end{proof}

\begin{lemma}[Linear disjointness with a free basis]\leavevmode\label{lem:pff-o-disjoint}\BookResult{Linear disjointness with a free basis}\phantomsection\label{term-476fa2ff302aeef}
Let $k_0$ have characteristic $p$ and let $A,B$ be subfields of one field
$D$ containing $k_0$. Suppose every separable algebraic element of $A$
over $k_0$ belongs to $k_0$, $B/k_0$ is separable, and a finite tuple
$t\in A$ is algebraically independent over $B$ with $A/k_0(t)$ algebraic.
Then $A\otimes_{k_0}B\to D$, $a\otimes b\mapsto ab$, is injective.
\end{lemma}

\begin{proof}
This is the primary--separable linear disjointness theorem in
the field-theoretic treatment of Weil~\hypertarget{use-9-504}{}\cite{Wei46} and Lang
(Ch.~III, Theorem~6, p.~61~\hypertarget{use-9-323}{}\cite{Lan58}); see also Bourbaki,
Ch.~V, \S\S2, 17.2~\cite{BouAlg}. The hypothesis on \(t\)
will identify the abstract tensor product with its image in this
particular common field \(D\).
By the Stacks Project, Lemma 10.47.12, tag \StackTag{0G33}
\cite{Stacks}, the first hypothesis means that $A/k_0$ is
geometrically irreducible. Lemma 10.44.2, tag \StackTag{030W}, says that $B/k_0$ is
geometrically reduced. Thus \(H=A\otimes_{k_0}B\) is a nonzero
reduced ring with irreducible spectrum, hence a domain.

The subring \(H_0=k_0(t)\otimes_{k_0}B\) embeds in \(H\) by
flatness over \(k_0\). Its image under multiplication is a
localization of \(B[T]\), since \(t\) is algebraically independent
over \(B\). Thus \(H_0\) maps injectively to \(D\) and we can
invert its nonzero elements. The resulting localization of \(H\)
is a domain algebraic over \(B(t)\), since \(A/k_0(t)\) is
algebraic. It is therefore a field. Its unital map to \(D\) is
injective, as is the restriction to \(H\).
\end{proof}

\begin{lemma}[Residues of every orthonormal family]\leavevmode\label{lem:pff-o-orth-residue}\BookResult{Residues of every orthonormal family}
Let $y_1,\ldots,y_r\in L\cap C_0$ have norm at most one and satisfy
the coefficient bounds in \eqref{eq:original-orth}.
Then $\res{\tau_Q(y_s)}\in A$ for every $s$, and this family is linearly
independent over $B$ in $D$.
\end{lemma}

\begin{proof}
The residue test for orthonormal vectors (Bosch--G\"untzer--Remmert,
\S2.5.1~\cite{BGR84}) first gives independence over \(k_0\).
Linear disjointness will carry it to \(B\).
For each $y_s\in C_0=\overline{R_0}$ choose $z_s\in R_0$ with
$|y_s-z_s|<1$. Then $|z_s|\leq1$, $z_s\in M$, and the Taylor norm
bound identifies the residues of $\tau_Q(y_s)$ and $\tau_Q(z_s)$.
This proves membership in $A$.

A nonzero linear relation among these residues over $k_0$ would lift to
coefficients $a_s\in N$ of norm at most one with at least one of norm
one. Equation~\eqref{eq:original-orth} and the ultrametric upper bound
give $|\sum_s a_sy_s|=1$. The isometric Taylor map then gives a nonzero
residue, contrary to the proposed relation. Thus the residues are
independent over $k_0$.

The tuple \(t\) is independent over \(B\)
(Lemma~\ref{lem:pff-o-residue}) and \(A/k_0(t)\) is algebraic
(Lemma~\ref{lem:pff-o-dimension}). Lemmas~\ref{lem:pff-o-primary}
and~\ref{lem:pff-o-separable} supply primarity of \(A/k_0\) and
separability of \(B/k_0\), respectively. Lemma~\ref{lem:pff-o-disjoint}
now applies in \(D\). Thus $A\otimes_{k_0}B\to D$ is injective. Independence
over $k_0$ remains independence after tensoring with $B$: extend the
finite independent family to a vector-space basis, or apply its coordinate
linear functionals. The injective multiplication map therefore makes the
original residue family independent over $B$ in $D$.
\end{proof}

\section{Returning to the Taylor series}
For norms under extension of scalars compare Poineau,
Proposition~3.9--Corollary~3.14~\hypertarget{use-9-393}{}\cite{Poi13}, and Ben~Yaacov,
Theorem~9~\hypertarget{use-9-511}{}\cite{BY14}. In \eqref{eq:final} the scalars are
series. What we need from the preceding argument is precisely
independence over the field of their reductions.

\begin{proof}[Proof of Theorem~\ref{thm:pff-forall-orthonormal}]
Write $F=\sum_b S(c_b)\tau_Q(y_b)$ and
$M_c=\max_b\sn{c_b}$. Empty families are vacuous, and if $M_c=0$ all
coefficients vanish, so the assertion holds. Suppose $M_c>0$ and, for a
contradiction, $\sn F<M_c$. Norm surjectivity of $Q$ gives a nonzero
$\lambda\in Q$ with $|\lambda|=M_c$. Put $c'_b=\lambda^{-1}c_b$.
Every $c'_b$ is integral and at least one has norm exactly one, because
there are only finitely many series in the tuple. We have
\[
 \left\lVert\sum_b S(c'_b)\tau_Q(y_b)\right\rVert
 =\sn{\lambda^{-1}F}<1.
\]
Reduction in $D$ gives a $B$-linear relation among the family in
Lemma~\ref{lem:pff-o-orth-residue}. Its independence implies
$\res{S(c'_b)}=0$ for every $b$. By the isometry of $S$ this means
$\sn{c'_b}<1$ for every $b$, contradicting the series of norm one.
Thus $M_c\leq\sn F$, which proves every inequality in \eqref{eq:final}.
The normalization used the supremum itself, rather than a coefficient
at which it is attained.
\end{proof}

The interior radius in Lemma~\ref{lem:pff-o-bounded} depends
on how closely one wants to approach a coefficient supremum.
The resulting tests at open-unit points give the unweighted norm
in \eqref{eq:final}. Thus the theorem applies to all bounded
coefficient series, including those for which evaluating at a
boundary point is unavailable.

Theorem~\ref{thm:pff-orthonormal-frame-extension} uses this
bounded-coefficient assertion together with the flag construction
of Theorem~\ref{thm:pff-next-flag-basis}. Its other inputs are
finite reduction over the hull (Theorem~\ref{thm:pff-finite-over-hull}),
the Tate span of the flag basis
(Theorem~\ref{thm:pff-tate-span-of-flag-basis}), and the extension
of a frame (Theorem~\ref{thm:pff-frame-extends}). The setting there
retains the ground approximation, hull translation and invariance,
automorphism action, virtual coordinates, and their compatibility
with the perfect norm-surjective subfield.
\endgroup

\chapter{Tate spanning on a polydisc hull}\label{chapter:10}
\label{credit-0b1e2adcf56c0e}

The polydisc hull gives coordinates for the fibre over a valued point.
At the point itself we need a presentation over its smaller coefficient
field \(F\). Write \(P\) for the field of the fibre, \(\eta:K\to P\)
for the point, and \(\mathcal A=\overline{F[\eta(K)]}\) for the
closed ring generated by its values. Given a flag \(x_1,\ldots,x_M\)
at the point, we seek \(m\) coordinates polynomial in \(x\) and a single
list of module generators for \(\mathcal A\). Every element must have
an expansion in which each coefficient is bounded by the norm of the
element being expanded. This bound allows the frame to be enlarged later
while keeping prescribed members of the flag.

\begin{theorem}[Tate spanning on a polydisc hull]
\leavevmode\label{thm:pff-tate-span-of-flag-basis}\BookResult{Tate spanning on a polydisc hull}
Let the fields, hull and orthonormal flag satisfy the conditions in
Section~\ref{sec:tatespan-setting}. Suppose that on the fibre the
reduced polynomial algebra is a finite module over the algebra
generated by the reductions of the flag functions. Then there are
polynomials \(W_\ell\in F[X_1,\ldots,X_M]\) with integral coefficients,
\(1\leq\ell\leq m\), and a finite list \(b_1,\ldots,b_s\in\mathcal A\)
of norm at most one with the following properties. Put \(w_\ell=W_\ell(x)\).
The \(w_\ell\) have norm at most one, and
\[
 |G(w)|=\max_I|G_I|
 \qquad\bigl(G=\textstyle\sum_I G_I Z^I\in F[Z_1,\ldots,Z_m]\bigr).
\]
For every \(a\in\mathcal A\) there are restricted series
\(f_i\in F\langle Z_1,\ldots,Z_m\rangle\) with
\[
            a=\sum_{i=1}^{s} f_i(w)b_i,\qquad
            \|f_i\|_{\rm G}\leq |a|\quad(1\leq i\leq s).
\]
The polynomials \(W_\ell\) and the elements \(b_i\) are independent
of \(a\). The statement includes empty tuples.
\end{theorem}

In the anonymous AI-authored resolution argument, this presentation gives the
bounded generators for an orthonormal flag frame. The hull and frame are
described in \emph{Local uniformization of rank-one valuations in
positive characteristic}, \S8.5, p.~40, and their use over an
\(F\)-finite ground field in the companion paper, \S7.7,
p.~42 \hypertarget{use-10-39}{}\cite{work:anonymous-resolution-2026}. The result concerns
the closed ring \(\mathcal A\). The completed field
\(C=\overline{F(\eta(K))}\) supplies coordinates for a finite-dimensional
span, but an expansion with coefficients in a field need not belong
to the algebra of functions on the closed polydisc.

One can read the proof from the conclusion in the following order.
\begin{enumerate}
\item For the passage from the flag on the fibre to polynomials
\(W_\ell\) at the point, see Section~\ref{sec:tatespan-application},
up to \eqref{eq:pff-ts-residual}. The construction uses a finite
basis for \(C\) and normalization of the residue algebra in
Section~\ref{sec:tatespan-fields}.
\item For the reason that the coefficients are analytic over \(F\),
see Section~\ref{sec:tatespan-coefficients}. Bounded generators over
\(P\) give integral coefficients of minimal polynomials. Descent
recovers coefficients over the smaller field.
\item For the passage from a separate strict error on each residue
class to an exact expansion with the same \(b_i\), see
Section~\ref{sec:tatespan-exact}. The final paragraphs of
Section~\ref{sec:tatespan-application} put these three steps together
and return to the frame.
\end{enumerate}

\section{The hull, the flag and reduction on the fibre}
\label{sec:tatespan-setting}

All absolute values are real-valued and nonarchimedean. We call an
element integral when its norm is at most one in a normed algebra,
and we use \emph{integral over} a ring in the algebraic sense of a
monic equation. For a complete field \(D\), write \(D^\circ\) for
its valuation ring and \(\widetilde D\) for the residue field. The
Tate algebra \(D\langle Z_1,\ldots,Z_m\rangle\) of the closed unit
polydisc consists of the series for which, for every \(\epsilon>0\),
only finitely many coefficients have norm at least \(\epsilon\).
Its Gauss norm is the maximum of the coefficient norms for a
nonzero series. These are Tate's restricted series
\hypertarget{use-10-463}{}\cite[\S4, pp.~260--262]{Tat71}.

A tuple \(w\) in a valued extension of \(D\) is a \emph{Gauss tuple}
if evaluation preserves the Gauss norm of every polynomial over \(D\).
In particular its entries have norm one. The evaluation of restricted
series then embeds \(D\langle Z\rangle\) isometrically into the
completed extension. Indeed, a nonzero series has a finite truncation
of maximal norm with a strictly smaller tail. The Gauss identity on
the truncation fixes the norm of the limit. Sums and products commute
with evaluation by continuity. Write \(D\langle w\rangle\) for
the resulting algebra. Equivalently, for integral \(w_i\) of norm
one, the residues of the \(w_i\) are algebraically independent
over \(\widetilde D\). Divide a polynomial by one of its coefficients
of largest norm and reduce to see the equivalence.
Tate uses this residue test in \cite[Proposition~4.3, p.~261]{Tat71}.

\paragraph{The valued point and its coefficient field.}
Let \(k\) be any field of characteristic \(p>0\), \(K/k\) a field
extension and \(\eta:K\hookrightarrow P\) a \(k\)-embedding. The
field \(P\) is algebraically closed, spherically complete and
norm-surjective, with uncountable residue field. Norm-surjectivity
means that every positive real number is the norm of a nonzero scalar.
There are subfields
\[
        P_0\subseteq F\subseteq L\subseteq P,\qquad \eta(K)\subseteq L.
\]
Here \(P_0\) is norm-surjective, \(F\) is spherically complete,
\(L\) is closed, and \(\#L<\#\widetilde P\). In particular \(F\)
is complete and norm-surjective. It has a finite orthonormal
\(p\)-basis \(u=(u_1,\ldots,u_j)\): each element of \(F\) has a
unique expansion \(\sum_{I<p}a_I^p u^I\) of norm \(\max_I|a_I|^p\).
An inequality on a multi-index is coordinatewise.

The approximation hypotheses describe how \(K\) and \(F\) meet.
There is a subfield \(k_*\subseteq K\) with finite \(p\)-basis
\((s^0,s')\), with \(K/k_*\) finitely generated. There is an
absolute \(p\)-basis \((t_1,\ldots,t_l,y_1,\ldots,y_m)\) of \(K\).
Every entry of \(s^0\) occurs among the \(t_i\), and
\(\eta(t_i)\in F\). A field embedding \(\alpha:k_*\hookrightarrow F\)
satisfies
\[
 |\alpha(c)|\leq1,\qquad |\eta(c)-\alpha(c)|\leq\rho_0
       \quad(c\in k_*),\qquad \rho_0<1,\qquad
 \alpha(s^0_i)=\eta(s^0_i).
\]
These data will be used to find a finitely generated field dense in
\(C\), with at most \(m\) independent variables over \(F\).

\paragraph{Restriction to the fibre.}
There is a unital ring map \(\tau:L\to P[[X_1,\ldots,X_{n+n'}]]\).
The constant term of \(\tau(a)\) is \(a\), and its coefficients have
norm at most \(|a|\). Fix \(n+n'\) integral formal series in \(Z_1,
\ldots,Z_m\) with zero constant terms at which to substitute the
\(X_i\). The substitution kills each displacement \(\tau(u_i)-u_i\).
It takes \(\tau(\eta(h))\) to a restricted series \(H(h)\) for
every \(h\in K\). These are the parts of a polydisc hull needed in
this proof. They suffice for arbitrary \(n,n',j,m\geq0\).
In the full hull setting \(F\) is its coefficient field \(K'\).
No perfection of \(k\) is assumed.

\paragraph{The two conditions on the given flag.}
Let \(h_1,\ldots,h_M\in K\) and let \(A=(A_{ab})\) be lower triangular
over \(F\), with all diagonal entries in \(P_0^\times\). Set
\[
        x_a=\sum_b A_{ab}\eta(h_b),\qquad
        z_a=\sum_b A_{ab}H(h_b).
\]
The point values \(x_a\) satisfy \(|x_a|\leq1\) and
\(|\sum_a c_a x_a|=\max_a|c_a|\) for \(c_a\in F\). The latter identity says
that the flag is orthonormal. The corresponding \(z_a\) are integral
restricted series, as follows also from the restriction calculation
in Section~\ref{sec:tatespan-application}.

Finiteness on the fibre has the following explicit meaning. There are
finitely many fixed integral \(q_i\in P[Z]\) such that, for every
integral polynomial \(G\in P[Z]\), there are integral
\(C_i\in P[X_1,\ldots,X_M]\) with
\[
              \left\|G-\sum_i C_i(z)q_i\right\|_{\rm G}<1 .
\]
After reduction, this says that the \(\bar q_i\) span
\(\widetilde P[Z]\) as a module over \(\widetilde P[\bar z]\). Coefficients and
polynomials in either residue algebra lift individually, which proves
the converse as well. The strict error is allowed to depend on \(G\).
In particular these \(q_i\) live on the fibre over \(P\). The
\(b_i\) in the theorem must be chosen in the closed ring at the
point, where the coefficients belong to \(F\).

\section{Polynomial denominators and norm bounds on Tate modules}
\label{sec:tatespan-algebra}

Two finiteness statements will be used in different ways. A common
denominator, with a bound on the degrees of its numerators, will let us
count linearly independent residues. Bounded generators of a Tate
submodule will turn finitely many strict inequalities into a single
contraction factor. We begin with the algebraic denominator.

\begin{lemma}[A common denominator and a bound at infinity]
\leavevmode\label{lem:pff-ts-polynomial-normalization}\BookResult{A common denominator and a bound at infinity}
Let \(\kappa\) be a field of characteristic \(p>0\) with
\([\kappa:\kappa^p]<\infty\). Put
\(R=\kappa[Z_1,\ldots,Z_m]\), \(F=\operatorname{Frac}R\),
and let \(L/F\) be a finite field extension with a prescribed basis
\(e_1,\ldots,e_d\). There are \(0\ne\Delta\in R\) and an integer
\(C\geq0\) such that, for every \(a\in L\) and integers \(s,N\geq0\),
if
\[
 a^s+\sum_{i<s}f_i a^i=0,\qquad
 f_i\in R,\qquad \deg f_i\leq(s-i)N,
\]
then there are \(g_i\in R\), \(\deg g_i\leq N+C\), with
\(\Delta a=\sum_{i=1}^{d}g_i e_i\).
In particular the integral closure of \(R\) in \(L\) is a finite
\(R\)-module.
\end{lemma}

\begin{proof}
We first produce a denominator for all integral elements, without a degree
estimate. For the separable part we use the trace-pairing proof of finite
normalization as in Atiyah and Macdonald \hypertarget{use-10-356}{}\cite[Proposition~5.17]{AM69}
and Bourbaki \hypertarget{use-10-82}{}\cite[Ch.~V, \S1, no.~6, Proposition~18]{BouAC}. Choose an integral field basis
\(\beta_1,\ldots,\beta_d\), by multiplying any basis by a nonzero
polynomial. The trace matrix \(T_{ij}=\operatorname{Tr}(\beta_i\beta_j)\)
has entries in \(R\) and nonzero determinant. Indeed, a polynomial ring
over a field is a unique factorization domain, hence normal, and the trace
pairing of a finite separable field extension is nondegenerate. For an
integral \(a\), every \(\operatorname{Tr}(a\beta_j)\) belongs to \(R\).
Cramer's rule, followed by one fixed change of basis, supplies a common
nonzero denominator for its coordinates in the prescribed basis.

For a general finite extension let \(L_s\) be its maximal separable
subextension, and choose \(q=p^r\) with \(L^q\subset L_s\). Use the
separable case with a basis \(\beta_j\) of \(L_s/F\) and a denominator
\(D\ne0\). Write
\[
 D e_i^q=\sum_j A_{ji}\beta_j,\qquad A_{ji}\in F.
\]
Because \(\kappa\) is finite over \(\kappa^p\), it is finite over
\(\kappa^q\). Choose a \(\kappa^q\)-basis \(v_a\) of \(\kappa\).
Then the finitely many \(v_a Z^I\), \(0\leq I_l<q\), are a basis
of \(F/F^q\), and give a direct-sum expansion of \(R\) over \(R^q\).
This follows first for polynomials by grouping exponents modulo \(q\)
and expanding their coefficients, and then for fractions by multiplying
numerator and denominator by the \((q-1)\)-st power of the denominator.
Write \(A_{ji}=\sum_{a,I}v_aZ^I a_{ji,aI}^{\,q}\).
The matrix \((a_{ji,aI})_{(j,a,I),i}\) has column rank \(d\): a vector
\((c_i)\) in its kernel would give
\(D(\sum_i c_i e_i)^q=0\), and hence \(c_i=0\) for all \(i\).

If \(a=\sum_i c_i e_i\) is integral over \(R\), the coordinates of
\(Da^q\) in the \(\beta\)-basis are polynomials \(P_j\). Expand
\(P_j=\sum_{a,I}v_aZ^I P_{j,aI}^{\,q}\) with \(P_{j,aI}\in R\).
Uniqueness of the Frobenius expansion gives
\(\sum_i a_{ji,aI}c_i=P_{j,aI}\). An invertible maximal minor of the
fixed matrix and a common denominator for its inverse give
\(\Delta c_i\in R\), for a fixed \(\Delta\ne0\). This proves the
ungraded denominator assertion in every finite extension. Its integral
closure is a submodule of \(\Delta^{-1}R^d\), so is finite because
\(R\) is noetherian.

The denominator does not yet bound the degrees of the numerators.
For this we measure their pole orders on the hyperplane at infinity.
Grauert and Remmert use such a degree estimate in their proof of
stability \hypertarget{use-10-189}{}\cite[pp.~123--127, especially Hilfss\"atze~3--4]{GrauertRemmert66}.
In the dimension count of Bosch--G\"untzer--Remmert, the pole bound
similarly filters the integral closure by degree
\hypertarget{use-10-73}{}\cite[\S5.3.3, Lemma~4 and its proof, pp.~216--218]{BGR84}.
Suppose first \(m>0\). Introduce the other polynomial
chart
\[
 U_1=Z_1^{-1},\qquad U_l=Z_l/Z_1\ (l>1),\qquad
 R'=\kappa[U_1,\ldots,U_m].
\]
The same denominator assertion, in this chart and the same field basis,
gives \(D'\in R'\setminus\{0\}\). The specified equation implies that
\(U_1^N a\) is integral over \(R'\), since
\(U_1^{(s-i)N}f_i(Z)\in R'\). Write
\(\Delta a=\sum_i g_i e_i\), \(g_i\in R\). Then
\(D'U_1^N g_i/\Delta\in R'\). For a nonzero polynomial \(g\in R\),
its order along \(U_1=0\) is \(-\deg g\): the highest homogeneous
part becomes a nonzero polynomial in \(1,U_2,\ldots,U_m\).
Taking this order gives
\[
 \deg g_i\leq N+\deg\Delta+\operatorname{ord}_{U_1}(D').
\]
The last two terms are a fixed nonnegative integer. Zero coordinates
satisfy the bound. If \(m=0\), all polynomial degrees are zero and the
first denominator assertion suffices. For \(s=0\) the alleged equation
is \(1=0\), so that case is vacuous.
\end{proof}

\begin{lemma}[Bounded generators of a Tate submodule]
\leavevmode\label{lem:pff-ts-normed-submodule}\BookResult{Bounded generators of a Tate submodule}
Let \(F\) be a complete valued field with surjective norm, and put
\(B=F\langle Z_1,\ldots,Z_m\rangle\). Equip \(B^d\) with the
maximum of the coordinate Gauss norms. Every \(B\)-submodule
\(N\subset B^d\) has a finite family \(n_1,\ldots,n_r\in N\),
each of norm one, such that every \(v\in N\) has a representation
\[
 v=\sum_i f_i n_i,\qquad f_i\in B,
 \qquad \|f_i\|\leq\|v\|.
\]
For \(N=0\) one takes the empty family. Every such submodule is closed.
\end{lemma}

\begin{proof}
The conclusion is the finite-free, maximum-norm case of
Bosch--G\"untzer--Remmert's theorem on submodules of cartesian Tate
modules \cite[\S5.2.7, Theorem~7, p.~210]{BGR84}.
Indeed \(B^d\) has the orthogonal coordinate basis. Bounded
generation expresses each \(v\) with the largest summand norm equal
to \(\|v\|\). Normalize the finitely many nonzero generators by
dividing each by a largest coefficient, which exists for restricted
series. Since \(\|f_i n_i\|=\|f_i\|\) after normalization, this
gives the stated bound. For closedness apply the same bound to the
first term and successive differences of a convergent sequence in
\(N\). The resulting coefficient series converge in \(B\) and
represent the limit.

The role of discreteness in the division argument is worth specifying.
For the discrete case see Caruso, Vaccon and Verron
\hypertarget{use-10-98}{}\cite[\S\S2--3]{CVV19}.
In arbitrary value groups, order module monomials by total degree,
then lexicographically and by component. For each nonzero \(v\in N\)
take the greatest monomial among the coefficients attaining its norm.
Dickson's lemma~\hypertarget{use-10-329}{}\cite[Lemma~A, pp.~413--414]{Dic13}
gives finitely many minimal such monomials under divisibility.
Choose one vector for each and normalize its leading coefficient to one.

Cancel the leading term of each successive remainder with a monomial
multiple of a chosen vector. At a fixed norm this strictly decreases
the leading monomial. To see convergence even for dense values, bound
all coefficients of norm below one in the finite list by one
\(\theta<1\), possible by restrictedness. Above any threshold
\(\epsilon>0\), each cancelled coefficient has a contributing summand
at least as large. Trace it to the initial vector or the earlier
cancellation producing it. Each summand is consumed at most once,
and restrictedness gives finitely many initial terms and finitely many
successors above the threshold. An infinite sequence of cancellations
above \(\epsilon\) would therefore give an infinite branch.
Along such a branch each use of a smaller coefficient costs a factor
\(\theta\), so eventually the monomials would decrease strictly forever.
This contradicts well-ordering. The resulting multiples thus tend to
zero, and summing their coefficients gives bounded generators even
without surjectivity of the norm. The zero module needs none.
\end{proof}

We can now use finite-dimensional algebra inside a Tate algebra.
We will need both normality, to control coefficients of a monic
factor, and the behavior of a \(p\)-basis on passing from its
fraction field to the completed Gauss field. The latter is where
imperfection of the coefficient field matters.

\begin{lemma}[Frobenius coordinates and normalization of the Tate algebra]
\leavevmode\label{lem:pff-ts-tate-normalization}\BookResult{Frobenius coordinates and normalization of the Tate algebra}
Let \(F\) be a complete valued field of characteristic \(p>0\) having
a finite orthonormal \(p\)-basis \(u_1,\ldots,u_j\). Put
\(B=F\langle Z_1,\ldots,Z_m\rangle\) and
\(L_0=\operatorname{Frac}B\). Then \(B\) is noetherian and integrally
closed. Every \(b\in B\) has a unique expansion
\[
 b=\sum_{\substack{0\leq I_i<p\\0\leq J_l<p}}
       u^I Z^J b_{IJ}^{\,p},\qquad b_{IJ}\in B,
 \qquad \|b\|=\max_{I,J}\|b_{IJ}\|^p.
\]
The same monomials form a basis of \(L_0\) over \(L_0^p\).
If \(K_c\) is the completion of the Gauss-valued field \(F(Z)\),
they also form an orthonormal \(p\)-basis expansion in \(K_c\).
Thus \(K_c/L_0\) is a separable field extension, in the sense that it
is linearly disjoint from \(L_0^{1/p}\) over \(L_0\).
For every finite field extension \(L/L_0\), the integral closure of
\(B\) in \(L\) is a finite \(B\)-module. Given any \(L_0\)-basis
\(e_1,\ldots,e_d\) of \(L\), there is \(0\ne\delta\in B\) such that
every integral \(a\in L\) belongs to
\(\delta^{-1}\sum_i B e_i\).
\end{lemma}

\begin{proof}
The ring-theoretic inputs hold over any complete valued field.
The Tate algebra is Noetherian by Tate~\cite[Theorem~4.5, p.~262]{Tat71}
and factorial by Weierstrass preparation and factorization
(Bosch--G\"untzer--Remmert~\cite[\S5.2.1, Theorem~2, \S5.2.2, Theorem~1, pp.~200--202,
and \S5.2.6, Theorems~1--2, pp.~207--208]{BGR84},
with division as in Bosch~\hypertarget{use-10-72}{}\cite[\S2.2]{Bos14}).
In particular it is normal. To recall the reduction to the polynomial
case, divide a nonzero series by a largest coefficient. A triangular
substitution \(Z_i\mapsto Z_i+Z_m^{N_i}\) makes its reduction
distinguished in \(Z_m\), by choosing distinct weighted degrees on
the finite support. Preparation then gives a unit times a monic
polynomial over the smaller Tate algebra. Its monic factors have
norm one by multiplicativity and are distinguished. Division identifies
each quotient by such a factor with the polynomial quotient, so
irreducible factors over the smaller factorial ring remain prime.
Induction starts with \(F\).

For the field-theoretic role of a \(p\)-basis with norm control, see
Kiehl's Definition~1.1 and Satz~1.2 \hypertarget{use-10-263}{}\cite[pp.~89--91]{Kie69}
and, for its relation to continuous derivations, van der Put
\hypertarget{use-10-399}{}\cite[\S7]{vdP73}. Here \(F\) already has an orthonormal \(p\)-basis.
We must carry its norm identity to power series and then to the
completed Gauss field. Expand every coefficient
of a series in the unique form \(\sum_Iu^I a_I^p\), and group its
exponent as \(pJ+J_0\), \(0\leq(J_0)_l<p\). This gives the displayed
expansion. The resulting coefficient families are restricted: their
\(p\)-th-power norms are bounded by the original coefficient norms,
which tend to zero. Conversely every original coefficient is a finite
orthogonal \(p\)-basis sum. Its norm is the maximum of the constituent
\(p\)-th-power norms, proving both uniqueness and the exact norm formula.
The same grouping, after multiplying a fraction's numerator by the
\((p-1)\)-st power of its denominator, proves the field-basis assertion
for \(L_0\). It proves the orthogonal expansion first in \(F(Z)\).
For a Cauchy sequence there, each of its finitely many coefficient
sequences is Cauchy by the norm formula. Passing to the completion gives
the same expansion in \(K_c\). Thus the displayed \(p\)-basis of
\(L_0\) remains \(p\)-independent in \(K_c\), precisely the claimed
linear disjointness. Iteration gives the analogous statement for every
\(p^r\).

Finiteness of normalization for the Tate algebra is the Japanese
property in Bosch--G\"untzer--Remmert,
\cite[\S5.3.1, Theorem~3, p.~213]{BGR84}. In our finite \(p\)-basis
case we can keep track of the denominator in the prescribed field
basis. Repeat the denominator proof of Lemma~\ref{lem:pff-ts-polynomial-normalization} with \(B\)
in place of \(R\). In its separable part normality of \(B\) makes all
the integral trace coordinates lie in \(B\). In its inseparable part
use the just-proved finite direct sum
\(B=\sum_{I,J}u^IZ^J B^{p^r}\), now with all exponents
strictly below \(p^r\), with its unique coefficients.
The same full-rank matrix and an invertible minor give a common
denominator for all integral elements in any prescribed field basis.
The integral closure is consequently a submodule of a finite free
\(B\)-module after one denominator. Noetherianity makes it finite.
\end{proof}

\section{The completed field and its residue coordinates}
\label{sec:tatespan-fields}

We must control two fields, the completed compositum \(C\) and its
residue field. An \(m\)-tuple of Gauss variables \(w\) gives a
subfield \(\overline{F(w)}\subset C\). A finite orthonormal basis
over this subfield will identify the norm of a vector with the
maximum of its coordinates. It will also bound the degree of the
residue field. We first prove the needed stability result for
a completed rational Gauss field, then transfer its basis to \(C\).

\begin{lemma}[Stability of the completed Gauss field]
\leavevmode\label{lem:pff-ts-gauss-stability}\BookResult{Stability of the completed Gauss field}
Let \(F\) be spherically complete of characteristic \(p>0\), with
surjective norm \(\lvert F\rvert=\mathbb R_{\geq0}\), and with a finite
orthonormal \(p\)-basis. Let \(K_c\) be the completion of
\(F(Z_1,\ldots,Z_m)\) with the Gauss norm. Every finite valued field
extension \(L/K_c\) has a finite orthonormal \(K_c\)-basis. Equivalently,
there are \(e_1,\ldots,e_d\in L\), \(\lvert e_i\rvert=1\), such that
\[
 L=\bigoplus_i K_c e_i,
 \qquad \left|\sum_i a_i e_i\right|=\max_i|a_i|.
\]
The assertion includes inseparable extensions. In particular
\([L:K_c]=[\widetilde L:\widetilde F(\widetilde Z)]\).
\end{lemma}

\begin{proof}
This is the complete, full-value-group case of Gauss-field stability.
Grauert and Remmert treat the algebraically closed rank-one case
\cite[degree comparison, pp.~123--127]{GrauertRemmert66}.
Gruson extends the stability argument in \hypertarget{use-10-200}{}\cite[pp.~64--67]{Gru68}.
Bosch--G\"untzer--Remmert give the stability theorem for the fraction
field of the Tate algebra and the rational Gauss-field comparison
\cite[\S5.3.2, Theorem~1 and Proposition~3, pp.~213--214]{BGR84}.
Kuhlmann's generalized stability theorem applies to valued function
fields without transcendence defect over a defectless base
\hypertarget{use-10-298}{}\cite[Theorem~1 and historical discussion, pp.~2--3]{p75-Kuhlmann}.
We give the dimension argument for the complete field itself,
retaining the estimate that also explains the role of the common
denominator.

Write \(\kappa=\widetilde F\). Reducing the orthonormal \(p\)-basis
shows that \(\kappa\) is finite over \(\kappa^p\). The residue field
of \(K_c\) is \(\kappa(\widetilde Z)\): normalize numerator and
denominator of a rational function and reduce; completion changes neither
the value group nor the residue field.

First suppose \(L/K_c\) is separable, of degree \(n\). Its residue
degree \(f\) is finite and at most \(n\). Indeed, lifts of a
residue-independent family are linearly independent over \(K_c\): scale
a putative relation so its largest coefficient has norm one and reduce.
Norm surjectivity supplies that scaling.

Choose a primitive element and approximate its separable minimal polynomial
by a monic polynomial over \(F(Z)\), keeping the degree \(n\).
There is a root in \(L\) as close to the primitive element as desired.
Here is the analytic justification: at the original simple root the
derivative has some norm \(a>0\); on a sufficiently small ball all
higher Taylor coefficients are bounded by \(B\), and the derivative
retains norm \(a\). Make the new residual small enough that its first
Newton displacement \(r\) satisfies \(Br<a\). Subsequent displacements
satisfy \(r_{i+1}\leq(B/a)r_i^2\), stay in that ball, and converge
to a root. Coordinate maps in a fixed basis of this finite-dimensional
extension are continuous by equivalence of norms over a complete
field \hypertarget{use-10-114}{}\cite[Theorem~5.5, p.~9]{p75-Conrad}. For a sufficiently
close root the determinant of its power
basis, in the original power basis, stays nonzero. It therefore still
generates \(L\). Clearing polynomial denominators and multiplying this
root by the common denominator gives a generator \(t\) whose monic
minimal polynomial \(G\) belongs to \(F[Z][T]\) and has degree \(n\)
in \(T\). Let \(c\) bound the total \(Z\)-degrees of its coefficients.

For \(D\geq0\), the space
\[
 V_D=\operatorname{span}_F\{Z^I t^a:|I|\leq D,\ 0\leq a<n\}
\]
has dimension \(n\binom{D+m}{m}\). It has an orthonormal \(F\)-basis.
One precise way to obtain this familiar spherical-completeness consequence
uses the norm-one retraction onto a spherically complete subfield
(Theorem~\ref{thm:pff-next-norm-one-retraction}, the valued-field
Hahn--Banach extension of Ingleton \hypertarget{use-10-241}{}\cite{Ingleton52}): for a unit vector \(v\)
in the ambient field, \(x\mapsto\pi(x/v)\) is a norm-one functional
with value one on \(v\). Its kernel splits off \(Fv\) orthogonally.
Repeat on the finite-dimensional kernel, normalizing each selected vector
using the surjective norm. The residues of the resulting unit vectors are
linearly independent over \(\kappa\).

For \(a\in V_D\), multiplication by \(a\) in the power basis of
\(t\) has polynomial matrix entries of degree at most \(D+nc\).
Consequently its characteristic polynomial has coefficients \(H_i\)
with \(\deg H_i\leq(n-i)(D+nc)\). If \(|a|=1\), all these
coefficients have norm at most one: every conjugate of \(a\) has norm
one, since a complete field's absolute value has a unique extension to
each algebraic extension (Conrad,
\cite[Lemma~6.1 and Theorem~6.4, pp.~10--11]{p75-Conrad}).
The Gauss identity then bounds every polynomial
coefficient of each \(H_i\) by one. Reducing gives an integral equation
for \(\bar a\) with the same degree bounds.

Apply Lemma~\ref{lem:pff-ts-polynomial-normalization} to the fixed finite extension
\(\widetilde L/\kappa(\widetilde Z)\), choosing a basis of size \(f\).
There are a nonzero polynomial \(\Delta\) and a constant \(C\),
independent of \(D\), such that all the residues of the orthonormal
basis of \(V_D\), after multiplication by \(\Delta\), lie in the
\(\kappa\)-span of
\(\widetilde Z^I b_l\), \(|I|\leq D+C\), \(1\leq l\leq f\).
Their independence yields
\[
 n\binom{D+m}{m}\leq f\binom{D+C+m}{m}.
\]
For \(m=0\) this gives \(n\leq f\) immediately; otherwise divide
by the first binomial coefficient and let \(D\) tend to infinity.
The ratio on the right tends to one. Thus \(f=n\). Lifts of any
residue basis are now an orthonormal \(K_c\)-basis of \(L\), since
they are independent and their number equals its dimension.

For a general finite extension choose its maximal separable subextension
\(M\) and \(q=p^r\) with \(L^q\subset M\). Work in an algebraic
closure with its uniquely extended norm. The field \(F^{1/q}\) is
spherically complete, norm-surjective and has the finite orthonormal
\(p\)-basis \(u^{1/q}\): raising to the \(q\)-th power transports
balls and the basis norm identities. The field \(K_c^{1/q}\) is the
completed Gauss field over \(F^{1/q}\) in variables \(Z^{1/q}\).
The extension \(M^{1/q}/K_c^{1/q}\) is finite separable, so has an
orthonormal basis by the preceding case. The finite extension
\(K_c^{1/q}/K_c\) has the explicit orthonormal basis
\(u^{I/q}Z^{J/q}\), \(0\leq I_i,J_l<q\), by Lemma~\ref{lem:pff-ts-tate-normalization}.
Products of these two bases form an orthonormal \(K_c\)-basis of
\(M^{1/q}\).

Every linear subspace of a finite coordinate maximum-norm space has an
orthonormal basis: choose a nonzero vector, divide by a coordinate of
largest norm, and use that coordinate as a pivot to eliminate it from
the remaining space. This elimination is norm nonincreasing. Iterating
over the finite coordinate list gives the claimed basis and norm equality.
Apply it to \(L\subset M^{1/q}\). Reducing that basis shows that its
residues span and are independent, proving the last degree equality too.
\end{proof}

\paragraph{Passing from a dense field model to the given Gauss tuple.}
We state the transfer separately because it is also used with other
coefficient fields. Let \(E\) be complete, \(F\subseteq E\) closed,
and \(L\) a field, all of characteristic \(p\). Suppose
\(x:L\hookrightarrow E\), a subfield \(k_*\subseteq L\), its
finite \(p\)-basis \((s^0,s')\), a finite \(p\)-basis \((t,y)\)
of \(L\) with \(m\) entries in \(y\), and \(\alpha:k_*\hookrightarrow F\)
satisfy the approximation hypotheses of
Section~\ref{sec:tatespan-setting} with \(x,L,E\) in place of
\(\eta,K,P\). Thus \(L/k_*\) is finitely generated, \(s^0\) occurs
in \(t\), \(x(t)\subset F\), and \(\alpha\) takes integral values,
agrees with \(x\) on \(s^0\) and approximates \(x\) on all of
\(k_*\) with one error bound \(\rho_0<1\). Put \(C=\overline{F(x(L))}\).

\begin{lemma}[Gauss coordinates on the completed compositum]
\leavevmode\label{lem:pff-ts-dense-gauss-basis}\BookResult{Gauss coordinates on the completed compositum}
Suppose additionally that \(F\)
is spherically complete, has surjective norm, and has a finite
orthonormal \(p\)-basis. For every \(m\)-tuple \(w\in C^m\) which
is a Gauss tuple over \(F\), put \(K_c=\overline{F(w)}\subset E\).
There are finitely many \(e_i\in C\) of norm one which form an
orthonormal \(K_c\)-basis of \(C\). Also
\(\widetilde C/\widetilde F(\widetilde w)\) is a finite field extension.
\end{lemma}

\begin{proof}
Proposition~\ref{PFF-RING-PBASIS} gives a finitely generated
\(k_*\)-subalgebra of \(L\), of fraction field \(L\), containing
\(t,y\) as a ring \(p\)-basis. The bounded approximation on \(k_*\)
and the condition \(x(t_i)\in F\) now allow us to apply
Theorem~\ref{PFF-SEPARABLE-APPROX} in the form of
Corollary~\ref{PFF-DENSE-MODEL}. Its finitely many separable
approximants belong to the closed ring generated by \(F\) and \(x(L)\).
Together with \(F(x(y))\) they generate a finite separable extension
\(F_1/F(x(y))\) whose closure contains \(x(L)\).
Thus \(F_1\subset C=\overline{F_1}\) and
\(\operatorname{trdeg}_F F_1\leq m\). The rest of the proof uses
only this finitely generated dense field and its transcendence-degree
bound. It applies as well when the dense field is given directly.

Choose \(w'_l\in F_1\) with \(|w'_l-w_l|\leq\theta<1\), for one
fixed \(\theta\); for \(m=0\) there is no approximation to make.

For an integral polynomial and two unit tuples at distance at most
\(\theta\), telescoping each monomial bounds the change in its value
by \(\theta\) times its largest coefficient norm. Thus \(w'\) is
also Gauss over \(F\). It is algebraically independent, so the finitely
generated field \(F_1\) is finite over \(F(w')\). Its completion
\(C\) is finite over \(K_c'=\overline{F(w')}\): take a finite field
spanning list before completion; its span over the complete base is
closed and contains the dense field. For completeness, finite-dimensional
subspaces of a normed extension of a complete field are closed. Induction
on dimension proves this: if a new vector is outside a closed previous
span, its distance to that span is positive, which bounds its coefficient
in a convergent sequence and makes that coefficient Cauchy; then subtract
and use the induction hypothesis. Lemma~\ref{lem:pff-ts-gauss-stability} supplies an orthonormal basis
\(e_i\) of \(C/K_c'\).

The substitution \(w'\mapsto w\) is an isometry on rational functions
and satisfies
\[
 |\sigma(a)-a|\leq\theta|a|\qquad(a\in F(w')).
\]
For polynomials this was just proved; for quotients subtract the two
fractions and use equality of their denominator norms. It extends to
an isometric field isomorphism \(\sigma:K_c'\to K_c\) with the same
inequality. For any coefficients \(a_i\in K_c'\), the change from
\(\sum_i a_ie_i\) to \(\sum_i\sigma(a_i)e_i\) has norm at most
\(\theta\max_i|a_i|\). The old sum has norm \(\max_i|a_i|\);
therefore the new sum has that norm too. The \(e_i\) are orthonormal
over \(K_c\). Every element of \(C\) is approximated by their
\(K_c\)-span with relative error at most \(\theta\). Repeat this
approximation on the error. The coefficients converge geometrically in
\(K_c\), giving an exact expression. Finally, reduction of this basis
identifies the residue degree with its finite size.
\end{proof}

\paragraph{Why the tuple must be Gauss.}

Take a perfect spherical norm-surjective field \(F\) of characteristic
\(p\), let \(E\) be the completed Gauss field \(F(Z)\), and use
\(L=\mathbb F_p(Z)\), \(k_*=\mathbb F_p\), \(t\) empty,
\(y=(Z)\), with the evident identical constant maps and \(\rho_0=0\).
This gives the stated approximation data with \(m=1\), and its compositum
completion is \(E\). Replacing its Gauss tuple by \((0)\) would ask
that the transcendental extension \(E/F\) be finite.

In the fibre the residue coefficients lie in \(\kappa=\widetilde P\).
At the point they must come from \(k_0=\widetilde F\). The following
form of Noether normalization chooses parameters in the algebra of the
original flag over \(k_0\), while keeping the full polynomial fibre
finite over their extension to \(\kappa\).

\begin{lemma}[Normalization of the residue algebra]
\leavevmode\label{lem:pff-ts-reduction-normalization}\BookResult{Normalization of the residue algebra}
Let \(k_0\subset\kappa\) be fields of characteristic \(p>0\), with
\(k_0\) finite over \(k_0^p\) and \(\kappa\) algebraically closed.
Let \(R\subset\kappa[Z_1,\ldots,Z_m]\) be a \(k_0\)-subalgebra,
and let \(x_1,\ldots,x_M\in R\). Assume:
\begin{enumerate}
\item \(\kappa[Z]\) is finite over \(\kappa[x]\);
\item \(\operatorname{trdeg}_{k_0}\operatorname{Frac}R\leq m\);
\item for every algebraically independent \(m\)-tuple
\(w\in k_0[x]^m\), the degree
\([\operatorname{Frac}R:k_0(w)]\) is finite.
\end{enumerate}
There are \(w_1,\ldots,w_m\in k_0[x]\) and finitely many \(b_i\in R\)
such that the \(w_l\) are algebraically independent over \(\kappa\),
\(\kappa[Z]\) is finite over \(\kappa[w]\), and
\(R=\sum_i k_0[w]b_i\).
\end{lemma}

\begin{proof}
The finitely generated domain \(k_0[x]\) has transcendence degree exactly
\(m\). The upper bound follows from its inclusion in \(R\); the lower
bound follows from the finite extension \(\kappa[x]\subset\kappa[Z]\).
Apply Noether normalization in the arbitrary-field form of Nagata
\hypertarget{use-10-368}{}\cite[\S14, Theorem~14.4, pp.~45--46]{Nag62}; see also Eisenbud
\hypertarget{use-10-167}{}\cite[Theorem~13.3]{Eisenbud95}. The scalar inverted
in his domain version is already a unit in the field \(k_0\).
It gives \(w_1,\ldots,w_m\in k_0[x]\)
such that \(k_0[x]\) is finite over \(k_0[w]\). This form works over
finite fields too. One direct proof repeatedly takes a nonzero polynomial
relation among the current generators and replaces all but the last by
\(x_i-x_M^{N_i}\), with sufficiently separated large positive integers
\(N_i\). In the relation the highest power of \(x_M\) then has a
nonzero scalar coefficient. After division by it the last generator is
integral over the new shorter list. Repeating leaves an algebraically
independent list, of length its transcendence degree. Integrality at
each finite step gives the stated module finiteness.

After adjoining \(\kappa\), both \(\kappa[x]\) and \(\kappa[Z]\)
are finite over \(\kappa[w]\). Since \(\kappa[Z]\) has
dimension \(m\), the \(m\) elements \(w_l\) are algebraically
independent over \(\kappa\). Indeed, an integral extension preserves
dimension; a nonzero prime relation in a polynomial ring on \(m\)
generators would lower the dimension. The third hypothesis now says that
\(L=\operatorname{Frac}R\) is finite over \(k_0(w)\).

We check integrality over \(k_0[w]\), which does not follow merely by
ignoring the change of constant field. Let \(k_a\) be the algebraic
closure of \(k_0\) inside \(\kappa\); it is algebraically closed.
For \(r\in R\), the field \(k_a(w,r)\) is algebraic over \(k_a(w)\),
and \(w\) is algebraically independent over \(\kappa\). Lemma~\ref{lem:pff-o-disjoint} on linear disjointness with an independent
transcendence basis (see Bourbaki \hypertarget{use-10-84}{}\cite[Ch.~V, \S17]{BouAlg}),
applied over the algebraically closed field \(k_a\), shows that the minimal polynomial
of \(r\) over \(k_a(w)\) stays irreducible over \(\kappa(w)\).
The first field has no new algebraic constants over
the algebraically closed base, and the second constant field extension is
separable. Since \(r\in\kappa[Z]\), it is integral over \(\kappa[w]\).
Normality of this polynomial ring puts the coefficients of that minimal
polynomial in \(\kappa[w]\). Their intersection with \(k_a(w)\)
is \(k_a[w]\). To verify the intersection, write a purported rational
element with numerator and denominator in \(k_a[w]\); compare coefficients
after multiplying its polynomial expression over \(\kappa\) by the
denominator, or apply a \(k_a\)-linear projection \(\kappa\to k_a\)
fixing \(1\). Thus \(r\) is integral over \(k_a[w]\), and hence over
\(k_0[w]\), since the former ring is itself integral over the latter.

By Lemma~\ref{lem:pff-ts-polynomial-normalization} the integral closure of \(k_0[w]\) in the finite field extension
\(L\) is finite, as in Bourbaki's finite normalization theorem
\cite[Ch.~V, \S3, no.~2, Theorem~2]{BouAC}. The ring \(R\), which contains \(k_0[w]\), is a
submodule of this finite module. Since \(k_0[w]\) is noetherian, it
has a finite generating family belonging to \(R\). This is the required
\(b_i\). All three conclusions, with the same \(w\), follow.
\end{proof}

\paragraph{The finite residue-degree hypothesis.}

Let \(k_0=\mathbb F_p\), \(\kappa=\overline{\mathbb F_p}\),
\(m=1\), \(R=\kappa[Z]\), and \(x_1=Z\). The first two
hypotheses of Lemma~\ref{lem:pff-ts-reduction-normalization} hold. The third fails, since
\(\kappa(Z)/\mathbb F_p(Z)\) has infinite degree. There cannot be
a finite spanning family for \(R\) over \(\mathbb F_p[w]\), for
any polynomial \(w\in\mathbb F_p[Z]\): localizing such a family
would bound all the finite constant-extension degrees
\([\mathbb F_{p^r}(Z):\mathbb F_p(Z)]=r\).

\section{Minimal polynomials over the two Gauss fields}
\label{sec:tatespan-coefficients}

Set \(B=F\langle w\rangle\) and \(K_c=\overline{F(w)}\).
To use the norm bound for a submodule of \(B^d\), we must know
that the coordinates of the elements under consideration are
fractions of Tate series. Integrality over \(B\) will provide the
needed control. On the fibre we can lift equations directly, but
there the coefficient field is \(P\). The first lemma extracts a
minimal polynomial from a bounded module presentation. The second
descends its coefficients from \(P\) to \(F\).

\begin{lemma}[Minimal-polynomial coefficients from bounded generators]
\leavevmode\label{lem:pff-ts-minpoly-bounded-algebra}\BookResult{Minimal-polynomial coefficients from bounded generators}
Let \(H\) be a complete valued field, \(F\subset H\) a closed
norm-surjective subfield, \(w\in H^m\) a Gauss tuple over \(F\),
and \(K_c=\overline{F(w)}\). Let \(A\subset H\) be a subring
containing \(B=F\langle w\rangle\). Suppose there are fixed
\(b_1,\ldots,b_s\in A\), \(|b_i|\leq1\), such that every \(y\in A\)
has a representation \(y=\sum_i f_i b_i\), with \(f_i\in B\) and
\(\|f_i\|\leq|y|\). For every \(y\in A\) with \(|y|\leq1\),
every coefficient of its monic minimal polynomial over \(K_c\)
belongs to \(B\) and has Gauss norm at most one.
\end{lemma}

\begin{proof}
Put \(L_0=\operatorname{Frac}B\). The finite \(B\)-module \(A\)
is a domain, and \(L=L_0A\) is a finite-dimensional domain over \(L_0\),
therefore a field. Choose an \(L_0\)-basis \(e_1,\ldots,e_d\) from
the given generating family \(b_i\), and write
\(b_i=\sum_j c_{ji}e_j\), \(c_{ji}\in L_0\). Let
\(C=\max_{i,j}|c_{ji}|\). Every element \(a\in A\) has an expression
\(\sum_i f_i b_i\) with \(\|f_i\|\leq|a|\). Its unique
\(L_0\)-coordinates \(a_j\) consequently satisfy
\begin{equation}\label{eq:pff-ts-coord}
 |a_j|\leq C|a|.
\tag{7.1}
\end{equation}

These \(e_j\) remain independent over \(K_c\). Suppose
\(\sum_j\alpha_j e_j=0\), and approximate \(\alpha_j\in K_c\)
by \(a_{j,n}\in F(w)\). Choose a common nonzero polynomial denominator
\(d_n\) for this finite list, and multiply it by a scalar in \(F\)
so that \(|d_n|=1\). Then
\(v_n=\sum_j d_na_{j,n}e_j\in A\) and \(|v_n|\to0\).
Its coordinates are \(d_na_{j,n}\), so \eqref{eq:pff-ts-coord} implies
\(|a_{j,n}|\leq C|v_n|\to0\). Hence all \(\alpha_j=0\).
Thus \(L\) and \(K_c\) are linearly disjoint over \(L_0\), in their
given embedding in \(H\). Minimal polynomials of elements of \(A\)
over these two fields are identical.

Write \(B^\circ=\{f\in B:\|f\|\leq1\}\) and
\(A^\circ=\{a\in A:|a|\leq1\}\). The norm bound in the hypothesis
gives \(A^\circ=\sum_i B^\circ b_i\). It is a ring containing one,
so the determinant argument for integrality (Atiyah--Macdonald,
\cite[Proposition~5.1]{AM69}) applied to multiplication by any \(y\in A^\circ\)
gives a monic polynomial over \(B^\circ\) annihilating \(y\).
This argument only uses a finite generating list: write the action on that
list as a matrix and apply its characteristic polynomial, which annihilates
the faithful module \(A^\circ\).

The coefficients of the monic minimal polynomial over \(L_0\) are
integral over \(B^\circ\), since it is a monic factor of the polynomial
just obtained. For example, in a splitting field its roots are integral,
so their elementary symmetric polynomials are integral. They lie in
\(L_0\). Normality of the Tate algebra, proved in Lemma~\ref{lem:pff-ts-tate-normalization} over every complete
coefficient field, puts them in \(B\). Their norms are at most one:
each satisfies a monic equation with coefficients of norm at most one,
and a root of norm greater than one would give a unique largest term.
The identical minimal polynomial over \(K_c\) therefore has exactly
the asserted coefficients.
\end{proof}

\paragraph{Why the norm bound on the generators is needed.}

Take a complete norm-surjective field \(F\) of odd prime characteristic,
choose \(0<|t|<1\), and let \(Z\) be Gauss over \(F\).
In the completed Gauss field the simple-root Hensel argument gives
\(s^2=1-t/Z\), with \(|s-1|<1\). Put \(a=Zs\). Then
\(a^2=Z(Z-t)\), so \(A=F\langle Z\rangle[a]\) is a finite
module over the Tate algebra. However \(a\) does not belong to that
Tate algebra: its order at the prime \(Z\) would have to satisfy
\(2\operatorname{ord}_Z(a)=1\). The minimal polynomial over the
completed Gauss field is \(T-a\); its constant coefficient is therefore
not a Tate series. Thus ordinary module finiteness alone would leave an uncontrolled
coefficient even in a linear minimal polynomial. The large-field
construction of Theorem~\ref{PFF-ISO} and its preceding setup
provide examples of the indicated coefficient fields.

\begin{lemma}[Descent of minimal-polynomial coefficients]
\leavevmode\label{lem:pff-ts-minpoly-descent}\BookResult{Descent of minimal-polynomial coefficients}
Let \(H\) be a complete valued field of characteristic \(p>0\).
Let \(F\subset P\subset H\) be valued subfields. Assume that \(P\)
is algebraically closed, spherically complete and norm-surjective;
that \(F\) is spherically complete; and that
\[
 |F|_{\mathrm{card}}<|\widetilde P|_{\mathrm{card}},
 \qquad\aleph_0<|\widetilde P|_{\mathrm{card}}.
\]
For any Gauss tuple \(w\in H^m\) over \(P\), put
\(K_c=\overline{F(w)}\) and \(P_c=\overline{P(w)}\).
Let \(y\in H\) be algebraic over \(K_c\). If every coefficient
of its monic minimal polynomial over \(P_c\) belongs to
\(P\langle w\rangle\) with Gauss norm at most one, then every
coefficient of its monic minimal polynomial over \(K_c\) belongs to
\(F\langle w\rangle\) with Gauss norm at most one.
\end{lemma}

\begin{proof}
Let \(\Gamma\) be the group of isometric automorphisms of \(P\) fixing
\(F\). The isometry-extension theorem for a field small relative to
the residue field, Theorem~\ref{PFF-ISO}, applies to every field
obtained from \(F\) by adjoining one element. Indeed, its cardinality is at most \(\max(|F|,\aleph_0)\), strictly
smaller than \(|\widetilde P|\). In Theorem~\ref{PFF-ISO} this
inequality lets one pair complementary residue transcendence bases,
then extend an isometry by the maximal-extension argument of
Kaplansky \hypertarget{use-10-254}{}\cite[Theorem~5]{Kap42} and Poonen \hypertarget{use-10-395}{}\cite[Theorem~2]{Poo93}.
We first determine how closely purely inseparable constants approximate
the elements of \(P\) fixed by \(\Gamma\). We then use this information
on the coefficients of factors over the larger Gauss field.

\emph{Fixed constants can be approximated by purely inseparable constants.}
If \(a\in P\) is fixed by \(\Gamma\), then for every \(\epsilon>0\)
there is \(t\in F^{\mathrm{perf}}\subset P\) with \(|a-t|<\epsilon\).
To see this, first fix \(r>0\). If no element algebraic over \(F\)
were within \(r\) of \(a\), choose \(0\ne\delta\in P\) with
\(|\delta|<r\). Both \(a\) and \(a+\delta\) are transcendental
over \(F\). For every polynomial over \(F\), factor it over \(P\).
Each root is algebraic over \(F\) and has distance at least \(r\)
from \(a\), so replacing \(a\) by \(a+\delta\) does not change any
factor norm. Thus this translation defines an isometric \(F\)-embedding
\(F(a)\to P\). Its extension to \(P\) contradicts invariance of
\(a\). There is therefore an algebraic \(\alpha\) arbitrarily close
to \(a\). Every conjugate \(\alpha'\) over \(F\) is the image of
\(\alpha\) under an isometric embedding of \(F(\alpha)\): \(F\)
is complete, so its absolute value has a unique extension to a finite
algebraic extension (Conrad \cite[Lemma~6.1 and Theorem~6.4,
pp.~10--11]{p75-Conrad}). For a trivial absolute value take its
trivial extension and apply uniqueness. Extend that
embedding to \(\Gamma\). Since it fixes \(a\),
\(|\alpha-\alpha'|\leq|\alpha-a|\).

The remaining step is the equal-characteristic approximation
by the perfect closure in Ax's conjugate-distance argument
\hypertarget{use-10-43}{}\cite[Lemmas~5--6, pp.~423--424]{Ax70}. We need an approximation
within every radius strictly larger than the conjugate radius.
We give the iteration because it records precisely the strict
inequality used below.
Let a monic polynomial \(f\in F[T]\), of positive degree \(n\),
have all its roots within radius \(r\) of \(\alpha\). Write
\(n=p^s h\), with \(p\nmid h\), and \(q=p^s\). For a polynomial \(f\), its Hasse derivative \(D^j f(T)\) is
the coefficient of \(U^j\) in \(f(T+U)\). This higher-derivative
calculus was developed by Hasse after a communication of F.~K.~Schmidt
\hypertarget{use-10-430}{}\cite[\S2, pp.~217--219]{HS37}; see also Schmidt's
\emph{Zusatz bei der Korrektur} \hypertarget{use-10-429}{}\cite[S\"atze~1--3, p.~226]{Schmidt37}.
Thus \(D^{n-q} f\) has degree \(q\) and nonzero leading coefficient
\(\binom n q=h\) in characteristic \(p\). After normalization it
is monic. All its roots are still within \(r\) of \(\alpha\).
Indeed, after translating by \(\alpha\), the coefficient in degree
\(i\) of \(f\) has norm at most \(r^{n-i}\). The derivative
coefficients have the corresponding bounds \(r^{q-i}\), since integer
coefficients have norm at most one and the leading binomial coefficient
has norm one. At distance greater than \(r\), its leading term strictly
dominates every other term, so it cannot vanish.

Call this degree-\(q\) polynomial \(g\). Starting with any
\(t\in F^{\mathrm{perf}}\), choose the unique \(q\)-th root
\(c\in F^{\mathrm{perf}}\) of \((-1)^q g(t)\), and replace
\(t\) by \(t+c\). If \(u=|\alpha-t|\geq r\), expansion of the
product over the roots gives
\begin{equation}\label{eq:pff-ts-cluster}
 |\alpha-(t+c)|^q\leq r u^{q-1}.
\tag{8.1}
\end{equation}
In detail, put \(\beta=\alpha-t\) and
\(\delta_i=\alpha-\alpha_i\), where \(\alpha_i\) are the roots
of \(g\), with multiplicity. Then
\(c^q=\prod_i(\beta-\delta_i)\), and the difference from
\(\beta^q\) is bounded by \(ru^{q-1}\), by the ultrametric inequality
and \(|\delta_i|\leq r\leq u\). Characteristic \(p\) turns this
difference into \((\beta-c)^q\).
For any \(r'>r\), as long as \(u>r'\), \eqref{eq:pff-ts-cluster} decreases \(u^q\)
by at least the fixed factor \(r/r'<1\). Starting at \(t=0\), a finite
number of such steps therefore yields \(|\alpha-t|\leq r'\).
Choosing \(\alpha\) close enough to \(a\) and \(r'<\epsilon\)
proves the fixed-constant approximation assertion. It includes a zero
cluster radius and \(q=1\).

\emph{Algebraic elements in the completed perfection.}
For any complete valued field \(K\), an element \(z\) algebraic over
\(K\) and approximable arbitrarily closely by \(K^{\mathrm{perf}}\)
is purely inseparable over \(K\). Choose \(r\) such that
\(d=z^{p^r}\) is separable over \(K\). It has the same approximation
property. Choose a purely inseparable \(b\) closer to \(d\) than
the distance to every distinct conjugate of \(d\). Krasner's lemma \hypertarget{use-10-288}{}\cite{Kra46}, in the conjugate-distance form
of Engler--Prestel \hypertarget{use-10-173}{}\cite[Theorem~4.1.7, pp.~91--92]{EP05}, gives \(d\in K(b)\): in a normal closure, any
\(K(b)\)-automorphism carries \(d\) to a conjugate at distance at most
\(|d-b|\), hence fixes it; separability then puts it in the fixed field.
Absolute values are preserved because the finite base extension is complete.
As \(K(b)/K\) is purely inseparable while \(d\) is separable,
\(d\in K\). With a trivial norm, a sufficiently close algebraic
approximation is already equal, giving the same conclusion.

Every \(\gamma\in\Gamma\) acts coefficientwise on \(P(w)\),
isometrically by the Gauss property, and hence on \(P_c\). It fixes
\(K_c\). Let \(f\) be the monic minimal polynomial of \(y\) over
\(K_c\), and \(g\) its monic minimal polynomial over \(P_c\).
The orbit of \(g\) consists of finitely many monic irreducible factors
of \(f\). By hypothesis and isometry, every such orbit factor has
coefficients in \(P\langle w\rangle^\circ\). Let \(M\) be their
product, with each orbit factor included once. It is fixed by \(\Gamma\),
divides \(f\), and vanishes at \(y\).

Each coefficient of \(M\) has a unique restricted-series expression
over \(P\), and invariance fixes each of its coefficients in \(P\):
the Gauss embedding of restricted series is injective. The fixed-constant
approximation, applied to a finite truncation, consequently approximates
each coefficient of \(M\) by elements of \(K_c^{\mathrm{perf}}\).
These coefficients are algebraic over \(K_c\), since a monic factor
of a polynomial over a field has algebraic coefficients. The preceding
paragraph makes them purely inseparable over \(K_c\). There is one
common \(q=p^r\) whose powers of all the finitely many coefficients
belong to \(K_c\). Thus \(M^q\in K_c[T]\), and \(f\mid M^q\)
because \(y\) is a root. Every irreducible factor of \(f\) over
\(P_c\) is therefore in the orbit. Factoring \(f\) with its actual
multiplicities shows that all its coefficients belong to
\(P\langle w\rangle^\circ\).

We have descended the coefficients to the smaller field \(K_c\).
To descend their restricted-series expansions as well, it remains to show
\begin{equation}\label{eq:pff-ts-intersect}
 P\langle w\rangle^\circ\cap K_c=F\langle w\rangle^\circ.
\tag{8.2}
\end{equation}
Since \(F\) is spherically complete,
Theorem~\ref{thm:pff-next-norm-one-retraction} gives a norm-one
\(F\)-linear retraction \(\pi:P\to F\). Apply \(\pi\) coefficientwise
to a restricted series \(h\) over \(P\). Then \(\pi h\) is
restricted and has no larger norm. If \(h(w)=z\in K_c\), approximate
\(z\) by \(U(w)/V(w)\), with \(U,V\in F[Z]\), \(V\ne0\).
An error at most \(\epsilon\) means
\(\|Vh-U\|\leq\epsilon\|V\|\). Coefficientwise linearity and the
fact that \(V\) has coefficients in \(F\) imply
\(\|V\pi h-U\|\leq\epsilon\|V\|\). Evaluating and dividing gives
the same error for \((\pi h)(w)\). Letting \(\epsilon\) tend to zero
gives \((\pi h)(w)=h(w)\), and injectivity makes their coefficients
equal. This proves \eqref{eq:pff-ts-intersect}, with its norm bound. Apply it to every
coefficient of \(f\), completing the descent.
\end{proof}

\section{From strict residual improvement to exact spanning}
\label{sec:tatespan-exact}

The normalized equations have been chosen on the residue ring.
Lifting them gives a representation with error strictly less than
one separately for each integral element. To iterate we need a
single factor less than one for all the errors in a fixed module.
For instance, \(r_n=\tfrac12+\tfrac1{n+2}\) decreases strictly
but has positive limit. Tate's lifting principle for a
topologically finitely generated algebra begins with finiteness
of its reduction \cite[Propositions~3.1 and~4.2,
pp.~259--261]{Tat71}. Here the algebra at the point is initially
specified only as a closed generated ring. We produce the required
module of coordinates for each element to be represented, keeping
the prescribed residue generators throughout.

\begin{lemma}[Exact spanning by the prescribed residue generators]
\leavevmode\label{lem:pff-ts-finite-reduction-span}\BookResult{Exact spanning by the prescribed residue generators}
Let \(E\) be a complete valued field of characteristic \(p>0\),
\(F\subset E\) a closed norm-surjective subfield with a finite
orthonormal \(p\)-basis, \(w\in E^m\) a Gauss tuple over \(F\),
and \(K_c=\overline{F(w)}\). Let \(A\subset E\) be a closed subring
containing \(F\) and every \(w_l\). Suppose:
\begin{enumerate}
\item fixed \(e_1,\ldots,e_d\in A\), \(|e_i|\leq1\), are orthonormal
over \(K_c\), and \(A\subset\sum_i K_c e_i\);
\item fixed \(b_1,\ldots,b_s\in A\) satisfy \(|b_i|\leq1\);
\item for every \(y\in A\), all coefficients of its minimal polynomial
over \(K_c\) belong to \(F\langle w\rangle\), with no common norm
bound required in this hypothesis;
\item for every \(y\in A\), \(|y|\leq1\), there exist
\(f_i\in F\langle w\rangle\), \(\|f_i\|\leq1\), with
\(\left|y-\sum_i f_i b_i\right|<1\).
\end{enumerate}
Then every \(y\in A\) has an exact representation
\[
 y=\sum_i f_i b_i,\qquad f_i\in F\langle w\rangle,
 \qquad\|f_i\|\leq|y|.
\]
In particular the last hypothesis has no prescribed uniform contraction
factor; the conclusion retains the original generators \(b_i\).
\end{lemma}

\begin{proof}
Put \(B=F\langle w\rangle\) and \(L_0=\operatorname{Frac}B\).
Closedness of \(A\) makes it contain \(B\). For \(a\in A\), every power of \(a\) lies in the same
finite-dimensional \(K_c\)-span of the \(e_i\), since \(A\) is a ring.
Thus \(a\) is algebraic over \(K_c\). Its specified minimal polynomial is monic
over \(B\), so \(a\) is integral over \(B\). In particular
\(L=L_0A=\operatorname{Frac}A\) is an algebraic extension of \(L_0\).
Here \(L_0A\) is already a field: the inverse of any nonzero algebraic
element is a polynomial in that element with coefficients in \(L_0\).
Every element of \(L\), after multiplication by a nonzero \(c\in B\),
therefore belongs to \(A\).

We prove that \(L\) and \(K_c\) are linearly disjoint over \(L_0\).
It suffices to do so for a finite subextension \(E/L_0\) of \(L\).
Let \(E_s\) be its maximal separable subextension, and choose a primitive
element \(\alpha\) of \(E_s/L_0\). For some \(0\ne c\in B\),
\(c\alpha\in A\). Its minimal polynomial over \(K_c\) has coefficients
in \(B\subset L_0\). An irreducible polynomial over \(K_c\) remains
irreducible when regarded over the smaller field \(L_0\); it is thus
also the minimal polynomial over \(L_0\). The degree of \(\alpha\)
is preserved, proving linear disjointness for \(E_s\).

The extension \(K_c/L_0\) is separable by Lemma~\ref{lem:pff-ts-tate-normalization}. This also supplies the
needed purely inseparable part without assuming perfection. Explicitly,
the \(p\)-basis \((u,w)\) of \(L_0\) is a \(p\)-basis of \(K_c\).
Finite separable extensions preserve an absolute \(p\)-basis, so it is
a \(p\)-basis both of \(E_s\) and of \(K_cE_s\). This elementary
field fact follows by tensoring the basis expansion with a separable
extension. Indeed, adjoining a purely inseparable element preserves
the degree of a finite separable extension. In the reverse tower,
the least \(p\)-power of that element lying in the separable extension
already lies in the base, as it is both separable and purely inseparable
there. Thus the purely inseparable degree is unchanged. Applying this
successively to the \(p\)-th roots of the basis entries gives the
claim, since Frobenius preserves finite extension degrees. Iterating
shows that the \(p^r\)-box monomials remain independent for every \(r\).
Choose \(q=p^r\) with \(E^q\subset E_s\). The \(q\)-root monomial
basis of \(E_s^{1/q}/E_s\) remains independent over \(K_cE_s\).
Its subextension \(E\) is therefore linearly disjoint from \(K_cE_s\),
and the already established separable disjointness proves the assertion
for \(E\). This proves it for \(L\).

The \(e_i\) are independent over \(L_0\), and every \(a\in A\)
has its \(K_c\)-coordinates in \(L_0\). Otherwise the list \((e_i,a)\)
would contain more independent vectors over \(L_0\) than over \(K_c\),
contradicting the proved disjointness. Fix the particular \(y\in A\)
to be represented. Clear a common denominator for the coordinates of
\(y\) and of all the fixed \(b_i\), and normalize this denominator
by a scalar in \(F\). We obtain \(0\ne r\in B\), \(|r|=1\), such
that \(ry\) and all \(rb_i\) belong to \(\sum_j B e_j\).
Define the \(B\)-submodule
\[
 N=\left\{(a_j)\in B^d:
       r^{-1}\sum_j a_j e_j\in A\right\}\subset B^d.
\]
Its coordinate norm equals the norm of the represented element of \(A\),
because the \(e_j\) are orthonormal and \(|r|=1\).
It contains the vectors representing \(y\) and all \(b_i\).
By Lemma~\ref{lem:pff-ts-normed-submodule} it has finitely many unit-norm generators; denote their represented
elements of \(A\) by \(a_1,\ldots,a_v\).

Apply the residual approximation hypothesis to these finitely many
\(a_l\). There are \(c_{il}\in B\), \(\|c_{il}\|\leq1\), with
\[
 h_l=a_l-\sum_i c_{il}b_i,\qquad |h_l|<1.
\]
Every \(h_l\) still belongs to the represented module \(N\). If
\(N=0\), then \(y=0\) and zero coefficients suffice. Otherwise put
\(\theta=\max_l|h_l|<1\). For any represented \(z\in N\), Lemma~\ref{lem:pff-ts-normed-submodule}
writes \(z=\sum_l d_la_l\), \(\|d_l\|\leq|z|\). Consequently
\begin{equation}\label{eq:pff-ts-contract}
 z=\sum_i\left(\sum_l d_lc_{il}\right)b_i+h,
 \qquad \left\|\sum_l d_lc_{il}\right\|\leq|z|,
 \qquad h\in N,\quad |h|\leq\theta|z|.
\tag{9.1}
\end{equation}
Starting at \(y\), apply \eqref{eq:pff-ts-contract} repeatedly to its error. The coefficient
corrections have norms at most \(\theta^n|y|\), so their sums converge
in \(B\) and have norms at most \(|y|\). The errors tend to zero.
This gives the exact required expression with the original \(b_i\).
The denominator and auxiliary generators were allowed to depend on \(y\);
the final \(b_i\) did not change. If \(\theta=0\), the first correction
is exact. If \(s=0\), the same argument forces \(y=0\); hence it also
covers the empty generator family without silently adding a generator.
\end{proof}

\paragraph{The choice of residue generators.}

Let \(A=F\langle w\rangle\) in its completed Gauss field, take
\(e_1=1\), and prescribe the single generator \(b_1=t\), where
\(0<|t|<1\). The ring is closed, the span is orthonormal, and the
minimal-polynomial coefficients of every element are in the Tate algebra.
But \(1=f(w)t\) forces \(\|f\|=|t|^{-1}>1\). The residual
approximation hypothesis fails for \(1\), exactly as it must.

\section{Application to the flag on the polydisc hull}
\label{sec:tatespan-application}

\begin{proof}[Proof of Theorem~\ref{thm:pff-tate-span-of-flag-basis}]
\emph{Restriction from the point to the fibre.}
Put \(A_0=F[\eta(K)]\), so \(\mathcal A=\overline{A_0}\) and
\(C=\overline{\operatorname{Frac}A_0}\) in \(P\).
The tuple \((t,y)\), the two ground maps and their common
approximation bound are those in Section~\ref{sec:tatespan-setting}.
They give the hypotheses of Lemma~\ref{lem:pff-ts-dense-gauss-basis}
with \(E=P\), source \(K\) and \(x=\eta\). The extension field in
that lemma is \(C\). In particular we may use the lemma as soon
as we have a Gauss tuple of length \(m\).

Substituting the given zero-constant fibre series in \(\tau\)
defines a ring homomorphism
\[
 R:L\longrightarrow P[[Z]],\qquad [Z^0]R(d)=d,\qquad
                   \|R(d)\|_{\rm G}=|d|.
\]
Indeed each coefficient uses finitely many terms and has norm at
most \(|d|\). The constant term gives the reverse inequality.
We need the arbitrary-ground-field version of the restriction in
Theorem~\ref{thm:pff-next-restriction-isometric}. Each \(u_i\)
has zero displacement under the substitution. For \(a\in F\), expand
\(a=\sum_{I<p^r}u^I a_I^{p^r}\) for each \(r\). In \(R(a)\) all
exponents are then componentwise divisible by \(p^r\) for every \(r\).
Thus \(R(a)=a\). On \(\eta(h)\), \(R\) has restricted value \(H(h)\)
by assumption. Restricted series form a closed ring in the coefficient
supremum norm, so all elements of \(A_0\) and of \(\mathcal A\)
have restricted images. The closure lies in \(L\) since \(L\)
is closed. In particular \(R(x_a)=z_a\) for the original flag tuple.

\emph{Choose parameters and generators in the reduction.}
Put \(k_0=\widetilde F\) and \(\kappa=\widetilde P\). The field \(k_0\) is finite over \(k_0^p\), by reduction of the
orthonormal \(p\)-basis of \(F\). The field \(\kappa\)
is algebraically closed, by lifting monic residue polynomials and reducing
roots in \(P\). Let
\[
 \overline A=\{\widetilde{R(a)}: a\in\mathcal A, |a|\leq1\}
       \subset\kappa[Z].
\]
Reduction gives polynomials because \(R(a)\) is restricted. Its kernel
is exactly the elements of norm below one: a restricted integral series
whose coefficients all have norm below one has supremum below one,
as its maximum coefficient norm is attained. Thus \(\overline A\)
identifies with a subalgebra of \(\widetilde C\) over \(k_0\).

Corollary~\ref{PFF-REDUCTION-RELATION} for the dense-model data implies
\(\operatorname{trdeg}_{k_0}\operatorname{Frac}\overline A\leq m\).
Indeed, lifts of any \(m+1\) residue elements have a polynomial relation
whose coefficients lie in the valuation ring and include a unit; its
value has norm below one, giving a nonzero reduced relation. The same
transcendence-degree bound holds for fractions of this domain.
The assumed finite reduction on the fibre
makes \(\kappa[Z]\) finite over \(\kappa[\bar z]\), with the
reductions of its fixed \(q_i\) as generators.

For every algebraically independent \(m\)-tuple
\(v\in k_0[\bar z]^m\), lift its finitely many polynomial coefficients
to integral coefficients in \(F\), obtaining \(V_l\in F[X]\).
The tuple \(V(x)\) is integral, belongs to \(A_0\), and is Gauss
over \(F\): normalize any polynomial over \(F\), then use the
nonvanishing of its reduction at \(v\). Lemma~\ref{lem:pff-ts-dense-gauss-basis} gives that \(\widetilde C\)
is finite over \(k_0(v)\). Therefore
\(\operatorname{Frac}\overline A/k_0(v)\) is finite. All hypotheses
of Lemma~\ref{lem:pff-ts-reduction-normalization} are now satisfied by \(\overline A\) and the original tuple
\(\bar z\).

Choose its conclusion \(\bar w_l\in k_0[\bar z]\) and generators
\(\bar b_i\in\overline A\). Lift the polynomial expressions for
\(\bar w_l\) to \(W_l\in F[X]\) with integral coefficients, and
put \(w_l=W_l(x)\). Choose \(b_i\in\mathcal A\), \(|b_i|\leq1\),
lifting \(\bar b_i\). These choices are made once. The tuple \(w\)
is Gauss over \(F\), and \(v_l=R(w_l)\) is Gauss over \(P\): their
reductions \(\bar w_l\) are algebraically independent over \(\kappa\),
which proves the polynomial norm equality after normalization.
For every \(a\in\mathcal A\), \(|a|\leq1\), the expression of
\(\widetilde{R(a)}\) in the \(k_0[\bar w]\)-span of the \(\bar b_i\)
lifts to
\begin{equation}\label{eq:pff-ts-residual}
 \left|a-\sum_i f_i(w)b_i\right|<1,
 \qquad f_i\in F[Z],\quad \|f_i\|\leq1.
\tag{10.1}
\end{equation}
No common contraction factor is asserted in \eqref{eq:pff-ts-residual}.

\emph{Bound minimal-polynomial coefficients on the fibre and descend them.}
The next step establishes the integrality hypothesis of Lemma~\ref{lem:pff-ts-finite-reduction-span}. Lemma~\ref{lem:pff-ts-reduction-normalization} also gives
that \(\kappa[Z]\) is finite over \(\kappa[\bar w]\). For each
coordinate \(Z_l\), choose a monic integral equation over this latter
ring, of degree \(N_l>0\), and lift all its coefficients to integral
polynomials in variables \(U\) over \(P\). This is the finite-equation step in Tate's reduction criterion
\cite[Proposition~4.2, p.~261]{Tat71}. We keep the norm in the
division to obtain coefficient bound one.
After substituting \(U=v\),
its residual
\[
 h_l=Z_l^{N_l}+\sum_{a<N_l}A_{la}(v)Z_l^a
\]
has Gauss norm strictly below one. There is one common bound
\(\theta<1\) for these finitely many residuals.
Formal monic division in each \(Z_l\), with \(U\) held as a separate
tuple of variables, writes any monomial as a combination of
\(Z^I\), \(0\leq I_l<N_l\), and multiples of these monic equations.
All coefficients have norm at most one: every division step uses only
integral coefficients. Applying this to a restricted series term by term
is legitimate, since its original coefficient norms tend to zero; its
quotient and remainder terms have no greater norms. Substitute \(U=v\).
For any \(g\in P\langle Z\rangle\) this gives a combination of the
finitely many \(Z^I\), with coefficients in \(P\langle v\rangle\)
bounded by \(\|g\|\), and an error of norm at most
\(\theta\|g\|\). Repeat on the error. The resulting coefficient
series converge and yield an exact expression with the same bound.
For \(m=0\), take the single monomial \(1\) and no division. Hence
\(P\langle Z\rangle\) is a finite \(P\langle v\rangle\)-algebra
with the precise bounded-generation property of Lemma~\ref{lem:pff-ts-minpoly-bounded-algebra}.

Let \(\mathcal H\) be the completion of the fraction field of
\(P\langle Z\rangle\), with its multiplicative Gauss norm.
The isometric map \(R:A_0\to P\langle Z\rangle\) extends first to
\(F(\eta(K))=\operatorname{Frac}A_0\) and then to an isometric field
embedding \(\widehat R:C\hookrightarrow\mathcal H\). Its restriction
to \(\mathcal A\) is the original \(R\), by continuity. It fixes
\(F\) and carries the completed field \(K_c=\overline{F(w)}\)
onto \(\overline{F(v)}\). By Lemma~\ref{lem:pff-ts-dense-gauss-basis} the field \(C\) is finite
over \(K_c\). Hence its image \(\widehat R(C)\), which contains every
\(R(a)\), is algebraic over \(\overline{F(v)}\). Apply Lemma~\ref{lem:pff-ts-minpoly-bounded-algebra} to the bounded finite
algebra \(P\langle Z\rangle\): for \(|a|\leq1\), the minimal
polynomial of \(R(a)\) over \(\overline{P(v)}\) has coefficients in
\(P\langle v\rangle^\circ\). Apply Lemma~\ref{lem:pff-ts-minpoly-descent} with the coefficient subfields
\(F\subset P\) of \(\mathcal H\). Its cardinality bounds hold because
\(\#F\leq\#L<\#\widetilde P\) and the latter is uncountable. It gives
coefficients in \(F\langle v\rangle^\circ\). Transport by
\(\widehat R\) proves that the minimal polynomial of \(a\) over
\(K_c\) has coefficients in \(F\langle w\rangle\).
For arbitrary \(a\ne0\), divide by a scalar in \(F\) of norm
\(|a|\), use the unit-norm assertion, and rescale the monic polynomial.
This proves the coefficient membership for every \(a\in\mathcal A\);
\(a=0\) has polynomial \(T\).

\emph{Return to the ring at the point.}
Choose the orthonormal \(K_c\)-basis of \(C\) supplied by Lemma~\ref{lem:pff-ts-dense-gauss-basis}.
Approximate its finitely many vectors within one by elements of
\(\operatorname{Frac}A_0\). The approximated vectors remain an
orthonormal basis: the error in every linear combination is strictly
smaller than its maximal coefficient norm, and the basis change is
invertible by the convergent geometric series for a matrix within one of
the identity. Clear a common nonzero denominator \(d\in A_0\), and
multiply all these vectors by \(\lambda d\), where \(\lambda\in F\)
has norm \(|d|^{-1}\). The resulting basis \(e_i\) lies in \(A_0\)
and remains orthonormal, since multiplication by \(\lambda d\) is
a \(K_c\)-linear isometry of \(C\).

We now apply Lemma~\ref{lem:pff-ts-finite-reduction-span} to the original closed ring \(\mathcal A\), with
this basis \(e\), the fixed tuple \(w\), and the previously fixed
\(b_i\). The ring is closed and contains \(F\) and \(w\). The basis gives the
finite orthonormal span, descent gives the minimal-polynomial
coefficients, and \eqref{eq:pff-ts-residual} gives the required strict
approximation. The lemma therefore gives
\(y=\sum_i f_i(w)b_i\), with restricted \(f_i\) over \(F\) and
\(\|f_i\|\leq|y|\), for every \(y\in\mathcal A\). The finite list \(b_i\) and the integral polynomials \(W_\ell\)
giving \(w_\ell=W_\ell(x)\) were chosen in the reduction step,
before \(y\) was specified. The conventions
for empty tuples in the field and module arguments apply here as well.
\end{proof}

The coordinates \(w_\ell=W_\ell(x)\) are integral polynomials in
the flag. Before choosing \(a\), fix \(b_i'\in F[\eta(K)]\) with
\(\delta=\max_i|b_i-b_i'|<1\), or \(\delta=0\) for the empty list.
Replacing \(b_i\) by \(b_i'\) in any expansion costs at most
\(\delta|a|\) since \(\|f_i\|_{\rm G}\leq|a|\).
As \(\eta(K)\) is closed under products, its \(F\)-span is
\(F[\eta(K)]\). Thus values from a finite list in \(K\) span
all \(w_\ell,b_i'\). Include the given independent family in this list. The construction in
Theorem~\ref{thm:pff-frame-extends} takes a basis of the enlarged
span beginning with the prescribed entries and orthogonalizes it
in flag order. In these new coordinates the integral \(w_\ell,b'_i\)
have coefficients of norm at most one. Substituting their linear
expressions preserves the bound \(|a|\) and leaves the error bounded
by \(\delta|a|\). Repetition gives corrections of norms at most
\(\delta^j|a|\), whose sum is the desired restricted-series expansion
in the new flag coordinates.

\chapter{Extending a prescribed family to a flag frame}\label{chapter:11}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname Der\endcsname{\operatorname{Der}}
\expandafter\def\csname eps\endcsname{\varepsilon}
\expandafter\def\csname pre\endcsname{\preccurlyeq}
\section{The prescribed family and the flag frame}

The preceding chapter expresses every element \(z\) of the closed
algebra of values at a point as a finite sum over a Tate algebra,
with coefficient norms bounded by \(|z|\). Its Gauss variables come from
an auxiliary flag. Suppose now that some functions \(h^0_0=1,h^0_1,\ldots,h^0_r\)
have already been chosen in the function field \(K\), in this order,
and that their values are linearly independent over the coefficient
field \(N\). Can these very functions begin the next flag, even if they
did not occur in the auxiliary one? Theorem~\ref{thm:pff-frame-extends}
shows that they can. Its frame retains the exact coefficient bound from
the Tate span and presents a finitely generated ring in \(K\) on which
each element has a unique \(p\)-basis expansion with coefficient roots in that same ring.
The extension is construction (d) of the anonymous author's \emph{Local uniformization} (\S8.6, p.~41) and Lean development of 6--8 December~\hypertarget{use-11-39}{}\cite{work:anonymous-resolution-2026}.

Write \(\eta:K\hookrightarrow P\) for the valued point. If \(h\)
is the new list of functions, the list to be made orthonormal is
\(x=A\eta(h)\). The entries of \(A\) belong to \(N\). Subtracting
multiples of earlier values may therefore give an element of \(P\)
that is not the image of a function in \(K\). We keep \(h\) and \(x\)
separate. A lower triangular \(A\) with nonzero diagonal makes the
first \(j\) entries of \(x\) span exactly the same \(N\)-space as the
values of the first \(j\) functions, for every \(j\).

We work in the setting with polydisc hull \(T\) over a field \(k\)
of prime characteristic \(p\). We recall the data that enter the
extension. The ambient field \(P\) and the coefficient field
\(N=T.K'\subseteq P\) are spherically complete. The subfield
\(P_0\subseteq N\) realizes every positive real norm. The approximating
ground field, denoted here by \(\kappa=T.\mathrm{an}.\mathrm{kst}\),
lies in \(K\), and \(K/\kappa\) is finitely generated. Write
\[
  \mathcal A=\overline{N[\eta(K)]}\subseteq P
\]
for the metric closure of the generated ring. The setting supplies
a finite tuple \(t=(t_1,\ldots,t_l)\) and an \(m\)-tuple \(y\) such that
\((t,y)\) is an absolute \(p\)-basis of \(K\). It also supplies an
absolute \(p\)-basis \((s^0,s')\) of \(\kappa\), with each entry of
\(s^0\) among the \(t_i\). The tuple \(s'\) is denoted by
\(T.\mathrm{an}.\mathrm{ss}\) in the frame data.

An \emph{orthonormal flag} \((h,A)\) of length \(M\) consists of a
tuple \(h\in K^M\) and a lower triangular matrix over \(N\) whose
diagonal entries lie in \(P_0^\times\). Its values
\(x_a=\sum_b A_{ab}\eta(h_b)\) are integral and satisfy
\[
    \left|\sum_b c_bx_b\right|=\max_b |c_b| \qquad(c\in N^M).
\]
Here integral means of norm at most one, and the empty maximum is
zero. Write \(H(g)\) for the restricted expansion of \(g\) on the
polydisc fibre. A flag is \emph{large on the fibre} if its
\(H(h_a)\) span every fibre coordinate over \(P\) and their \(N\)-span
contains an integral \(m\)-tuple \(Y\) such that
\(\|G(Y)\|_{\rm G}\ge |G_I|\) for every polynomial \(G\) over \(P\)
and every coefficient \(G_I\). The norm here is the supremum of the
coefficient norms of a series on the fibre.

A \emph{finite Tate span at the point} consists of integral
polynomials \(W_1,\ldots,W_m\) over \(N\) in \(M\) variables and a finite
list of integral \(b_i\in\mathcal A\). The tuple \(w_l=W_l(x)\)
is Gauss over \(N\), so \(|w_l|\le1\) and
\(|G_I|\le |G(w)|\) for each coefficient of each polynomial \(G\) over \(N\).
For every \(z\in\mathcal A\) there must be restricted series
\(c_i\) over \(N\) in \(m\) variables with
\[
        z=\sum_i c_i(w)b_i,\qquad \|c_i\|_{\rm G}\le |z|.
\]
Restricted means that for every \(\epsilon>0\) only finitely many
coefficients have norm at least \(\epsilon\). The tuple \(w\) and the
list \(b_i\) are fixed as \(z\) varies. This is \(T.\mathrm{HasTateSpan}(m,x)\) in the proof below. The preceding fibre condition is \(T.\mathrm{IsLarge}(h)\). The Tate span is supplied
by Theorem~\ref{thm:pff-tate-span-of-flag-basis} when the old flag
has finite reduction.

\begin{theorem}[A flag frame with a prescribed initial family]
\leavevmode\label{thm:pff-frame-extends}\BookResult{A flag frame with a prescribed initial family}
For each finite set \(S\subseteq K\), suppose that there is an
orthonormal flag which is large on the fibre, gives a finite Tate span
at the point, and whose function values span \(\eta(S)\) over \(N\).
Let \(h^0_0,\ldots,h^0_r\in K\), \(r\ge0\), satisfy \(h^0_0=1\)
and suppose that their images under \(\eta\) are \(N\)-linearly
independent. There is an orthonormal flag frame of length \(M\ge r+1\)
whose list \(h\) satisfies \(h_a=h^0_a\) for \(0\le a\le r\).
Its data have the following properties.

\begin{enumerate}
\item A length $M$, tuple $h\in K^M$, lower triangular matrix
$A\in\operatorname{Mat}_M(N)$ with nonzero diagonal in $P_0$, and
an integral $N$-orthonormal tuple $x$ satisfying
$x_a=\sum_b A_{ab}\eta(h_b)$. The first entry of $h$ is $1$, and
$A_{00}=1$.
\item For every $z\in\mathcal A$, there is a restricted series
$c\in N\langle Z_1,\ldots,Z_M\rangle$ whose every coefficient has
norm at most $|z|$ and whose evaluation at $x$ is $z$.
\item A single integer $D\geq0$ such that every integral polynomial
$G\in N[Z]$ with $|G(x)|<1$ has a finite expression modulo strictly
small coefficients
\[
 G-\sum_i H_iR_i,
 \qquad \text{every coefficient of this difference has norm }<1,
\]
where $H_i,R_i\in N[Z]$ have integral coefficients,
$\deg R_i\leq D$, and $|R_i(x)|<1$. The number of terms may depend
on $G$; the degree bound does not.
\item A finite tuple $h^1\in K^{M_1}$ and a matrix
$a\in\operatorname{Mat}_{M_1\times M}(N)$ with
$\eta(h^1_r)=\sum_b a_{rb}\eta(h_b)$. Every $t_i$ occurs among
the $h^1_r$, and each entry of $T.\mathrm{an}.\mathrm{ss}$ occurs
among $h$ or $h^1$.
\item The ring \(A_{\mathrm{alg}}=\kappa[h,h^1]\subseteq K\)
has fraction field \(K\).
\item A finite tuple $v\in A_{\mathrm{alg}}^{m_y}$ for which
$(t,v)$ is an absolute $p$-basis of the ring $A_{\mathrm{alg}}$.
Explicitly, every $g\in A_{\mathrm{alg}}$ has a unique coefficient
function $r$ on the digit multi-indices $I\in\{0,\ldots,p-1\}^{l+m_y}$
such that every $r_I\in A_{\mathrm{alg}}$ and
\[
 g=\sum_I(t,v)^I r_I^p.
\]
\item Finitely many polynomials $f_1,\ldots,f_{n_f}$ over
$\kappa$ in the combined variables for $h,h^1$, whose generated ideal
is exactly the kernel of evaluation at $(h,h^1)$.
\end{enumerate}
We may also prescribe any finite subset of \(K\) to occur in \(h^1\).

For a fixed setting, existence of these frames for every prescribed
family is equivalent to a single bounded presentation. Namely, there is
a finite integral tuple \(w\) in \(\mathcal A\) such that each
\(z\in\mathcal A\) is the value at \(w\) of a restricted series over
\(N\) with coefficient norms at most \(|z|\). The length of \(w\)
may differ from \(m\).
\end{theorem}
The theorem retains the full hull setting, including the Taylor and
ground approximation hypotheses. The proof uses the auxiliary flag
for \(S=\varnothing\), whose finite Tate span supplies the \(w_l\) and
the \(b_i\). Theorem~\ref{thm:pff-orthonormal-frame-extension} explains
how the stronger hypothesis for \emph{every} \(S\) arises from the
polydisc hull at a small isometric point.

\section{Choosing the functions before normalizing their values}

We will choose all the algebraic generators first. Some must be retained
for their values, others for the \(p\)-basis in the ground-field model.
Lemma~\ref{lem:pff-e-ring} places both kinds in a single finite list.
Lemma~\ref{lem:pff-e-flag} then selects an ordered basis from that list,
leaving the prescribed functions at its start.

\begin{lemma}[A finite ring model with the prescribed field \(p\)-basis]\leavevmode\label{lem:pff-e-ring}\BookResult{A finite ring model with the prescribed field p-basis}
Let $\kappa\subseteq K$ be fields of prime characteristic $p$, with
$K$ finitely generated as a field over $\kappa$. Suppose that $\kappa$
has a finite absolute $p$-basis $s=(s_1,\ldots,s_e)$ and that $K$ has
a finite absolute $p$-basis $\tau=(\tau_1,\ldots,\tau_d)$.
For every finite subset $S\subseteq K$, there is a finite tuple
$g=(g_1,\ldots,g_q)$ containing every element of $S$ and every
$\tau_j$ among its entries, such that the ring $R=\kappa[g]$ has
fraction field $K$ and $\tau$ is an absolute $p$-basis of $R$.
Explicitly, each $a\in R$ has a unique family $(r_I)_{I\in\{0,\ldots,p-1\}^d}$
of elements of $R$ with $a=\sum_I\tau^I r_I^p$.
No separability hypothesis on $K/\kappa$ is imposed. Empty $p$-bases
and empty prescribed finite sets are included. More generally,
\(\kappa\) may be a subdomain finite over \(\kappa^p\),
with \(K\) finitely generated over its fraction field, and
one may prescribe finitely many absolute \(p\)-bases of \(K\)
simultaneously. One localization at one nonzero element of the
initial finitely generated algebra will suffice.
\end{lemma}

\begin{proof}
We follow the ring construction in the anonymous author's \emph{Resolution over \(F\)-finite fields}, \S12.3, Proposition~12.6, p.~74~\cite{work:anonymous-resolution-2026}. Only finitely many Frobenius coefficients need to be cleared.
Apply the construction of Proposition~\ref{PFF-RING-PBASIS}
simultaneously. Take \(G_0\) to consist of \(S\), generators of
\(K/\operatorname{Frac}(\kappa)\) and all prescribed basis elements.
Then \(R_0=\kappa[G_0]\) is finite over \(R_0^p\). Indeed the digit
monomials in \(G_0\) times module generators of \(\kappa/\kappa^p\)
span it. Expand this finite list in each prescribed field basis
and take one \(0\ne f\in R_0\) clearing all coefficient roots.
For \(R=R_0[1/f]\), the same carrying argument gives
\(R_0\subseteq\sum_{I<p}\tau^I R^p\) for each \(\tau\).
The right side is a ring containing \(f^{-1}=f^{p-1}(f^{-1})^p\).
Thus it equals \(R\), with uniqueness inherited from \(K\).
\end{proof}

Once the generators of the ring have been chosen, we are free to
discard \(N\)-dependent values when selecting a basis for their span.
The unused functions will be retained in the second list \(h^1\).
Thus the next lemma can select independent values without having to
generate the ring with that basis alone.

\begin{lemma}[An anchored orthonormal flag in a prescribed finite set]\leavevmode\label{lem:pff-e-flag}\BookResult{An anchored orthonormal flag in a prescribed finite set}
Let $P$ be a nonarchimedean normed field, $N\subseteq P$ a spherically
complete subfield, and $P_0\subseteq N$ a subfield whose norms attain
every nonnegative real number. Let $\eta:K\hookrightarrow P$ be a field
embedding. Fix $r\geq0$ and $h^0=(h^0_0,\ldots,h^0_r)$ such that
$h^0_0=1$ and the $\eta(h^0_s)$ are $N$-linearly independent.
For every finite set $G\subseteq K$ containing the $h^0_s$, there are
$M\geq r+1$, a tuple $h\in G^M$ beginning with the prescribed ordered
tuple $h^0$, and a lower triangular matrix $A\in\operatorname{Mat}_M(N)$
with nonzero diagonal entries in $P_0$ and $A_{00}=1$, such that
\[
 x_a=\sum_bA_{ab}\eta(h_b),\quad |x_a|\leq1,
 \quad \left|\sum_a c_ax_a\right|=\max_a|c_a|\quad(c\in N^M),
\]
and the $N$-span of the $\eta(h_a)$ contains $\eta(G)$.
In particular every chosen $h_a$ stays in any subring that contains $G$.

There is also an exact test for any fixed independent list \(h\)
beginning with \(1\), without spherical completeness or surjectivity.
Such a matrix exists exactly when, for each later entry, its image
has an attained positive distance to the span of the previous
images and this distance belongs to \(|P_0^\times|\).
Then every admissible diagonal has absolute values the reciprocals
of these distances after the initial one.
\end{lemma}

\begin{proof}
Starting with the prescribed independent ordered family $h^0$, inspect
the finitely many elements of $G$ and append an element precisely when
its image is outside the current $N$-linear span. The resulting tuple
$h=(h_0,\ldots,h_{M-1})$ has independent images, begins with $h^0$,
consists entirely of elements of $G$, and spans $\eta(G)$. Put
$z_a=\eta(h_a)$. In particular $z_0=1$.

Use the orthogonalization in the proof of
Theorem~\ref{thm:pff-next-flag-basis} on this ordered list,
starting with \(x_0=z_0=1\). At step \(a>0\) the preceding
span \(E\) is isometric to \(N^a\), hence spherically complete.
Choose \(v_*\in E\) minimizing \(\delta=|z_a-v_*|\), positive by
independence. The distance calculation there gives
\[
 |w+c(z_a-v_*)|=\max(|w|,|c|\delta)\qquad(w\in E,\ c\in N).
\]
Choose \(\lambda_a\in P_0\) of norm \(\delta^{-1}\) and put
\(x_a=\lambda_a(z_a-v_*)\). The new row is lower triangular
with diagonal \(\lambda_a\), the first row remains fixed, and
the functions in \(h\) keep their prescribed order.

For a fixed list with the stated distances, the same construction
uses the given minimizers. Conversely \(x_a\) has distance one from
the preceding span by orthonormality, with zero a minimizer.
Solving the triangular equation for \(z_a\) gives distance
\(|A_{aa}|^{-1}\), attained by subtracting the preceding terms.
\end{proof}

\section{Recovering bounded expansions after a change of flag}

The variables \(w_l\) and generators \(b_i\) may lie only in the
closed algebra. Approximating both lists within distance one gives
a strict contraction and hence an exact expansion.

\begin{lemma}[Exact bounded analytic generation from a finite Tate span]\leavevmode\label{lem:pff-e-aff}\BookResult{Exact bounded analytic generation from a finite Tate span}
Let $P$ be a complete nonarchimedean field, let $N\subseteq P$ be a
closed subfield, and let $\mathcal A\subseteq P$ be a closed subring
containing $N$. Let $x=(x_1,\ldots,x_M)\in\mathcal A^M$ be integral
and $N$-orthonormal, and put $V=\operatorname{span}_N\{x_a\}$.
Suppose that \(w=(w_1,\ldots,w_m)\in\mathcal A^m\) is integral,
and that \(b_1,\ldots,b_s\in\mathcal A\) have norm at most one.
Assume that for every $z\in\mathcal A$ there exist restricted series
$c_i\in N\langle W_1,\ldots,W_m\rangle$ with every coefficient of
norm at most $|z|$, such that
\[
 z=\sum_i c_i(w)b_i.
\]
If there exist \(w'_l,b'_i\in V\) with
\(|w_l-w'_l|<1,\ |b_i-b'_i|<1\) for all indices, then every
\(z\in\mathcal A\) is
$f(x)$ for a restricted series $f\in N\langle Z_1,\ldots,Z_M\rangle$
all of whose coefficients have norm at most $|z|$.
In particular one may take \(w'=w\) when \(w\) already belongs
to \(V^m\). All finite dimensions, including zero, are allowed.
\end{lemma}

\begin{proof}
Give the restricted series over $N$ their multiplicative Gauss norm. We use its completeness and the bound on evaluation at an integral tuple (Bosch, \S2.2, Lemma~1, Definition~2 and Propositions~3 and~5, pp.~12--15~\hypertarget{use-11-72}{}\cite{work:bosch-2014}).
This normed algebra is complete because $N$ is closed in the complete
field $P$: a norm-Cauchy family has coefficientwise limits in $N$,
the limits are uniform, and approximation by one restricted family
gives the cofinite tail condition for the limit. Finite polynomials
are dense. Polynomial multiplication and evaluation at an integral
tuple have norm at most one, so extend continuously. Substitution of
integral polynomials into restricted series also has norm at most one:
prove the bound on finite polynomials and pass to their uniform limit.
The limit is again a restricted series by completeness.

An element $v\in V$ has a unique expression
$v=\sum_a q_ax_a$, $q_a\in N$, and orthonormality gives
\(\max_a|q_a|=|v|\). Since the approximants to \(w,b\) differ from integral entries by
strictly less than one, they are integral. Thus \(w'_l,b'_i\)
are the values of integral linear polynomials \(W_l(Z),Q_i(Z)\)
at \(x\). Let \(\delta<1\) be the maximum of all approximation
errors, including zero. Telescoping the factors of each monomial
gives \(|(w')^\alpha-w^\alpha|\le\delta\) in every degree.
Thus for each restricted series \(c\),
\[
             |c(w')-c(w)|\le\delta\|c\|.
\]
Indeed the bound for every finite sum persists in the limit.
Given \(z\in\mathcal A\),
choose the coefficient series $c_i$ in the hypothesis and define
\[
 F_z(Z)=\sum_i c_i(W_1(Z),\ldots,W_m(Z))Q_i(Z).
\]
This is restricted and has coefficient norm at most $|z|$. Its evaluation
belongs to $\mathcal A$, because every polynomial approximation uses
only $N$ and the $x_a$, and $\mathcal A$ is closed. Moreover
\[
 \left|z-F_z(x)\right|
 =\left|\sum_i\bigl(c_i(w)(b_i-b'_i)
                  +(c_i(w)-c_i(w'))b'_i\bigr)\right|
 \leq\delta|z|.
\]

Starting with $z_0=z$, choose $F_n=F_{z_n}$ and set
$z_{n+1}=z_n-F_n(x)\in\mathcal A$. Then
$|z_n|\leq\delta^n|z|$ and $\|F_n\|\leq\delta^n|z|$.
If $\delta=0$, the first step is already exact. Otherwise the series
$f=\sum_{n\geq0}F_n$ converges in the complete restricted-series
algebra. In both cases its coefficient norm is at most $|z|$, and
continuity of evaluation together with the telescoping identity gives
\[
 f(x)=\lim_{n\to\infty}(z-z_{n+1})=z.
\]
Empty tuples and families use the same zero maxima and sums. If a
degenerate hypothesis forces every $z\in\mathcal A$ to vanish, the
displayed argument simply gives its zero series; it does not require
inserting a positive-dimensional assumption.
\end{proof}

\section{The two kinds of polynomial relations}

The functions \(h,h^1\) will generate a ring over \(\kappa\). Its
defining relations must vanish exactly in \(K\). For the normalized
values \(x\) we instead need a degree bound on relations over the
residue field of \(N\). The two statements use polynomial
Noetherianity over different fields.

\begin{lemma}[Finite generation of a polynomial kernel]\leavevmode\label{lem:pff-e-kernel}\BookResult{Finite generation of a polynomial kernel}
For every field $F$, every commutative ring $R$, every finite variable
set $J$ and every unital ring map $\phi:F[Z_j:j\in J]\to R$, there
are finitely many polynomials $f_1,\ldots,f_q$ with
\[
 \phi(G)=0\quad\Longleftrightarrow\quad
 G\in(f_1,\ldots,f_q)
 \qquad(G\in F[Z_j:j\in J]).
\]
The codomain need not be a field or Noetherian ring, and the empty
variable set and zero ideal are allowed. More generally \(F\)
may be any commutative Noetherian ring. The list can be chosen
so that for each nonzero \(G\) in the kernel there is an expression
\(G=\sum_i H_i f_i\) with \(\deg H_i+\deg f_i\le\deg G\)
for every nonzero summand, using total degrees.
\end{lemma}

\begin{proof}
Homogenization lets us use Hilbert's argument for forms
\hypertarget{use-11-221}{}\cite[Theorem~I, p.~450]{Hilbert1888Gebilde}
even when the kernel is inhomogeneous. By the Hilbert basis theorem
(Matsumura~\hypertarget{use-11-350}{}\cite[\S3, Theorem~3.3, pp.~16--17]{Mat86}
and the Stacks Project~\hypertarget{use-11-40}{}\cite[Lemma~10.31.1, Tag~\StackTag{00FN}]{Stacks}),
\(F[Z,U]\) is Noetherian. Thus the ideal generated by
\(G^h=U^{\deg G}G(Z/U)\) for all nonzero \(G\in\ker\phi\)
is generated by finitely many such \(f_i^h\).
Indeed, write any finite set of generators in terms of the original
family and keep just the members that occur.
In an expression for \(G^h\) take the homogeneous part of degree
\(\deg G\). The multiplier of \(f_i^h\) then has degree
\(\deg G-\deg f_i\) or vanishes. Setting \(U=1\) gives the desired
expression. For the zero kernel take the empty family.
\end{proof}

For the second statement, a value of norm less than one is the
input, and coefficients of norm less than one in the remainder are
the output. Keeping track of this difference gives a bound independent
of the polynomial being reduced.

\begin{lemma}[A uniform degree bound for small polynomial values]\leavevmode\label{lem:pff-e-relations}\BookResult{A uniform degree bound for small polynomial values}
Let $P$ be a nonarchimedean normed field, $N\subseteq P$ any subfield,
and $x\in P^M$ any finite tuple, without an integrality or completeness
assumption on $x$ or $P$. There is $D\geq0$ such that every polynomial
$G\in N[Z_1,\ldots,Z_M]$ with integral coefficients and $|G(x)|<1$
has a finite family $H_i,R_i\in N[Z]$ with integral coefficients,
$\deg R_i\leq D$, $|R_i(x)|<1$, and every coefficient of
$G-\sum_iH_iR_i$ of norm strictly less than one.
One fixed list \(R_i\) works for all \(G\), and for \(G\ne0\)
one can require \(\deg H_i+\deg R_i\le\deg G\) whenever
\(H_i\ne0\), using total degrees. No ideal property of the
set of reductions is assumed.
\end{lemma}

\begin{proof}
Write \(\overline N=N^\circ/N^{\circ\circ}\).
For every nonzero \(R\in N^\circ[Z]\) with \(|R(x)|<1\)
form the reduction of \(U^{\deg R}R(Z/U)\). Homogenize
\emph{before} reduction so the degree accounted for is the actual
degree upstairs even when leading coefficients disappear.
The ideal generated by all these homogeneous reductions in
\(\overline N[Z,U]\) has a finite subfamily of them as generators
by Lemma~\ref{lem:pff-e-kernel} and its proof. Discard zero
reductions. Keep the originating polynomials \(R_i\), and let
\(D\) be the maximum of their degrees and zero.

For \(G\ne0\) as in the statement, express its homogenized
reduction using these generators and take only terms of degree
\(\deg G\). The multiplier of the \(i\)-th generator is then
zero or homogeneous of degree \(\deg G-\deg R_i\).
Set \(U=1\) and lift just the nonzero coefficients of the
multipliers to \(N^\circ\), giving \(H_i\) with the indicated
degree bounds. The difference \(G-\sum_iH_iR_i\) reduces to
zero coefficientwise. For \(G=0\) take zero multipliers.
This uses neither completeness nor integrality of \(x\), and
works also if every homogeneous reduction vanishes.
\end{proof}

\section{Combining the algebraic and analytic constructions}

\begin{proof}[Proof of Theorem~\ref{thm:pff-frame-extends}]
Fix \(h^0\) and the extra finite subset required in \(h^1\).
The ring \(R_0=N[\eta(K)]\) equals the \(N\)-linear span of
\(\eta(K)\), since \(\eta(K)\) is closed under multiplication.
Its closure is \(\mathcal A\). Spherical completeness gives
completeness of \(N,P\), so \(N\) is closed in \(P\).

Apply the flag hypothesis to \(S=\varnothing\). Its Tate span gives integral
Gauss variables $w_1,\ldots,w_m\in R_0$, finitely many
$b_i\in\mathcal A$ with $|b_i|\leq1$, and, for every
$z\in\mathcal A$, the exact bounded decomposition
\[
 z=\sum_i c_i(w)b_i,
 \qquad c_i\in N\langle W_1,\ldots,W_m\rangle,
 \qquad\|c_i\|\leq|z|.
\]
Here \(w_l\) is polynomial over \(N\) in the old flag values.
For the reverse implication in the characterization, start instead
with the single bounded presentation, taking \(s=1\), \(b_1=1\)
and using its length in place of \(m\) in the displayed formula.

In either case choose \(w'_l,b'_i\in R_0\) approximating \(w_l,b_i\)
with errors strictly below one. Express these approximants as finite
\(N\)-linear combinations of images of elements of \(K\).

Choose the tuple $y$ supplied by $T.\mathrm{ysep}$, so that
$\tau=(t,y)$ is an absolute $p$-basis of $K$. The field
$\kappa=T.\mathrm{an}.\mathrm{kst}$ has the finite absolute
$p$-basis supplied by $T.\mathrm{an}.\mathrm{pbst}$, and $K$
is finitely generated over $\kappa$ by $T.\mathrm{an}.\mathrm{fin}$.
Let $S$ contain the prescribed $h^0_s$, all finite supporting elements
just chosen, all entries of \(T.\mathrm{an}.\mathrm{ss}\)
and the further prescribed finite subset of \(K\).
Lemma~\ref{lem:pff-e-ring} gives a finite tuple $g$ containing $S$
and every entry of $\tau$, for which
\[
 R=\kappa[g]\subseteq K,\qquad\operatorname{Frac}(R)=K,
 \qquad (t,y)\text{ is an absolute }p\text{-basis of }R.
\]
This step does not require $K/\kappa$ to be separable.

Apply Lemma~\ref{lem:pff-e-flag} to the finite set of entries of $g$
and the prescribed ordered family $h^0$. Its hypotheses on $N$ and
$P_0$ hold by the hull hypotheses. We obtain $h$, $M$, $A$
and $x$ with every required flag property, $A_{00}=1$, and the exact
prescribed initial entries. Every $h_a$ belongs to the set of entries
of $g$, hence lies in $R$. Since $A$ is lower triangular with nonzero
diagonal, it is invertible over $N$; consequently the $N$-spans of
the $\eta(h_a)$ and the $x_a$ are equal. Denote this common space
by $V$. It contains the images of every entry of $g$, and therefore
contains all \(w'_l,b'_i\). Lemma~\ref{lem:pff-e-aff} therefore
represents each \(z\in\mathcal A\) by a restricted series in \(x\)
over \(N\) with coefficient norms bounded by \(|z|\).

Lemma~\ref{lem:pff-e-relations} applied to $N\subseteq P$ and $x$
provides a single finite degree bound and all the polynomial data in
the clause \texttt{rel}. Set $h^1=g$. For every entry $g_i$ choose
its $N$-linear expression in the $\eta(h_a)$; these coefficient
rows form the required matrix $a$. Every $t_i$ occurs among $h^1$
because it is part of $\tau$, and every entry of
$T.\mathrm{an}.\mathrm{ss}$ occurs there because it was in $S$.

Take
\[
 A_{\rm alg}=\langle\kappa,h,h^1\rangle=\kappa[g]=R.
\]
The equality holds because $h^1=g$ and every entry of $h$ is already
an entry of $g$. Its fraction-field clause follows from the construction
of $R$. Take the same tuple $y$ for the frame's additional $p$-basis
tuple; its entries belong to $R$. Lemma~\ref{lem:pff-e-ring} gives
existence and uniqueness of the required coefficients inside $R$.
Equivalently, if coefficients are written as elements of $K$ with an
explicit membership condition in $R$, the assertion is unchanged:
inclusion of the subring is injective, so existence and uniqueness
transport in both directions.

Finally apply Lemma~\ref{lem:pff-e-kernel} to the polynomial evaluation
map over $\kappa$ at the combined finite tuple $(h,h^1)$. It gives
a finite generating set for the kernel. The supplementary list \(h^1=g\)
includes the prescribed extra elements. The first
\(r+1\) entries of \(h\) are exactly \(h^0\), with \(A_{00}=1\).

Conversely apply the frame conclusion to the list \((1)\). The
frame values \(x_a\) lie in \(R_0\), and the bounded expansions in
these values give the required single presentation.
\end{proof}

The ordered list \(h\) gives
independent values, and \(h^1\) retains the other generators of
\(\kappa[h,h^1]\) even when their values are dependent over \(N\).
Theorem~\ref{thm:pff-orthonormal-frame-extension} uses this construction
after obtaining the auxiliary Tate span. Theorem~\ref{thm:pff-frame-enlarges-to-datum}
then enlarges the frame to carry finite Frobenius data, retaining
the old functions through an injection. The normal extension theorem
for a finite ground frame, Theorem~\ref{thm:pff-exists-normal-frame-extension},
addresses the further question of all restricted-series relations at a
point. Here the exact presentation is the polynomial one over \(\kappa\).

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Normal extension of a ground frame}\label{chapter:12}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

% GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\section{What the extension must preserve}

Fix the fields \(\kappa\xrightarrow{\alpha}E\xrightarrow{\iota}P_f\).
Polynomial equations have coefficients in \(\kappa\), restricted
series have coefficients in \(E\), and the point at which the series
are evaluated has coordinates in \(P_f\). The embedding \(\iota\)
is isometric. Both normed fields are complete and nonarchimedean,
and \(E\) is spherically complete. The ground frame \(F\) specifies
a perfect subfield \(P\subset E\) for rescaling, polynomials \(f_i\)
over \(\kappa\), and analytic series \(g_i\) representing the
polynomial variables.
Evaluation at an orthonormal tuple \(x\in P_f^m\) makes the given
relations vanish. The aim is to make them generate every analytic
relation at this particular tuple. The construction enlarges the frame over these fixed fields.

Here \(X\) are the frame coordinates and \(Y\) are auxiliary variables
for dependent generators. Write \(s_Y\) for setting \(Y=0\), and
\(\mathcal R_F\) for the ideal of \(E\langle X\rangle\) generated
by the given relation series at \(Y=0\) and by \(X_0-1\).
\emph{Normality} means that this ideal is the full kernel of evaluation.
The ground data and the four hypotheses on evaluation used in the theorem
are specified in Sections~\ref{sec:normal-ground-data} and~\ref{sec:normal-value-tests}.

\begin{theorem}[Normal extension of a ground frame]\leavevmode\label{thm:pff-exists-normal-frame-extension}\BookResult{Normal extension of a ground frame}
Given a Frobenius-finite ground frame \(F\) and a tuple \(x\)
satisfying the hypotheses below, there is a normal ground frame \(F'\)
over the same fields, with a tuple \(x'\in P_f^{m'}\). Write
\([d]=\{0,\ldots,d-1\}\). There are injections \(e:[m]\hookrightarrow
[m']\), \(e_1:[M_1]\hookrightarrow[M'_1]\), and a polynomial
\(\psi_i\in\kappa[Z,W]\) in the old generators for every new
generator index \(i\in[m']\sqcup[M'_1]\). They satisfy the following
conditions.
\begin{enumerate}
\item \(x'_{e(l)}=x_l\) for every \(l<m\).
\item The tuple \(x'\) is orthonormal, and the evaluated digit
monomials for \(F'\) are \(p\)-independent over the closed algebra
\(A_{\iota,x'}=\overline{\iota(E)[x']}\), in the sense of the second
value hypothesis below.
\item All new relations vanish at \(x'\).
\item For every \(G\in E\langle X'\rangle\),
\[
             \operatorname{ev}_{\iota,x'}(G)=0
                   \quad\Longleftrightarrow\quad G\in\mathcal R_{F'}.
\]
\item The rescaling field, radius parameter and constant coefficient map
satisfy \(P'=P,\ \rho'=\rho,\ \alpha'=\alpha\).
\item The \(p\)-basis \(u\) of \(E\) and the first coefficient
tuple \(s^0\) are retained, including their lengths \(j,e_0\).
\item The second coefficient tuple \(s^\sharp\) and its length \(e''\)
are retained, with
\((\sigma^\sharp)'=(e\sqcup e_1)\circ\sigma^\sharp\).
\item The anchored rows retain their indices: \(n_t'=n_t\) and
\(t'=e_1\circ t\).
\item \(e(0)=0\), and the unchanged old rows have zero entries in
new frame columns:
\[
 \begin{aligned}
 M'_{e(l),e(h)}&=M_{lh},&
 M'_{e(l),k}&=0 &&(k\notin e([m])),\\
 a'_{e_1(r),e(h)}&=a_{rh},&
 a'_{e_1(r),k}&=0 &&(k\notin e([m])).
 \end{aligned}
\]
\item \(m'_\tau=m_\tau\), and
\(T'_b=\operatorname{rename}_{e\sqcup e_1}(T_b)\).
Tuples of equal lengths here are identified in their given order.
\item \(\psi_{(e\sqcup e_1)(i)}=\mathsf X_i\) for every old generator
index \(i\), where \(\mathsf X_i\) is its \emph{polynomial} variable,
including \(Z_0\).
\item For every polynomial \(H\) in the enlarged list, the substitution
\(H\mapsto H(\psi)\) satisfies
\(H\in(f_i')_i\ \Longleftrightarrow\ H(\psi)\in(f_i)_i\).
These are ideals of polynomial rings over \(\kappa\).
\item The value of the new generator is the evaluation of its
polynomial in the old values. Explicitly, with \(\nu\) ranging over
the support of \(\psi_i\),
\[
 \begin{aligned}
  \operatorname{ev}_{\iota,x'}(s_Yg'_i)
   =\sum_\nu{}&
       \operatorname{ev}_{\iota,x}\bigl(s_Y\alpha_T((\psi_i)_\nu)\bigr)\\
       &{}\cdot\prod_j\operatorname{ev}_{\iota,x}(s_Yg_j)^{\nu_j}.
 \end{aligned}
\]
\end{enumerate}
\end{theorem}

The polynomial substitution in the last two clauses is what allows
Theorem~\ref{thm:pff-frame-enlarges-to-datum} to recover the new
flag generators in the original function field. The fourth clause
then controls restricted functions on that flag. Even preserving
the old values alone can force an extra frame coordinate, as
Proposition~\ref{prop:c6-normal-minimum} shows.

The frame and extension assertion are from the anonymous
\emph{Resolution} formalization \hypertarget{use-12-39}{}\cite{work:anonymous-resolution-2026}. The argument has three choices, in order.
\begin{enumerate}
\item For the original frame, find one series equal to \(1\) at \(x\)
that annihilates its residual kernel. The coefficient argument is in
\hyperref[step:normal-separator]{part B}.
\item Approximate that series by a polynomial. For each of its finitely
many generator monomials, choose a best approximation in the current
span. The two possible enlargements are in
\hyperref[step:normal-adjoin]{part C}.
\item Use the new orthonormal coordinates to turn the separator into a
unit modulo the new relations, then pass from old relations to all
restricted series in the new coordinates. These are
\hyperref[step:normal-invert]{part D} and
\hyperref[step:normal-new-kernel]{part E}.
\end{enumerate}

\section{Coefficient data and polynomial generators}\label{sec:normal-ground-data}

Let \(E,P_f\) be complete nonarchimedean normed fields, let \(\kappa\)
be a field, and let \(p=\operatorname{char}E\), allowing initially
\(p=0\). A Frobenius-finite ground frame \(F\) has the following data.
Its subfield \(P\subset E\) contains a \(p\)-th root of each of its
elements, and its norms fill \(\mathbb R_{\ge0}\). Already \(p\)
must be prime: in characteristic zero the requirement of a zeroth
power equal to \(0\) in the field \(P\) is impossible. In particular
\(E\) is nontrivially valued, since \(P\) contains an element of norm
\(1/2\).

For a nonnegative integer \(d\),
let \(D_d=\{0,\ldots,p-1\}^{[d]}\). For a tuple \(v\), put
\(v^I=\prod_s v_s^{I_s}\); this is \(1\) for an empty tuple. Fix an
orthonormal \(p\)-basis \(u=(u_s)_{s<j}\) of \(E\). In detail,
\(|u_s|\le1\), every \(b\in E\) has an expression
\(b=\sum_{I\in D_j}u^Ia_I^p\), and for every coefficient family and
each \(J\in D_j\),
\[
             |a_J|^p\le\left|\sum_I u^Ia_I^p\right|.
\]
There are two tuples \(s^0\in\kappa^{e_0}\) and
\(s^\sharp\in\kappa^{e''}\) whose concatenation \(s\) is a \(p\)-basis
of \(\kappa\): each \(b\in\kappa\) has a unique expression
\(\sum_{I\in D_{e_0+e''}}s^Ia_I^p\) with \(a_I\in\kappa\).
The ground embedding \(\alpha:\kappa\to E\) satisfies
\(|\alpha(c)|\le1\) for every \(c\); thus \(\kappa\) also has
characteristic \(p\). Fix a real \(\rho<1\).

The two lists of variables have different functions. Variables
\(Z_l\), \(l<m\), and \(W_r\), \(r<M_1\), are polynomial generators
over \(\kappa\). Variables \(X_l,Y_r\) are the analytic coordinates
in which we shall represent those generators. Here \(m>0\), and
\(M\) is a lower triangular \(m\)-by-\(m\) matrix over \(E\) with
diagonal entries in \(P^\times\) and \(M_{00}=1\). There is also an
\(M_1\)-by-\(m\) matrix \(a\) over \(E\). With \(V_0=1\) and
\(V_l=X_l\) for \(l\ne0\), the generator series in \(E[[X,Y]]\) are
\[
  g_l=\sum_{h<m}(M^{-1})_{lh}V_h,\qquad
  g_{m+r}=Y_r+\sum_{h<m}a_{rh}g_h .
\]
Thus \(g_0=1\). We index these series by the disjoint union
\([m]\sqcup[M_1]\), writing \(m+r\) for a right-hand index.
The map \(t:[n_t]\to[M_1]\) selects the anchored rows:
\(a_{t(i),l}=0\) for \(l\ne0\), and for each \(b<e_0\) some
\(i<n_t\) satisfies \(a_{t(i),0}=\alpha(s^0_b)\).
A further map \(\sigma^\sharp:[e'']\to[m]\sqcup[M_1]\)
specifies generators for the second list of ground elements.

The coefficients of polynomial expressions are themselves allowed to
vary with the analytic coordinates. A unital map
\(\alpha_T:\kappa\to E[[X,Y]]\) sends \(s^0_b\) to the constant
\(\alpha(s^0_b)\) and \(s^\sharp_b\) to \(g_{\sigma^\sharp(b)}\).
Each coefficient of \(\alpha_T(c)\) has norm at most one. For
\(R\ge1,\ 0\le\varepsilon<1,\ \rho R<1\) we impose both of the
following conditions:
\begin{itemize}
\item Some \(r<1\), depending on the radii, satisfies
\[
 |(\alpha_T(c)-\alpha(c))_{I,J}|R^{|I|}\varepsilon^{|J|}\le r
 \qquad(c\in\kappa,\ I\in\mathbb N^m,\ J\in\mathbb N^{M_1}).
\]
\item For each \(c\), the weighted coefficients
\(|(\alpha_T(c))_{I,J}|R^{|I|}\varepsilon^{|J|}\) tend to zero:
only finitely many are at least any specified positive threshold.
\end{itemize}
Here and below \(0^0=1\). The definition also allows negative
\(\rho\).

In \(\kappa[Z,W]\) the frame specifies relations
\(f_i\), \(i<n_f\), and polynomials \(T_b\), \(b<m_\tau\).
Modulo \((f_i)_i\), their required Frobenius-spanning property is
that every \(H\in\kappa[Z,W]\) admits polynomials \(c_{I,J}\) with
\[
 H\equiv
 \sum_{I\in D_{n_t},\,J\in D_{m_\tau}}
       \prod_{i<n_t}W_{t(i)}^{I_i}
       \prod_{b<m_\tau}T_b^{J_b}\,c_{I,J}^p\pmod{(f_i)_i}.
\]
Only spanning is required in this polynomial quotient. The frame
also carries an integer \(d_g\ge0\) and a set
\(\overline{\mathcal I}\subseteq\widetilde E[X_0,\ldots,X_{m-1}]\),
where \(\widetilde E\) is the residue field. These two data are free
at this stage.

Let \(\chi(Q)=Q^{\alpha_T}(g)\) denote polynomial substitution,
and let \(s_Y\) set all \(Y\)'s equal to zero; its coefficient at
\(I\) is the old coefficient at \((I,0)\). Put
\[
  r_i=\chi(f_i),\quad b_b=\chi(T_b),\quad
  \chi_0=s_Y\chi,\quad r_i^0=\chi_0(f_i),\quad b_b^0=\chi_0(T_b).
\]
Specializing the weighted condition at \(R=1,\ \varepsilon=1/2\)
shows that \(s_Y\alpha_T(c)\) is restricted, so \(\chi_0(Q)\)
is restricted for every polynomial \(Q\). A restricted series in
finitely many variables has only finitely many coefficients of norm
at least \(\delta\) for every \(\delta>0\). These series form
the Tate algebra \(T=E\langle X_0,\ldots,X_{m-1}\rangle\).
Set
\[
                 \mathcal R_F=(r_i^0\ (i<n_f),\,X_0-1)\subset T.
\]
Thus membership means an expression with restricted multipliers.
The last generator enforces the convention on the zeroth coordinate.

\section{Four conditions on the frame values}\label{sec:normal-value-tests}

Fix an isometric field embedding \(\iota:E\to P_f\) and a tuple
\(x\in P_f^m\) with \(x_0=1,\ |x_l|\le1\). Write
\[
 A_{\iota,x}=\overline{\iota(E)[x_0,\ldots,x_{m-1}]}\subset P_f,
 \qquad v(G)=\operatorname{ev}_{\iota,x}(G)
       =\sum_{I\in\mathbb N^m}\iota(G_I)x^I\quad(G\in T).
\]
The bar denotes closure in \(P_f\). On arbitrary formal series the unordered sum uses the usual convention for nonsummable families. For each
restricted \(G\) it converges because its terms tend to zero off
finite sets. Assume \(E\) is spherically complete, so every nonempty
family of pairwise intersecting closed balls has a common point.
The assumptions on \(x\) are:
\begin{enumerate}
\item The frame is orthonormal. For every \(c\in E^m\) and every \(l\),
\(\displaystyle |c_l|\le\left|\sum_h\iota(c_h)x_h\right|\).
Together with \(|x_h|\le1\) this gives equality with \(\max_h|c_h|\).
\item The evaluated digit monomials are independent over \(p\)-th
powers in the closed algebra. For \(c_{I,J}\in A_{\iota,x}\),
\[
 \sum_{I\in D_j,\,J\in D_{m_\tau}}
   \left(\prod_s\iota(u_s)^{I_s}\right)
   \left(\prod_b v(b_b^0)^{J_b}\right)c_{I,J}^p=0
 \quad\Longrightarrow\quad c_{I,J}=0\quad\text{for all }I,J.
\]
\item The old relations vanish: \(v(r_i^0)=0\) for \(i<n_f\).
\item Each \(y\in A_{\iota,x}\) has a lift \(C\in T\) with
\(v(C)=y\) and \(|C_I|\le |y|\) for all \(I\).
\end{enumerate}
The last condition is an exact norm bound. It will permit us to
correct an approximate relation by a lift of its small evaluation.

\section{Choosing generators for the analytic kernel}

\begin{proof}[Proof of Theorem~\ref{thm:pff-exists-normal-frame-extension}]
In calculations we identify \(E\) with its isometric image in \(P_f\).
For the old frame write
\[
 T=E\langle X_0,\ldots,X_{m-1}\rangle,\qquad
 \mathfrak a=(r_i^0,\ X_0-1)\subseteq T,\qquad
 v=\operatorname{ev}_{\iota,x}:T\longrightarrow P_f.
 \tag{1}
\]
Equip \(T\) with the Gauss norm \(\|G\|=\sup_I|G_I|\). The
kernel of \(v\) may exceed \(\mathfrak a=\mathcal R_F\); all
relations in this difference must be accounted for after enlargement.

\paragraph{A. Evaluation in the Tate algebra.}
A restricted series is the Gauss limit of its polynomial truncations.
At an integral tuple the tails are bounded by the corresponding
coefficient suprema. Evaluation therefore extends as a ring map with
\[
 |v(G)|\leq\|G\|,\qquad v(G)\in A_{\iota,x}.
 \tag{2}
\]
Each truncation evaluates in \(\iota(E)[x]\). This also shows that
injective renaming of variables does not affect evaluation when the
corresponding tuple entries agree.

For the separator we need Noetherianity and for the final change of
coordinates we need closed ideals. Both follow from Tate's theorem
\hypertarget{use-12-463}{}\cite[Theorem~4.5, p.~262]{work:john-tate-rigid-analytic-spaces}.
Piotr Achinger gives the normalization and closed-ideal arguments in
\hypertarget{use-12-15}{}\cite[Propositions~3.4.2, 3.4.4 and 3.4.5, pp.~31--33]{p84-Achinger}.
The coefficient field \(E\) is complete and nontrivially valued,
as \(1/2\) occurs as a norm. In particular the closedness conclusion
applies even for nondiscrete values. Equivalently, use the proof of
Lemma~\ref{lem:pff-ts-normed-submodule} with one free generator.
Completeness for the Gauss norm follows by taking coefficientwise
limits and using the uniform tail bound of a Cauchy sequence.

Return to the old generator series. The lower triangular matrix
\(M\) is invertible, since its diagonal is nonzero. Its first row
is \((1,0,\ldots,0)\), and hence
\[
 g_0=1,\qquad V_l=\sum_h M_{lh}g_h,\qquad
 g_{m+r}=Y_r+\sum_h a_{rh}g_h.
 \tag{3}
\]
Use the polynomial substitution
\[
 \chi:\kappa[Z,W]\longrightarrow E[[X,Y]],
 \qquad \chi(Q)=\operatorname{eval}_{\alpha_T,g}(Q),
 \qquad \chi_0(Q)=s_Y(\chi(Q)).
 \tag{4}
\]
We will also need these substitutions before setting \(Y=0\).
The weighted convergence condition applies at \(R=1,\ \varepsilon=1/2\)
since \(\rho<1\). With these weights, \(\alpha_T(c)\), the finitely
supported \(g_i\), and hence every \(\chi(Q)\) are restricted.
Their restrictions at \(Y=0\) belong to \(T\).

\paragraph{B. A single separator for the old kernel.}
\phantomsection\label{step:normal-separator}
We prove that there is a single \(\epsilon_0\in T\) such that
\[
 v(\epsilon_0)=1,\qquad
 \epsilon_0 G\in\mathfrak a
       \quad\text{for every }G\in T\text{ with }v(G)=0.
 \tag{5}
\]
Once \(\epsilon_0\) becomes invertible modulo the enlarged relations,
(5) will make every old kernel element a consequence of those relations.
The auxiliary \(Y\)-variables let us use the polynomial Frobenius
expansion before enforcing the anchor equations.

Let \(\varepsilon=1/2\), let \(Z\) now denote the combined
analytic variables \(X,Y\), and form
\[
 \mathcal T=
 \left\{\sum_N c_NZ^N:
        |c_N|\varepsilon^{|N_Y|}\longrightarrow0
                  \text{ along the cofinite filter}\right\}.
 \tag{6}
\]
Choose \(b\in P\) with \(|b|=\varepsilon\), which is nonzero.
The change of variables \(Y=bU\) identifies \(\mathcal T\),
with its weighted norm, with the ordinary Tate algebra
\(E\langle X,U\rangle\). Thus \(\mathcal T\) is Noetherian.
In it consider the finite ideal
\[
 \mathfrak j=(\,\chi(f_i),\ Y_{t(h)},\ X_0-1\,).
 \tag{7}
\]
The map
\[
 \widetilde v:\mathcal T\longrightarrow P_f,\qquad
 G\longmapsto v(s_YG)
 \tag{8}
\]
is a ring map: restriction to \(Y=0\) is a ring map into \(T\),
and evaluation there is a ring map. It annihilates
\(\mathfrak j\). The three types of generators are killed,
respectively, by the relation-vanishing hypothesis, by \(Y=0\),
and by \(x_0=1\).

Write \(B_b=\chi(T_b)\in\mathcal T\). We first establish the
following exact expansion in the quotient \(\mathcal T/\mathfrak j\):
for every \(G\in\mathcal T\) there are \(H_{I,J}\in\mathcal T\)
such that
\[
 G\equiv\sum_{I\in\{0,\ldots,p-1\}^{j}}
             \sum_{J\in\{0,\ldots,p-1\}^{m_\tau}}
       u^I B^J H_{I,J}^{\,p}\pmod{\mathfrak j}.
 \tag{9}
\]

First take a polynomial over \(E\) in the analytic variables.
Modulo \(X_0-1\), (3) writes these variables as affine combinations
of the \(g_i\). It suffices, by expansion, to treat \(\chi(Q)\)
with \(Q\in\kappa[Z,W]\) and an outer coefficient in \(E\).
Apply polynomial Frobenius generation to \(Q\), then \(\chi\).
Modulo the \(\chi(f_i)\) this gives
\[
 \sum_{A,J}
       \left(\prod_h g_{m+t(h)}^{A_h}\right)
       B^J \chi(c_{A,J})^p .
 \tag{10}
\]
The constant-row conditions and (3) give
\[
 g_{m+t(h)}=Y_{t(h)}+a_{t(h),0},
 \tag{11}
\]
so modulo \(\mathfrak j\) the first factor in (10) belongs to
\(E\). Expand it together with the outer coefficient as
\(\sum_I u^I d_I^p\). Weighted convergence of \(F\) places every
substitution in \(\mathcal T\), proving (9) for polynomials.

For a restricted series we need a finite decomposition before
reducing modulo \(\mathfrak j\). Expand each coefficient by the
orthonormal \(p\)-basis
\[
 G_N=\sum_Iu^I d_{I,N}^{\,p},\qquad
 |d_{I,N}|^p\leq |G_N|.
 \tag{12}
\]
Orthonormality also gives uniqueness by applying (12) to the
difference of two expansions. For each digit vector
\(S\in\{0,\ldots,p-1\}^{m+M_1}\), define
\[
 D_{I,S}(Z)=\sum_N d_{I,S+pN}Z^N.
 \tag{13}
\]
The coefficient estimate in (12) gives
\[
 \bigl(|d_{I,S+pN}|\varepsilon^{|N_Y|}\bigr)^p
 \leq
 \varepsilon^{-|S_Y|}
 |G_{S+pN}|\varepsilon^{|(S+pN)_Y|}.
 \tag{14}
\]
The right side tends to zero cofinally in \(N\), so
\(D_{I,S}\in\mathcal T\). Coefficient comparison in
characteristic \(p\) gives the finite identity
\[
 G=\sum_{S,I}u^I Z^S D_{I,S}^{\,p}.
 \tag{15}
\]
Apply the polynomial case to the finitely many \(Z^S\), expand
the resulting products of \(u\)-monomials over \(E^p\), and collect
equal pairs \(I,J\) by additivity of Frobenius. This proves (9)
using only finite ideal operations.

Let \(C=\mathcal T/\mathfrak j\), let
\(\bar v:C\to P_f\) be the induced map, and put
\(\mathfrak p=\ker\bar v\). The quotient \(C\) is Noetherian
and \(\mathfrak p\) is prime. For \(G\) representing an element
of \(\mathfrak p\), evaluate (9). Every
\(\widetilde v(H_{I,J})\) lies in \(A_{\iota,x}\), by (2).
The images of \(u\) and of \(B\) are exactly the families
appearing in the assumed \(p\)-independence condition.
That condition gives
\(\widetilde v(H_{I,J})=0\) for every \(I,J\).
Thus (9) expresses every member of \(\mathfrak p\) as a sum
of coefficients times \(p\)-th powers of members of
\(\mathfrak p\). Since \(p\geq2\),
\[
 \mathfrak p\subseteq\mathfrak p^p
                    \subseteq\mathfrak p^2
                    \subseteq\mathfrak p;
 \qquad\mathfrak p=\mathfrak p^2.
 \tag{16}
\]

Apply the determinant form of Nakayama's lemma to the finite
\(C\)-module \(\mathfrak p=\mathfrak p\mathfrak p\)
\hypertarget{use-12-40}{}\cite[Tag~\StackTag{00DV}, part~(1)]{work:stacks-project}. Choose generators
\(k_1,\ldots,k_s\) of
\(\mathfrak p\). From (16) write
\(k_i=\sum_j A_{ij}k_j\), with every
\(A_{ij}\in\mathfrak p\). The adjugate identity for
\(I_s-A\) shows that
\[
 e=\det(I_s-A)\quad\text{satisfies}\quad
 e k_i=0,\qquad e-1\in\mathfrak p.
 \tag{17}
\]
If \(s=0\), take \(e=1\); the same conclusions hold.
Lift \(e\) to \(\widetilde e\in\mathcal T\). Then
\(\widetilde v(\widetilde e)=1\), and
\(\widetilde e H\in\mathfrak j\) whenever
\(\widetilde v(H)=0\).
For \(G\in T\), view it as a series independent of \(Y\)
in \(\mathcal T\), and restrict the resulting finite
ideal expression to \(Y=0\).
The \(Y_{t(h)}\) terms disappear, and all restricted
multipliers lie in \(T\). Consequently
\(\epsilon_0=s_Y\widetilde e\) satisfies (5).

\paragraph{C. Adjoining one polynomial value.}
\phantomsection\label{step:normal-adjoin}
Before choosing the polynomials needed for \(\epsilon_0\), consider
what it means to adjoin one old polynomial \(Q\). Its value is already
in the closed algebra. It can be represented by a dependent generator
if it lies in the span of \(x\); otherwise its distance to that span
will determine the scale of a new orthonormal coordinate.

Let \(Q\in\kappa[Z,W]\) and
\[
 y=v(\chi_0(Q))\in A_{\iota,x}.
 \tag{18}
\]
Use the minimizer from the proof of
Theorem~\ref{thm:pff-next-flag-basis}. Here the old span is
isometric to \(E^m\) with its maximum norm. Write
\[
 r_\gamma=\left|y-\sum_l\iota(\gamma_l)x_l\right|.
 \tag{19}
\]
Orthonormality and the ultrametric inequality give
\[
 |\gamma_l-\gamma'_l|
          \leq\max(r_\gamma,r_{\gamma'})\quad\text{for every }l.
 \tag{20}
\]
Thus for each \(l\) the closed balls of centres \(\gamma_l\)
and radii \(r_\gamma\) are nested. Spherical completeness gives
\(\beta_l\) with
\[
 |\beta_l-\gamma_l|\leq r_\gamma\quad\text{for all }\gamma,l.
 \tag{21}
\]
It follows from \(|x_l|\leq1\) and the ultrametric inequality
that
\[
 \delta=y-\sum_l\iota(\beta_l)x_l,\qquad
 |\delta|\leq r_\gamma\quad\text{for every }\gamma.
 \tag{22}
\]
Thus \(\sum_l\iota(\beta_l)x_l\) attains the distance to the old span,
including when that distance is zero.

If \(\delta=0\), keep \(m,M,x\), add one new \(Y\)-row, and
put
\[
 a_{\mathrm{new},h}=\sum_l\beta_lM_{lh}.
 \tag{23}
\]
The new generator is
\[
 g_{\mathrm{new}}=Y_{\mathrm{new}}+\sum_l\beta_lV_l.
 \tag{24}
\]
Its value at \((x,0)\) is \(y\). Add the new polynomial
relation
\[
 W_{\mathrm{new}}-\operatorname{rename}(Q).
 \tag{25}
\]
Define the polynomial substitution \(\psi\) by the old
variables on old indices and by \(Q\) on the new index.

If \(\delta\ne0\), choose \(c\in P\) with
\(|c|=|\delta|>0\). Add one new frame coordinate
\[
 x_{\mathrm{new}}=\delta/\iota(c)
 \tag{26}
\]
and append a zero column to \(a\). With the old coordinates
first and the new one last, put
\[
 M'=
 \begin{pmatrix}M&0\\-c^{-1}\beta M&c^{-1}\end{pmatrix},
 \qquad
 (M')^{-1}=
 \begin{pmatrix}M^{-1}&0\\\beta&c\end{pmatrix}.
 \tag{27}
\]
Multiplication of these two displayed block matrices gives
the identity, including their bottom-left blocks.
The new generator is now
\[
 g_{\mathrm{new}}=\sum_l\beta_lV_l+cX_{\mathrm{new}},
 \tag{28}
\]
whose value is again \(y\).
Add the polynomial relation
\[
 Z_{\mathrm{new}}-\operatorname{rename}(Q)
 \tag{29}
\]
and define \(\psi\) by \(Q\) on the new index and by the
old variables elsewhere.

In the second case the enlarged tuple is orthonormal.
Its new coordinate has norm one. For coefficients
\((b,d)\in E^m\times E\), put
\[
 S=\sum_l\iota(b_l)x_l+\iota(d)x_{\mathrm{new}}.
 \tag{30}
\]
If \(d\ne0\), (22), applied to
\(\gamma_l=\beta_l-(c/d)b_l\), and the identity
\[
 S=\iota(d/c)
       \left(y-\sum_l\iota(\beta_l-(c/d)b_l)x_l\right)
 \tag{31}
\]
show that \(|S|\geq|d|\).
Then
\[
 \left|\sum_l\iota(b_l)x_l\right|
      \leq\max(|S|,|d|)\leq|S|,
 \tag{32}
\]
so \(|b_l|\le|S|\) by old orthonormality. This is immediate
also for \(d=0\). In either construction \(x_0=1\) remains first.

Both choices extend all the polynomial and coefficient data.
Use the inclusions on the old finite sets and put
\[
 \begin{gathered}
 \alpha_T'=\operatorname{rename}_{e\sqcup e_1}\circ\alpha_T,\\
 f'=(\operatorname{rename}(f_i))_i
                       \ \text{followed by (25) or (29)},\\
 T_b'=\operatorname{rename}(T_b).
 \end{gathered}
 \tag{33}
\]
Keep \(P,\rho,\alpha,j,u,e_0,s^0,e'',s^\sharp,n_t,m_\tau\);
transport \(t\) by \(e_1\) and \(\sigma^\sharp\) by
\(e\sqcup e_1\). Choose \(d_g'=0\) and
\(\overline{\mathcal I}'=\varnothing\).
The reduced-ideal data are free, so this is an allowed choice.

The old generators remain unchanged after renaming. Indeed (23)
keeps their \(a\)-rows, while in (27) the inverse has upper-left
block \(M^{-1}\) and the old \(a\)-rows have zero new column.
The lower triangular \(M'\) retains first diagonal entry one and,
if extended, acquires \(c^{-1}\in P^\times\) on the diagonal.
The constant rows and \(s^0\)-coverage involve only old indices.
The rescaling field, the two coefficient \(p\)-basis conditions
and the bound on \(\alpha\) are unchanged.

Renaming preserves the values required of \(\alpha_T'\) at
\(s^0,s^\sharp\) and preserves both total degrees separately.
Thus the same weighted estimates hold for all allowed \(R,\varepsilon\),
even at \(\varepsilon=0\). Coefficients on the renamed support are
unchanged, so the bound by one and the congruence bound with
\(r<1\) persist. Off that support the coefficients are zero and
\(r\ge0\) follows from the old bound at \(c=0\) and index zero,
also for negative \(\rho\).

The new relation (25) or (29) eliminates the appended variable.
Division by this monic linear relation leaves the renamed
\(\psi(H)\), and \(\psi\) fixes the old relations. Hence
\[
 H\in(f')\quad\Longleftrightarrow\quad\psi(H)\in(f).
 \tag{34}
\]
In this quotient the old Frobenius expansion of \(\psi(H)\)
transfers to \(H\), since the anchored and \(T\)-monomials become
exactly those of (33).

Let \(v'\) denote evaluation at the enlarged tuple.
The coefficient values are unchanged:
\[
 v'(s_Y\alpha_T'(a))=v(s_Y\alpha_T(a))
                   \quad(a\in\kappa).
 \tag{35}
\]
The values of old generators are unchanged, and the value
of the new generator is (18), by (24) or (28).
Thus for every polynomial \(H\),
\[
 v'(\chi_0'(H))=v(\chi_0(\psi(H))).
 \tag{36}
\]
Thus every relation vanishes. In the independent case the new
coordinate also lies in \(A_{\iota,x}\) by (18), (22) and
\(\iota(c^{-1})\in\iota(E)\). In both cases the old coordinates
remain, so
\[
 A_{\iota,x'}=A_{\iota,x}.
 \tag{37}
\]
Equation (36) fixes the evaluated \(T_b\). By (37) even the
coefficient ring for the \(p\)-independence test is unchanged, so
the enlarged frame passes this test.

Iterate on the successive renamed polynomials of the given list,
composing inclusions and substitutions. Retraction and (34)--(37)
are preserved by composition. Both old matrix blocks persist, since
at each step a new column restricts to zero on all earlier rows.
Each prescribed polynomial is then \(\psi_i\) for some final
generator. For the empty list take the identity maps.

\paragraph{D. Making the separator invertible.}
\phantomsection\label{step:normal-invert}
We now choose the finite list. The separator may have large Gauss norm
even though its value is one. We approximate it by a polynomial and
use the construction of part C to represent that polynomial by a linear
combination of orthonormal coordinates. In those coordinates its
distance from one can be estimated from its value.
Choose a polynomial \(P\in E[X]\) with
\[
 \|\epsilon_0-P\|\leq\tfrac12.
 \tag{38}
\]
Such a polynomial is obtained by keeping the finitely many
coefficients of \(\epsilon_0\) above the chosen threshold.
Using (3) after \(Y=0\), and \(X_0\equiv1\pmod{\mathfrak a}\),
expand \(P\) as a finite linear combination of substituted
polynomials:
\[
 P-\sum_{\nu=1}^N c_\nu\chi_0(Q_\nu)\in\mathfrak a,
 \qquad c_\nu\in E,\quad Q_\nu\in\kappa[Z,W].
 \tag{39}
\]
Explicitly one can replace \(X_0\) by \(1\), replace each
other \(X_l\) by \(\sum_hM_{lh}g_h^0\), and expand; the
resulting \(Q_\nu\) may even be taken to be monomials.
The discarded difference is a polynomial multiple of
\(X_0-1\), so (39) is exact ideal membership.

Use the finite construction in part C for the list
\(Q_1,\ldots,Q_N\), and denote its final frame by \(F'\).
Write \(T'=E\langle X'\rangle\),
\(\mathfrak a'=((r_i')^0,X_0'-1)\), and let
\[
 \eta:T\longrightarrow T'
 \tag{40}
\]
be the injective renaming along \(e\).
Choose \(j_\nu\) with \(\psi_{j_\nu}=Q_\nu\), and put
\[
 \lambda=\sum_\nu c_\nu(g'_{j_\nu})^0\in T'.
 \tag{41}
\]

We record two exact ideal compatibilities. First,
\[
 \eta(\mathfrak a)\subseteq\mathfrak a'.
 \tag{42}
\]
For each old relation, its renamed polynomial lies in
\((f')\) by (34). Substitute \(\alpha_T',g'\) and set
\(Y'=0\); coefficients of the resulting finite ideal
expression are restricted. The identity
\(\alpha_T'=\operatorname{rename}\alpha_T\) and the full
old-generator identities identify its left side with the
renamed old relation. The remaining generator \(X_0-1\)
renames to \(X_0'-1\), since \(e(0)=0\). This proves (42)
for every finite sum of restricted multiples.
Second, for every new generator index \(i\),
\[
 (g_i')^0-\eta(\chi_0(\psi_i))\in\mathfrak a'.
 \tag{43}
\]
To see this, the polynomial
\(\mathsf X_i-\operatorname{rename}(\psi_i)\) maps to zero
under \(\psi\), and hence belongs to \((f')\) by (34).
The same restricted substitution proves (43).
From (39), (42), and (43) we obtain
\[
 \lambda-\eta(P)\in\mathfrak a'.
 \tag{44}
\]

Each \((g_i')^0\) is a finite \(E\)-linear combination of
\(V_l'\), by its defining matrix formula. Consequently
\(1-\lambda=\sum_l\beta_l'V_l'\) for some \(\beta_l'\in E\).
Equations (36), (39), and old relation vanishing give
\[
 v'(\lambda)=v(P),\qquad
 |1-v'(\lambda)|=|v(\epsilon_0-P)|\leq\tfrac12.
 \tag{45}
\]
Orthonormality of \(x'\), applied to the coefficients of
\(1-\lambda\), implies \(|\beta_l'|\leq1/2\) for all \(l\).
The series \(V_0'=1,V_l'=X_l'\) for \(l\ne0\) have distinct
supports, so
\[
 \|1-\lambda\|\leq\tfrac12.
 \tag{46}
\]
Set
\[
 U=\lambda+\eta(\epsilon_0-P).
 \tag{47}
\]
Injective renaming preserves the Gauss norm. By (38) and
(46), \(\|1-U\|\leq1/2<1\); thus
\(\sum_{n\geq0}(1-U)^n\) converges in \(T'\) and is an
inverse of \(U\).
Equation (44) also gives
\[
 U-\eta(\epsilon_0)\in\mathfrak a'.
 \tag{48}
\]
If \(G\in T\) and \(v(G)=0\), (5) and (42) put
\(\eta(\epsilon_0)\eta(G)\) in \(\mathfrak a'\).
Multiplying (48) by \(\eta(G)\) gives
\(U\eta(G)\in\mathfrak a'\). Multiplication by the
restricted inverse of \(U\) proves
\[
 \eta(G)\in\mathfrak a'
       \quad(G\in T,\ v(G)=0).
 \tag{49}
\]
Both the finite list and the final frame were chosen before
this universal quantifier over \(G\).

\paragraph{E. The kernel in the new coordinates.}
\phantomsection\label{step:normal-new-kernel}
Equation (49) handles every old restricted relation. For a series in
the new variables, first express its polynomial approximants using
old series modulo the new relations. The norm bound for lifts in
\(A_{\iota,x}\) controls the error when these approximants are
corrected to relations.
We prove \(\ker v'=\mathfrak a'\). The inclusion
\(\mathfrak a'\subseteq\ker v'\) follows from new relation
vanishing, \(x_0'=1\), and multiplicativity of evaluation.

For the other inclusion fix \(G'\in T'\) with \(v'(G')=0\).
For every polynomial \(H\in E[X']\), there is \(w\in T\)
such that
\[
 H-\eta(w)\in\mathfrak a'.
 \tag{50}
\]
Indeed \(X_l'\equiv V_l'\pmod{\mathfrak a'}\), and
\[
 V_l'=\sum_hM'_{lh}(g_h')^0
      \equiv\eta\!\left(\sum_hM'_{lh}
                               \chi_0(\psi_h)\right)
                      \pmod{\mathfrak a'}
 \tag{51}
\]
by (43). Substitute these finitely many restricted
series into the polynomial \(H\). This proves (50)
by ordinary polynomial addition and multiplication,
without substituting into an arbitrary formal series.

Let \(\delta>0\) be arbitrary and choose a polynomial
\(H\) with \(\|G'-H\|\leq\delta\). Obtain \(w\) from
(50). Evaluation of (50), using the restricted-series
renaming compatibility proved in part A,
gives \(v(w)=v'(H)\). Hence
\[
 |v(w)|=|v'(H-G')|\leq\delta.
 \tag{52}
\]
By (2), \(v(w)\in A_{\iota,x}\). The original
coefficient-lifting hypothesis supplies \(d\in T\) with
\[
 v(d)=v(w),\qquad \|d\|\leq|v(w)|\leq\delta.
 \tag{53}
\]
Thus \(w-d\in\ker v\), so (49) and (50) imply
\[
 H-\eta(d)
       =(H-\eta(w))+\eta(w-d)\in\mathfrak a'.
 \tag{54}
\]
Moreover
\[
 \|G'-(H-\eta(d))\|
       \leq\max(\|G'-H\|,\|\eta(d)\|)\leq\delta.
 \tag{55}
\]
The ideal \(\mathfrak a'\) is closed in the Tate algebra \(T'\) by
part A. Taking \(\delta\) to zero therefore gives
\(G'\in\mathfrak a'\), an expression in the listed relation series
and \(X'_0-1\) with restricted multipliers. This proves normality.

The equalities of lengths and the inclusions of old matrix rows in
part C identify the specified tuples in their original order, with
\(e(0)=0\). Iterating (34) gives the polynomial-ideal equivalence.
Evaluating (36) on each new generator and expanding its polynomial
gives the last assertion of the theorem, with each coefficient
evaluated through the original \(\alpha_T\).
\end{proof}

\section{When a new frame coordinate is necessary}

A new dependent generator costs no frame dimension. The following
example shows when a new orthonormal coordinate is unavoidable:
two conjugate points satisfy every polynomial relation but a
restricted series distinguishes them. The characteristic-three
example is due to Gemini 4 Neon (Google, extra high effort); this version
works at every prime and determines the minimum.

\begin{proposition}[A minimum of five frame coordinates]
\leavevmode\label{prop:c6-normal-minimum}\BookResult{A minimum of five frame coordinates}
For every prime \(p\) there are data satisfying all hypotheses
of Theorem~\ref{thm:pff-exists-normal-frame-extension}, with
\(m=4\) and \(j=n_t=M_1=m_\tau=1\), for which the least
possible \(m'\) in its conclusion is five.
\end{proposition}

\begin{proof}
\par\smallskip\noindent\textit{Fields and series.}\enspace
First choose the polynomial coefficient field \(\kappa=k=\mathbf F_p\).
For \(s\) transcendental over \(k\), take the rescaling field
\(P\) and the analytic coefficient field \(E\) to be
\[
 P=k((t^{\mathbb R})),\qquad E=k(s)((t^{\mathbb R})),
 \qquad |t|=\exp(-1).
\]
For the support arithmetic and the field assertion see
Bjorn Poonen~\hypertarget{use-12-395}{}\cite[\S3, Lemmas~1--2 and Corollaries~1--2, pp.~3--4]{work:poonen-1993}
in the author's pagination.
Both fields are spherically complete, hence complete, and
\(P\) realizes every nonnegative norm
(Lemmas~\ref{lem:hahn-spherical} and~\ref{lem:hahn-values-residue}).
Dividing exponents by \(p\) gives \(p\)-th roots in \(P\).
The tuple \(u=(s)\) is an orthonormal \(p\)-basis of \(E\).
Indeed split each Hahn coefficient in the basis \(1,s,\dots,s^{p-1}\)
of \(k(s)\) over \(k(s)^p\) and divide the exponents by \(p\).
The resulting supports remain well ordered. In any nonzero
combination \(\sum_{i<p}s^i c_i^p\), the terms at the least
exponent cannot cancel by this same independence. Its norm is
therefore \(\max_i|c_i|^p\).

To obtain the value field \(P_f\), adjoin an indeterminate \(D\) to
\(E\), give \(E(D)\) the Gauss norm with \(|D|=1\), and complete.
Take \(\iota\) to be the isometric inclusion of \(E\).
The norm is multiplicative since nonzero normalized polynomials
have nonzero product on reduction. The closure of \(E[D,D^{-1}]\)
in \(P_f\) is
\[
 B=E\langle D,D^{-1}\rangle
   =\left\{\sum_{a\in\mathbf Z}c_aD^a:
                 c_a\in E,\ |c_a|\longrightarrow0
                      \text{ as }|a|\to\infty\right\}.
\]
This follows by completing Laurent polynomials in the maximum
coefficient norm. In particular the expansion in \(B\) is unique.

Use the formal series
\[
 w(H)=1-\sum_{i\ge0} H^{p^i},\qquad w(H)^p-w(H)=H.
\]
Put \(y=tD,\ z=y^2w(y)\). The substitution \(H=tD\) gives a
restricted series. We have
\[
 z^p-y^{2p-2}z-y^{2p+1}=0.
\]

\par\smallskip\noindent\textit{The ground frame.}\enspace
Over the chosen \(\kappa\), take both ground lists empty, their
unique index maps, \(\rho=0\), and the constant coefficient maps
\(\alpha,\alpha_T\). The empty basis is absolute over \(k\),
all coefficient bounds hold, the weighted congruence has error
zero, and finite support gives weighted convergence for every
allowed pair of weights. Take \(d_g=0\) and
\(\overline{\mathcal I}=\varnothing\), which are free input data.
Use the lengths of the statement, the perfect subfield \(P\) above,
and
\[
 \begin{gathered}
 M=\operatorname{diag}(1,t^{-1},t,t^{-2}),\qquad
 a=(s,0,0,0),\qquad
 x=(1,D,D^{-1},D^2w(tD)),\\
 f=(Z_0-1,\ Z_1Z_2-1,\ Z_3^p-Z_1^{2p-2}Z_3-Z_1^{2p+1}),
 \qquad T_0=Z_1 .
 \end{gathered}
\]
The sole anchor selects the only dependent row, indexed by zero.
That row vanishes outside its zeroth column. The matrix is lower
triangular with diagonal in \(P^\times\) and first entry one.

For the polynomial Frobenius condition work in the quotient
of \(k[Z_0,Z_1,Z_2,Z_3,W_0]\) by \((f)\). Here \(Z_1\) is
invertible. Set \(b=Z_3/Z_1^2\), so \(b=b^p-Z_1\).
The subring generated over the \(p\)-th powers by \(W_0,Z_1\)
contains \(Z_1^{-1}=(Z_1^{-1})^p Z_1^{p-1}\), hence contains
\(b,Z_3\) as well. It is the whole quotient. Gathering powers
modulo \(p\) and lifting the finitely many coefficient roots
gives exactly the required polynomial expansion modulo \((f)\).

\par\smallskip\noindent\textit{The four tests on the values.}\enspace
The residues of \(x\) are \(1,\bar D,\bar D^{-1},\bar D^2\).
They are linearly independent over \(k(s)\) by the Gauss norm.
Scaling by a largest coefficient proves orthonormality, with
\(x_0=1\). The specialized generator values are
\((1,y,y^{-1},z,s)\), so every listed relation vanishes.
The closed generated ring is \(B\), since the tuple is in \(B\)
and contains \(D,D^{-1}\). Every Laurent expansion gives a
restricted lift with the same norm, using \(X_1\) for positive
powers and \(X_2\) for negative ones. The complementary basis
polynomial evaluates to \(y\). In a relation
\[
                \sum_{i,j<p}s^i(tD)^j c_{ij}^p=0,\qquad c_{ij}\in B,
\]
the \(D\)-exponent modulo \(p\) separates the different \(j\).
At each remaining exponent, cancel \(t^j\) and use independence
of the \(s\)-digits in \(E\). Every Laurent coefficient of every
\(c_{ij}\) is zero. This proves independence over the entire
closed ring.

\par\smallskip\noindent\textit{Why four cannot suffice.}\enspace
The polynomial \(H^p-H-y\) is irreducible over \(E(y)\).
A rational root cannot exist, since a pole of a rational function
\(h\) gives a pole of order divisible by \(p\) for \(h^p-h\),
whereas \(y\) has a simple pole at infinity. Adjoining one root
already splits the separable polynomial, with Galois group a
nontrivial subgroup of the additive group of \(k\). It is
therefore the whole group. In particular the field \(E(y,w(y))\)
has an \(E(y)\)-automorphism taking \(w(y)\) to \(w(y)+1\).

Suppose \(m'=4\). Then the injection \(e\) is bijective, so
\(x'\) is the old tuple in the order specified by \(e\).
The conjugate tuple still lies in the closed unit polydisc
and has zeroth coordinate one since \(e(0)=0\). In characteristic two the changed
coordinate even has norm \(|t|\). Since \(\kappa=\mathbf F_p\),
every output coefficient homomorphism \(\alpha_T'\) is constant
on \(\kappa\). Every specialized relation is thus a polynomial
over \(E\), even with arbitrarily many new dependent rows.
Vanishing at \(x'\) implies vanishing at the conjugate tuple.
Evaluation of restricted multipliers there is defined and
multiplicative, so every member of \(\mathcal R_{F'}\) vanishes
there. But the restricted series
\[
       X'_{e(3)}-(X'_{e(1)})^2w(tX'_{e(1)})
\]
vanishes at \(x'\) and takes the nonzero value \(D^2\) at the
conjugate. This contradicts the asserted kernel identity.
The argument only conjugates polynomial equations. It requires
no continuity of the conjugating automorphism.

\par\smallskip\noindent\textit{An extension with five coordinates.}\enspace
Append the generator \(y^2\), retaining the old four rows with
a zero last column and taking the new last row of \(M'\) to be
\((0,0,0,t^{-3},-t^{-3})\). Thus
\[
       x'_4=t^{-3}(z-y^2)
             =D^2\frac{w(tD)-1}{t},
 \qquad g'_4=t^2X'_3-t^3X'_4.
\]
Append a zero column to \(a\) and the relation \(Z_4-Z_1^2\)
to \(f\), with the natural renaming of old variables.
Keep all other ground data, including the renamed \(T_0\).
The matrix is still normalized and triangular. Polynomial
elimination of \(Z_4\) identifies the quotient with the old one,
so the Frobenius expansion persists. The old inclusions are
the index injections. The family \(\psi\) fixes all old
variables, including \(Z_0,W_0\), and sends \(Z_4\) to \(Z_1^2\).
Elimination gives the polynomial ideal equivalence, and the
new generator evaluates to \(y^2\), exactly the old evaluation
of \(\psi_4\). All old values, distinguished indices and rows
are unchanged. Thus the full generator-value formula holds,
and every new relation vanishes. The reduction of the new
coordinate is \(-\bar D^3\), independent of all four old
residues. This gives orthonormality. The closed generated
ring remains \(B\), so the independence calculation is unchanged.

To verify the restricted kernel exactly, first impose
\(X'_0=1,\ X'_1X'_2=1\). Write \(D\) for \(X'_1\).
The quotient is \(B\langle X'_3,X'_4\rangle\).
Indeed reducing a monomial by \(X'_1X'_2=1\) changes it by
a multiple of \(X'_1X'_2-1\) whose multiplier has norm at most
one, by the finite geometric sum. Summing with the original
restricted coefficients gives a restricted multiplier, and the
remaining Laurent expansion is unique. For any substitution
of a variable by a restricted series \(a\) of norm at most one
in the other variables, the same argument with
\(X^i-a^i=(X-a)\sum_{h<i}X^{i-1-h}a^h\) gives exact elimination.
This also justifies setting \(X'_0=1\).

Here \(X'_0-1\) is the additional generator in the definition
of the restricted ideal. The equation \(Z_1 Z_2-1\) specializes
to \(X'_1 X'_2-1\).
The appended equation now eliminates \(X'_3=D^2+tX'_4\).
After this substitution the old equation for \(Z_3\), divided
by \(t^{2p+1}\), becomes
\[
      t^{p-1}(X'_4)^p-D^{2p-2}X'_4-D^{2p+1}=0.
\]
Let \(b=D^2(w(tD)-1)/t\in B\). This root has norm one.
The left side factors as
\[
 (X'_4-b)\bigl(t^{p-1}(X'_4-b)^{p-1}-D^{2p-2}\bigr).
\]
The second factor is a unit by the geometric series, since
\(|t|^{p-1}<1\) and \(D\) is a unit of norm one with inverse of
norm one. Eliminating \(X'_4=b\) leaves exactly \(B\), embedded
in \(P_f\) by the original evaluation. Thus the restricted
kernel is precisely the required ideal with restricted
multipliers. This proves all the conclusions with \(m'=5\).

To see the role of retaining the four values, allow instead a
change of the fourth generator from \(z\) to \(z-y^2\).
Use \(t^{-3}\) as the last diagonal entry in the four-row
matrix. This gives the normal tuple \((1,D,D^{-1},b)\).
Indeed \(w-1\) solves the same Artin--Schreier equation,
the fourth residue is \(-\bar D^3\), and the last factorization
applies directly with the fourth coordinate in place of \(X'_4\).
The other three values and the two digit calculations are
unchanged. The polynomial substitution \(Z_3\mapsto Z_3-Z_1^2\)
preserves the ideal, but it does not fix the original coordinate
as required by the retraction.
\end{proof}

\section{Where the hypotheses enter}

The next three examples omit one value hypothesis at a time.
For all three examples choose a prime \(p\) and a complete
spherically complete perfect nonarchimedean field \(E\) of
characteristic \(p\) whose norm takes every nonnegative real
value. One concrete choice is the real-exponent Hahn field
\(\overline{\mathbf F}_p((t^{\mathbf R}))\), with
\(|t^r|=\exp(-r)\). Take \(P=E\), \(P_f=E\), \(\iota\) the
identity, and \(\kappa=\mathbf F_p\). Perfectness permits the
empty \(p\)-basis \(u\); take \(j=e_0=e''=n_t=0\),
\(\rho=0\), and the constant coefficient maps
\(\alpha,\alpha_T\). All weighted congruence bounds hold with
constant zero, and all weighted convergence conditions hold.
Set the unused reduced-ideal data to \(d_g=0\) and the empty set.

For the indicated Hahn field, take \(p\)-th roots coefficientwise
and divide the exponents by \(p\). This preserves well-ordered
support and inverts Frobenius. Monomials realize every positive norm.
In a chain of balls a radius-zero ball gives a point in the intersection.
Otherwise, the centres prescribe compatible coefficients below the
exponent cutoffs of the balls. Fill all other coefficients by zero.
If the resulting support had a descending sequence, one cutoff would
already contain its first term and all subsequent terms, contradicting
the well-ordered support of that centre. This is the construction of
Lemma~\ref{lem:hahn-spherical}. Intersecting ultrametric balls are
nested, so it works for pairwise intersecting families. Applying the
same result to a Cauchy sequence gives completeness as in
Theorem~\ref{thm:hahn-standing-complete}.

\paragraph{Removing orthonormality.}
Take \(m=2\), \(M=I_2\), \(M_1=0\), \(m_\tau=0\),
\(x=(1,0)\), and
\[
 f=(Z_0-1,\ Z_1).
\]
The polynomial quotient is \(\mathbf F_p\), so its
Frobenius-generation field holds: each quotient class has a
constant \(p\)-th root. Both relations vanish.
The closed generated ring is \(E\); every element has its
constant norm-bounded lift. Closed-ring \(p\)-independence
with empty \(u,T\) says that \(c^p=0\) implies \(c=0\),
which holds in the field.
All the remaining hypotheses are satisfied, including
\(x_0=1\) and \(|x_l|\leq1\). Any claimed extension would
retain the zero coordinate \(x_1\). The coefficient family
equal to one at its retained index and zero elsewhere would
give the demanded inequality \(1\leq0\), impossible.

\paragraph{Removing relation vanishing.}
Take \(m=1\), \(M=(1)\), \(x=(1)\), \(M_1=m_\tau=0\),
and \(f=(1)\). The polynomial Frobenius-generation
condition is automatic modulo the unit ideal; all other
hypotheses, including orthonormality, independence and
norm-bounded lifting, hold as above.
If an output existed, its polynomial-ideal equivalence at
the constant polynomial \(1\) would give \(1\in(f')\).
Apply the coefficient homomorphism and the generator
substitution to a finite expression of \(1\) in that
polynomial ideal. Evaluation gives zero on every new
relation by the demanded output, but gives one on the
left. This contradicts \(1\ne0\).

\paragraph{Removing closed-ring \(p\)-independence.}
Take \(m=1\), \(M=(1)\), \(x=(1)\), \(M_1=1\), and
\(a=(0)\), with
\[
 f=(Z_0-1,\ W^p),\qquad m_\tau=1,\quad T_0=W.
\]
The quotient \(\mathbf F_p[W]/(W^p)\) has the prescribed
Frobenius-generation: every class is
\(\sum_{j=0}^{p-1}W^jc_j^p\), with constant \(c_j\).
Both analytic relation values are zero, because at \(Y=0\)
the generator \(W\) has value zero. All the other hypotheses
hold, including orthonormality and constant norm-bounded
lifts from \(E\).
Any output must retain \(T_0\) by polynomial renaming.
Its old \(W\)-generator has value zero by the required
polynomial-value identity and old-variable retraction.
Thus the new value of \(T_0\) is still zero.
The \(p\)-independence test with coefficient one at
\(J=1\) and zero at all other indices has sum zero and
a nonzero coefficient. Since \(p\geq2\), that index is
among the required tests. The output independence
condition is impossible.

\subsection{Three distinctions in the proof}

The row used for a dependent append must be \(\beta M\).
For \(M=\bigl(\begin{smallmatrix}1&0\\3&4\end{smallmatrix}\bigr)\),
\(\beta=(1,2)\), and \(V=(1,5)^t\), the correct product
\(\beta MM^{-1}V\) equals \(11\), whereas
\(\beta M^tM^{-1}V\) does not. The coefficients in (23) multiply the rows of \(M\).

In the dual-number ring \(C=\mathbf F_p[\epsilon]/(\epsilon^2)\),
the kernel of evaluation at \(\epsilon=0\) is nonzero and
has square zero. Every element with value one has the form
\(1+a\epsilon\) and its product with \(\epsilon\) is
\(\epsilon\ne0\). Thus the separator does not follow from
Noetherianity and polynomial power generation alone; the
independence implication that gives
\(\mathfrak p=\mathfrak p^2\) is essential.

Finally \(1-X\in E\langle X\rangle\) has
\(\|1-(1-X)\|=1\) and is not a unit, since evaluation at
\(X=1\) annihilates it. The strict inequality in the
Neumann-series argument cannot be replaced by a weak
bound of one.

In Theorem~\ref{thm:pff-frame-enlarges-to-datum}, these restrictions
are met by the frame-value assertions of
Theorem~\ref{thm:pff-frame-values-properties}. One can therefore
use the polynomial retraction to construct the flag generators and
the analytic kernel identity to control their restricted relations.

\endgroup

\chapter{Enlarging an orthonormal flag}\label{chapter:13}
\label{credit-dbed309b937e2a}

At a descent level one knows how to choose elements of a field \(K\)
whose images, after a triangular change of coordinates, give an
orthonormal flag. The descent tests woundness on relations among these
coordinates. It needs a presentation of the \emph{whole} restricted
evaluation kernel and a specified finite-dimensional space of its
reductions. An arbitrary flag comes with algebraic relations and a bound
on small polynomials. To obtain the stronger presentation we may have to
adjoin generators. The point of the construction is to do this at the
given valued point, recovering the old elements of \(K\) individually.

\begin{theorem}[Enlargement to a Frobenius-finite frame datum]
\leavevmode\label{thm:pff-frame-enlarges-to-datum}\BookResult{Enlargement to a Frobenius-finite frame datum}
Let \(k\) be a perfect field of characteristic \(p>0\). Fix a descent
level of top, invariant or flat kind, with its valued point
\(\eta:K\hookrightarrow P\), and let \(F\) be an orthonormal flag
frame of its setting. There is an orthonormal flag frame \(F'\)
of the same setting bearing a Frobenius-finite frame datum, together
with an injection \(e\) of frame indices satisfying \(h'_{e(l)}=h_l\) in
\(K\) for every \(l\). In particular this holds over the scalar field
\(\mathbb F_p\).
\end{theorem}

This enlargement and its use in descent originate in the anonymous resolution
proof~\hypertarget{use-13-39}{}\cite{work:anonymous-resolution-2026}. The accompanying accounts
describe the flag and woundness in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=40}{\emph{Local uniformization}, \S\S8.5--8.6, pp.~40--41},
and the extra ground data in the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=43}{\(F\)-finite paper, \S7.7, pp.~42--43}.

For the passage from analytic coordinates to elements of \(K\), see
\hyperref[part:datum-A]{step 1} and \hyperref[part:datum-B]{step 2} below. For the degree bound and
the reduction space tested for woundness, see
\hyperref[part:datum-C]{step 3} and \hyperref[part:datum-E]{step 5}.
The descent uses the result in Lemma~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1404}{168.2} \href{https://hexagonmath.org/abs/2612.01851}{(Paper~8)}.
\section{A flag at a fixed valued point}

Fix a perfect scalar field \(k\) of characteristic \(p>0\). Let \(K/k\)
be a field with a real-valued nonarchimedean multiplicative valuation
\(v\), and \(\eta:K\hookrightarrow P\) a \(k\)-embedding into an
ultrametric normed field over \(k\) with \(|\eta(g)|=v(g)\).
Take a ground datum \(G\), a valued \(p\)-basis frame
\((t,s,e')\) for \(G,v\) with \(t\in K^n\), and \(s\le j\le n\).
The quantifier here is over \emph{every} descent level \(Y\) for
\(\eta,t,j\) of the chosen kind (top, invariant or flat) with frame
indices \(s,e'\) and ground subfield \(G.\kappa\), as in
Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1216}{164.25} \href{https://hexagonmath.org/abs/2612.01849}{(Paper~6)}.
One does not need a separate smallness or thickness assumption to
enlarge a frame already given on the level.

Write \(T\) for its setting with hull, \(E=T.K'\subset P\) for the
spherically complete coefficient field and \(P_0\subseteq E\) for the
perfect subfield containing elements of every prescribed nonnegative
norm. The field \(P\) is large and in particular spherically complete.
The tuple \(u\in E^j\) is the specified orthonormal \(p\)-basis of \(E\).
The two relevant subfields of \(K\) are
\[
 \kappa_{\rm g}=G.\kappa,\qquad
 \kappa=\kappa_{\rm g}^{p^a}(s^0)\subseteq\kappa_{\rm g}.
\]
The level supplies the exponent \(a\). The approximation
\(\alpha:\kappa\to E\) is defined on the smaller ground \(\kappa\).
The tuple \(b=(s^0,s^\sharp)\) of lengths \(e_0,e''\) is an absolute
\(p\)-basis of \(\kappa\). The images of this field under \(\eta\)
and \(\alpha\) are integral. The maps agree on \(s^0\) and satisfy
\[
 |\eta(s^\sharp_b)-\alpha(s^\sharp_b)|\le\rho<1,\qquad
 |\eta(c)-\alpha(c)|\le\rho_0<1\quad(c\in\kappa).
\]
Write \(t_b\) for the tuple of distinguished base generators of length
\(\ell\). Its images lie in \(E\), and it includes all \(s^0_i\).
Here \(t_b\) consists of the first \(j\) entries of \(t\), and the fibre
dimension is \(m=n-j\). In a general setting with hull the dimensions
are \(n,n',j,m\), and its basis hypothesis gives an absolute \(p\)-basis
\((t_b,y_{\rm hull})\) of \(K\) with \(n=\ell+m\).
Only the equipment of such a setting is used once the flag is given.

\paragraph{What a flag supplies.}
Put \(\mathcal A=\overline{E[\eta(K)]}\), the closure in \(P\).
A flag \(F\) consists of tuples \(h=(h_l)_{l<d}\), \(h^1=(h^1_r)_{r<v_1}\)
in \(K\), a lower triangular \(d\)-square matrix \(A\) and a
\(v_1\)-by-\(d\) matrix \(a_1\) over \(E\).
We use indices starting at zero. We have \(d>0\), \(h_0=A_{00}=1\),
and the diagonal entries of \(A\) lie in \(P_0^\times\). Put
\(x=A\eta(h)\). Then
\[
 \eta(h^1)=a_1\eta(h),\qquad |x_l|\le1,\qquad
 \left|\sum_l c_lx_l\right|=\max_l|c_l|\quad(c\in E^d).
\]
In particular \(x_0=1\). Each \(t_{b,i}\) occurs among \(h^1\), and
each \(s^\sharp_b\) occurs in the concatenation \(z=(h,h^1)\).
The following three assertions are part of the flag.
\begin{enumerate}
\item Every \(y\in\mathcal A\) is \(B(x)\) for some restricted series
\(B\in E\langle X\rangle\) with every coefficient of norm at most
\(|y|\). A series is restricted if for each \(\delta>0\) just finitely
many coefficients have norm at least \(\delta\). This is Tate's
closed-polydisc algebra \hypertarget{use-13-463}{}\cite[\S2]{Tat71}. Evaluation at an integral
tuple in a complete field is obtained by taking polynomial limits.
\item A bound \(N\) works for all \(H\in\mathcal O_E[X]\) with
\(|H(x)|<1\), where \(\mathcal O_E=\{c\in E:|c|\le1\}\).
There exist finitely many \(R_i,H_i\in\mathcal O_E[X]\) with
\(\deg R_i\le N\), \(|R_i(x)|<1\), and every coefficient of
\(H-\sum_i H_iR_i\) of norm \(<1\). This includes any polynomial
presented over \(P\) all of whose coefficients belong to \(\mathcal O_E\).
\item Let \(R=\kappa[h,h^1]\subseteq K\). Its fraction field is \(K\).
Some \(y_1,\ldots,y_q\in R\) make \((t_b,y)\) an absolute \(p\)-basis
of \(R\). Each element has a unique sum of digit monomials in this
tuple times \(p\)-th powers of elements of \(R\). This is the ring
notion of Grothendieck and Dieudonn\'e
\hypertarget{use-13-197}{}\cite[\(0_{\mathrm{IV}}\), Definition~21.1.9, p.~156]{EGA4}. The coefficient roots are unique since \(R\) is a domain.
Specified polynomials \(f_i\in\kappa[Z,W]\), with \(d\) independent
and \(v_1\) dependent variables, generate the exact kernel of
\(\kappa[Z,W]\to R\), \((Z,W)\mapsto z\).
\end{enumerate}

\paragraph{What its Frobenius-finite datum adds.}
The finite ground frame carries the same \(P_0\) inside \(E\), \(u\),
\(s^0,s^\sharp,\alpha,\rho\), the two matrices over \(E\), indices
selecting the \(t_b\) and \(s^\sharp\) among the generators, and the
polynomial relations with their full index sets. It also carries
polynomial representatives of the remaining ring \(p\)-basis and a
deformed ground homomorphism
\(\alpha_T:\kappa\to E[[X,Y]]\). Here \(X\) are analytic frame
variables and \(Y\) are auxiliary dependent variables. The precise
deformation, estimates and Frobenius spanning identity are given in the next section.
For each relation \(f_i\), insert the generator series and apply
\(\alpha_T\) to its coefficients, then set \(Y=0\). Denote the
resulting restricted series by \(r_i^0\). In the Tate algebra put
\[
 \mathcal R=(X_0-1,(r_i^0)_{i<n_f})\subset E\langle X\rangle .
\]
Thus membership means an exact finite sum with restricted multipliers.
A datum on a flag requires that every restricted series vanishing at
its \(x\) belong to \(\mathcal R\). For its degree bound \(N\) it also
requires the specified set
\[
 \overline{\mathcal I}
 =\{\bar B\in\widetilde E[X]:\deg\bar B\le N,\
       \bar B=\operatorname{red}B\ \text{for an integral }B\in\mathcal R\}.
\]
Here \(\widetilde E\) is the residue field and integral means coefficient
norms \(\le1\). Reduction is coefficientwise and is a polynomial by
restrictedness. Finally the number \(m_\tau\) of remaining ring-basis
generators must satisfy \(\ell+m_\tau=n\). All lengths, matrices,
polynomials, ground entries, distinguished indices and the radius must
agree with the flag and setting in the indicated coordinates.

\section{The ground deformation on the given frame}

Let \(V=(1,X_1,\ldots,X_{d-1})^{\mathsf t}\). The analytic generator
series are the components of
\[
 \gamma^{\rm f}=A^{-1}V,\qquad
 \gamma^{\rm d}=Y+a_1\gamma^{\rm f},\qquad
 \gamma=(\gamma^{\rm f},\gamma^{\rm d}).
\]
At \((X,Y)=(x,0)\) they take the values \(\eta(z)\). For each \(s^\sharp_b\)
choose a position \(\nu_b\) in \(z\) representing it. Let \(r_b\) be
the standard row \(e_l\) for a position \(l\) in \(h\), or row \(r\)
of \(a_1\) for a position \(r\) in \(h^1\). Put
\[
 D_b=(r_b-\alpha(s^\sharp_b)e_0)A^{-1},\qquad
 \lambda=\max(\rho,0).
\]
Since \(e_0 A=e_0\), we have \(D_bx=\eta(s^\sharp_b)-\alpha(s^\sharp_b)\).
Orthonormality over \(E\) gives \(|D_{bl}|\le\lambda<1\) for every \(l\).

Hasse's Taylor expansion in a separating variable
\hypertarget{use-13-430}{}\cite[\S2, pp.~217--219]{HS37} and F.~K.~Schmidt's description of
higher derivatives by power-series homomorphisms
\hypertarget{use-13-429}{}\cite[Zusatz, S\"atze~1--2, p.~226]{Schmidt37} give the classical
one-variable construction. Here is the absolute, multivariable
construction on \(\kappa\). For \(q_N=p^N\), iterated digit expansion in
\(b=(s^0,s^\sharp)\) gives unique coefficients in
\(c=\sum_{I<q_N} b^I c_I^{q_N}\), with the inequality imposed in
each coordinate. Indeed iteration decomposes each exponent into its
successive base-\(p\) digits, and successive uniqueness gives uniqueness
for the whole box. On this box define
\[
 \tau(c)=\sum_{I<q_N}(b+U)^I c_I^{q_N}
                 \pmod{(U_i^{q_N})_i}.
\]
Substitution is multiplicative because \((b_i+U_i)^{q_N}=b_i^{q_N}\)
in the quotient: these are precisely the relations for adjoining the
\(b_i\) over \(\kappa^{q_N}\), by the box basis. These maps agree on
smaller boxes, by the same identity applied to the finer expansion.
Their inverse limit is a homomorphism
\(\tau:\kappa\to\kappa[[U]]\) with constant term the identity and
\(\tau(b_i)=b_i+U_i\).

First evaluate the coefficients of \(\tau(c)\) through \(\alpha\)
and then evaluate \(U\) at \(t_*=(0,(D_{b0})_b)\).
This gives a homomorphism \(\alpha_*:\kappa\to E\). Indeed all
coefficients after \(\alpha\) have norm \(\le1\), so terms of positive
degree \(h\) have norm at most \(\lambda^h\); the sums and their Cauchy
products converge in \(E\). In particular
\(|\alpha_*(c)|\le1\) and \(|\alpha_*(c)-\alpha(c)|\le\lambda\).
Next use the homogeneous linear tuple
\[
 L_i=0\quad(s^0_i),\qquad
 L_b=Y_{\nu_b}+\sum_{l>0}D_{bl}X_l\quad(s^\sharp_b),
\]
where \(Y_{\nu_b}=0\) on a frame position and \(Y_{\nu_b}=Y_r\) on
dependent position \(r\). Now set
\[
 \alpha_T(c)=\sum_I \alpha_*([U^I]\tau(c))\,L^I\ \in E[[X,Y]].
\]
Every coefficient uses only finitely many \(I\) since \(L\) has zero
constant term. This is a formal substitution after the convergent
recentering. It fixes the \(s^0_i\) as constants \(\alpha(s^0_i)\).
For \(s^\sharp_b\) it gives \(\alpha(s^\sharp_b)+D_{b0}+L_b
=\gamma_{\nu_b}\), by the displayed row identity and \(e_0A^{-1}=e_0\).

All coefficients are integral. More precisely, give \(X,Y\) weights
\(R_X,\epsilon\) with \(R_X\ge1,\ 0\le\epsilon<1,\ \rho R_X<1\).
Put \(\theta=\max(\lambda R_X,\epsilon)<1\).
Every term of \(L_b\) has weighted norm at most \(\theta\).
Since \(L\) is homogeneous linear and the coefficients from \(\alpha_*\)
are integral, every coefficient of degree \(h>0\), multiplied by
\(R_X^{|I|}\epsilon^{|J|}\) for its \(X^IY^J\), is bounded by
\(\theta^h\). For any positive threshold only finitely many weighted coefficients
have norm at least that threshold. For the difference
\(\alpha_T(c)-\alpha(c)\) the same estimate in positive degree and
the constant estimate \(\lambda\) give the one bound
\(\max(\lambda,\theta)<1\) for all coefficients and all \(c\).
At \(R_X=1,\epsilon=0\) this gives a restricted series after \(Y=0\).
The series before specialization is used formally or at the stated
weights. At \(Y=0\), the restricted series can be evaluated on the
entire closed \(X\)-unit polydisc.

To complete the initial ground frame choose \(Q_b\in\kappa[Z,W]\)
representing \(y_b\in R\) and dependent positions \(j(i)\) for
the anchors \(t_{b,i}\). The anchor row \(a_{1,j(i)}\) equals
\(\eta(t_{b,i})e_0\). Indeed the \(\eta(h_l)\) are \(E\)-independent since
\(A\) is invertible and \(x\) is orthonormal, while \(h_0=1\) and
\(\eta(t_{b,i})\in E\). The constant in the corresponding row for
an \(s_i^0\) is therefore \(\alpha(s_i^0)\). For every polynomial
\(H\in\kappa[Z,W]\), expand \(H(z)\) in the ring \(p\)-basis and lift
its finitely many coefficient roots to polynomials \(C_{IJ}\). The
kernel description of \(R\) gives
\[
 H\equiv\sum_{I,J}\prod_i W_{j(i)}^{I_i}
                \prod_b Q_b^{J_b} C_{IJ}^{\,p}\pmod{(f_i)_i},
       \qquad 0\le I_i,J_b<p.
\]
This polynomial identity modulo the relations supplies the Frobenius
spanning condition. The associated basis series are
\(Q_b^{\alpha_T}(\gamma)\), and \(r_i^0=f_i^{\alpha_T}(\gamma)|_{Y=0}\).
Use \(N\) and the bounded-degree reductions of the resulting restricted
relation ideal for the initial degree and reduction data. Denote this
ground frame by \(\mathfrak F_0\).

The associated dense field model uses \(K=\operatorname{Frac}R\),
finite generation over \(\kappa\), the two ground tuples, and the basis
\((t_b,y)\) of \(K\) established in \hyperref[part:datum-D]{step~4}.
It remembers the embedding \(\eta\), the inclusions of the fixed
\(s^0_i\) among the anchors with \(\eta(t_{b,i})\in E\), and the
integral map \(\alpha\) agreeing there and approximating
\(\eta|_\kappa\) uniformly within \(\rho_0<1\). To take reductions
of relations one needs the additional analytic presentation below.

\section{Proof of the enlargement theorem}

\begin{proof}[Proof of Theorem~\ref{thm:pff-frame-enlarges-to-datum}]
\label{proof:pff-frame-enlarges-to-datum}
\textbf{1. A normal presentation at the given point.}\enspace
\phantomsection\label{part:datum-A}
Both \(E\) and \(P\) are complete. Indeed for any Cauchy sequence a
subsequence with successive tail diameters at most \(2^{-r}\) defines
nested closed balls of these radii. Spherical completeness gives a
point in their intersection, to which the whole sequence converges.
Characteristic \(p\) is inherited by \(P,K\) and the subfield
\(E\) of \(P\). The embedding used for evaluation is the isometric
inclusion \(\iota:E\hookrightarrow P\).

Apply Theorem~\ref{thm:pff-frame-values-properties} to \(T,F\).
Its closed coefficient ring is
\(\mathcal C=\overline{E[x]}\subseteq P\).
In fact \(\mathcal C=\mathcal A\). The entries of \(x\) lie in
\(E[\eta(K)]\), and every element of \(\mathcal A\) is the value of
a restricted series at \(x\), hence a limit of polynomials in \(x\).
Put \(w_b=Q_b^{\alpha_T}(\gamma)(x,0)\).
The theorem gives the orthonormality of \(x\), the implication
\[
  \sum_{I,J}u^I w^J c_{IJ}^p=0,\quad c_{IJ}\in\mathcal C,\
 0\le I_i,J_b<p
       \quad\Longrightarrow\quad c_{IJ}=0\ \text{for all }I,J,
\]
the vanishing of every \(r_i^0(x)\), the restricted lifts on \(\mathcal C\)
with bound \(|y|\), and intrinsic spherical completeness of \(E\).
Its sixth conclusion identifies the coefficient values at the given point, namely
\[
                 \alpha_T(c)(x,0)=\eta(c)\qquad(c\in\kappa).
 \tag{1}
\]
The map on the left first specializes \(Y=0\) in an \(E\)-coefficient
series and then uses \(E\hookrightarrow P\) to evaluate at \(x\).
On \(s^\sharp_b\) this gives \(\gamma_{\nu_b}(x,0)=\eta(s^\sharp_b)\);
on \(s^0_i\) it gives \(\alpha(s^0_i)=\eta(s^0_i)\).
The theorem gives the equality on \emph{all} ground coefficients,
which is the form needed when evaluating the polynomials of the
enlargement.

The first five conclusions and the completeness and isometry just
checked meet the hypotheses of Theorem~\ref{thm:pff-exists-normal-frame-extension}
with valued fields \(E,P\) and algebraic ground \(\kappa\).
It returns a finite ground frame \(\mathfrak G\) over \(E,\kappa\),
a tuple \(x'\) in the \emph{same} \(P\), injections \(e,e_1\) on the
two index sets, and a polynomial \(\psi_i\in\kappa[Z,W]\) for each
new generator. Write \(e^+=e\sqcup e_1\), and \(f'_i,\gamma'_i\)
for its relations and generator series. Its normality says
\[
 \ker\big(E\langle X'\rangle\xrightarrow{X'\mapsto x'}P\big)
        =\mathcal R_{\mathfrak G}.
 \tag{2}
\]
Here \(x'_0=1,\ x'_{e(l)}=x_l,\ e(0)=0\), and \(x'\) is integral and
orthonormal over \(E\). Closed-ring digit independence and vanishing
of the new specialized relations hold as well. The old rows of both
matrices occur at \(e,e_1\), with zeros on the new columns outside
\(e\). The coefficient field data \(P_0,u\), the approximate map
\(\alpha\), radius and ground tuples are retained. The anchor indices
are carried by \(e_1\), ground generator indices by \(e^+\), and the
\(q\) polynomials \(Q_b\) by variable renaming along \(e^+\). The two polynomial conclusions of normal extension read
\[
 \psi_{e^+(i)}=\text{the old variable at }i,\qquad
 H\in(f'_i)_i\ \Longleftrightarrow\ H(\psi)\in(f_i)_i
                \quad(H\in\kappa[Z',W']).
 \tag{3}
\]

\paragraph{2. Recovering the generators in \(K\).}
\phantomsection\label{part:datum-B}
Define \(z'_i=\psi_i(z)\) by the inclusion \(\kappa\subset K\).
Split \(z'=(h',(h^1)')\) into frame and dependent entries. By (3)
we have \(z'_{e^+(i)}=z_i\), in particular \(h'_0=1\).
We must identify these algebraic elements at the valued point.
If \(\psi_i=\sum_\nu c_{i\nu}(Z,W)^\nu\), the last conclusion of
normal extension gives the \emph{numerical} identity
\[
 \gamma'_i(x',0)
   =\sum_\nu\alpha_T(c_{i\nu})(x,0)\,\gamma(x,0)^\nu
   =\sum_\nu\eta(c_{i\nu})\,\eta(z)^\nu
   =\eta(z'_i).
 \tag{4}
\]
This uses (1) on coefficients and the formula for the old generators
on variables. All terms belong to \(P\); the polynomials defining
\(z'\) have coefficients in \(\kappa\).

Write \(A',a_1'\) for the two matrices of \(\mathfrak G\). In (4) the
frame block on the left is \((A')^{-1}x'\) since \(x'_0=1\);
the dependent block is \(a_1'(A')^{-1}x'\). Multiplying by \(A'\)
in the first identity gives
\[
              x'=A'\eta(h'),\qquad \eta((h^1)')=a'_1\eta(h').
\]
Here the triangular matrix is invertible over \(E\) because its
diagonal entries belong to \(P_0^\times\), and \(A'_{00}=1\).
For any \(y\in\mathcal A\), rename the old lift \(B\) by \(X_l\mapsto
X'_{e(l)}\). Its coefficients on the image of the induced injection of
monomials are those of \(B\) and its other coefficients are zero.
Restrictedness and the bound \(|y|\) follow, and evaluation at \(x'\)
gives \(y\) by polynomial approximation.

All new \(z'_i\) belong to \(R\), while each old \(z_i\) occurs among
them. Hence \(\kappa[z']=R\), with fraction field \(K\) and the same
ring \(p\)-basis. All anchors remain dependent entries, and all moving
ground elements occur at the transported indices. For every \(H\in\kappa[Z',W']\), we have \(H(z')=H(\psi)(z)\).
The old polynomial kernel and (3) therefore identify the new
polynomial kernel with \((f'_i)_i\).

\paragraph{3. A degree bound for all small polynomials.}
\phantomsection\label{part:datum-C}
The inclusion \(\mathcal O_E\to\mathcal O_P\) induces a residue-field
injection. All \(x'_l\) are integral. Consider the ordinary polynomial
ideal
\[
 J=\ker\big(\widetilde E[X']\longrightarrow\widetilde P,\
                         X'_l\longmapsto\overline{x'_l}\big).
 \tag{5}
\]
Apply Lemma~\ref{lem:pff-e-relations} to the integral tuple \(x'\).
Here the reductions in that lemma already form the ideal \(J\).
Indeed reduction commutes with evaluation, and lifting the coefficients
of any element of \(J\) gives a small value at \(x'\).
Thus the fixed list obtained by the homogeneous basis argument
(Hilbert~\hypertarget{use-13-221}{}\cite[Theorem~I, p.~450]{work:david-hilbert-zur-theorie-der-algebraischen-gebilde},
in the polynomial-ring form~\hypertarget{use-13-40}{}\cite[Lemma~10.31.1]{p87-Stacks00FN})
provides one degree bound \(N'\) for all \(H\). Take \(N'=0\)
if the list is empty. This completes the flag \(F'\) at \(\eta\).

\paragraph{4. The number of Frobenius coordinates.}
\phantomsection\label{part:datum-D}
The ring \(p\)-basis \(\tau_0=(t_b,y)\) of length \(\ell+q\)
remains a \(p\)-basis of \(K=\operatorname{Frac} R\). For spanning,
write \(a/b=ab^{p-1}/b^p\) and expand the numerator in \(R\).
For independence, clear a common denominator of the coefficient roots
in any relation. Hence the digit monomials form a basis over
\(K^p\). As in the field \(p\)-basis calculation of Matsumura
\hypertarget{use-13-350}{}\cite[\S26]{Mat86}, the length is determined by the number of these
monomials. The hull basis of length \(n\) gives another such basis, so
\[
              p^{\ell+q}=[K:K^p]=p^n,\qquad \ell+q=n .
\]
This calculation works when either block of digits is empty.

\paragraph{5. The space on which descent tests woundness.}
\phantomsection\label{part:datum-E}
Keep the coefficients, deformation, matrices, polynomial presentation,
distinguished indices and basis of \(\mathfrak G\). Set its degree to
\(N'\) and its specified reduction set to
\[
 \overline{\mathcal I}
 =\{\bar B : B\in\mathcal R_{\mathfrak G},\ B\text{ integral},\
                                      \deg\bar B\le N'\}.
 \tag{6}
\]
Neither degree nor reduction set occurs in the definition of the
relations or of their restricted multipliers, so (2) remains true.
It follows from (2) that the series in (6) can be taken to be
precisely the integral restricted series with zero value at \(x'\).
The bound is on their reductions. A representative may have infinitely
many nonzero coefficients. The representation in (2) uses restricted
multipliers with no degree bound. The polynomial kernel (5) supplied
the degree bound for small values. Formula (6) uses that bound to
select the reductions of exact restricted relations.

This gives the required compatibilities. The perfect subfield inside \(E\) maps
onto \(P_0\), the orthonormal coefficient basis is \(u\), both
matrices and the relations are those of \(F'\), the radius, map and
two ground tuples are those of \(T\). The chosen anchors and moving
entries have the prescribed values by (3), the reduction set and
normality follow from (6) and (2), and the transported \(m_\tau=q\)
gives the dimension equality. Finally (3) gives \(h'_{e(l)}=h_l\)
as elements of \(K\). Since the argument applies for every setting
with hull supplied at the level, the proof works for all three kinds.
More generally, over any scalar field of characteristic \(p\) it gives
the same conditional implication from the two input theorems. Perfection
is used for the unconditional frame-value input.
\label{proof:pff-frame-enlarges-to-datum-end}
\end{proof}

\section{Use in descent and examples}

In Lemma~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1404}{168.2} \href{https://hexagonmath.org/abs/2612.01851}{(Paper~8)}, at a small isometric point
one first applies Theorem~\ref{thm:pff-orthonormal-frame-extension}
to the independent singleton \(1\). This gives a flag, and independently
the unit-ball inequality after each large isometric extension of the
ambient field. The present theorem enlarges that flag on the specified
level. In Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1405}{168.3} \href{https://hexagonmath.org/abs/2612.01851}{(Paper~8)} the separate
countable-component criterion, Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1262}{165.44} \href{https://hexagonmath.org/abs/2612.01850}{(Paper~7)}, forces the resulting datum to be wound
under the hypothesis that no polynomial family exists. Woundness tests
polynomial lower unitriangular matrices over
\(\widetilde E^{\rm sep}[t]\), based at the identity, which stabilize
the span of (6) after scalar extension. Woundness says that all these
curves are constant. At the invariant level the finite-pair theorem uses woundness and the
deck hypotheses on \(S_0(Y)\) to obtain a finite origin fibre. The flat level uses
the dichotomy giving a family or a lower state. At the last top level
one obtains the terminal contradiction. Normalization can give a new
ambient field and a new isometric embedding of \(K\) at each step.
The flag and its datum are chosen afresh there. Within each use of the
enlargement \(K,\eta,E,P,\kappa\) stay fixed.
Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1410}{169.1} \href{https://hexagonmath.org/abs/2612.01851}{(Paper~8)} uses this input with scalar field \(\mathbb F_p\);
the Frobenius-finite ground of the family can be imperfect.

\paragraph{The residue field and the degree bound.}
Let \(E=\mathbb F_p((s))\) and \(P=\mathbb F_p(u)((s))\) with the
\(s\)-adic norm and \(u\) transcendental over \(\mathbb F_p\). At
\(x'=(1,u+s,(u+s)^2+s)\) the two polynomials \(X_0-1,X_2-X_1^2\)
take the values \(0,s\). Their reductions generate \(J\) over
\(\mathbb F_p\): the quotient is \(\mathbb F_p[X_1]\), which embeds
by \(X_1\mapsto u\). Thus degree two suffices, and integral multiples
and sums of the two relations still have norm \(<1\) upon evaluation.
Enlarging the \emph{coefficient} residue field to \(\mathbb F_p(u)\)
adds the relation \(X_1-u\). The strict threshold also matters: the
constant \(1\) has value of norm one and nonzero reduction.

\paragraph{Recovering exactly the reduced space and the old coordinates.}
At \(x=1\) in one variable the relation \(X-1\) has a nonzero
reduction of degree one, so even this example rules out choosing the
degree-one reduction set to be empty. Exact recovery of the old
elements needs the retraction (3): over \(\mathbb F_5\), \(t\) and
\(2t\) generate the same polynomial ring in \(\mathbb F_5(t)\), but
are distinct field elements.

\paragraph{Two uniqueness requirements.}
In \(\mathbb F_p(t)\) the digit monomials in \((t,t)\) span over
\(\mathbb F_p(t^p)\), but the exponent vectors \((1,0)\) and \((0,1)\)
give the same element. The actual degree is \(p\), since the distinct
exponent classes modulo \(p\) make \(1,t,\ldots,t^{p-1}\) independent.
This is why the ring basis in the dimension argument needs uniqueness.
A second example explains the need for the all-ground identity (1).
The endomorphisms of \(\mathbb F_p(t)\) taking \(t\) to \(t\) and to
\(t+1\) give different values even on the coefficient \(t\).
In (4) it is (1) that permits replacing every evaluated deformed
coefficient by its image under the specified field embedding.

\begingroup\let\chapter\section\endgroup
\chapter{Finiteness under triangular actions and norm-one retractions}\label{chapter:14}
\label{credit-e97757e49bd74c}
% Written source: GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\begingroup
\allowdisplaybreaks[2]
\section{An invariant denominator}

The polynomial algebra of the reduced fibre will carry a group action
with only constant invariants. Algebraic dependence of the coordinates
supplies equations with leading coefficients in the frame subalgebra.
A fixed vector argument will let us clear these leading coefficients
by a scalar, so that the resulting equations are monic. This is the
input for Theorem~\ref{thm:pff-finite-over-hull}. The other tool in
this chapter, Theorem~\ref{thm:pff-next-norm-one-retraction}, lets
one bring coefficients back to a spherically complete valued subfield
without increasing their norms.

\begin{theorem}[Finiteness from a triangular action and algebraicity]
\leavevmode\label{thm:pff-next-finite-unipotent}\BookResult{Finiteness from a triangular action and algebraicity}
Let \(A\) be a commutative domain over a field \(\kappa\), generated
as a \(\kappa\)-algebra by \(a_0,\ldots,a_{N-1}\), \(N\ge0\). Suppose
\(\Gamma\) is a subgroup of \(\operatorname{Aut}_\kappa(A)\) such that
\(A^\Gamma=\kappa\) and
\[
  g(a_s)-a_s\in\operatorname{span}_\kappa\{a_t:t<s\}
       \qquad(g\in\Gamma,\ 0\le s<N).                       \tag{U1}
\]
Let \(A_0\subseteq A\) be a \(\kappa\)-subalgebra such that
\[
  g(A_0)\subseteq A_0\quad(g\in\Gamma),\qquad
  \text{every }x\in A\text{ is algebraic over }A_0.          \tag{U2}
\]
Algebraicity means that \(x\) satisfies a nonzero polynomial in
\(A_0[T]\). Then \(A\) is a finite
\(A_0\)-module. The group may be infinite and the subalgebra need
not be finitely generated.
\end{theorem}

\begin{proof}
Kolchin's simultaneous triangularization theorem
\hypertarget{use-14-281}{}\cite[\S1, announced on p.~774]{Kolchin1948} gives a common triangular
form for a group of unipotent matrices over an algebraically closed
field (see also Borel~\hypertarget{use-14-70}{}\cite[I, \S4.8]{Bor91}). Here (U1) already
gives a common order over \(\kappa\).
We need its fixed-vector consequence on polynomial expressions in
the \(a_s\).

For each integer \(d\geq0\), let
\(V_d\) be the \(\kappa\)-span in \(A\) of all monomials
\[
 a^I=a_0^{I_0}\cdots a_{N-1}^{I_{N-1}},\qquad
 I_0+\cdots+I_{N-1}\leq d.
\]
These are finite-dimensional spaces, their union is \(A\), and
each is invariant under every \(g\in\Gamma\). Indeed, (U1)
replaces each generator by a linear combination of itself and earlier
generators, so total degree cannot increase.

Order the finitely many exponent tuples in this list by lexicographic
order read from the highest generator index down to the lowest. If a
monomial changes under \(g\), every term of
\(g(a^I)-a^I\) has an earlier exponent tuple in this order:
at the largest index where a replacement occurs, that exponent has
decreased, and all larger exponents are unchanged. Let
\[
 0=W_0\subseteq W_1\subseteq\cdots\subseteq W_q=V_d
\]
be the spans of the successive monomials in this order. The spaces
may repeat because the generators satisfy relations. Nevertheless,
\[
 (g-1)W_t\subseteq W_{t-1}\qquad
 (g\in\Gamma,\ 1\leq t\leq q).                 \tag{U4}
\]
This assertion holds after passing from the polynomial algebra to
\(A\), since it was established on each monomial before taking
its image.

It follows that every nonzero \(\Gamma\)-invariant
\(\kappa\)-linear subspace \(J\subseteq A\) contains a
nonzero fixed element. To see this, choose \(d\) with
\(J\cap V_d\ne0\), and then choose the least \(t\) with
\(J\cap W_t\ne0\). For a nonzero \(v\) in that intersection,
invariance of \(J\) and (U4) give
\[
 g(v)-v\in J\cap W_{t-1}=0\qquad(g\in\Gamma).
 \tag{U5}
\]
No algebraic group, closure of \(\Gamma\), or hypothesis on the
characteristic is needed for this argument.

The anonymous AI-authored resolution proof~\hypertarget{use-14-39}{}\cite{work:anonymous-resolution-2026}
applies this observation to a subspace of common integral multipliers. Write
\(B\subseteq A\) for the elements integral over \(A_0\).
This is a subring containing \(A_0\), by the integral-element
criterion~\hypertarget{use-14-356}{}\cite[Proposition~5.1 and Corollaries~5.2--5.3]{AM69}.
Indeed, adjoining finitely many integral
elements gives a module generated by the bounded powers of those
elements; multiplication by any element of that finite algebra
satisfies a monic polynomial by the determinant argument. Thus sums,
products and negatives of integral elements are integral. In
particular \(B\) is a \(\kappa\)-linear subspace as well.
Define the integrality subspace
\[
 J=\{d\in A_0:\ a_s d\in B\text{ for every }0\leq s<N\}.
 \tag{U6}
\]
It is a \(\kappa\)-linear subspace because \(A_0\) and \(B\)
are closed under addition and multiplication by elements of
\(\kappa\).

We check first that \(J\ne0\). For each generator \(a_s\),
choose a nonzero annihilating polynomial
\[
 c_{s,d_s}T^{d_s}+\cdots+c_{s,0}\in A_0[T],
 \qquad c_{s,d_s}\ne0.
\]
Its degree is positive: a nonzero constant cannot vanish in the
domain \(A\). Set \(q_s=c_{s,d_s}\). Multiplying its equation
at \(a_s\) by \(q_s^{d_s-1}\) shows that \(q_s a_s\)
satisfies the monic equation
\[
 (q_sa_s)^{d_s}
 +\sum_{i=0}^{d_s-1}
     c_{s,i}q_s^{d_s-1-i}(q_sa_s)^i=0.
 \tag{U7}
\]
Thus \(q_sa_s\) is integral. The element
\(d=\prod_{s=0}^{N-1}q_s\) is nonzero, belongs to \(A_0\),
and satisfies
\[
 a_s d=(q_s a_s)\prod_{t\ne s}q_t\in B
 \quad(0\leq s<N).
\]
Hence \(d\in J\). If \(N=0\), use the empty product
\(d=1\); the same assertion is immediate.

We next check that \(J\) is invariant under \(\Gamma\).
Fix \(g\in\Gamma\) and \(d\in J\). Stability of \(A_0\)
gives \(g(d)\in A_0\). Applying \(g\) to a monic equation
over \(A_0\) gives another such equation, so
\(g(B)\subseteq B\). Induct on \(s\). The identity
\[
 a_s g(d)=g(a_s d)-(g(a_s)-a_s)g(d)                 \tag{U8}
\]
has first term in \(B\). The second term is a
\(\kappa\)-linear combination of \(a_tg(d)\), \(t<s\),
by (U1), and those elements are in \(B\) by induction.
For \(s=0\) that combination is empty. Consequently every
\(a_sg(d)\) belongs to \(B\), proving \(g(d)\in J\).

By (U5), this nonzero invariant subspace contains a nonzero element
\(d_0\) fixed by every \(g\in\Gamma\). The invariant
hypothesis gives \(d_0=c\,1_A\) with \(0\ne c\in\kappa\).
As \(c^{-1}\in A_0\) and \(a_s d_0\) is integral, each
\[
 a_s=(a_s d_0)c^{-1}
\]
is integral over \(A_0\). The generators already generate
\(A\) over \(\kappa\), and \(\kappa\subseteq A_0\),
so \(A=A_0[a_0,\ldots,a_{N-1}]\). Choose one monic
integral equation of degree \(e_s\geq1\) for each \(a_s\).
Successively reducing powers with these equations expresses every
element of \(A\) as an \(A_0\)-linear combination of
\[
 \prod_{s=0}^{N-1}a_s^{i_s},\qquad 0\leq i_s<e_s.
 \tag{U9}
\]
This finite family is the required module generating set. In the
empty-generator case it is the singleton \(1\).
\end{proof}

\subsection*{Examples testing the hypotheses}
\paragraph{A positive algebraic model.}
Take \(\kappa=\mathbf F_5(s)\), \(A=\kappa[t]\), and let
\(\Gamma\) consist of all translations \(t\mapsto t+c\),
\(c\in\kappa\). Use the ordered generators \((1,t)\).
Then (U1) holds. The only invariant polynomials are constants:
if a nonconstant polynomial \(f(t)\) of degree \(d\) were fixed by
every translation, the polynomial \(f(t+U)-f(t)\) in \(U\)
over \(\kappa(t)\) would have infinitely many roots but a nonzero
coefficient of \(U^d\). Put \(A_0=\kappa[t^5]\).
It is stable since \((t+c)^5=t^5+c^5\), and \(t\) is
integral over it. The module basis \(1,t,\ldots,t^4\)
exhibits the conclusion.
For \(N=0\), the algebra generated over \(\kappa\) by the
empty tuple is \(\kappa\); the required module generator is \(1\).

\paragraph{Omitting the invariant hypothesis.}
Let \(A=\kappa[t,t^{-1}]\), \(A_0=\kappa[t]\), and
\(\Gamma=\{1\}\), with ordered generators \((t,t^{-1})\).
All the other conditions hold, including algebraicity, but \(A\)
is not finite over \(A_0\). Indeed, a monic equation for
\(t^{-1}\), multiplied by the corresponding power of \(t\),
would give a polynomial identity whose value at \(t=0\) is
\(1=0\). A finite algebra is integral by the determinant argument,
so this proves nonfiniteness.

\paragraph{Omitting stability of the subalgebra.}
Let \(\kappa\) be infinite, \(A=\kappa[x,y]\), and let
\(\Gamma\) be all independent translations of \(x\) and \(y\).
The ordered generators \((1,x,y)\) satisfy (U1), and the same
polynomial-in-a-translation-parameter argument, first in \(x\)
and then in \(y\), gives \(A^\Gamma=\kappa\).
Set \(A_0=\kappa[x,xy]\). Its fraction field is
\(\kappa(x,y)\), so all elements of \(A\) are algebraic
over \(A_0\). But translation of \(x\) by \(1\) sends
\(xy\) to \(xy+y\), and \(y\notin A_0\): after
setting \(x=0\), every polynomial in \(x,xy\) is constant.
Moreover \(A\) is not finite over \(A_0\). The two elements
\(x,xy\) are algebraically independent, as substitution sends
distinct monomials \(U^iV^j\) to distinct monomials
\(x^{i+j}y^j\). Hence \(A_0/(x,xy)\simeq\kappa\),
whereas \(A/(x,xy)A\simeq\kappa[y]\) is infinite-dimensional.
Finiteness would pass to this quotient, a contradiction.

\paragraph{Omitting triangularity.}
For an infinite field \(\kappa\), use
\(A=\kappa[t,t^{-1}]\), \(A_0=\kappa[t]\), and all
scalings \(t\mapsto ct\), \(c\in\kappa^\times\).
The invariants are constants: for any nonzero Laurent exponent
\(n\), some \(c\in\kappa^\times\) satisfies \(c^n\ne1\).
The subalgebra is stable and all elements of \(A\) are algebraic
over \(A_0\). The first generator \(t\) in the tuple
\((t,t^{-1})\) fails (U1), and the preceding monic-equation
argument again proves nonfiniteness.

\paragraph{Omitting algebraicity.}
Let \(\kappa\) be infinite, \(A=\kappa[t]\),
\(A_0=\kappa\), and take all translations, with generators
\((1,t)\). The invariants and stability conditions hold, but
\(t\) is transcendental over \(A_0\) and the monomials
\(1,t,t^2,\ldots\) are linearly independent. Thus module
finiteness fails.

\section{Extending the identity functional}

For a valued field \(K\), spherical completeness means that every
nonempty nested family of nonempty closed balls has a common point.
The radii may be arbitrary nonnegative real numbers. Two intersecting
ultrametric balls are nested, so one can equivalently require a family
with pairwise nonempty intersections to have a common point.

\begin{theorem}[A norm-one linear retraction]\leavevmode\label{thm:pff-next-norm-one-retraction}\BookResult{A norm-one linear retraction}
Let \(K\) be a spherically complete subfield of a nonarchimedean
normed field \(L\), with the induced absolute value. There is a
\(K\)-linear map \(\pi:L\to K\) such that
\[
             \pi(c)=c\quad(c\in K),\qquad
             |\pi(x)|\le |x|\quad(x\in L).                 \tag{U3}
\]
Its operator norm is one.
\end{theorem}

\begin{proof}
Extend the identity on \(K\subseteq L\) by Ingleton's
nonarchimedean Hahn--Banach theorem~\hypertarget{use-14-241}{}\cite[pp.~41--45]{Ingleton52}.
Its norm is one. To include a trivial absolute value and possibly
incomplete \(L\), recall the one-dimensional step
(Robert~\hypertarget{use-14-22}{}\cite[IV, \S4.7, pp.~194--195]{Robert2000}).
Choose a maximal \(K\)-linear extension \(f:V\to K\) satisfying
\[
 |f(v)|\leq|v|\qquad(v\in V).
 \tag{U10}
\]
Such an extension exists by Zorn's lemma, since the identity satisfies
(U10) and a chain of compatible maps has its union as an upper bound.
If \(x\in L\setminus V\), form the balls
\[
 B_v=\{y\in K:|y-f(v)|\leq|x-v|\}.
 \tag{U11}
\]
They are nested because
\[
 |f(v)-f(w)|
 \leq|v-w|
 \leq\max\{|x-v|,|x-w|\}.                       \tag{U12}
\]
Indeed for \(|x-v|\le|x-w|\), the centre of \(B_v\) lies in
\(B_w\), hence \(B_v\subseteq B_w\). By spherical completeness choose
\[
 y\in\bigcap_{v\in V} B_v.
 \tag{U13}
\]

On the direct sum \(V\oplus Kx\) define
\[
 f'(v+cx)=f(v)+cy.                                \tag{U14}
\]
This linear map is contractive on \(V\). For \(c\ne0\), set
\(w=-c^{-1}v\in V\). Then (U13) gives
\[
 \begin{split}
 |f'(v+cx)|
 &=|c|\,|y-f(w)|\leq |c|\,|x-w|\\
 &=|v+cx|.
 \end{split}                                      \tag{U15}
\]
This contradicts maximality. Thus \(V=L\) and \(\pi=f\) satisfies
(U3), with norm attained at \(1\).
\end{proof}

For a concrete retraction, take \(L=\mathbf F_5[\alpha]/(\alpha^2-2)\)
and \(K=\mathbf F_5\), with trivial absolute values. The quadratic
is irreducible since \(2\) is a nonsquare. The only nonempty balls
in \(K\) are singletons and \(K\), so \(K\) is spherically complete.
The map \(a+b\alpha\mapsto a\) is contractive and fixes \(K\), although
\(\pi(\alpha^2)=2\) and \(\pi(\alpha)^2=0\). In the coefficient
arguments the identity \(\pi(cx)=c\pi(x)\) is used for \(c\in K\).
The projection on residue fields used in Lemma~\ref{lem:pff-f-descent}
has a simpler purpose: it acts coefficientwise on a finite polynomial
identity, where no norm bound is needed.
\endgroup
\chapter{Finite reduction over the polynomial hull}\label{chapter:15}
\label{credit-ef26b37e91addd}
% Written source: GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\begingroup
\allowdisplaybreaks[2]
\def\Frac{\operatorname{Frac}}
\def\sn#1{\left\lVert #1\right\rVert}
\def\res#1{\overline{#1}}
\def\kk{\kappa}
\def\Span{\operatorname{span}}

\section{Polynomial approximation on the fibre}

Let \(k\) be a perfect field of characteristic \(p>0\). Work with the
valued Taylor setting and hull used to construct an orthonormal frame in
Chapter~\ref{credit-8132b1c4166462}. Write \(\eta:K\hookrightarrow P\)
for the given point, \(N\) for the valued coefficient field in \(P\),
and \(H:K\to P\langle Z_1,\ldots,Z_m\rangle\) for the hull, the
expansion on the closed unit fibre with constant term \(\eta h\) at
\(h\in K\). Here and below a restricted series is one whose
coefficients tend to zero, its Gauss norm \(\sn f\) is the supremum of
their absolute values, and \emph{integral} means of Gauss norm at most
one. The residue field of a valued field \(F\) is \(\kk_F\). The Taylor and translation
identities for this setting are given immediately after the theorem.

\begin{theorem}[Finite reduction over the hull]\leavevmode\label{thm:pff-finite-over-hull}\BookResult{Finite reduction over the hull}
Assume the unit-ball estimate \eqref{eq:orth}. Let \(h_1,\ldots,h_M\in K\)
and a lower triangular matrix \(A\in\operatorname{Mat}_M(N)\) give an
orthonormal flag: the diagonal entries belong to \(P_0^\times\),
where \(P_0\subseteq N\) is the distinguished perfect norm-surjective
subfield, and the elements
\[
                x_a=\sum_l A_{al}\eta(h_l)
\]
are integral and satisfy \(\lvert c_a\rvert\le\lvert\sum_b c_bx_b\rvert\)
for every \(c\in N^M\). Suppose the tuple \(h\) has both of the
following properties.
\begin{enumerate}
\item Every fibre coordinate \(Z_l\) belongs to the \(P\)-linear span
of \(H(h_1),\ldots,H(h_M)\).
\item There are \(m\) integral series \(Y_l\) in the \(N\)-linear span
of the same family such that
\(\lvert G_I\rvert\le\sn{G(Y)}\) for every polynomial \(G\in P[Z]\)
and every coefficient \(G_I\).
\end{enumerate}
Put \(r_a=\sum_l A_{al}H(h_l)\). There are finitely many integral
polynomials \(b_1,\ldots,b_s\in P[Z]\) such that, for each integral
polynomial \(G\in P[Z]\), there are integral polynomials
\(c_1,\ldots,c_s\in P[V_1,\ldots,V_M]\) with
\begin{equation}\label{eq:target}
       \left\lVert G(Z)-\sum_{i=1}^{s}c_i(r_1,\ldots,r_M)b_i(Z)
                    \right\rVert<1 .
\end{equation}
The same \(b_i\) serve for all \(G\). This includes empty tuples
whenever the hypotheses hold.
\end{theorem}

The strict inequality means that the two sides of the approximation
have identical reductions. The proof in the anonymous AI-authored
resolution development~\hypertarget{use-15-39}{}\cite{work:anonymous-resolution-2026} establishes
finite generation first over an enlarged residue field.
\begin{enumerate}
\item Realize a generic point of the closed fibre by two isometries.
Their comparison controls the entries of the flag matrix
(Lemma~\ref{lem:pff-f-compatible}).
\item Let these comparisons act on the residue polynomial ring. One
flag gives triangular generators, the other supplies a stable
subalgebra, and generic points force the common invariants to be
constant (Lemma~\ref{lem:pff-f-group}).
\item Use the second span hypothesis to prove algebraicity. The
triangular action then gives finiteness, which descends to
\(\kk_P\). Lifting module generators gives the polynomials in
\eqref{eq:target} (Lemmas~\ref{lem:pff-f-algebraic}--\ref{lem:pff-f-lifting}).
\end{enumerate}

\paragraph{Taylor data on the base and the fibre.}
Write \(N\subseteq L\subseteq P\), with \(L\) the closed Taylor field
containing \(\eta(K)\). The large ambient field \(P\) is algebraically
closed, spherically complete and norm-surjective onto \(\mathbb R_{\ge0}\).
Its norm is trivial on \(k\), and its prescribed uncountable independent
residue family in particular makes \(\kk_P\) infinite. Put
\(R_0=N[\eta(K)]\), \(M_0=N(\eta(K))=\Frac(R_0)\), and let
\(\overline{R_0}\) be the metric closure in \(P\). It lies in \(L\).

The Taylor map \(\tau:L\to P[[X_1,\ldots,X_d]]\), \(d=n+n'\), has
constant coefficient \(x\) on \(x\in L\), coefficients of norm at most
\(|x|\), and sends the entries of the specified orthonormal \(p\)-basis
of \(L\) to their translates by \(X_i\).
For the orthonormal \(p\)-basis \(u_1,\ldots,u_j\) of \(N\) put
\(s_i=\tau(u_i)-u_i\). These are the base substitution series.
The unit-ball estimate referred to in the theorem says that for
every integral \(N\)-orthonormal tuple \(y_b\in\overline{R_0}\), every
large isometric extension \(i:P\hookrightarrow Q\), every tuple of
bounded series \(c_b\in Q[[U_1,\ldots,U_j]]\), and every \(a\),
\begin{equation}\label{eq:orth}
   \sn{c_a}\le
   \left\lVert\sum_b c_b(i_*s)\,i_*\tau(y_b)\right\rVert .
\end{equation}
Here \(i_*\) acts on coefficients. Theorem~\ref{thm:pff-forall-orthonormal}
supplies the estimate in the frame construction. For each isometric
\(k\)-automorphism \(g\) of such a \(Q\) fixing \(i\eta(K)\), the
Taylor action gives integral tuples \(\Theta(X)\), \(\Sigma(U)\)
vanishing at zero. Their linear parts have determinants of norm one,
and \(\Sigma\) is a polydisc automorphism. They
satisfy
\[
 ((gi)_*\tau(\eta h))(\Theta)=i_*\tau(\eta h),\qquad
 ((gi)_*s_b)(\Theta)=\Sigma_b(i_*s).
\]

The hull is a \(k\)-algebra map. Its nonconstant coefficients at
\(h\ne0\) have norms strictly less than \(|\eta h|\), and \(H\) is
constant on the distinguished base subfield of \(K\). The fibre lift
\(\lambda\) is an integral tuple of \(d\) series in \(Z\), vanishing at
zero. It satisfies \(s(\lambda)=0\) and
\(\tau(\eta h)(\lambda)=H(h)\). By
Theorem~\ref{thm:pff-next-restriction-isometric}, the map
\(R(x)=\tau(x)(\lambda)\) is an isometric ring homomorphism on \(L\),
is the inclusion as constant series on \(N\), has constant term \(x\)
on every \(x\in L\), and has restricted
values on \(\overline{R_0}\). In particular
\(r_a=R(x_a)\) are integral restricted series.

\begin{definition}[Frame reduction algebra]\leavevmode\label{def:pff-f-frame}\BookResult{Frame reduction algebra}
For an isometric extension \(i:P\hookrightarrow Q\), put
\(H_Q=i_*H\), \(B=i(A)\), \(r_a^Q=i_*r_a\) and
\[
 V_Q=\Span_Q H_Q(K),\qquad D_Q=\kk_Q[Z_1,\ldots,Z_m],
 \qquad C_Q=\kk_Q[\res{r_1^Q},\ldots,\res{r_M^Q}]\subseteq D_Q .
\]
The bar denotes coefficientwise reduction of integral restricted
series, which produces a polynomial; see Bosch~\hypertarget{use-15-72}{}\cite[\S\S2.2, 3.1]{Bos14}
for reduction on the closed polydisc. The span \(V_Q\) is a
\(Q\)-algebra by multiplicativity of \(H_Q\). It contains \(Q[Z]\)
by the first span hypothesis.
\end{definition}

The hull translation hypothesis applies at every point \(z\) of the
closed unit fibre after every large extension \(i\). It supplies a
\(k\)-automorphism \(g\) of \(Q\) with
\(g(i\eta h)=H_Q(h)(z)\), \(|g(a)-a|<|a|\) for \(a\ne0\), and
\[
       \left\|\sum_b g(c_b)H_Q(h_b)\right\|
             =\left\|\sum_b c_bH_Q(h_b)\right\|
\]
for all finite families \(c_b\in Q,\ h_b\in K\).
The hull norm is also invariant under isometric \(k\)-automorphisms
fixing \(i\eta(K)\). We shall compare a hull translation with the
ordinary isometry which fixes \(i(N)\). Their agreement on \(i\eta(K)\)
allows us to use the Taylor action on the base.

\section{From generic evaluation to an integral change of flag}

The points used here are ordinary points in a larger residue field.
Algebraic independence of their residues makes simultaneous evaluation
of all the restricted series over \(P\) isometric.

\begin{lemma}[Closed-unit generic evaluation]\leavevmode\label{lem:pff-f-generic}\BookResult{Closed-unit generic evaluation}
Let $i:P\hookrightarrow Q$ be isometric between complete valued fields
with infinite $\kk_P$. If $z\in(Q^\circ)^m$ has residue algebraically
independent over $\kk_P$, then every restricted series $f$ over $P$
satisfies $|(i_*f)(z)|=\sn f$. Such a residue tuple exists for every
finite $m$ if $|\kk_P|<|\kk_Q|$. Once one exists, all such tuples form
a Zariski-dense subset of affine $m$-space over $\kk_Q$. Restricted
evaluation on the closed unit polydisc converges, preserves sums and
products, and commutes with polynomial reduction on integral series.
\end{lemma}

\begin{proof}
We use the closed-polydisc algebra of Tate~\hypertarget{use-15-463}{}\cite[\S2]{Tat71}, with
the coefficient norm and polynomial reduction of restricted series
\hypertarget{use-15-73}{}\cite[\S\S5.1.3--5.1.4]{BGR84}. The coefficient tails of a restricted series tend uniformly to zero.
At an integral tuple this gives convergence in \(Q\) and preserves
the ring laws by polynomial approximation. An integral series reduces
to a polynomial, since only finitely many coefficients have norm one.
Reduction commutes with evaluation. Divide \(f\ne0\) by a largest
coefficient. Its nonzero reduction cannot vanish at the independent
residues, so the normalized value has norm one. Rescaling realizes
the Gauss point~\hypertarget{use-15-496}{}\cite[\S2.2]{Ber90}.

After finitely many adjunctions the relative algebraic closure
of \(\kk_P\) with the chosen elements still has cardinality
\(|\kk_P|\). The strict inequality therefore lets us choose a new
transcendental residue at each step.

If $t$ is one independent tuple, then $t+a$ is independent over $\kk_P$
for every $a\in\kk_P^m$. A polynomial over $\kk_Q$ vanishing on all
these tuples becomes, after translating by $t$, a polynomial vanishing
on the full grid $\kk_P^m$. Repeated use of the one-variable root
bound~\hypertarget{use-15-322}{}\cite[IV, \S1]{Lan02} shows that it is zero, since $\kk_P$ is
infinite. This proves density.
All assertions for $m=0$ reduce to the corresponding assertion about a
constant and the single empty tuple.
\end{proof}

\begin{lemma}[Full flag invariance]\leavevmode\label{lem:pff-f-flag-invariant}\BookResult{Full flag invariance}
In any valued Taylor setting with large \(P\) and \eqref{eq:orth},
let \(h,A\) be an orthonormal flag. The following holds before choosing
a hull. For every large isometric extension \(i:P\hookrightarrow Q\)
and isometric \(k\)-automorphism \(g\) of \(Q\) fixing \(i\eta(K)\)
pointwise, all entries of
\[
 i(A)g(i(A))^{-1}\quad\hbox{and}\quad g(i(A))i(A)^{-1}
\]
have norm at most one.
\end{lemma}

\begin{proof}
The lower-triangular matrix $A$ is invertible over $N$; write $A^{-1}=E$.
Use the canonical bounded Taylor map $\tau_N$ for the orthonormal
$p$-basis $u$ of $N$. Its construction and formal uniqueness are proved
for arbitrary such fields in Lemma~\ref{lem:pff-o-points}.
Formal uniqueness also gives
$\tau|_N=\tau_N(s)$: these maps have the same constants and the same
images of the absolute $p$-basis. This uses no hull assumption.

Put $S(c)=c(i_*s)$, $X_b=i_*\tau(x_b)$ and
$E_l'=i_*\tau(\eta(h_l))$. Let $C_{al}=i_*\tau_N(A_{al})$ and
$D_{lb}=i_*\tau_N(E_{lb})$, which are bounded series in $j$ variables.
The identities $x=A\eta(h)$ and $\eta(h)=Ex$ give
\[
 X_a=\sum_l S(C_{al})E_l',\qquad
 E_l'=\sum_b S(D_{lb})X_b.
\]
The Taylor action supplies integral zero-constant tuples
$\Theta$ and $\Sigma$, the latter a polydisc automorphism, such that
the operator $\mathcal U_g(F)=(g_*F)(\Theta)$ fixes every $E_l'$ and
\[
 \mathcal U_g(S(c))=S\bigl((g_*c)(\Sigma)\bigr).
\]
The second identity follows by composing the base action with \(c\), using formal
associativity of zero-constant substitution. Set
\[
 n_b(U)=\sum_l (g_*C_{al})(\Sigma(U))D_{lb}(U).
\]
Every $n_b$ is bounded: the finite factors are bounded and integral
zero-constant substitution is norm-nonincreasing. The preceding identities
give $\mathcal U_g(X_a)=\sum_bS(n_b)X_b$.
On the other hand $\sn{\mathcal U_g(X_a)}\leq1$ because
$|x_a|\leq1$, the Taylor coefficients on $x_a$ are bounded by one,
$g$ is isometric, and $\Theta$ is integral with zero constants.
The $x_b$ lie in $R_0$, are integral and orthonormal over $N$.
Property \eqref{eq:orth} therefore gives $\sn{n_b}\leq1$ for every $b$.
Their constant coefficients are
\[
 (n_b)_0=\sum_lg(i(A_{al}))i(E_{lb}),
\]
since $\Sigma(0)=0$. This proves the entrywise bound for
$g(i(A))i(A)^{-1}$. Apply the same conclusion to $g^{-1}$ and then apply
the isometry $g$ to its entries to obtain the bound for
$i(A)g(i(A))^{-1}$. The case $M=0$ has no indexed inequalities.
\end{proof}

\begin{lemma}[Generic-point isometry fixing $N$]\leavevmode\label{lem:pff-f-fixing}\BookResult{Generic-point isometry fixing N}
For the hull described above, let $Q$ be a large isometric extension with
$|P|<|\kk_Q|$. At every integral $z$ with residue independent over
$\kk_P$, there is an isometric $k$-automorphism $\sigma$ of $Q$ such that
\[
 \sigma(i(c))=i(c)\quad(c\in N),\qquad
 \sigma(i(\eta(h)))=H_Q(h)(z)\quad(h\in K).
\]
\end{lemma}

\begin{proof}
A small-subfield isometry can be extended in the large ambient field by
Theorem~\ref{PFF-ISO}, in the maximal-field setting of Kaplansky and
Poonen~\hypertarget{use-15-254}{}\cite[Thms.~4--5]{Kap42}\hypertarget{use-15-395}{}\cite[\S4]{Poo93}. To apply it we
first need an isometry on the compositum which agrees with closed-fibre
evaluation. On $R_0$ define $\phi(x)=(i_*R(x))(z)$. The restriction theorem makes
$R(x)$ restricted for $x\in R_0$, multiplicative and additive, with
$R(c)=c$ for $c\in N$. Lemma~\ref{lem:pff-f-generic} shows
$|\phi(x)|=\sn{R(x)}=|x|$. Thus $\phi$ is an injective unital ring map
fixing $N$ through $i$. It extends uniquely by fractions to an isometric
embedding of $M_0=\Frac(R_0)$ into $Q$. The latter equality follows
because the fraction field of the generated ring is precisely the field
generated by $N$ and $\eta(K)$.

Identify $M_0$ with $i(M_0)\subseteq Q$. Its cardinality is at most
$|P|<|\kk_Q|$. Since $P$ is infinite, also
$\aleph_0<|\kk_Q|$. Theorem~\ref{PFF-ISO} supplies an isometric automorphism $\sigma$ of $Q$
extending this embedding. It fixes $i(N)$ and hence $k$, since
$k\subseteq P_0\subseteq N$. Finally $R(\eta(h))=H(h)$ gives the
displayed identity. Only restricted values on $R_0$ were evaluated at
the closed-unit point; no such evaluation on all of $L$ was required.
\end{proof}

\begin{lemma}[Compatible hull automorphisms]\leavevmode\label{lem:pff-f-compatible}\BookResult{Compatible hull automorphisms}
For the same $Q$ and $z$, there are a $k$-automorphism $g$ of $Q$ and
integral matrices $U,U'$ such that, simultaneously,
\begin{gather*}
 |g(a)-a|<|a|\quad(a\ne0),\qquad
 g(i(\eta(h)))=H_Q(h)(z)\quad(h\in K),\\
 \left\lVert\sum_bg(c_b)H_Q(h_b)\right\rVert
 =\left\lVert\sum_bc_bH_Q(h_b)\right\rVert
 \quad\hbox{for all finite families},\\
 g(B)=UB,\qquad g^{-1}(B)=U'B.
\end{gather*}
\end{lemma}

\begin{proof}
Apply the hull translation hypothesis at this integral \(z\) to obtain \(g\) with the first three stated properties. In particular $g$ is
isometric: the strict inequality on nonzero elements and the ultrametric
inequality imply $|g(a)|=|a|$.
Take $\sigma$ from Lemma~\ref{lem:pff-f-fixing}. Then
$\alpha=g^{-1}\circ\sigma$ is an isometric $k$-automorphism fixing
$i(\eta(K))$. Since every entry of $A$ belongs to $N$, we have
$\alpha(B)=g^{-1}(B)$. Lemma~\ref{lem:pff-f-flag-invariant} gives
integral matrices
$g^{-1}(B)B^{-1}$ and $B(g^{-1}(B))^{-1}$.
Applying $g$ to the second gives the integral matrix $g(B)B^{-1}$.
Set $U=g(B)B^{-1}$ and $U'=g^{-1}(B)B^{-1}$. Their defining identities
give the two required matrix equations. It is the hull translation \(g\) that
acts trivially on leading terms. The isometry \(\sigma\) was chosen to
fix \(i(N)\).
\end{proof}

\section{The action on the residue polynomial ring}

The field automorphism \(g\) acts on the scalars of expressions
\(\sum_b c_bH_Q(h_b)\) while the series \(H_Q(h_b)\) themselves
are held fixed. This action need not be the coefficientwise action
on a power series in the fibre variables. Its reduction will supply
a polynomial automorphism.

\begin{definition}[Norm-preserving coefficient action]\leavevmode\label{def:pff-f-action}\BookResult{Norm-preserving coefficient action}
Let $e:K\to Q[[Z]]$ be a unital ring map with restricted values, and
let $V=\Span_Q e(K)$ contain the coordinates $Z_l$. Call an automorphism
$g$ of $Q$ compatible with $e$ if it is globally graded-trivial,
$|g(a)-a|<|a|$ for $a\ne0$, and preserves the norms of all finite
coefficient combinations:
\[
 \left\lVert\sum_b g(c_b)e(h_b)\right\rVert
 =\left\lVert\sum_b c_be(h_b)\right\rVert.
\]
For \(e=H_Q\), Lemma~\ref{lem:pff-f-compatible} gives such an
automorphism above every point with independent residues.
\end{definition}

\begin{lemma}[Induced polynomial automorphism]\leavevmode\label{lem:pff-f-reduction-action}\BookResult{Induced polynomial automorphism}
For a compatible $g$, coefficient action defines a semilinear isometric
ring automorphism $\Phi_g$ of $V$, and a $\kk_Q$-algebra automorphism
$\gamma_g$ of $\kk_Q[Z]$, satisfying
\[
 \Phi_g\left(\sum_bc_be(h_b)\right)=\sum_bg(c_b)e(h_b),\qquad
 \gamma_g(\res f)=\res{\Phi_g(f)}\quad(f\in V,\ \sn f\leq1).
\]
Its inverse is $\gamma_{g^{-1}}$. If $z$ is integral and
$g(e(h)(0))=e(h)(z)$ for every $h$, then any polynomial $q$ fixed by
$\gamma_g$ satisfies $q(\res z)=q(0)$.
\end{lemma}

\begin{proof}
If two finite representations of the same element differ, their
difference has norm zero. The assumed norm identity makes the coefficient
transforms of that difference have norm zero too. Thus $\Phi_g$ is
well-defined and isometric. Applying the same identity to coefficients
$g^{-1}(c_b)$ proves the corresponding properties for $g^{-1}$.
These two transformations are inverse. They are additive and semilinear.
Multiplicativity follows by expanding two finite sums and using
$e(h)e(h')=e(hh')$; they send $1$ to $1$ and constants $c$ to $g(c)$.

All elements of $V$ are restricted. Polynomial reduction maps its unit
ball onto $\kk_Q[Z]$, since $Q[Z]\subseteq V$ and every residue
coefficient has an integral lift. Its kernel is exactly
$\{f\in V:\sn f<1\}$: a nonzero restricted series attains its norm.
The isometric automorphism preserves this kernel and unit ball, so descends
to a ring automorphism. Graded-triviality makes the induced map on
$\kk_Q$ the identity, proving the algebra assertion and the inverse
description.

Evaluation at \(z\) can be taken in the completion of \(Q\).
The hypothesis \(e(h)(z)=g(e(h)(0))\) puts each of these values in
\(Q\), hence so too every finite linear combination. The finite-tail
estimate of Lemma~\ref{lem:pff-f-generic} applies there.
For $f=\sum_bc_be(h_b)$ the point hypothesis gives
\[
 \Phi_g(f)(z)=\sum_bg(c_b)e(h_b)(z)=g(f(0)).
\]
If $q$ is fixed, lift it to an integral polynomial $f\in Q[Z]\subseteq V$.
Reducing this identity, using the evaluation compatibility of
Lemma~\ref{lem:pff-f-generic} and the trivial residue action of $g$,
gives $q(\res z)=q(0)$.
\end{proof}

\begin{lemma}[Normalized flags and triangular action]\leavevmode\label{lem:pff-f-normalized}\BookResult{Normalized flags and triangular action}
Over a spherically complete, norm-surjective field $Q$, any finite tuple
of restricted series $e_s$ has an orthogonal flag $F_s$ with
$F_s-e_s$ in the span of earlier entries, equal spans at every initial
segment, and
\[
 \left\lVert\sum_s c_sF_s\right\rVert
 =\max_s |c_s|\sn{F_s}.
\]
For $F_s\ne0$ choose $|\lambda_s|\sn{F_s}=1$; for $F_s=0$ put
$\lambda_s=0$. Set $v_s=\lambda_sF_s$. Integral vectors in any initial
span reduce to the span of the corresponding $\res{v_s}$. If the
coordinates lie in the full span, the $\res{v_s}$ generate $\kk_Q[Z]$
as an algebra. If $e_s=e(h_s)$ as above, every compatible $g$ satisfies
\[
 \gamma_g(\res{v_s})-\res{v_s}
 \in\Span_{\kk_Q}\{\res{v_j}:j<s\}.
\]
\end{lemma}

\begin{proof}
Use the closest-point criterion and spherical-completeness argument of
Bosch, G\"untzer and Remmert~\cite[\S2.4.4, Proposition~2 and
Lemmas~3--4, pp.~102--103]{BGR84}. Construct the flag successively. Suppose the earlier nonzero $F_j$ are
orthogonal. Their span $E$ is isometric to a finite product of copies of
$Q$ with weighted maximum norm, and is spherically complete: a nested
family of its balls gives one nested family in each coordinate of $Q$.
For the next $e_s$, let $\delta=\inf_{w\in E}\sn{e_s-w}$.
Choose decreasing radii $r_n>\delta$ tending to $\delta$, and
$w_n\in E$ with $\sn{e_s-w_n}<r_n$. The balls
$\{w\in E:\sn{w-w_n}\leq r_n\}$ are nested by the ultrametric
inequality. Their common point $w_0$ satisfies
$\sn{e_s-w_0}=\delta$. Put $F_s=e_s-w_0$.

For any $w\in E$ and $c\ne0$, minimality gives
$\sn{w+cF_s}\geq |c|\delta$. If $\sn w>|c|\delta$, strict
ultrametric equality gives $\sn{w+cF_s}=\sn w$; otherwise the preceding
lower bound and the upper bound give equality with $|c|\delta$.
This proves the maximum formula, also for $c=0$ and $F_s=0$.
The construction preserves all initial spans and proves the finite
induction. Every $F_s$ remains restricted.

After normalization, the nonzero $v_s$ are orthonormal. An integral
vector in any initial span has a representation using these nonzero
$v_s$ with all coefficient norms at most one. Reduction gives the span
assertion. Applying it to the integral coordinates $Z_l$ places each
residue coordinate in the span of the $\res{v_s}$, proving algebra
generation. The zero family causes no problem.

For the last assertion write $F_s=e(h_s)+w$ with $w$ in the earlier
span. The semilinear action fixes $e(h_s)$ and preserves every earlier
span. If $F_s\ne0$, put $\mu=g(\lambda_s)/\lambda_s$; then
$|\mu|=1$ and $\res\mu=1$ by graded-triviality. The difference
\[
 \Phi_g(v_s)-\mu v_s
 =g(\lambda_s)\bigl(\Phi_g(w)-w\bigr)
\]
lies in the earlier span and is integral, because its two left-hand
terms have norm one. The span assertion gives the required residue
relation. If $F_s=0$, then $v_s=0$ and the relation is immediate.
\end{proof}

\begin{lemma}[A triangular group with constant invariants]\leavevmode\label{lem:pff-f-group}\BookResult{A triangular group with constant invariants}
For a hull and flag as in Theorem~\ref{thm:pff-finite-over-hull} and a large extension with $|P|<|\kk_Q|$, choose
a normalized flag $v_s$ for $e_s=H_Q(h_s)$. There is a subgroup
$\Gamma\subseteq\operatorname{Aut}_{\kk_Q}(D_Q)$ such that
\[
 \gamma(\res{v_s})-\res{v_s}
 \in\Span_{\kk_Q}\{\res{v_j}:j<s\},\qquad
 \gamma(C_Q)\subseteq C_Q,
 \qquad D_Q^\Gamma=\kk_Q.
\]
\end{lemma}

\begin{proof}
For every residue tuple $w$ independent over $\kk_P$, choose an integral
lift $z$ and the compatible $g,U,U'$ of
Lemma~\ref{lem:pff-f-compatible}. Let $\Gamma$ be the subgroup generated
by the induced automorphisms $\gamma_g$.
Lemma~\ref{lem:pff-f-normalized} proves the triangular relation for
each generator and its inverse, since $g^{-1}$ is also compatible.
Each such map preserves all earlier spans. Composing two maps with the
triangular relation preserves it: expand
$\phi\psi(v)-v=\phi(\psi(v)-v)+(\phi(v)-v)$.
It therefore holds for the whole generated group.

For a reduced frame generator,
\[
 \Phi_g(r_a^Q)=\sum_l g(B_{al})H_Q(h_l)
             =\sum_bU_{ab}r_b^Q.
\]
The matrix $U$ is integral, so reduction lies in $C_Q$. The same argument
with $U'$ handles the inverse. Thus the group preserves $C_Q$.

If $q\in D_Q$ is fixed by the group, it is fixed by the chosen map
for every independent residue tuple $w$. Lemma~\ref{lem:pff-f-reduction-action}
gives $q(w)=q(0)$ for all such $w$. These tuples exist because
$|\kk_P|\leq|P|<|\kk_Q|$, and are Zariski dense by
Lemma~\ref{lem:pff-f-generic}. Hence the polynomial $q-q(0)$ is zero.
Conversely the group consists of $\kk_Q$-algebra automorphisms, so fixes
every scalar. This proves the invariant assertion, including $m=0$.
\end{proof}

\section{From algebraic dependence to polynomial approximations}

We now have a group with constant invariants. To apply
Theorem~\ref{thm:pff-next-finite-unipotent} to \(C_Q\subseteq D_Q\)
we still need algebraicity. This is where the integral tuple from the
\(N\)-span enters, with its polynomial inequalities over \(P\).

\begin{lemma}[Algebraicity over the reduced frame]\leavevmode\label{lem:pff-f-algebraic}\BookResult{Algebraicity over the reduced frame}
For every isometric extension $P\hookrightarrow Q$, every element of
$D_Q$ is algebraic over the subalgebra $C_Q$.
\end{lemma}

\begin{proof}
Return to the \(m\) integral series \(Y_l\) from the second span
hypothesis of Theorem~\ref{thm:pff-finite-over-hull}. Each is an
\(N\)-linear combination of the \(H(h_a)\), so \(Y_l=R(y_l)\) for
an \(N\)-linear combination \(y_l\) of the \(\eta(h_a)\) in \(R_0\).
Since \(A\) is invertible over \(N\), write \(y_l=\sum_b e_{lb}x_b\)
with \(e_{lb}\in N\). Isometry of \(R\) and orthonormality of the
\(x_b\) give \(\lvert e_{lb}\rvert\le\lvert y_l\rvert=\sn{Y_l}\le1\).
Thus \(Y_l=\sum_b e_{lb}r_b\) is an integral linear combination of
the frame series. It is restricted and its reduction belongs to the
reduced frame algebra.

The Gauss inequality implies that the $\res{Y_l}$ are algebraically
independent over $\kk_P$. Indeed, a nonzero polynomial relation can be
lifted with integral coefficients and one coefficient of norm one; its
restricted value would have norm below one, contradicting that coefficient
inequality. This independence persists over $\kk_Q$: the injective map
$\kk_P[T]\to\kk_P[Z]$ stays injective after tensoring with the field
$\kk_Q$. Thus $C_Q$ contains $m$ algebraically independent elements
of $\kk_Q[Z]$.

The fraction field $\kk_Q(Z)$ has transcendence degree $m$. It is
algebraic over the field generated by these $m$ independent
elements~\cite[VIII, \S1]{Lan02}.
Every element of $D_Q$ therefore satisfies a nonzero polynomial over
that field. Clearing its finitely many denominators gives a nonzero
polynomial with coefficients in the polynomial algebra generated by the
$\res{i_*Y_l}$, which is contained in $C_Q$. This is precisely
algebraicity over $C_Q$; no integrality has yet been inferred.
\end{proof}

\begin{lemma}[Descent of polynomial module finiteness]\leavevmode\label{lem:pff-f-descent}\BookResult{Descent of polynomial module finiteness}
Let $\kk\hookrightarrow\Lambda$ be any field extension and let
$f_1,\ldots,f_M\in\kk[Z_1,\ldots,Z_m]$. If $\Lambda[Z]$ is a finite
module over $\Lambda[f]$, then $\kk[Z]$ is a finite module over $\kk[f]$.
\end{lemma}

\begin{proof}
This is descent of finite generation along a faithfully flat map
\hypertarget{use-15-40}{}\cite[Lemma~10.83.2(1), Tag~\StackTag{03C4}]{Stacks}: the extension
\(\kk[f]\to\Lambda[f]=\Lambda\otimes_\kk\kk[f]\) is faithfully flat,
and scalar extension takes \(\kk[Z]\) to \(\Lambda[Z]\). Here is the
coefficient argument. Finiteness implies that each $Z_l$ is integral over $\Lambda[f]$.
For completeness, choose finite module generators and write multiplication
by $Z_l$ as a matrix on them. The adjugate identity for that matrix
shows that its monic characteristic polynomial annihilates all generators,
and hence $1$ and the entire module. Thus we have a relation
\[
 Z_l^d+\sum_{a<d}q_a(f)Z_l^a=0,
 \qquad q_a\in\Lambda[V_1,\ldots,V_M].
\]
Choose a $\kk$-linear retraction $\rho:\Lambda\to\kk$ with
$\rho(1)=1$, by extending $1$ to a vector-space basis. Here \(\rho\) is a linear
projection between the residue fields when the lemma is applied. Only linearity over the smaller
field enters. Apply $\rho$ coefficientwise to the
polynomial identity in $Z$. Every $f_i$ has
coefficients in $\kk$, so the result is
\[
 Z_l^d+\sum_{a<d}(\rho_*q_a)(f)Z_l^a=0.
\]
It is a monic relation over $\kk[f]$. All coordinates are thus integral
over $\kk[f]$. If their monic degrees are $d_l$, repeated reduction
of powers shows that the finitely many monomials
$\prod_lZ_l^{a_l}$, $0\leq a_l<d_l$, span $\kk[Z]$ as a module over
$\kk[f]$. For $m=0$ the empty monomial $1$ suffices. No finiteness of
the coefficient-field extension was assumed.
\end{proof}

\begin{lemma}[Residue finiteness and strict polynomial approximation]\leavevmode\label{lem:pff-f-lifting}\BookResult{Residue finiteness and strict polynomial approximation}
Let $P$ be complete and $r_1,\ldots,r_M$ integral restricted series in
$m$ variables. The ring $\kk_P[Z]$ is a finite module over
$\kk_P[\res r]$ if and only if there are finitely many integral
polynomials $b_i\in P[Z]$ such that every integral polynomial $G\in P[Z]$
admits integral polynomials $c_i\in P[V_1,\ldots,V_M]$ with
\[
 \left\lVert G-\sum_i c_i(r)b_i\right\rVert<1.
\]
The $b_i$ are uniform in $G$, and all coefficients lie in $P$.
\end{lemma}

\begin{proof}
Suppose the module is finite, and choose polynomial generators
$\beta_i\in\kk_P[Z]$. Lift their finitely many coefficients to $P^\circ$,
giving integral polynomials $b_i$. For a given integral $G$, its residue
has an expression
$\res G=\sum_i q_i(\res r)\beta_i$ with $q_i\in\kk_P[V]$, by the
definition of the generated coefficient algebra. Lift these finitely
many coefficients to obtain integral polynomials $c_i$. The error is
an integral restricted series with zero polynomial reduction. A nonzero
restricted series attains its norm, so zero reduction forces that norm
to be strictly less than one. The zero error also has this property.
This proves the stated uniform approximation.

Conversely, lift any polynomial over $\kk_P$ to an integral polynomial
$G$ over $P$ and apply the assumed approximation. Reducing the strict
error gives $\res G=\sum_i\res{c_i}(\res r)\res{b_i}$. Thus the
fixed finite family $\res{b_i}$ generates the entire residue polynomial
ring as a module over $\kk_P[\res r]$. Both lifts use only finitely many coefficients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-finite-over-hull}]
Choose a large isometric extension $Q$ with $|P|<|\kk_Q|$, using the
construction in Theorem~\ref{PFF-BIG}. The norm on \(P\) is trivial on \(k\), as required there.
The coordinate-span clause and Lemma~\ref{lem:pff-f-normalized} give
a finite tuple $\res{v_s}$ generating the domain $D_Q=\kk_Q[Z]$.
Lemma~\ref{lem:pff-f-group} supplies a subgroup $\Gamma$ acting
triangularly on these generators, preserving $C_Q$, and with
$D_Q^\Gamma=\kk_Q$. Lemma~\ref{lem:pff-f-algebraic} proves that every
element of $D_Q$ is algebraic over $C_Q$.

Every hypothesis of Theorem~\ref{thm:pff-next-finite-unipotent}
has now been checked for the field $\kk_Q$, the domain
$D_Q$, the subgroup $\Gamma$, the finite generating tuple
$\res{v_s}$ and the subalgebra $C_Q$. It follows that $D_Q$ is
a finite $C_Q$-module.

Reduction of restricted series commutes with the isometric coefficient
embedding. Hence $\res{r_a^Q}$ is the image of $\res{r_a}$ under
$\kk_P[Z]\to\kk_Q[Z]$. Lemma~\ref{lem:pff-f-descent} gives finiteness
of $\kk_P[Z]$ over $\kk_P[\res r]$ in the original residue field.
Finally Lemma~\ref{lem:pff-f-lifting} supplies the uniform integral
polynomials $b_i$ and, for every integral $G$, the integral coefficient
polynomials $c_i$ over $P$ giving the strict approximation \eqref{eq:target}.
\end{proof}

In Theorem~\ref{thm:pff-orthonormal-frame-extension} the flag is
chosen after enlarging a prescribed finite set to capture both span
hypotheses. The present theorem supplies polynomial approximation for
that same flag. Theorem~\ref{thm:pff-tate-span-of-flag-basis} then
uses this approximation to obtain the bounded Tate representation.
\endgroup
\chapter{Constructing an orthonormal frame}\label{chapter:16}
\label{credit-8132b1c4166462}

At a level of the descent, the elements of the function field \(K\)
have two realizations. Their values at the given point lie in a
valued field \(P\), and their expansions along its polydisc fibre
are restricted power series over \(P\). The coefficient field
\(N\subseteq P\) controls the norm at the point. Theorem~\ref{thm:pff-orthonormal-frame-extension}
constructs a single ordered list in \(K\) that extends prescribed
independent elements, presents the closed algebra of their values
with exact coefficient bounds, and gives a finitely generated
model of \(K\) with an absolute \(p\)-basis. Its other conclusion, the unit-ball estimate~\eqref{eq:frame-unit-estimate},
holds before a frame has been chosen.

This is the frame construction in the anonymous resolution proof.
The LLM-generated account of local uniformization accompanying the proof describes a frame
and its role in the descent in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=40}
{\S\S8.5--8.6, construction~(d), pp.~40--41}. For its use over
\(F\)-finite fields see the accompanying
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=42}
{account of the descent in \S7.7, p.~42}~\hypertarget{use-16-39}{}\cite{p79-anonymous}.
GPT-6 Astra supplied the written reconstruction
and the rank bounds and examples at the end of the chapter.
The next step in the descent is
Theorem~\ref{thm:pff-frame-enlarges-to-datum}, which retains the
chosen entries in an enlarged frame carrying finite Frobenius data.
Both results enter the normalized family in Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1410}{169.1} \href{https://hexagonmath.org/abs/2612.01851}{(Paper~8)}.
Finiteness for pairs above the same base values, including points
from different blocks, enters that family through
Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1126}{156.2} \href{https://hexagonmath.org/abs/2612.01849}{(Paper~6)}.

\begingroup
\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\section{The valued point and its polydisc hull}

Let \(p\) be prime and \(k\) a field of characteristic \(p\).
The definitions below also apply when \(k\) is imperfect.
The frame existence theorem assumes \(k\) is perfect.
Let \(\eta:K\hookrightarrow P\) be a \(k\)-embedding from a field
extension into a nonarchimedean normed \(k\)-field. We use
multiplicative valuations and unital ring homomorphisms.

\paragraph{The point and its ground fields.}
An absolute \(p\)-basis \(b\) of a ring \(D\) here means a
finite tuple such that each \(z\in D\) has an expansion
\[
 z=\sum_I b^I a_I^p,\qquad a_I\in D,\qquad 0\le I_i<p,
\]
with a unique family of roots \(a_I\). An orthonormal \(p\)-basis of a normed field is an integral tuple
with such expansions satisfying
\[
 |a_J|^p\le\left|\sum_I b^I a_I^p\right|
 \qquad\text{for every family }(a_I)\text{ and every }J.
\]
The expansion and this bound already imply uniqueness by subtraction.

A ground \(G\) for a valuation \(v:K\to\mathbb R_{\geq0}\)
consists of a subfield \(\kappa_G\subseteq K\), a finite absolute
\(p\)-basis of \(\kappa_G\), finite generation of \(K\) over
\(\kappa_G\), and triviality of \(v\) on \(\kappa_G^\times\).
The valuation \(v\) is \emph{thick} if for every finite family
\(b_1,\ldots,b_d\in K\) linearly independent over \(K^p\) there is
a number \(c>0\) such that
\[
 c\,v(a_i)^p\leq v\!\left(\sum_jb_j a_j^p\right)
 \qquad(a\in K^d,\ 1\le i\le d).
\]
Here independence tests the entries \(b_i\) themselves. In the
definition of a \(p\)-basis it tests all their digit monomials.
Write \(\widetilde P\) for the residue field of the norm valuation.
A subset \(S\subseteq P\) is small if
\(\max(\#S,\aleph_0)<\#\widetilde P\).
The embedding \(\eta\) is a \emph{small isometric point} for \(v\) and its ground
\(G\) if \(v\) is thick and nontrivial, \(\eta(K)\) is small, and
\(|\eta(g)|=v(g)\) for every \(g\in K\). Nontriviality means that
some element has value different from \(0\) and \(1\).

\paragraph{Fields and series.}
A field is spherically complete if every nonempty family of
pairwise intersecting nonempty closed balls has common intersection.
A nonarchimedean normed \(k\)-field \(Q\) is large if it is
algebraically closed, spherically complete, has norm range
\(\mathbb R_{\ge0}\), is trivially valued on \(k\), and contains
an uncountable subset \(D\) on which every nonzero polynomial
over \(k\) in finitely many distinct members has value of norm one.
Throughout, a large isometric extension is an isometric \(k\)-embedding
\(i:P\hookrightarrow Q\) into such a \(Q\).

For series in finitely many variables use the coefficient supremum
\(\|f\|_{\rm G}=\sup_I |f_I|\). Bounded series have finite
supremum, integral series have all coefficients of norm at most one,
and restricted series have only finitely many coefficients of norm
at least \(\delta\) for each \(\delta>0\). An integral tuple
has entries of norm at most one, coefficientwise for series.
For a complete coefficient field \(E\) we write
\(E\langle Z\rangle\) for the algebra of restricted series in \(Z\)
with this norm, the closed-polydisc algebra of
Tate~\hypertarget{use-16-463}{}\cite[\S2]{work:john-tate-rigid-analytic-spaces}.
Write \(C(c)\) for a constant series and \(i_*f\) for coefficient
extension. Substitution by series with zero constant terms is formal.
Evaluation at a point \(a\) means \(\sum_I f_Ia^I\), used for bounded
series on the open unit polydisc or restricted series on the closed
unit polydisc in a complete field. The respective coordinate
conditions are \(|a_i|<1\) and \(|a_i|\le1\).

\paragraph{The ultrametric setting.}
Fix nonnegative \(n,n',j\), write \(d=n+n'\), and use \(X\) for
\(d\) variables, \(U\) for \(j\) variables. The \(U\)-variables belong to the base of the polydisc family.
The \(X\)-variables record Taylor expansion in the ambient field.
We require the following data.

\begin{enumerate}
\item We have subfields
\[
 \begin{gathered}
 k\subseteq B_0=k(t)\subseteq K,\qquad
 k\subseteq P_0\subseteq N\subseteq L\subseteq P,\\
 \eta(B_0)\subseteq N,\qquad\eta(K)\subseteq L,
 \end{gathered}
\]
where \(t=(t_1,\ldots,t_\ell)\) generates \(B_0\) as a field
over \(k\). Thus \(N\) contains \(\eta(t_i)\) for every \(i\).
Here \(P_0\) is perfect with norm range \(\mathbb R_{\ge0}\),
\(N\) is spherically complete, and \(L\) is closed and small in \(P\).
There are orthonormal \(p\)-bases \(u\) of \(N\) and
\(\varepsilon\) of \(L\), of lengths \(j\) and \(d\).

\item For approximation of the ground field we are given
subfields \(\kappa,\kappa_*\) of \(K\), with
\(\kappa^{p^a}\subseteq\kappa_*\subseteq\kappa\) for a given
integer \(a\ge0\). Each has trivial norm under \(\eta\) and
\(K\) is finitely generated over each. Their respective absolute
\(p\)-bases are \(s\) and \((s^0,s')\), with lengths \(e\) and
\(e_0+e''\). Here \(s^0\) has length \(e_0\), each of its entries
occurs in \(t\), and the remaining tuple is \(s'\).
A ring homomorphism \(\alpha:\kappa_*\to N\) and real numbers
\(\rho,\rho_0<1\) satisfy
\[
 \begin{gathered}
 |\alpha(c)|\le1,\qquad |\eta(c)-\alpha(c)|\le\rho_0
       \quad(c\in\kappa_*),\\
 \alpha(s_i^0)=\eta(s_i^0)\quad(1\le i\le e_0),\qquad
 |\eta(s'_b)-\alpha(s'_b)|\le\rho\quad(1\le b\le e'').
 \end{gathered}
\]
These are data of the Taylor setting. The subfield \(\kappa_G\)
chosen with the point can differ from \(\kappa\).

\item There is a ring map \(\operatorname{tay}:L\to P[[X]]\) whose value at \(x\in L\)
has constant term \(x\) and all coefficients of norm at most \(|x|\),
and \(\operatorname{tay}(\varepsilon_i)=C(\varepsilon_i)+X_i\).
There is a \(k\)-algebra map
\(\Phi:K\to P[[X_1,\ldots,X_n]]\) such that for each \(h\),
\(\operatorname{tay}(\eta h)\) equals \(\Phi(h)\) viewed in \(P[[X]]\)
by inclusion of the first \(n\) variables.
In particular its constant term is \(\eta h\) and its coefficients
are bounded by \(|\eta h|\). For each integer \(b\ge0\), index
\(1\le l\le n\) and real \(c>1\), there are finite lists
\(h_r\in K,\ a_r\in P\) with
\[
 |a_r|\,|\eta h_r|\le c\quad\text{for all }r,\qquad
 [X^I]\sum_r a_r\Phi(h_r)=[X^I]X_l
 \quad(0\le I_i<p^b\text{ for all }1\le i\le n).
\]

\item The \emph{base substitution} is the tuple with entries
\(\operatorname{st}_i=\operatorname{tay}(u_i)-C(u_i)\).
For every bounded \(f\in P[[U]]\) we require
\(\|f(\operatorname{st})\|_{\rm G}=\|f\|_{\rm G}\).
For every large isometric extension \(i:P\hookrightarrow Q\),
\(i_*\operatorname{st}\) maps the open unit \(d\)-polydisc of \(Q\) onto its
open unit \(j\)-polydisc.

For each such \(i\) and each isometric \(k\)-automorphism \(g\)
of \(Q\) fixing \(i\eta(K)\) pointwise there are integral tuples
\(\tau\in Q[[X]]^d\), \(\sigma\in Q[[U]]^j\), both vanishing at
zero, with the determinants of both linear parts of norm one, such that
\[
 \begin{aligned}
 ((g i)_*\operatorname{tay}(\eta h))(\tau)
     &=i_*\operatorname{tay}(\eta h) &&(h\in K),\\
 ((g i)_* \operatorname{st}_b)(\tau)&=\sigma_b(i_* \operatorname{st}) &&(1\le b\le j).
 \end{aligned}
\]

\item For every \(h\in K^\times\) and every integer \(b\ge0\)
there are finitely many \(c_r\in B_0,\ a_r\in K\) satisfying
\[
 |\eta(c_r a_r^{p^b})|\le|\eta h|\quad\text{for each }r,\qquad
 \left|\eta\left(h-\sum_r c_r a_r^{p^b}\right)\right|<|\eta h|.
\]
For every integral \(x\) in the compositum \(N(\eta(K))\)
and every polynomial \(f\in N[V]\) with integral coefficients,
\[
 |f(x)|<1,\quad |f'(x)|=1
 \quad\Longrightarrow\quad
 \exists c\in N,\quad |x-c|<1.
\]
\end{enumerate}

\paragraph{Restriction to the fibre.}
A \emph{setting with hull} adds the following data to the
ultrametric setting. The fibre has \(m\geq0\) variables \(Z\).
The field \(P\) is large, \(n=\ell+m\), and for some
\(y^\natural\in K^m\), \((t,y^\natural)\) is an absolute \(p\)-basis of \(K\).
We use this basis to pass later from \(K\) to a finitely generated
\(\kappa_*\)-subalgebra with the same digit expansions.

\begin{enumerate}
\item In \(m\) variables \(Z\), the hull is a \(k\)-algebra map
\(\mathcal H:K\to P[[Z]]\) with restricted values,
\(\mathcal H(h)_0=\eta h\), and
\[
 |\mathcal H(h)_I|<|\eta h|\quad(h\ne0,\ I\ne0),\qquad
 \mathcal H(h)=C(\eta h)\quad(h\in B_0).
\]
Each \(Z_l\) belongs to the \(P\)-linear span of \(\mathcal H(K)\).

\item For a large isometric extension \(i:P\hookrightarrow Q\) write
\(H_i(h)=i_*\mathcal H(h)\). Say that a \(k\)-automorphism \(g\) of \(Q\) preserves the
hull norm on coefficients if
\[
 \left\|\sum_r g(c_r)H_i(h_r)\right\|_{\rm G}
  =\left\|\sum_r c_r H_i(h_r)\right\|_{\rm G}
\]
for all finite lists \(c_r\in Q,\ h_r\in K\).
For every \(i\) and every \(z\) in the closed unit \(m\)-polydisc
of \(Q\) there exists such a \(g\) for which
\[
 |g(a)-a|<|a|\quad(a\in Q^\times),\qquad
 g(i\eta h)=H_i(h)(z)\quad(h\in K).
\]
For every \(i\) the same norm identity must also hold for every
isometric \(k\)-automorphism of \(Q\) fixing \(i\eta(K)\)
pointwise.

\item There is an integral tuple \(\lambda\in P[[Z]]^d\)
with zero constant terms and
\[
 \operatorname{tay}(\eta h)(\lambda)=\mathcal H(h)
       \quad(h\in K),\qquad \operatorname{st}_i(\lambda)=0\quad(1\le i\le j).
\]
There is an integral tuple \(Y\in P[[Z]]^m\), each entry in
the \(N\)-linear span of \(\mathcal H(K)\), such that
\[
 |G_I|\le\|G(Y)\|_{\rm G}
 \qquad(G\in P[Z],\ \text{every multi-index }I).
\]
\end{enumerate}
All these lists may be empty when their lengths permit it.
Use the metric closure of the generated ring
\[
 \mathcal A=\overline{N[\eta(K)]}\subseteq L.
\]
The inclusion holds because \(L\) is a closed subfield of \(P\)
containing both \(N\) and \(\eta(K)\).

\paragraph{Orthonormality over the unit ball.}
The unit-ball assertion concerns families before any generators of
\(\mathcal A\) have been chosen.
For any \(q\ge0\) take an integral tuple \(y\in L^q\) with
entries in \(\mathcal A\) satisfying
\[
 |a_b|\le\left|\sum_{l=1}^q a_l y_l\right|
 \qquad(a\in N^q,\ 1\le b\le q).
\]
For every large isometric extension \(i:P\hookrightarrow Q\) and
every tuple of bounded series \(c_l\in Q[[U]]\), the estimate to be proved is
\begin{equation}\label{eq:frame-unit-estimate}
 \|c_b\|_{\rm G}\le
 \left\|\sum_{l=1}^q c_l(i_*\operatorname{st})\,
                 i_*\operatorname{tay}(y_l)\right\|_{\rm G}
 \qquad(1\le b\le q).
\end{equation}
The coefficients of a bounded series need not attain their supremum.

\paragraph{The frame.}
An \emph{orthonormal flag frame} consists of the following data
for the same embedding and coefficient field.
\begin{enumerate}
\item A positive length \(M\), a tuple \(h\in K^M\) starting
with \(1\), and a lower triangular matrix \(A\) with entries in
\(N\), nonzero diagonal entries in \(P_0\), and \(A_{00}=1\). We index this tuple from zero.
The tuple \(x_a=\sum_bA_{ab}\eta(h_b)\) is integral and satisfies
\(|c_a|\leq|\sum_b c_bx_b|\) for all \(c\in N^M\).
\item Every \(z\in\mathcal A\) equals \(f(x)\) for a restricted
series \(f\in N\langle V_0,\ldots,V_{M-1}\rangle\) with
\(|f_I|\leq|z|\) for every coefficient.
\item There is one integer \(D\ge0\) such that every integral
\(G\in N[V_0,\ldots,V_{M-1}]\) with \(|G(x)|<1\) admits finitely many
integral polynomials \(H_s,R_s\) over \(N\) for which
\[
 \left\|G-\sum_sH_s R_s\right\|_{\rm G}<1,\qquad
       \deg R_s\leq D,\qquad |R_s(x)|<1 .
\]
The degrees are total degrees. The number of terms may depend on \(G\).
\item A finite tuple \(h^1\in K^{M_1}\) and a matrix \(a\in N^{M_1\times M}\)
satisfy \(\eta(h^1_r)=\sum_ba_{rb}\eta(h_b)\). Every \(t_i\) occurs in \(h^1\), and every entry of \(s'\)
occurs in \(h\) or \(h^1\).
\item The ring
\(A_{\rm alg}=\kappa_*[h,h^1]\subseteq K\)
has fraction field \(K\). There is a finite tuple \(v^\prime\) in this
same ring such that \((t,v^\prime)\) is an absolute
\(p\)-basis of \(A_{\rm alg}\). Each element has a unique
\(p\)-monomial expansion with all coefficient roots in
\(A_{\rm alg}\).
\item A finite list of polynomials over \(\kappa_*\) generates
the kernel of the evaluation map
\(\kappa_*[V_0,\ldots,V_{M-1},V'_1,\ldots,V'_{M_1}]
 \longrightarrow K\) at \((h,h^1)\).
Its image is \(A_{\rm alg}\).
\end{enumerate}

\begin{theorem}[Complete orthonormal-frame extension]
\leavevmode\label{thm:pff-orthonormal-frame-extension}\BookResult{Complete orthonormal-frame extension}
Let \(k\) be any perfect field of characteristic \(p>0\). At every
small isometric point \(\eta:K\hookrightarrow P\), for all
\(n,n',j,m\geq0\) and every setting with hull as above, the unit-ball
estimate~\eqref{eq:frame-unit-estimate} holds. Moreover, let
\(h^0=(h^0_0,\ldots,h^0_r)\) be any tuple in \(K\), \(r\geq0\),
with \(h^0_0=1\) and with \(\eta(h^0_0),\ldots,\eta(h^0_r)\)
linearly independent over \(N\). There is an orthonormal flag frame
with all six properties above for which
\[
             M\geq r+1,\qquad h_s=h^0_s\quad(0\leq s\leq r).
\]
\end{theorem}

\begin{proof}
Theorem~\ref{thm:pff-forall-orthonormal} gives
\eqref{eq:frame-unit-estimate} on this hull, for every large isometric
extension and every bounded coefficient series. In particular it
applies even when no coefficient realizes the Gauss norm. We will
use this conclusion a second time to obtain finiteness on the
polydisc fibre.

\emph{Transport of linear relations.}
Taylor restriction to the fibre is the map
\[
 R:L\longrightarrow P[[Z]],\qquad R(z)=\operatorname{tay}(z)(\lambda).
\]
Theorem~\ref{thm:pff-next-restriction-isometric} makes \(R\) a ring
homomorphism with \(R(c)=C(c)\) for \(c\in N\). To see the scalar
point directly, the equations for the lift give \(R(u_b)=C(u_b)\)
for every member of the \(p\)-basis \(u\) of \(N\). Iterating digit
expansions writes any \(c\in N\) as
\(\sum_{0\leq I_b<p^s}u^I c_I^{p^s}\), with \(c_I\in N\).
Each nonconstant monomial of \(R(c_I)^{p^s}\) has total degree at
least \(p^s\). Thus every nonconstant coefficient of \(R(c)\)
vanishes by taking \(s\) sufficiently large, and its constant term
is \(c\). Since \(R(\eta g)=\mathcal H(g)\), applying \(R\) to an equality in \(L\)
gives
\begin{equation}\label{eq:frame-transport}
 \eta(g)=\sum_a c_a\eta(h_a),\quad c_a\in N
 \quad\Longrightarrow\quad
 \mathcal H(g)=\sum_a c_a\mathcal H(h_a).
\end{equation}
Both sides of the first equality lie in \(L\) because it contains
\(N\) and \(\eta(K)\). The scalar assertion matters even for a map
from a field. Substitution \(t\mapsto t+X\) defines a ring map
\(\mathbf F_5(t)\to\mathbf F_5(t)[[X]]\), since the substituted
denominator has nonzero constant term. The image of \(t\) lies outside the
\(\mathbf F_5(t)\)-span of the image of \(1\).

\emph{A flag for an arbitrary finite set.}
The extension theorem for an ordered family,
Theorem~\ref{thm:pff-frame-extends}, requires an auxiliary flag for
each finite \(S\subset K\). It must span the values of \(S\) over
\(N\), retain the coordinates and the integral Gauss tuple on the
fibre, and exhibit \(\mathcal A\) as a finite module over a Tate
algebra with a bound on the representing coefficients.
We construct this flag before asking that its entries begin with \(h^0\).

Choose one tuple \(Y=(Y_1,\ldots,Y_m)\) as in the hull hypotheses.
Express each fibre coordinate and each member of this tuple as
a finite linear combination.
\begin{equation}\label{eq:frame-coordinate-supports}
 \begin{aligned}
 Z_l&=\sum_{g\in C_l}\alpha_{lg}\mathcal H(g),&\quad \alpha_{lg}&\in P,\\
 Y_l&=\sum_{g\in D_l}\beta_{lg}\mathcal H(g),&\quad \beta_{lg}&\in N.
 \end{aligned}
\end{equation}
Here \(C_l,D_l\subset K\) are the finite supports in the two
algebraic spans. Enlarge the requested set to
\begin{equation}\label{eq:frame-enlarged-set}
                S^+=S\ \cup\bigcup_{l=1}^m(C_l\cup D_l).
\end{equation}
For example, the list \(1\) spans the request \(\{1\}\) in the
space with basis \(1,X\), while it misses \(X\). The additional
supports in~\eqref{eq:frame-enlarged-set} ensure that we can recover the particular
coordinates and test tuple in~\eqref{eq:frame-coordinate-supports}.

Apply Theorem~\ref{thm:pff-next-flag-basis} to the underlying
ultrametric setting, the large field \(P\), the empty initial
family and the set \(S^+\). It gives \(h=(h_a)_{a<M}\) in \(K\)
and a lower triangular matrix \(A\) over \(N\) with diagonal in
\(P_0^\times\). The values \(x_a=\sum_b A_{ab}\eta(h_b)\) are
integral and orthonormal over \(N\), and the \(N\)-span of
\(\eta(h_a)\) contains \(\eta(S^+)\). There is no prescribed
first entry for this auxiliary flag.

By~\eqref{eq:frame-transport}, the space \(E_h=\operatorname{span}_N\{\mathcal H(h_a):a<M\}\)
contains \(\mathcal H(g)\) for every \(g\in S^+\). Substituting
these expressions in~\eqref{eq:frame-coordinate-supports} places \(Z_l\) in
\(\operatorname{span}_P\{\mathcal H(h_a)\}\) and \(Y_l\) in \(E_h\).
The distinction is necessary. For example, in
\(P=\mathbf F_{25}=\mathbf F_5(\theta)\) with \(\theta^2=2\),
\(e=(3\theta)(\theta e)\) for a nonzero vector \(e\), whereas
no \(\mathbf F_5\)-multiple of \(\theta e\) equals \(e\).
The tuple \(Y\) itself has stayed fixed, so its entries are still
integral and \(|G_I|\leq\|G(Y)\|_{\rm G}\) for every
\(G\in P[Z]\) and every \(I\). Integrality alone could not give
this last inequality, as \(Y=0,\ G=Z_1\) shows when \(m>0\).

\emph{From the fibre to the closed algebra at the point.}
Put \(z_a=\sum_b A_{ab}\mathcal H(h_b)\). By \(N\)-linearity this
equals \(R(x_a)\). Since \(x_a\in N[\eta(K)]\), the restriction
theorem makes \(z_a\) a restricted series of Gauss norm \(|x_a|\leq1\).
We now have the three
hypotheses of Theorem~\ref{thm:pff-finite-over-hull} on the same
hull. We have the unit-ball estimate, an orthonormal flag, and both
span properties, including the polynomial inequalities.
It gives finitely many integral \(q_i\in P[Z]\) such that, for
every integral \(G\in P[Z]\), there are integral
\(C_i\in P[V_0,\ldots,V_{M-1}]\) with
\begin{equation}\label{eq:frame-reduction}
                \left\|G-\sum_i C_i(z)q_i\right\|_{\rm G}<1 .
\end{equation}
Thus the reductions of the \(q_i\) generate the polynomial algebra
of the reduced fibre as a module over the algebra generated by the
reductions of the \(z_a\). The \(q_i\) are chosen once. The error
in~\eqref{eq:frame-reduction} is strictly below one separately for each \(G\).

Theorem~\ref{thm:pff-tate-span-of-flag-basis} applies to this
orthonormal flag with~\eqref{eq:frame-reduction}. To match its ground fields, \(P\) is
complete and \(N\) is closed in \(P\) by spherical completeness.
The norm of \(N\) is surjective since \(P_0\subseteq N\), and
\(u\) is its finite orthonormal \(p\)-basis. The field \(K\) is finitely generated
over \(\kappa_*\), and \((s^0,s')\) is a finite \(p\)-basis of \(\kappa_*\). The tuple \((t,y^\natural)\) is a
\(p\)-basis of \(K\), every entry of \(s^0\) occurs in \(t\), and
\(\eta(t_i)\in N\). The ground map \(\alpha\) takes integral
values in \(N\), agrees with \(\eta\) on \(s^0\) and is uniformly
within \(\rho_0<1\) of \(\eta\) on \(\kappa_*\). These are the
dense-model data of Lemma~\ref{lem:pff-ts-dense-gauss-basis}.

It follows that there are integral polynomials \(W_l\in N[V]\)
in the \(M\) flag variables, and a fixed finite list of integral
\(b_i\in\mathcal A\), such that \(w_l=W_l(x)\) are integral,
\begin{equation}\label{eq:frame-tate-span}
 \begin{gathered}
 |G_I|\leq |G(w)|\qquad(G\in N[Z],\ \text{every }I),\\
 a=\sum_i f_i(w)b_i,\qquad
 f_i\in N\langle Z\rangle,\quad \|f_i\|_{\rm G}\leq |a|
 \qquad(a\in\mathcal A).
 \end{gathered}
\end{equation}
For each \(a\) it is the coefficients \(f_i\) that may vary.
The polynomials tested at \(w\) have coefficients in \(N\). Those tested at \(Y\) in the fibre have coefficients in \(P\).

Thus one auxiliary flag recovers the coordinates and the chosen
Gauss tuple on the fibre, gives the bounded module presentation~\eqref{eq:frame-tate-span}
at the point, and spans \(\eta(S)\) over \(N\) because \(S\subseteq S^+\). This proves the hypothesis of
Theorem~\ref{thm:pff-frame-extends} for \emph{every} finite
\(S\). Apply that theorem to the prescribed list beginning with
\(1\). To see why the construction can keep these entries, take
\(b'_i\in N[\eta(K)]\) with \(|b_i-b'_i|<1\). The generated ring
is the \(N\)-span of \(\eta(K)\), since \(\eta(K)\) is closed under
multiplication. Thus the \(w_l\) and \(b'_i\) involve only finitely
many elements of \(K\). Collect these elements with \(h^0\) and \(s'\).
Lemma~\ref{lem:pff-e-ring} puts them all in a single finite generating
list \(g\) for a \(\kappa_*\)-algebra of fraction field \(K\) with
\(p\)-basis \((t,y^\natural)\), whose entries also belong to \(g\).
Extend the images of \(h^0\) to an ordered basis of the
\(N\)-span of \(\eta(g)\) by selecting further entries of \(g\), then orthogonalize with first
row fixed at \(1\), as in Lemma~\ref{lem:pff-e-flag}. The new \(x\)
therefore span both \(w\) and \(b'\). Taking \(h^1=g\) gives the
required matrix of expressions in the original \(h\) and the ring
\(\kappa_*[h,h^1]=\kappa_*[g]\).

The \(w_l\) and \(b'_i\) are integral, so orthonormality bounds their
linear expressions in the new \(x\) by one. In~\eqref{eq:frame-tate-span} replace \(b_i\)
by \(b'_i\). For any \(a\in\mathcal A\) the resulting restricted
series in \(x\) has all coefficients of norm at most \(|a|\)
and leaves an error at most \(\delta |a|\), where
\(\delta=\max_i|b_i-b'_i|<1\) (use zero for an empty list).
Applying the same construction to each successive error gives
correction series of norms at most \(\delta^j|a|\). They sum in
the complete Tate algebra over \(N\), so their evaluation is \(a\)
with the claimed coefficient bound (Lemma~\ref{lem:pff-e-aff}).

Finally, the Hilbert basis theorem makes each of
\(\widetilde N[V]\) and \(\kappa_*[V,V']\) Noetherian
(Stacks Project, Lemma~10.31.1, Tag~\StackTag{00FN}~\hypertarget{use-16-40}{}\cite{work:stacks-project}).
Over \(\widetilde N\), take the ideal generated by the reductions
of integral polynomials \(R\) with \(|R(x)|<1\). Finitely many
such reductions generate it. Choose their original lifts and take
the maximum of their degrees, using zero if the ideal is zero.
An expression for the reduction of \(G\) in these generators lifts
to the required expression with error of norm less than one
(Lemma~\ref{lem:pff-e-relations}). Over \(\kappa_*\), apply finite
generation directly to the kernel of evaluation at \((h,g)\)
(Lemma~\ref{lem:pff-e-kernel}). This supplies all six properties
for the same anchored frame.

If \(m=0\), both support families in~\eqref{eq:frame-enlarged-set} are empty, \(S^+=S\)
and the fibre Gauss test is equality on constants. The auxiliary
flag can then be empty if the requested span is zero. The final
frame contains \(1\), even when \(r=0\). Every step used only the
given setting with hull. Thus the construction also applies when
that setting is supplied directly without a separately chosen
small point.
\end{proof}

\section{The linear part of the base substitution}

The base substitution is an isometry on bounded series and maps
the open polydisc onto the base after every large extension.
These two properties allow a singular linear part in positive
characteristic. The following bounds describe what the Taylor and
hull coordinates do force.

\begin{proposition}[Linear ranks in a setting with hull]
\leavevmode\label{prop:c6-frame-rank}\BookResult{Linear ranks in a setting with hull}
Let \(J\) be the \(j\times d\) linear part of \(\operatorname{st}\)
and write \(\widetilde J\) for its reduction. Then
\[
 \ell\leq \operatorname{rank}_P J\leq\min(j,d-m),\qquad
 \operatorname{rank}_{\widetilde P}\widetilde J\leq
 \operatorname{rank}_P J.
\]
In fact the intersection of the row space of \(J\) with the
span of the first \(n\) coordinate forms is exactly the span of
the \(\ell\) linear parts associated to \(t\) below. In particular
\[
             \operatorname{rank} J=\ell+\operatorname{rank}J',
\]
where \(J'\) comprises the last \(n'\) columns.
Whenever \(\eta(K)\subseteq N\), in particular when \(B_0=K\),
the reduced row space contains the first \(n\) coordinate forms.
Its rank is then \(n+\operatorname{rank}\widetilde{J'}\) and its
corank in the target is at most \(j-n\).
\end{proposition}

\begin{proof}
For \(h\in K\) let \(D(h)\) be the linear part of
\(\operatorname{tay}(\eta h)\). Each \(D(h)\) uses only the first \(n\) coordinates.
In the virtual coordinate equations with \(b=1\), the exponent of
each linear monomial lies in the prescribed box since \(p\geq2\).
Taking linear terms therefore puts each of the first \(n\)
coordinate forms in the \(P\)-span of the \(D(h)\). Expand \(h\) in the digits of \((t,y^\natural)\).
The Taylor map is multiplicative, and the linear term in a product
is the sum of the linear terms of its factors multiplied by their
other constant terms. A \(p\)-th power has zero linear term.
Thus \(D(h)\) lies in the span of the \(D(t_i)\) and the
\(D(y^\natural_i)\).
Consequently those \(n\) forms are independent. For each \(t_i\)
we may also expand \(\eta t_i\in N\) in the \(u\)-digits.
This puts \(D(t_i)\) in the row space of \(J\), giving the
lower bound. Write \(\Lambda\) for the \(d\times m\) matrix of linear terms of
\(\lambda\). As each hull coordinate is a \(P\)-linear combination
of \(\mathcal H(h)=\operatorname{tay}(\eta h)(\lambda)\), the rows
\(D(h)\Lambda\) span the \(m\) coordinate forms. Only the first \(n\)
rows of \(\Lambda\) occur, so these rows have rank \(m\).
Since \(\operatorname{st}(\lambda)=0\), we have \(J\Lambda=0\).
Among the first \(n\) coordinate forms the annihilator of \(\Lambda\)
has dimension \(n-m=\ell\), already attained by the \(D(t_i)\).
This proves the intersection assertion. Projection of the row space
onto the last \(n'\) coordinates gives the rank formula and the
upper bound. Reduction cannot increase rank, by the minor criterion.

When \(\eta(K)\subseteq N\) the \(u\)-digit argument gives
\(D(h)=a(h)J\) for every \(h\), with
\(\|a(h)\|_\infty\leq|\eta h|\). Indeed in the expansion
\(\eta h=\sum_I u^I b_I^p\) we have \(|b_I|^p\leq|\eta h|\)
and the derivative of each digit monomial is integral.
Suppose some coordinate form with index \(l\leq n\) is outside
the reduced row space. There is then a vector annihilated by
the reduced matrix with nonzero \(l\)-th coordinate.
Lifting this vector gives integral \(w\) with \(|w_l|=1\) and
\(q=\|Jw\|_\infty<1\). Choose a real \(c>1\) with \(cq<1\).
Use the virtual coordinate equation for the \(l\)-th variable with
this \(c\) and \(b=1\). Taking its linear part and evaluating at \(w\)
yields
\[
 1=|w_l|\leq\max_r |a_r|\,|\eta h_r|\,q\leq cq,
\]
a contradiction. Projecting as before gives the rank formula
after reduction. The maximum norm of the empty vector is zero.
\end{proof}

\begin{proposition}[The substitution can have arbitrary Jacobian corank]
\leavevmode\label{prop:c6-frame-corank}\BookResult{The substitution can have arbitrary Jacobian corank}
For every integer \(r\ge0\) and every prime \(p\), there is
a full setting with hull at a small isometric point with
\(n=1,\ n'=r,\ j=r+1,\ m=0\) in which the substitution
\(\operatorname{st}\) has reduced linear part of rank one.
It is an isometry on bounded series and surjective on open
points after every large isometric extension.
\end{proposition}

\begin{proof}
Take \(k=\mathbf F_p\), \(K=k(t)\), and independent variables
\(a,b_1,\ldots,b_r\) over \(k\). Write \(b=(b_i)_i\). For a field
\(F\) use the Hahn field \(F((s^{\mathbb R}))\) with \(|s|=e^{-1}\).
Use the four coefficient fields
\[
 k,\qquad k(a,b_1^p,\ldots,b_r^p),\qquad k(a,b),\qquad \Omega
\]
to form \(P_0,N,L,P\), respectively. Take \(\Omega\) algebraically
closed containing \(k(a,b)\) and of transcendence degree greater
than \(\#L\) and \(\aleph_0\). For a Hahn field the least exponent gives its valuation, its residue
field is the coefficient field, and it is spherically complete.
With divisible exponent group and algebraically closed residue field
it is algebraically closed. See Poonen~\hypertarget{use-16-395}{}\cite[\S3, Lemmas~1--2 and
Corollaries~1--2, pp.~3--4, and \S5, Theorem~1 and Corollary~4,
pp.~9--10 of the author's text]{p83-poonen}, who credits Krull
for maximal completeness in equal characteristic.
Lemmas~\ref{lem:hahn-spherical} and~\ref{lem:hahn-values-residue}
and Theorem~\ref{thm:hahn-standing-algclosed} give these facts
in our norm notation. Here the group is \(\mathbb R\) and the
residue field of \(P\) is \(\Omega\). In particular \(L\) is closed and small, an uncountable algebraically independent set of constants in
\(\Omega\) gives the large-field condition on \(P\), and \(P_0\)
is perfect by dividing exponents by \(p\). The tuples
\((a,b_1^p,\ldots,b_r^p)\) and \((a,b)\) are orthonormal
\(p\)-bases of \(N,L\). Expand each Hahn coefficient in the
respective digit basis and divide exponents by \(p\). Independence
of the residue digits prevents cancellation at the least exponent.

Embed \(t\) as \(sa\), and use its induced valuation.
The additive value group of \(k(t)\) is \(\mathbb Z\).
The \(t\)-digits \(1,t,\ldots,t^{p-1}\) have values in distinct
classes modulo \(p\mathbb Z\). Thus the norm of
\(\sum_{i<p} c_i t^i\), with \(c_i\in K^p\), is
\(\max_i |c_i|\,|t|^i\). For any \(K^p\)-linearly independent
family \(b_j\), its digit-coordinate matrix has a left inverse over
\(K^p\). Applied to the digit coordinates of \(\sum_j a_j^p b_j\),
this fixed matrix bounds each \(|a_j|^p\) by a constant times the
norm of the sum. This is thickness. The valuation is nontrivial
since \(|t|=e^{-1}\), and \(\eta(K)\subseteq L\) is small.
Use \(k\) for all three ground subfields, with empty ground
lists, identity approximation, exponent zero and both bounds
zero. Take \(B_0=K\) with the single generator \(t\).
The graded approximation is exact with coefficient \(h\) and
power factor one, the simple-root condition follows from
\(N(\eta K)=N\), and \(t\) is an absolute \(p\)-basis of \(K\).

On Hahn coefficients use formal Taylor substitution
\[
 a\longmapsto a+X_1,\qquad b_i\longmapsto b_i+X_{i+1},
\]
fixing every \(s^\gamma\). This is defined on rational functions
since each nonzero denominator has nonzero constant term after
substitution. The support of each Taylor coefficient is contained
in the input support. Products commute with the construction
because each Hahn exponent receives finitely many contributions
from the two supports and each Taylor index has finitely many
splittings. This proves the ring and norm conditions. Restriction
to \(K\) uses only \(X_1\), with \(\Phi(t)=sa+sX_1\). The identity
\(s^{-1}\Phi(t)-a\Phi(1)=X_1\) realizes all requested jets with
both weighted terms of norm one.

Now \(\operatorname{st}=(X_1,X_2^p,\ldots,X_{r+1}^p)\).
Distinct monomials stay distinct, and taking \(p\)-th roots
in any large target preserves the open disc. Given \(i,g\)
in the action condition, put \(c=i(s)/g(i(s))\). Scale just the
first coordinate by \(c\) in both tuples \(\tau,\sigma\). The
determinants have norm one. The Taylor identity holds on \(t\)
because \(g\) fixes \(i(sa)\), and hence on \(K\). The substitution
identity follows coordinate by coordinate.

In dimension zero the hull is \(h\mapsto\eta h\). Use the
identity automorphism for translation. Invariance follows by
applying the given isometry to the scalar sum, since it fixes
each \(i\eta h\). The lift is zero, both variable lists are
empty, and the polynomial test is equality on constants.
This supplies all the hull data. The reduced linear part of the
base substitution is
\(\operatorname{diag}(1,0,\ldots,0)\). In particular full
linear rank cannot be assumed in the unit-ball argument. These
examples attain the bound \(j-n\) in
Proposition~\ref{prop:c6-frame-rank}.
\end{proof}

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Frame values over a perfect field}\label{chapter:17}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Evaluating the functions of a ground frame}
A flag frame gives orthonormal values in a complete field. To use it as a ground frame we must evaluate its restricted series, identify its relations, and show that Frobenius independence survives passage to the closed ring of values. This last assertion needs more than independence on a dense subfield. The six conclusions of Theorem~\ref{thm:pff-frame-values-properties} are those of the anonymous Lean development of 6--8 December~\hypertarget{use-17-39}{}\cite{work:anonymous-resolution-2026}.
Let \(p\) be a prime, and let \(k\) be a perfect field of
characteristic \(p\). Let \(K/k\) be a field extension,
\(P/k\) a nonarchimedean normed field extension with
\(\operatorname{char}P=p\), and \(\eta:K\hookrightarrow P\)
a \(k\)-embedding. Let \(T\) be a setting with hull of dimensions \(n,n',j,m\), and let \(F\) be a complete orthonormal flag frame for its underlying ultrametric setting.
The source records are in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/PurelyInseparableApproximation/GroundFieldApproximation.lean\#L87-L194}{\path{GroundFieldApproximation.lean}},
lines 87--194 and 205--242. The six assertions below correspond
to \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/OrthonormalFrames/OrthonormalFrame.lean\#L64-L72}{\path{OrthonormalFrames/OrthonormalFrame.lean}}, lines 64--72. For the hypotheses on \(T\) see the definitions
before Theorem~\ref{thm:pff-orthonormal-frame-extension}.
Here we use the setting without a separate small point.
Write
\[
 E=T.K',\quad \kappa=T.\operatorname{an}.\operatorname{kst},
 \quad \mathcal A=\overline{\langle E,\eta(K)\rangle_{\rm ring}},
 \quad x=F.x,\quad h=F.h,\quad h^1=F.h^1.
\]
We assume all the spherical completeness, closedness, Taylor, hull, ground approximation, norm, cardinality and \(p\)-basis hypotheses on \(E\subseteq T.KK\subseteq P\). The hull dimension \(m\) may differ from the frame length \(F.M\).

\paragraph{The coefficient basis and the flag frame.}
The tuple \(u\) is the original orthonormal absolute \(p\)-basis of
\(E\): each element has a Frobenius expansion in the monomials
\(u^I\), and
\[
 |a_J|^p\leq\left|\sum_{I<p}u^I a_I^p\right|,
 \qquad |u_i|\leq1.
\]
The setting also supplies an absolute \(p\)-basis \((t,y)\) of
\(K\), with \(t=T.\operatorname{tb}\), \(|y|=m\), and
\(\eta(t_i)\in E\). Here \(|y|\) means the tuple length.
With the lift, span and norm hypotheses on the hull, an orthonormal
flag frame \(F\) consists of the following data. The evaluation of
its associated series is proved in Lemma~\ref{lem:pff-frame-values-evaluation}.
\begin{enumerate}
\item A positive length \(M\), a tuple \(h\in K^M\) starting
with \(1\), and a lower triangular matrix \(A\) with entries in
\(E\), nonzero diagonal entries in \(P_0\), and \(A_{00}=1\).
The tuple \(x_a=\sum_bA_{ab}\eta(h_b)\) is integral and satisfies
\(|c_a|\leq|\sum_b c_bx_b|\) for all \(c\in E^M\).
\item Every \(z\in\mathcal A\) equals \(f(x)\) for a restricted
series \(f\in E\langle Z_1,\ldots,Z_M\rangle\) with
\(|f_I|\leq|z|\) for every coefficient.
\item There is one integer \(D\) such that every integral
\(G\in E[Z]\) with \(|G(x)|<1\) can be written modulo
coefficientwise strictly small error as \(\sum_s H_sR_s\), where
\(H_s,R_s\in E[Z]\) are integral, \(\deg R_s\leq D\), and
\(|R_s(x)|<1\). The number of terms may depend on \(G\).
\item A finite tuple \(h^1\) and a matrix \(a\) over \(E\)
satisfy \(\eta(h^1_r)=\sum_ba_{rb}\eta(h_b)\). Every entry of
\(T.\operatorname{tb}\) occurs in \(h^1\), and every entry of
\(T.\operatorname{an}.\operatorname{ss}\) occurs in \(h\) or
\(h^1\).
\item The ring
\(A_{\rm alg}=\langle\kappa,h,h^1\rangle_{\rm ring}\subseteq K\)
has fraction field \(K\). There is a finite tuple \(v\) in this
same ring such that \((T.\operatorname{tb},v)\) is an absolute
\(p\)-basis of \(A_{\rm alg}\): every element has a unique
\(p\)-monomial expansion with all coefficient roots in
\(A_{\rm alg}\).
\item A finite list of polynomials over \(\kappa\) generates
exactly the kernel of evaluation at \((h,h^1)\).
\end{enumerate}

\paragraph{The associated finite ground frame.}
Let \(\mathfrak F=\operatorname{fFiniteGroundFrame}(F)\) be the
ground frame associated to \(F\) in
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/OrthonormalFrames/GroundFrameFlagMatrix.lean\#L428-L496}{\path{OrthonormalFrames/GroundFrameFlagMatrix.lean}}, lines 428--496.
The next section specifies the frame and its series. In particular,
\(\mathfrak F.m=F.M\), \(\mathfrak F.M\) is the matrix
\(F.A\) regarded over \(E\), \(\mathfrak F.a=F.a\),
\(\mathfrak F.u=T.u\), and its coefficient field is \(\kappa\).
The chosen tuple \(v=(v_1,\ldots,v_q)\) is the witness of the
ring \(p\)-basis field in \(F\), and
\(\mathfrak F.Tpol_b\) is a polynomial over \(\kappa\)
representing \(v_b\) in the generators \((h,h^1)\).
The ground map, the weighted convergence bounds, the relation list and its reductions are all those of \(\mathfrak F\).

For a complete nonarchimedean normed field \(Q\), an isometric unital ring map
\(\iota:E\to Q\) and an integral tuple \(z\in Q^d\), write
\[
 \operatorname{ev}_{\iota,z}(f)
   =\sum_I\iota(f_I)z^I,
 \qquad
 \mathcal C(\iota,z)
   =\overline{\langle\iota(E),z_1,\ldots,z_d\rangle_{\rm ring}}.
\]
The evaluation sum is unordered. A series is restricted if only
finitely many coefficients have norm at least \(\varepsilon\) for
each \(\varepsilon>0\). For the inclusion \(\iota:E\hookrightarrow P\)
put \(\mathcal C=\mathcal C(\iota,x)\).

\paragraph{Frobenius independence over a closed ring.}
For any finite ground frame \(G\) over \((p,E,\kappa)\), put
\[
 b_b(z)=\operatorname{ev}_{\iota,z}
       \bigl(\operatorname{setYZero}(G.\operatorname{ringPBasisSeries}_b)\bigr).
\]
We say that the values \(\iota(G.u), b(z)\) are \(p\)-independent
over the closed ring when for every \(c_{IJ}\in\mathcal C(\iota,z)\),
indexed by \(I\in\{0,\ldots,p-1\}^{G.j}\) and
\(J\in\{0,\ldots,p-1\}^{G.m_\tau}\),
\[
 \sum_{I,J}\iota(G.u)^I b(z)^J c_{IJ}^{\,p}=0
 \quad\Longrightarrow\quad c_{IJ}=0\text{ for every }I,J.
\]

\begin{theorem}[All six frame-value properties]
\leavevmode\label{thm:pff-frame-values-properties}\BookResult{All six frame-value properties}
For every setting \(T\) and flag frame \(F\) as above over a perfect
field \(k\) of characteristic \(p\), the associated ground frame
\(\mathfrak F\) satisfies the following six assertions.
\begin{enumerate}
\item The tuple \(x\) is an orthonormal frame over \(E\):
\(x_0=1\), every \(|x_a|\leq1\), and
\[
 |d_a|\leq\left|\sum_b\iota(d_b)x_b\right|
 \qquad(d\in E^{F.M},\ a<F.M).
\]
\item The values \(\iota(\mathfrak F.u),b(x)\) are \(p\)-independent
over \(\mathcal C\) in the sense just defined.
\item For every index \(i<\mathfrak F.n_f\),
\[
 \operatorname{ev}_{\iota,x}
 (\mathfrak F.\operatorname{relationSeriesAtYZero}_i)=0.
\]
\item For every \(y\in\mathcal C\), there is a restricted series
\(c\in E[[Z_1,\ldots,Z_{F.M}]]\) such that
\[
 |c_I|\leq|y|\quad\text{for every }I,
 \qquad \operatorname{ev}_{\iota,x}(c)=y.
\]
\item The field \(E\) is spherically complete in its intrinsic norm.
\item For every \(c\in\kappa\),
\[
 \operatorname{ev}_{\iota,x}
 \bigl(\operatorname{setYZero}(\mathfrak F.\operatorname{alT}(c))\bigr)
 =\eta(c).
\]
\end{enumerate}
This includes the prime-field case \(k=\mathbb F_p\).

\end{theorem}

\section{Data of the associated finite ground frame}

In the notation of the theorem put
\(d=F.M\), \(r=F.M1\), \(A=F.A\), and \(a=F.a\),
regarding the matrices over \(E=T.K'\). The lower triangular matrix
\(A\) has nonzero diagonal, so it is invertible. Let
\[
 q_0(Z)=1,\qquad q_l(Z)=Z_l\ (l>0),
\]
and define the generator series, in variables \((Z,Y)\), by
\[
 \gamma_l(Z,Y)=\sum_b(A^{-1})_{lb}q_b(Z),\qquad
 \gamma_{d+s}(Z,Y)=Y_s+\sum_l a_{sl}\gamma_l(Z,Y).
\]
The first formula gives the frame coordinates and the second the generator series. Setting \(Y=0\) discards all monomials of positive \(Y\)-degree. In coefficients,
\([Z^I]\operatorname{setYZero}(f)=[Z^IY^0]f\).

\paragraph{Ground data and the coefficient homomorphism.}
The ground approximation supplies an absolute \(p\)-basis
\((s^0,s')\) of \(\kappa\), a unital ring map
\(\alpha:\kappa\to E\) with \(|\alpha(c)|\leq1\), and real
numbers \(\rho,\rho_0<1\). It specifies
\(\alpha(s^0_i)=\eta(s^0_i)\),
\(|\eta(s'_b)-\alpha(s'_b)|\leq\rho\), and
\(|\eta(c)-\alpha(c)|\leq\rho_0\) for every \(c\in\kappa\).
Let \(\nu_b\) be the prescribed index of \(s'_b\) among the generators \((h,h^1)\). Write
\(r_b=e_l\) if \(\nu_b=l\) is an \(h\) index, and
\(r_b=a_s\) if \(\nu_b=d+s\) is an \(h^1\) index. Set
\[
 z_b=\bigl(r_b-\alpha(s'_b)e_0\bigr)A^{-1}\in E^d.
\]

Let
\(\tau:\kappa\to\kappa[[U_1,\ldots,U_{e_0+e''}]]\)
denote the absolute \(p\)-basis Taylor map. Equivalently, if
\(b=(s^0,s')\), \(q_N=p^N\), and
\(c=\sum_{0\leq I<q_N}b^I c_I^{q_N}\), its reduction modulo
\((U_i^{q_N})_i\) is
\[
 \tau(c)=\sum_{0\leq I<q_N}(b+U)^I c_I^{q_N}
 \pmod{(U_i^{q_N})_i}.
\]
This specifies the Taylor map uniquely. Let \(t=(0,(z_{b0})_b)\), and define
\[
 \alpha_*(c)=\sum_I\alpha([U^I]\tau(c))t^I.
\]
In the original construction \(|z_{bl}|\leq\max(\rho,0)<1\);
the displayed sums defining \(\alpha_*\) therefore converge in
the complete field \(E\). For a selected combined index \(\nu\),
put \(Y_\nu=0\) when it is an \(h\) index and \(Y_\nu=Y_s\)
when it is the \(h^1_s\) index. Define the zero-constant-term tuple
\[
 L_i=0\quad(i\text{ corresponding to }s^0),\qquad
 L_b=Y_{\nu_b}+\sum_{l>0}z_{bl}Z_l
       \quad(b\text{ corresponding to }s').
\]
The exact coefficient homomorphism in the associated frame is
\[
 \mathfrak F.\operatorname{alT}(c)
   =\operatorname{subst}_{L}\bigl(\alpha_{*\,\mathrm{coeff}}(\tau(c))\bigr).
\]
Thus we first recenter the Taylor map and then make the zero-constant substitution.

\paragraph{Ring basis and relations.}
The frame specifies a tuple \(v\) in
\(A_{\rm alg}=\langle\kappa,h,h^1\rangle\) such that
\((T.\operatorname{tb},v)\) is an absolute \(p\)-basis of that
ring, with uniqueness of its coefficient roots in the ring.
Choose representing polynomials \(Q_b\) with
\(Q_b(h,h^1)=v_b\), retaining the given finite generators
\(f_i\) of the kernel of evaluation at \((h,h^1)\). Then
\[
 \mathfrak F.\operatorname{ringPBasisSeries}_b
     =Q_b^{\mathfrak F.\operatorname{alT}}(\gamma),\qquad
 \mathfrak F.\operatorname{relationSeries}_i
     =f_i^{\mathfrak F.\operatorname{alT}}(\gamma),
\]
and \(\operatorname{relationSeriesAtYZero}_i\) means the latter
series after \(Y=0\).

\paragraph{All remaining constructor data.}
The associated ground frame has
\(\mathfrak F.P=T.P_0\cap E\), \(\mathfrak F.j=j\),
\(\mathfrak F.u=T.u\), \(\mathfrak F.m=d\),
\(\mathfrak F.M=A\), \(\mathfrak F.M1=r\),
\(\mathfrak F.a=a\), and ground data
\((e_0,e'',s^0,s',\alpha,\rho)\) exactly as above.
Its integer \(n_t\) is \(T.l\), and \(tIdx_i\) is the
selected index in \(h^1\) with \(h^1_{tIdx_i}=T.\operatorname{tb}_i\).
Its \(ssIdx_b\) is \(\nu_b\).
Its finite relation data are \(n_f=F.n_f\) and the original
\(f_i\); its ring-basis data are \(m_\tau=q\) and \(Tpol_b=Q_b\).
Its degree bound is \(dg=F.N\).

For a series \(G\in E[[Z]]\), the exact relation-ideal predicate is
\[
 G=\sum_i q_i\,
       \mathfrak F.\operatorname{relationSeriesAtYZero}_i
       +q_*(Z_0-1),
\]
for restricted \(q_i,q_*\in E[[Z]]\).
The reduced relation set \(\mathfrak F.Ibar\) consists of all
polynomials over \(\widetilde E\) of degree at most \(F.N\)
which are reductions of coefficientwise integral restricted series
\(G\) in this relation ideal. No normality or exact-kernel assertion
is added to the definition of this set.

The ground frame also satisfies the polynomial Frobenius-span condition, weighted convergence and weighted uniform ground congruence.
For weights \(R,\epsilon\), the exact weighted restrictedness is
\[
 \forall\delta>0\quad
 \{(I,J):\delta\leq|f_{I,J}|R^{|I|}\epsilon^{|J|}\}
 \text{ finite}.
\]
We require this for \(R\ge1\), \(0\le\epsilon<1\),
\(\rho R<1\), with a single corresponding \(\theta<1\) bounding
all coefficients of \(\operatorname{alT}(c)-C(\alpha(c))\)
uniformly in \(c\in\kappa\). The normalizer and reduced-ideal
criterion enter only after enlargement.

\section{Two auxiliary frame-value statements}

We use the associated ground frame under the hypotheses of Theorem~\ref{thm:pff-frame-values-properties}. The tuples \(u=T.u\), \(v\), \(h,h^1\), \(x\),
the coefficient map \(\iota:E\hookrightarrow P\), and the ring
\(\mathcal A\) have the meanings fixed there.

\begin{lemma}[Evaluation of the associated ground and relation data]
\leavevmode\label{lem:pff-frame-values-evaluation}\BookResult{Evaluation of the associated ground and relation data}
The specialized series
\(\operatorname{setYZero}(\mathfrak F.\operatorname{alT}(c))\),
\(\operatorname{setYZero}(\gamma_i)\),
\(\operatorname{setYZero}(\mathfrak F.\operatorname{ringPBasisSeries}_b)\)
and \(\mathfrak F.\operatorname{relationSeriesAtYZero}_i\) are
restricted over \(E\). Their evaluations at \(x\) satisfy
\[
 \operatorname{ev}_{\iota,x}
 (\operatorname{setYZero}(\mathfrak F.\operatorname{alT}(c)))=\eta(c),
 \qquad c\in\kappa,
\]
\[
 \operatorname{ev}_{\iota,x}(\operatorname{setYZero}(\gamma_l))=\eta(h_l),
 \qquad
 \operatorname{ev}_{\iota,x}(\operatorname{setYZero}(\gamma_{d+s}))=\eta(h^1_s),
\]
\[
 \operatorname{ev}_{\iota,x}
 (\operatorname{setYZero}(\mathfrak F.\operatorname{ringPBasisSeries}_b))
 =\eta(v_b),\qquad
 \operatorname{ev}_{\iota,x}
 (\mathfrak F.\operatorname{relationSeriesAtYZero}_i)=0.
\]
More generally for any two homomorphisms from \(\kappa\)
into the valuation ring of \(P\) at uniform distance strictly
below one, their uniform distance equals the maximum norm of
the differences on the absolute \(p\)-basis, taking zero for an empty basis.
\end{lemma}

\begin{lemma}[Full Frobenius independence over the closed generated ring]
\leavevmode\label{lem:pff-frame-values-p-independent}\BookResult{Full Frobenius independence over the closed generated ring}
For every coefficient array \(c_{IJ}\in\mathcal A\), indexed by
\(I\in\{0,\ldots,p-1\}^{j}\) and
\(J\in\{0,\ldots,p-1\}^{q}\),
\[
 \sum_{I,J}u^I\eta(v)^Jc_{IJ}^{\,p}=0
 \quad\Longrightarrow\quad c_{IJ}=0\quad\text{for every }I,J.
\]
This uses the entire topological closed generated ring
\(\mathcal A=\overline{\langle E,\eta(K)\rangle_{\rm ring}}\).
No additional algebraicity, completeness, finite-dimensionality or
independence hypothesis on this ring is assumed.
\end{lemma}

\section{Proofs}

\begin{proof}[Proof of Lemma~\ref{lem:pff-frame-values-evaluation}]
We evaluate the relation series and the ground map by substituting the same tuple in the same complete target.
We identify subfields of \(P\) with their images. Put \(d=F.M\).
The first element of \(h\) is \(1\), and the first row of the
lower triangular matrix \(A\) is \((1,0,\ldots,0)\).
Consequently \(d>0\) and \(x_0=1\). The matrix is invertible:
its determinant is the product of its nonzero diagonal entries.
The given inequalities for \(F.x\) say that \(x\) is integral
and orthonormal over \(E\). Thus \(\eta(h)=A^{-1}x\) is
linearly independent over \(E\). Evaluating the polynomial
generator series at \((x,0)\) therefore gives, directly,
\[
 \gamma_l(x,0)=\eta(h_l),\qquad
 \gamma_{d+s}(x,0)=\sum_l a_{sl}\eta(h_l)=\eta(h^1_s).
 \tag{10}
\]

It remains to identify the coefficient homomorphism at \(x\).
Let \(r_b\) be the selected row for \(s'_b\), and let \(z_b\)
be as in the data section. The identity
\[
 z_bx=\eta(s'_b)-\alpha(s'_b)
\]
follows from \(x=A\eta(h)\), \(h_0=1\) and the definition
of \(r_b\). Orthonormality gives
\[
 |z_{bl}|\leq|\eta(s'_b)-\alpha(s'_b)|
 \leq\rho\leq\rho_+:=\max(\rho,0)<1.
 \tag{11}
\]
These coefficients lie in \(E\), which is complete by spherical
completeness. The intrinsic and induced metrics agree.

For clarity, the absolute \(p\)-basis Taylor map \(\tau\)
used by the construction is an algebraic object, even when \(\kappa\)
is not perfect. Iterating the unique \(p\)-basis expansion gives
unique expansions with exponent ranges \(0\leq I_i<p^N\).
Modulo \((U_i^{p^N})_i\), the substitution formula displayed in
the data section preserves sums and products: in characteristic
\(p\), \((b_i+U_i)^{p^N}=b_i^{p^N}\) in this quotient.
The formulas for successive \(N\) are compatible by uniqueness
of the expansions. Their inverse limit is therefore a ring map with
\(\tau(b_i)=b_i+U_i\) and constant coefficient \(c\) on
\(\tau(c)\). This is also its unique such Taylor map: the same
finite-box identity determines every coefficient of any proposed map.

Every coefficient of \(\alpha_{\mathrm{coeff}}\tau(c)\)
has norm at most one. By (11), its value at the recentering point
\(t=(0,(z_{b0})_b)\) converges. Evaluation of these bounded
series is a ring homomorphism, since all terms of large total degree
are bounded by a fixed geometric sequence and the finite polynomial
identities pass to the limit. Thus \(\alpha_*\) is a ring map,
\[
 |\alpha_*(c)|\leq1,\qquad
 |\alpha_*(c)-\alpha(c)|\leq\rho_+.
 \tag{12}
\]
In particular \(\alpha_*(s^0_i)=\alpha(s^0_i)\) and
\(\alpha_*(s'_b)=\alpha(s'_b)+z_{b0}\).

The second, zero-constant substitution in the stated definition of
\(\operatorname{alT}\) is a formal ring homomorphism; the
coefficient of each degree uses finitely many terms. For allowed
weights \(R\geq1\), \(0\leq\epsilon<1\) and
\(\rho R<1\), put
\[
 \theta=\max(\rho_+R,\epsilon)<1.
\]
Each linear substitution form has weighted coefficient norm at most
\(\theta\). The part of total Taylor degree \(N\) is therefore
bounded, in the weighted norm, by \(\theta^N\). There are
finitely many multi-indices of each bounded degree. This proves
the required weighted restrictedness, including zero weights, and
the uniform weighted bound \(\theta\) for
\(\operatorname{alT}(c)-C(\alpha(c))\). The constant term
uses (12), and \(\rho_+\leq\theta\); every positive-degree
term uses the preceding geometric bound. Coefficient norms of
\(\operatorname{alT}(c)\) are at most one, since the
coefficients of the linear forms and of \(\alpha_*\tau(c)\)
are at most one. These statements are uniform in all \(c\in\kappa\).

For the moving basis, the first-row identity implies
\(e_0A^{-1}=e_0\). Hence
\[
 r_b A^{-1}=z_b+\alpha(s'_b)e_0.
\]
Combining this with (12) and the definition of the zero-constant
linear form gives exactly
\[
 \operatorname{alT}(s^0_i)=C(\alpha(s^0_i)),\qquad
 \operatorname{alT}(s'_b)=\gamma_{\nu_b}.
 \tag{13}
\]
This gives the coefficient and generator identities directly,
without composing Taylor maps with different centres.

The perfect subfield, norm surjectivity, orthonormal coefficient
\(p\)-basis, matrix and ground conditions restrict to \(E\).
For a selected
\(t_i\)-row, \(\eta(t_i)\in E\); uniqueness in the independent
family \(\eta(h)\), beginning with \(1\), gives a row with
only its first entry nonzero. The exact ground-basis tie follows
from \(s^0_i=t_{i'}\). Every element of \(A_{\rm alg}\)
has a polynomial representative in \((h,h^1)\) over \(\kappa\).
Apply the ring \(p\)-basis field of \(F\) to the value of an
arbitrary polynomial, and choose polynomial representatives for all
its coefficient roots. Subtracting the resulting Frobenius sum
has zero value; the exact kernel field of \(F\) puts this
difference in the ideal generated by the \(f_i\). This is the
entire polynomial Frobenius-span condition of the ground frame.
Finally its reduced relation set is the set specified in the data
section, by definition. None of these verifications asserts the
normal-extension or reduced-kernel theorem sought later.

Set \(Y=0\) and use \(R=1,\epsilon=0\) in the weighted
conditions just checked. We obtain a restricted series in \(Z\)
for every \(\operatorname{alT}(c)\), and a uniform bound
\(\theta_0<1\) for the coefficients of
\(\operatorname{setYZero}(\operatorname{alT}(c))-C(\alpha(c))\).
The complete ambient field \(P\) evaluates restricted series
at the integral tuple \(x\) by a ring map: polynomial truncations
converge in coefficient norm and their evaluations have no larger
norm. Define the ring homomorphism
\[
 \sigma(c)=\operatorname{ev}_{\iota,x}
       (\operatorname{setYZero}(\operatorname{alT}(c))).
\]
It satisfies \(|\sigma(c)|\leq1\) and
\(|\sigma(c)-\alpha(c)|\leq\theta_0\). Equations (10)--(13)
give \(\sigma(b_i)=\eta(b_i)\) on the entire absolute
\(p\)-basis \(b=(s^0,s')\). By the original ground
approximation, for all \(c\in\kappa\),
\[
 |\sigma(c)-\eta(c)|\leq
 \delta:=\max(0,\theta_0,\rho_0)<1.
 \tag{14}
\]
To see the role of uniformity, let \(d_*\) be the uniform distance
between any two such maps and \(b_*\) the maximum distance on the
basis, with empty maximum zero. Expand \(c=\sum_{I<p} b^I c_I^p\).
All images are integral, so telescoping a monomial costs at most \(b_*\).
The \(p\)-th powers differ by at most \(d_*^p\). Thus
\[
 b_*\le d_*\le\max(b_*,d_*^p).
\]
If \(d_*<1\) this forces equality \(d_*=b_*\).
In (14) we have \(b_*=0\), so \(\sigma=\eta\) on all of \(\kappa\).

The specialized generator series are polynomials. Restricted series
form a ring, so the specialized finite polynomial expressions
defining the basis and relation series are restricted as well.
Their evaluation is the polynomial evaluation at \((\eta(h),
\eta(h^1))\) with coefficients \(\eta(c)\). Since
\(Q_b(h,h^1)=v_b\) and \(f_i(h,h^1)=0\), their values
are exactly \(\eta(v_b)\) and zero. These are all the claimed
identities and convergence assertions.
\end{proof}
\begin{proof}[Proof of Lemma~\ref{lem:pff-frame-values-p-independent}]
Counting the digit monomials computes the absolute \(p\)-degree (Stacks Project, \emph{More on Algebra}, Definition~15.47.1 and Lemma~15.47.2, Tags~\StackTag{07P1}--07P2, pp.~117--118~\hypertarget{use-17-40}{}\cite{Stacks}). To pass to the closed ring we shall also use the bounds for coefficient functionals on a finite-dimensional normed space over a complete field (Crew, Proposition~1.2.2.1 and Corollary~1.2.2.2, pp.~22--24~\hypertarget{use-17-132}{}\cite{CrewLocal19,work:richard-crew-local-class-field-theory}).
We first identify the length of the chosen ring basis. The absolute
\(p\)-basis \((t,v)\) of \(A_{\rm alg}\) extends to an
absolute \(p\)-basis of \(K=\operatorname{Frac}(A_{\rm alg})\).
Indeed, for \(a/b\), expand \(ab^{p-1}\) in the ring and
divide its coefficient roots by \(b\). For uniqueness of a
relation with roots in \(K\), multiply them by one common
nonzero denominator in \(A_{\rm alg}\); uniqueness in the ring
then forces every root to vanish. Thus
\[
 [K:K^p]=p^{l+q}.
\]
The other full setting field gives the absolute \(p\)-basis
\((t,y)\) of length \(l+m\). Consequently
\[
 q=m. \tag{15}
\]
This comparison uses the whole fraction-field condition in the frame;
it would not follow from a \(p\)-basis of an arbitrary subring.

Let \(D=E(\eta(K))\) and write \(\widehat G\) for its closure in
\(P\), also the closure of \(\operatorname{Frac}\mathcal A\).
We will bound the \(p\)-degree of \(\widehat G\) from below by its
residue field and from above by the digits of \((u,\eta(v))\).

For any subring use a tilde for reduction of its unit ball. Then
\[
 \widetilde{\mathcal A}=\widetilde E[\widetilde x],\qquad
 \widetilde{\widehat G}=\operatorname{Frac}(\widetilde{\mathcal A}). \tag{16}
\]
Indeed, an integral element of \(\mathcal A\) is an integral restricted
series in \(x\) by the flag hypothesis. Its reduction is polynomial,
and the reverse inclusion follows from \(x_a\in\mathcal A\).
Approximate a unit of \(\widehat G\) by a fraction in
\(\operatorname{Frac}\mathcal A\) with error less than one.
Scale both terms by an element of \(P_0\subset E\) so both have
norm one. Reducing gives the second equality, since conversely
each residue quotient lifts to a fraction.

The restricted Taylor map \(R\) in the proof of
Theorem~\ref{thm:pff-orthonormal-frame-extension} is an isometry
fixing \(E\). Choose the integral Gauss tuple \(Y\) of length \(m\)
in the \(E\)-span of the hull series. Replacing each hull series of
\(h\) in these finite sums by \(\eta(h)\) gives \(w\in E[\eta(K)]^m\)
with \(R(w)=Y\). Thus \(w\) is integral and for every \(G\in E[Z]\),
\[
 |G(w)|=\|G(Y)\|_{\rm G}=\max_I |G_I|. \tag{17}
\]
Lifting any nonzero residue polynomial shows that \(\widetilde w\)
is algebraically independent. By (16),
\[
 m\le t_*:=\operatorname{trdeg}_{\widetilde E}
             \widetilde{\widehat G}<\infty. \tag{18}
\]
The reduction of the orthonormal basis \(u\) is a \(p\)-basis of
\(\widetilde E\). Its coefficient bound gives integral roots on integral
inputs and excludes a nonzero relation after reduction. Adjoining a
transcendence basis adds \(t_*\) digits by sorting exponents modulo
\(p\) and clearing denominators with \(p\)-th powers. The remaining
extension is finite by (16). A finite extension \(L/H\) preserves
finite \(p\)-degree by comparing the towers over \(H^p\) and using
\([L^p:H^p]=[L:H]\). Hence
\[
 [\widetilde{\widehat G}:\widetilde{\widehat G}^{\,p}]=p^{j+t_*}. \tag{19}
\]
Lift a residue \(p\)-basis to an integral tuple \(b\). Dividing
a nonzero array of coefficient roots by a largest one and reducing gives
\[
 \left|\sum_I b^I a_I^p\right|=\max_I |a_I|^p
 \qquad(a_I\in\widehat G). \tag{20}
\]
This gives the lower bound \(p^{j+t_*}\).

Conversely \(K=K^p(t,v)\), \(\eta(t)\subseteq E\) and \(E=E^p(u)\), so
\[
 D=D^p(u,\eta(v)). \tag{21}
\]
Each generator has \(p\)-th power in \(D^p\), hence the digit
monomials span \(D\) over \(D^p\). Their span over \(\widehat G^p\)
is closed. Indeed \(\widehat G^p\) is complete by
\(|a-b|^p=|a^p-b^p|\), and finite-dimensional subspaces over a
complete valued field are closed. For the latter fact, adjoining
\(z\) to a closed span \(V\) with \(z\notin V\) gives
\(|a|d(z,V)\le\|v+az\|\). The last coordinates of a Cauchy
sequence are Cauchy, and subtraction reduces to \(V\) by induction.

This closed span contains the dense field \(D\), so it is
\(\widehat G\). By (15) it has at most \(p^{j+m}\) generators.
Comparison with (18)--(20) forces \(t_*=m\), and both digit lists
are bases over \(\widehat G^p\). Thus even with coefficient roots
anywhere in \(\widehat G\), a zero sum forces all the roots to vanish.
This includes \(\mathcal A\) and the case \(m=q=0\).

For the sharp constant let \(C\) have as columns the coordinates of
the \((u,\eta(v))\)-digits in the \(b\)-digits. Put
\(L=\max_{i,j}|(C^{-1})_{ij}|\). By (20), applying \(C^{-1}\)
to the output coordinates gives
\[
 \left|\sum_{I,J}u^I\eta(v)^J c_{IJ}^p\right|
       \ge L^{-1}\max_{I,J}|c_{IJ}|^p.
\]
A column of \(C^{-1}\) containing an entry of norm \(L\) gives equality,
since all entries are \(p\)-th powers. The constant is sharp even on
\(E[\eta(K)]\). Approximate the roots by elements of \(D\) so closely
that both nonzero norms are unchanged, then clear a common denominator.
This rescales both sides equally.

With a finite Tate span as in \eqref{eq:frame-tate-span}, the degree
calculation also follows by localizing the finite extension of
\(E\langle w\rangle\) for its Gauss tuple \(w\).
The resulting finite-dimensional domain over the fraction field is
a field. Its basis spans a closed space over the completed base, which
is the closure of \(E(w)\) by polynomial approximation. The digits
of \((u,w)\) form an orthonormal \(p\)-basis there by the Gauss
identity and passage to limits of coefficient roots. Finite extension
again gives \(p\)-degree \(p^{j+m}\).
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:pff-frame-values-properties}]
The first row of the flag matrix gives \(x_0=1\). Integrality
and the norm inequality in (1) hold by orthonormality of the flag.
The orthonormalization used to construct this flag rests on best approximation over a spherically complete field (Bosch, G\"untzer and Remmert, \S2.4.4, Proposition~2 and Lemmas~3--4, pp.~102--103~\hypertarget{use-17-73}{}\cite{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}).

Every \(x_a=\sum_l A_{al}\eta(h_l)\) belongs to \(E[\eta(K)]\),
so \(\mathcal C\subseteq\mathcal A\). Conversely the bounded
restricted expansions in \(x\) from the flag hypothesis give
\(\mathcal A\subseteq\mathcal C\) by polynomial approximation.
They prove (4), including \(y=0\) by the zero series.
Here evaluation is bounded for the multiplicative Gauss norm on the complete algebra of restricted series (Bosch, \S2.2, Lemma~1, Definition~2 and Propositions~3 and~5, pp.~12--15~\hypertarget{use-17-72}{}\cite{work:bosch-2014}).

By Lemma~\ref{lem:pff-frame-values-evaluation}, the basis values are
\(\eta(v_b)\), the relations vanish and the ground evaluation is
\(\eta\). This proves (3) and (6). Since \(\mathfrak F.u=u\),
Lemma~\ref{lem:pff-frame-values-p-independent} gives (2) on all of
\(\mathcal C=\mathcal A\). Spherical completeness of \(E\) in (5)
is a hypothesis of the setting.
\end{proof}

\section{Examples and limiting cases}

For the Frobenius--Gauss coefficient calculation one can take a small parameter \(s\) and independent norm-one residue variables \(t_i,w_i\). Then distinct exponent residue classes stay separate, including for negative Laurent exponents. The following examples show which conclusions depend on strict closeness, finite Gauss dimension and the initial normalization.

\paragraph{Uniform closeness is necessary for the ground-map argument.}
In \(\mathbb F_4\) the absolute \(2\)-basis is empty. The
identity and Frobenius agree on that basis, but differ on both
elements outside \(\mathbb F_2\). With the trivial norm, the
nonzero differences have norm one. Thus agreement on the entire
\(p\)-basis cannot replace the strict, uniform closeness used in
(14). The proof retains this condition for every coefficient.

\paragraph{Independence in a dense field does not itself survive completion.}
Choose \(z\in\mathbb F_p((s))\) transcendental over
\(\mathbb F_p(s)\). Such a choice exists: the algebraic closure
of the countable field \(\mathbb F_p(s)\) has only countably
many elements, whereas the Laurent-series field is uncountable.
The field \(K=\mathbb F_p(s,z^p)\) has absolute \(p\)-basis
\((s,z^p)\), because its two displayed generators are algebraically
independent. It contains \(\mathbb F_p(s)\), so its completion
for the inherited norm is \(\mathbb F_p((s))\). In that
completion there is the nonzero coefficient-root relation
\[
 (-z)^p+(z^p)\,1^p=0.
\]
It uses the monomials \(1\) and the second basis generator.
Density alone therefore cannot prove Lemma~\ref{lem:pff-frame-values-p-independent}. The finite Gauss dimension in its hypotheses prevents this loss of \(p\)-degree.

\paragraph{The coefficient basis must be independent.}
If the proposed one-element coefficient basis is \(u_1=1\),
the two roots \(-1\) and \(1\) yield
\((-1)^p+u_1\,1^p=0\). Norm-one generators alone do not
give Frobenius independence. The tests verify this relation in
characteristics 2, 3 and 5.

\paragraph{The fraction-field and normalization fields have content.}
The ring \(\mathbb F_p[t]\) has a one-element absolute
\(p\)-basis, while \(\mathbb F_p(t,s)\) has a two-element
one. A subring with the wrong fraction field cannot be used to
deduce (15). Separately, the one-dimensional choice \(h_0=1\),
\(A_{00}=2\) over a trivially normed field of characteristic 5
is an invertible unit scaling and yields an orthonormal tuple,
but its initial value is 2. Thus the exact normalization
\(A_{00}=1\) is needed for clause~1. These are failures of
specific omitted hypotheses, not counterexamples to the theorem.

\paragraph{Zero dimensions and zero values.}
When \(m=0\), the comparison of \(p\)-degrees gives \(q=0\)
and the Gauss algebra is the coefficient field. Empty products and
the single empty multi-index remain in every sum. For the analytic
representation of \(y=0\), the zero series has the required
coefficient bound. Neither case introduces division by a zero norm.

\section{The role of the ground field}

The residue and \(p\)-degree calculations give independence for coefficients in the entire closed generated ring. The evaluation identity holds on all of \(\kappa\). For the underlying norm-equivalence result see Crew, Proposition~1.2.2.1 and Corollary~1.2.2.2, printed pp.~23--24, \url{https://people.clas.ufl.edu/rcrew/files/LCFT.pdf}. The absolute \(p\)-basis convention is the prime-field case in \url{https://stacks.math.columbia.edu/tag/07P0}.
\endgroup

\chapter{Displaced Taylor maps and base change}\label{chapter:18}
\label{credit-d727e90c6af5bf}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}

Fix a map from a valued field into a normed ring. How far can its
values move if we prescribe the movement on a \(p\)-basis?
Theorem~\ref{thm:fp2-ring-hom-unique-displaced} gives an exact
answer inside the open unit polydisc. Evaluating a Taylor series
moves the basis by the chosen small tuple. Agreement on the basis
forces two uniformly close maps to agree on the whole field.

A second question arises when we enlarge the field in which a
point takes its values. The coefficients in a linear combination
may now be new, even though its functions come from the old chart.
We shall follow three comparisons in order.
\begin{enumerate}
\item For displacement into a complete ring, use
Theorem~\ref{thm:fp2-ring-hom-unique-displaced}. Its evaluation
formula will translate the centre of a polydisc in
Theorem~\ref{thm:fp2-final-homogeneous-polydisc}.
\item For a tangent state over a larger field, use
Theorem~\ref{thm:fp2-state-base-change}. The subfield of functions
stays fixed. A norm bound witnessed by a series coefficient
remains witnessed after extending the scalars.
\item For a finite linear combination on the fibre over zero, use
Theorem~\ref{thm:fp2-block-norm-flag-hull} for the flag hull and
Theorem~\ref{thm:fp2-block-norm-hull} for the ambient hull. The
first identifies which coefficient-field automorphisms preserve the
norm. The second allows one to compute that norm in the ambient
coordinates. These comparisons enter the fixed-frame argument of
Theorem~\ref{thm:fp2-final-frame-fixed-origin}.
\end{enumerate}
These constructions come from the anonymous resolution
proof~\hypertarget{use-18-39}{}\cite{work:anonymous-resolution-2026}.

\section{Moving the images of a \(p\)-basis}
\paragraph{Normed series.}
All rings and maps are unital. A nonarchimedean norm is multiplicative on
a field, and submultiplicative on a normed ring. For a finite variable set
\(J\), let \(\mathcal B_J(F)\) be the ring of formal series over \(F\)
whose coefficients have bounded norm, with
\(\|f\|_{\mathrm G}=\sup_A|f_A|\). A series is integral if every
coefficient has norm at most one. A series is restricted if, for every
\(\epsilon>0\), only finitely many coefficients have norm at least
\(\epsilon\). Substitution into a tuple with zero constant terms is
formal substitution. All finite index sets below may be empty.
Tate's strictly convergent series on the closed polydisc are the
restricted series here~\hypertarget{use-18-463}{}\cite{work:john-tate-rigid-analytic-spaces}; see also
\hypertarget{use-18-73}{}\cite[\S\S5.1.1--5.1.4]{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis} and \hypertarget{use-18-72}{}\cite[\S2.2]{work:bosch-2014}.
At a point of the \emph{open} polydisc even a bounded series
can be evaluated, as the proof below shows.

An orthonormal \(p\)-basis \(u=(u_j)_{j\in J}\) of a nonarchimedean
field \(F\) of characteristic \(p\) satisfies the following two conditions:
every \(x\in F\) has an expansion
\[
 x=\sum_{A\in\{0,\ldots,p-1\}^{J}}u^A b_A^p,
\]
and for every coefficient family and every \(B\),
\[
 |b_B|^p\le\left|\sum_Au^Ab_A^p\right|,
 \qquad |u_j|\le1\quad(j\in J).
\]
A Taylor map for \(u\) is a ring map
\(T:F\to F[[X_j:j\in J]]\) such that
\([X^0]T(x)=x\), \(T(u_j)=u_j+X_j\), and
\(|[X^A]T(x)|\le|x|\) for every \(x,A\).
The digit basis goes back to \href{https://doi.org/10.1515/crll.1937.176.141}{Teichm\"uller, Hilfss\"atze~10--11, pp.~145--146};
for the valued-field use of coefficient bounds compare van der
Put~\hypertarget{use-18-399}{}\cite[\S7, Proposition~7.1]{work:marius-van-der-put-continuous-derivations-of-valued-fields}. The Taylor convention is
that of Hasse following F.~K.~Schmidt~\hypertarget{use-18-430}{}\cite[\S2, pp.~217--219]{work:hasse-schmidt-1937}.
Theorem~\ref{PFF-TAYLOR} treats the construction and coefficient
bounds; here the basis and Taylor map are given.

\begin{theorem}[Uniqueness and evaluation of a displaced Taylor map]
\leavevmode\label{thm:fp2-ring-hom-unique-displaced}\BookResult{Uniqueness and evaluation of a displaced Taylor map}
Let \(p\) be any prime, \(F\) any nonarchimedean normed field of
characteristic \(p\), and \(u\) an orthonormal \(p\)-basis with any finite
index set \(J\). Let \(R\) be any commutative nonarchimedean normed ring,
and let \(\phi:F\to R\) be a ring map satisfying
\(\|\phi(x)\|\le |x|\) for every \(x\). Then both assertions hold.
\begin{enumerate}
\item For every ring map \(\phi':F\to R\) and every real \(c<1\),
      if \(\|\phi'(x)-\phi(x)\|\le c|x|\) for every \(x\), and
      \(\phi'(u_j)=\phi(u_j)\) for every \(j\), then \(\phi'=\phi\).
\item If \(R\) is complete, then for every Taylor map \(T\) for \(u\),
      every \(z\in R^J\), and every real \(0\le c<1\) satisfying
      \(\|z_j\|\le c\) for all \(j\), there is a ring map
      \(\phi':F\to R\) such that
      \[
       \phi'(u_j)=\phi(u_j)+z_j,\qquad
       \|\phi'(x)-\phi(x)\|\le c|x|,
      \]
      and, for every \(x\in F\), the unordered sum over all finite
      multi-indices satisfies
      \[
       \sum_{A\in\mathbf N^J}\phi([X^A]T(x))z^A=\phi'(x).
      \]
\end{enumerate}
The uniqueness statement allows any real \(c<1\). The target may be a
normed ring with zero divisors, including the zero ring.
\end{theorem}

\begin{proof}
Iterate the digit expansion of the orthonormal
\(p\)-basis condition. For every \(q=p^r\), each \(x\in F\) has an
expansion
\begin{equation}\label{eq:fp2-q-digits}
 x=\sum_{A\in\{0,\ldots,q-1\}^{J}}u^A b_A^q,
 \qquad |b_A|^q\le |x|.
\end{equation}
For \(r=0\) this is the one-term expansion. At an induction step,
expand each coefficient in its \(p\)-basis expansion and use the
characteristic-\(p\) identity for the \(q\)-th power of a finite sum.
The new exponent is the old digit plus \(q\) times a digit between zero
and \(p-1\); these are exactly the digits between zero and \(pq-1\).
The bounds \(|b_A|^q\le |x|\) and \(|d_B|^p\le |b_A|\) for a
coefficient \(d_B\) of \(b_A\) give \(|d_B|^{pq}\le |x|\).
Uniqueness follows by repeating the independence of the original
digit monomials, starting with the least significant digit.

For the first conclusion, the inequality at \(x=1\) implies \(0\le c\),
since the maps are unital and \(|1|=1\) in \(F\). The relation
\(p\,1_R=\phi(p\,1_F)=0\) gives the characteristic-\(p\) binomial
identity in \(R\), including when \(R\) is the zero ring. Because the
two maps agree on \(u\), expansion~\eqref{eq:fp2-q-digits} gives
\[
 \phi'(x)-\phi(x)=
 \sum_A\phi(u^A)\bigl(\phi'(b_A)-\phi(b_A)\bigr)^q.
\]
The norm of each term is at most
\[
 |u^A|\,c^q|b_A|^q\le c^q|x|.
\]
Here \(|u^A|\le1\), the bound on \(\phi\), and submultiplicativity of
the norm of \(R\) suffice; neither injectivity of \(\phi\) nor a field
structure on \(R\) is needed. The nonarchimedean triangle inequality
therefore gives
\(\|\phi'(x)-\phi(x)\|\le c^{p^r}|x|\) for every \(r\).
As \(0\le c<1\) and \(p\ge2\), the right side tends to zero.
Thus \(\phi'(x)=\phi(x)\) for every \(x\).

For the second conclusion, set
\[
 a_A(x)=\phi([X^A]T(x))z^A.
\]
The inequality for \(\phi\) at one gives \(\|1_R\|\le1\), which also
covers the empty product in \(z^A\). Hence
\begin{equation}\label{eq:fp2-eval-terms}
 \|a_A(x)\|\le |x|c^{|A|}.
\end{equation}
If \(c=0\), all positive-degree terms vanish. If \(0<c<1\), then for
every positive \(\epsilon\) only finitely many indices can have the
right side at least \(\epsilon\): a finite variable set has only
finitely many multi-indices of bounded degree. The net of finite partial
sums is therefore Cauchy, because the norm of every tail is at most the
largest norm of its terms. Completeness of \(R\) supplies a limit,
and the same tail estimate proves convergence of the entire unordered
sum. Define \(\phi'(x)\) to be this sum.

The constant and zero Taylor series show that \(\phi'(1)=1\) and
\(\phi'(0)=0\). Additivity follows from coefficientwise additivity
and addition of convergent sums. To justify multiplication, rather than
assuming a rearrangement of a merely formal sum, observe that
\[
 \|a_A(x)a_B(y)\|\le |x||y|c^{|A|+|B|}.
\]
There are finitely many pairs of multi-indices with bounded total
degree. Thus this double family is summable by the same Cauchy argument,
and its sum is the product of the two single sums: finite rectangular
partial sums have that product, and both their limits and the unordered
double-sum limit agree by the displayed tail bound. The coefficient
identity for \(T(xy)=T(x)T(y)\) groups the double family by \(A+B\);
each such fibre is finite. It follows that
\(\phi'(xy)=\phi'(x)\phi'(y)\).

The identity \(T(u_j)=u_j+X_j\) gives
\(\phi'(u_j)=\phi(u_j)+z_j\). Finally, the constant term of \(T(x)\)
is \(x\). Subtracting it leaves only indices of positive degree,
whose norms by~\eqref{eq:fp2-eval-terms} are at most \(c|x|\).
Closedness of the norm ball of that radius gives
\(\|\phi'(x)-\phi(x)\|\le c|x|\). The argument includes empty \(J\),
zero displacement and the zero target ring.
\end{proof}

\section{Extending the coefficient field of a tangent state}

For the rest of the chapter let \(k\) be perfect of prime characteristic
\(p\). Recall the large valued field of Theorem~\ref{PFF-BIG}.
It is an algebraically closed, spherically complete nonarchimedean
\(k\)-field \(P\) in which every nonnegative real number occurs as a
norm, \(k^\times\) has norm one, and an uncountable set of residues
is algebraically independent over \(k\). Equivalently, on the chosen
set of representatives every nonzero polynomial over \(k\) has norm
one. Spherical completeness means that a pairwise-intersecting
family of closed balls has a common point.

We use the valued point and frame of
Theorem~\ref{thm:pff-orthonormal-frame-extension}.
Write \(G\) for the ground of \(K\), \(v\) for its nontrivial thick
valuation and \(\eta:K\to P\) for the given isometric embedding.
At a small point both \(\#\eta(K)<\#\widetilde P\) and
\(\aleph_0<\#\widetilde P\), where a tilde denotes the residue field.
A large isometric extension is a large valued \(k\)-field \(Q\)
with an isometric \(k\)-embedding \(i:P\to Q\).

For comparisons involving a descent level we take the given valued
\(p\)-basis frame \((t,s,e')\) with \(t\in K^n\), an index
\(s\le j\le n\), and a level \(Y\) of any of the three kinds
\(\mathrm{top},\mathrm{inv},\mathrm{flat}\). Its two frame indices
are the prescribed \(s,e'\), and its analytic ground subfield is
\(\kappa_G\). The state base-change theorem itself takes any
\(n,j\ge0\), without choosing a descent level.

\paragraph{What a state remembers.}
A tangent state \(S\) for \((p,\eta,t,j)\) consists of an
intermediate field \(M\subseteq K\), an integer \(a\ge0\),
\(K^{p^a}\subset M\), membership \(t_b\in M\) for every base index
\(b<n\) with \(b<j\), and a \(k\)-map \(\Phi:M\to P[[Z_0,\ldots,Z_{n-1}]]\)
in \(n\) variables. These are virtual coordinates: the constant
coefficient is \(\eta(h)\), all coefficients have norms
at most \(|\eta(h)|\), and the variables are generated to every finite
Frobenius order. For every \(N\ge0\), \(m<n\) and \(d>1\) there are
finitely many \(h_s\in M\), \(a_s\in P\) such that
\[
 |a_s||\eta(h_s)|\le d,\qquad
 [Z^I]\sum_s a_s\Phi(h_s)=[Z^I]Z_m
 \quad\text{for all }I\text{ with } I_l<p^N\text{ for every }l.
\]
For \(b<j\) in the
base index set, \(\Phi(t_b)\) uses only base variables.

Put \(J_f=\{m<n:j\le m\}\). A state has \emph{norm-detecting
fibres} if there are integral series \(y_l\in P[[Z_{J_f}]]\),
\(l\in J_f\), each in the
\(P\)-linear span of the restrictions of \(\Phi(M)\) to the zero
base fibre, such that
\[
 \forall G\in P[Z_{J_f}]\quad\forall A\quad\exists B,
 \qquad |G_A|\le |[Z^B]G(y)|.
\]
In particular the coefficient on the right is a coefficient;
a supremum bound alone is not the stated condition.

\begin{theorem}[Base change of a tangent state]
\leavevmode\label{thm:fp2-state-base-change}\BookResult{Base change of a tangent state}
At every small isometric point over \(k\) with \(P\) large, for any
\(n,j\ge0\), \(t\in K^n\), tangent state \(S\), and large isometric
extension \(i:P\to Q\), there is a tangent state \(S'\) for
\((p,i\eta,t,j)\) such that
\[
 M'=M,\qquad
 \Phi'(h)=i_*\Phi(h)\quad(h\in M'=M),
\]
and if \(S\) has norm-detecting fibres then \(S'\) does also.
\end{theorem}

\paragraph{Extending a functional.}
By Theorem~\ref{thm:pff-next-norm-one-retraction} we have a
norm-one \(i(P)\)-linear retraction \(Q\to i(P)\), since \(P\)
and hence \(i(P)\) are spherically complete. This is Ingleton's
extension of the identity functional~\hypertarget{use-18-241}{}\cite{p89-Ingleton}
as in Robert~\hypertarget{use-18-22}{}\cite[Ch.~IV, \S4.7,
pp.~194--195]{p89-Robert}.

\begin{proof}[Proof of Theorem~\ref{thm:fp2-state-base-change}]
Keep the same field \(M\), exponent \(a\) and base elements, and
map every coefficient of each series into \(Q\):
\[
 \Phi'(h)=i_*\Phi(h).
\]
This is a \(k\)-algebra map. Its constant coefficient is \(i\eta(h)\),
and every coefficient bound is preserved because \(i\) is isometric.
For each prescribed finite jet of a coordinate and each real bound
\(d>1\), transport the finite list \((h_s,a_s)\) in the
jet expansion to \((h_s,i(a_s))\). Coefficient mapping
commutes with that finite linear combination and takes the coordinate
series to itself. It preserves all bounds
\(|a_s||\eta(h_s)|\le d\) at each order \(N\). Vanishing outside the
base variables persists as well. This gives a state over \(i\eta\)
with \(M'=M\) and the displayed formula for \(\Phi'\).

Suppose now that \(S\) has a norm-detecting tuple \(y\). Put
\(y'_l=i_*y_l\). Each is integral. A finite linear combination
representing \(y_l\) in the indicated \(P\)-span transports to a
finite linear combination over \(Q\), and restriction to the zero
base fibre commutes with coefficient mapping. Hence the required span
condition holds for \(y'\).

To detect coefficients over \(Q\), compose the retraction with
\(i^{-1}:i(P)\to P\), obtaining \(\rho:Q\to P\) with
\[
 \rho(i(a)b)=a\rho(b),\qquad \rho(i(a))=a,
 \qquad |\rho(b)|\le |b|.
\]
Multiplicativity of \(\rho\) is neither asserted nor used.

Let \(G\in Q[Z_{J_f}]\), and fix any coefficient index \(A\).
If \(G_A=0\), choose the zero coefficient index as witness; its norm
is nonnegative. Otherwise set \(d=G_A\) and \(G_1=d^{-1}G\).
Define the finite polynomial \(G_0\in P[Z_{J_f}]\) by applying
\(\rho\) to each coefficient of \(G_1\). Its coefficient at \(A\)
is one. For each coefficient index \(B\), polynomial evaluation has
the finite coefficient formula
\[
 [Z^B]G_1(y')=
 \sum_{D\in\operatorname{supp}G_1}(G_1)_D\,
                    i\bigl([Z^B]y^D\bigr).
\]
Linearity over \(i(P)\) consequently gives
\begin{equation}\label{eq:fp2-retract-coefficient}
 \rho\bigl([Z^B]G_1(y')\bigr)=[Z^B]G_0(y).
\end{equation}
The original norm-detecting property applied to \(G_0,A\) supplies
an index \(B\) with \(1\le |[Z^B]G_0(y)|\). Contractivity in
\eqref{eq:fp2-retract-coefficient} implies
\(1\le |[Z^B]G_1(y')|\). Multiplication by \(|d|\) now gives
\( |G_A|\le |[Z^B]G(y')|\), as required.
The same tuple \(y'\) works for every polynomial \(G\) and every
index \(A\). Only the index \(B\) witnessing the inequality depends
on them. This also applies when \(J_f\) is empty.
\end{proof}

\paragraph{A scalar projection in coordinates.}
Let \(P=\mathbf Q_3\) and \(Q=\mathbf Q_3(\iota)\), with
\(\iota^2=-1\). The reduction of \(T^2+1\) is irreducible over
\(\mathbf F_3\), so this is the unramified quadratic extension and
\[
 |a+b\iota|=\max(|a|_3,|b|_3).
\]
For completeness, divide by a power of three so that the maximum is one.
The reduction of \(a+b\iota\) is then nonzero in the residue field,
and the product of two such reductions is nonzero. Rescaling proves
multiplicativity of the displayed norm. Projection
\(\pi(a+b\iota)=a\) is \(P\)-linear, fixes \(P\), and has norm at
most one. Conjugation is an isometry fixing \(P\).

\paragraph{Linearity of the projection.}
In the same example \(\pi(\iota)=0\), while
\(\pi(\iota^2)=-1\). Consequently the retraction cannot be moved
through arbitrary products of extension-field coefficients. The state
proof moves it only through a finite sum of scalar multiples by
coefficients from \(P\).

\section{The norm on the fibre over zero}

Fix a descent level \(Y\) with tangent state \(S\). Write \(M\) for its tangent field, \(H_j\)
for its flag hull, \(H\) for its ambient hull and \(K_j\) for the
flag coefficient field. For a large extension \(i:P\to Q\) take any
state \(S'\) obtained by coefficient base change as above. Write
\[
 B_{S'}(a;c,h')=
 \left\|\sum_{s<r}c_s\,
   \Phi'(h'_s)(a,Z_{J_f})\right\|_{\mathrm G}.
\]
Here the base variables are evaluated at \(a\) and the fibre variables
remain formal. We use only \(a=0\), which simply discards monomials
containing a base variable. Both hull maps take values in restricted
series. An automorphism \(\gamma\)
is an \emph{isometry fixing \(i(K_j)\)} when
\(|\gamma(x)|=|x|\) for \(x\in Q\) and \(\gamma(i(c))=i(c)\)
for \(c\in K_j\).

\paragraph{The two hulls and their comparison data.}
The setting with hull has intermediate fields
\(P_0\subseteq N\subseteq P\) and a field
\(L\subseteq P\) containing \(N\) and \(\eta(K)\).
The field \(P_0\) represents every nonnegative real norm.
Put \(m=n-j\). The ambient hull map
\(H:K\to P[[X_1,\ldots,X_m]]\) is a \(k\)-algebra map with
restricted coefficients on each input. A zero-constant integral tuple
\(\ell\) expresses it as the substitution of the
ambient Taylor map. The following two compatibility properties will
let us compare its values with the flag hull.

First, the ambient hull supplies \(m\) restricted integral
series \(y_l\) in the \(N\)-linear span of \(H(K)\) with
\(|G_A|\le\|G(y)\|_{\mathrm G}\) for every polynomial \(G\)
over \(P\) and every coefficient index \(A\). Each span membership
is a finite representation with coefficients in \(N\); these are
the representations used in the proof.
Theorem~\ref{thm:pff-next-restriction-isometric} with the lift
identity supplies an additive and multiplicative map
\(R:L\to P[[X_1,\ldots,X_m]]\) which is isometric for the
coefficient supremum, fixes \(N\) as constants, and satisfies
\(R(\eta(h))=H(h)\). The restricted-series conclusions of that theorem apply on the whole closed ring.

Second, the flag hull is \(H_j:M\to P[[X_1,\ldots,X_m]]\).
Its coefficient field \(K_j\) is spherically complete and contains
\(N\). After a bijective renaming of the fibre indices there is an
integral zero-constant tuple \(\alpha\) with Jacobian determinant
of norm one at zero such that
\[
 \Phi(h)|_{Z_b=0}=H_j(h)\circ\alpha \qquad(h\in M).
\]
We shall also need the level's compatibility with the coefficient
field \(P\). If an independent subfamily \(\eta(h_{s_l})\)
of a finite list is changed by a square invertible matrix over \(K_j\)
to an orthonormal family over \(K_j\), the same matrix applied to
the corresponding \(H_j(h_{s_l})\) gives coefficient lower bounds
for all linear combinations over \(P\). We will use this after
orthogonalizing over \(K_j\) and before extending scalars to \(Q\).

\paragraph{The coordinate compatibility.}
Let \(\mathbf c\) be the integral zero-constant coordinate tuple of the level. Write \(L_j\) for the domain of its Taylor map over the flag and \(\theta:L_j\to P[[Z]]\) for that map. Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1080}{148.2} \href{https://hexagonmath.org/abs/2612.01849}{(Paper~6)} gives
\(\eta(M)\subset L_j\),
\(\theta(\eta(h))=\Phi(h)\), and support only in the
base variables for \(\theta(K_j)\). The same Taylor map
has constant term its input and every coefficient bounded by the norm
of its input. The coordinate and lift identities identify
\(H(h)\) with \(\Phi(h)\circ(\mathbf c\circ\ell)\).
Write \(\rho_{\rm base}=(\mathbf c\circ\ell)_{\rm base}\). The quotient
coordinates give \(w(\rho_{\rm base})=0\), \(w(0)=0\), and an
invertible linear part for \(w\). These identities will eliminate the
base variables when we compare the ambient and flag hulls.

\begin{theorem}[Flag-hull formula and its invariance]
\leavevmode\label{thm:fp2-block-norm-flag-hull}\BookResult{Flag-hull formula and its invariance}
For every complete level \(Y\) of every kind \(\kappa\), every big
extension \((Q,i)\), and every state \(S'\) that is a base change of
\(S\), the following three assertions hold.
\begin{enumerate}
\item For every \(r\ge0\), every \(c\in Q^r\), every \(h\in M^r\),
      and every \(h'\in(M')^r\) with the same underlying elements,
      \[
       B_{S'}(0;c,h')=
       \left\|\sum_{s<r}c_s\,i_*H_j(h_s)\right\|_{\mathrm G}.
      \]
\item For every \(r\ge0\), every \(c\in P^r\) with \(c_s\in K_j\),
      and every \(h'\in(M')^r\),
      \[
       B_{S'}(0;i(c),h')=
       \left|\sum_{s<r}c_s\eta(h'_s)\right|.
      \]
\item For every \(k\)-automorphism \(\gamma\) of \(Q\) that is an
      isometry fixing \(i(K_j)\), and every \(r,c,h'\) as in the
      first clause,
      \[
       B_{S'}(0;\gamma(c),h')=B_{S'}(0;c,h').
      \]
\end{enumerate}
\end{theorem}

\paragraph{Changing formal coordinates.}
The flag hull parametrizes the same fibre in different coordinates.
Its linear part is invertible over the valuation ring, so we first
record what such a change does to an arbitrary bounded series.

\begin{lemma}[Integral formal changes of variables preserve the bounded norm]
\leavevmode\label{lem:fp2-integral-formal-isometry}\BookResult{Integral formal changes of variables preserve the bounded norm}
Let \(F\) be any nonarchimedean normed field, \(J\) any finite set, and
\(\alpha\in F[[X_J]]^J\) a tuple with zero constant terms, integral
coefficients, and linear Jacobian determinant of norm one. There is a
unique formal inverse tuple \(\beta\), with zero constant terms and
integral coefficients, satisfying
\(\alpha\circ\beta=X\) and \(\beta\circ\alpha=X\).
For every nonarchimedean normed field \(Q\), every isometric field
embedding \(i:F\to Q\), and every \(f\in\mathcal B_J(Q)\),
\[
 f\circ i_*\alpha\in\mathcal B_J(Q),\qquad
 \|f\circ i_*\alpha\|_{\mathrm G}=\|f\|_{\mathrm G}.
\]
No completeness of \(F\) or \(Q\) is required, and no nonzero constant
terms are allowed in this auxiliary statement.
\end{lemma}

\begin{proof}
Let \(A\) be the matrix of linear coefficients of \(\alpha\).
It is integral and \(|\det A|=1\), so the adjugate formula gives
\(A^{-1}\) over the valuation ring. The formal inverse theorem
\hypertarget{use-18-82}{}\cite[Ch.~III, \S4.4]{work:nicolas-bourbaki-commutative-algebra-chapters-1-7}
as used in Lemma~\ref{PFF-FORMAL-PBASIS} supplies a unique integral
two-sided inverse \(\beta\) with zero constant terms, without any
completeness hypothesis.

After isometric extension to \(Q\) both tuples remain integral.
Each output coefficient of degree \(d\) is a finite integral linear
combination of the input coefficients of degrees at most \(d\).
Both substitutions are thus contractive. Being inverse to one another,
they are isometries. Empty \(J\) gives the identity.
\end{proof}

Return for a moment to \(P=\mathbf Q_3\) and its unramified quadratic extension \(Q=P(\iota)\). The integral substitution \((X,Y)\mapsto(X+3Y^2,Y)\)
has the integral inverse \((X,Y)\mapsto(X-3Y^2,Y)\). Its action on
bounded series therefore preserves the coefficient norm for all
coefficients in \(Q\). For \(y=X+3X^2\), reduction gives \(X\).
The identity
\(\pi([X^B]G(y))=[X^B](\pi_*G)(y)\) follows by moving \(\pi\)
past the coefficients of powers of \(y\), all of which belong to
\(P\). It applies also to \(G/G_A\) when \(G_A\ne0\).

\paragraph{The two hypotheses on a formal change of variables.}
If the linear determinant has norm less than one, the inverse may
enlarge coefficients. Let \(F=Q=\mathbf Q_3\) and take
\(\alpha=3X\). The tuple is integral and has zero constant term,
but its formal inverse is \(X/3\), which is not integral, and
\(\|X\circ\alpha\|_{\mathrm G}=1/3<1=\|X\|_{\mathrm G}\).

Alternatively remove only the integral-coefficient condition and take
\(\alpha=X+X^2/3\) over the same field. Its constant term is zero
and its linear Jacobian determinant is one. Nevertheless
\(\|X\circ\alpha\|_{\mathrm G}=3>1=\|X\|_{\mathrm G}\).

\begin{proof}[Proof of Theorem~\ref{thm:fp2-block-norm-flag-hull}]
Identify the two tangent fields \(M'=M\) inside \(K\). By Taylor compatibility
(Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1080}{148.2} \href{https://hexagonmath.org/abs/2612.01849}{(Paper~6)}),
\begin{equation}\label{eq:fp2-level-taylor}
 \eta(h)\in L_j,\qquad
 \theta(\eta(h))=\Phi(h),\qquad
 \theta(c)\text{ uses only base variables }(c\in K_j).
\end{equation}
The constant coefficient of \(\theta(x)\) is \(x\), and every coefficient has norm at most \(|x|\).

For the first clause, restriction at the zero base point simply discards
every monomial involving a base variable. Indeed the unordered
evaluation at zero of any base coefficient series has only its constant
term possibly nonzero. Thus the definition of base change gives
\begin{equation}\label{eq:fp2-block-restriction}
 B_{S'}(0;c,h')=
 \left\|\sum_s c_s i_*\bigl(\Phi(h_s)|_{Z_b=0}\bigr)
                                      \right\|_{\mathrm G}.
\end{equation}
The flag-hull coordinate change gives a bijection of the fibre index set
with \(\{0,\ldots,n-j-1\}\), a tuple \(\alpha\) integral with
zero constant terms and Jacobian determinant of norm one, and
\[
 \Phi(h)|_{Z_b=0}=H_j(h)\circ\alpha
\]
after that bijective renaming. Renaming is isometric for the coefficient
supremum. Lemma~\ref{lem:fp2-integral-formal-isometry}, applied after
\(i\) and to the finite combination of hull series, shows that the
right side of~\eqref{eq:fp2-block-restriction} is
\(\|\sum_s c_s i_*H_j(h_s)\|_{\mathrm G}\). This is the first clause
with completely arbitrary coefficients in \(Q\).

For the second clause, let \(c_s\in K_j\) and put
\(x=\sum_s c_s\eta(h_s)\in L_j\). Since \(\theta\) is a ring
map and its value on \(K_j\) has only base variables,
\[
 \theta(x)|_{Z_b=0}=
 \sum_s c_s\,\Phi(h_s)|_{Z_b=0}.
\]
The constant coefficient is \(x\), and every coefficient is bounded
by \(|x|\). Hence its Gauss norm equals \(|x|\), including \(x=0\).
Coefficient mapping by the isometry \(i\) preserves this norm. Equation
\eqref{eq:fp2-block-restriction} proves the second clause.

For the third assertion we first choose orthogonal coordinates over
\(K_j\). Bosch, G\"untzer and Remmert show that a finite-dimensional
normed space over a spherically complete field has an orthogonal
basis~\cite[\S2.4.4, Proposition~2, pp.~102--103]{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}. Here is the
construction in this span.
An orthogonal finite-dimensional span is itself spherically complete: in orthogonal
coordinates, its closed norm balls are products of closed balls in
the ground field, with fixed positive coordinate weights. A nested
family of such products therefore has a point by spherical
completeness in each of the finitely many coordinates.

Given a vector \(v\) outside this span, choose approximate best
approximants \(v_r\) in the span with distances \(d_r=|v-v_r|\)
decreasing to the infimum \(d\). The balls with centres \(v_r\) and
radii \(d_r\) intersect pairwise, since
\(|v_r-v_s|\le\max(d_r,d_s)\); they are consequently nested after
ordering radii. A common point \(v_0\) satisfies
\(|v-v_0|\le d_r\) for every \(r\), and hence realizes the minimum
\(d\). It follows that \(d>0\), since otherwise \(v=v_0\).
The vector \(w=v-v_0\) is orthogonal to the span: minimality gives
\(|w+a|\ge|w|\) for every vector \(a\) in the span, and the strong
triangle inequality then gives
\(|w+a|=\max(|w|,|a|)\). Induction constructs the orthogonal basis,
with each vector in the span of a chosen independent subfamily of the
original list.

Apply this to the \(K_j\)-span of the finitely many \(\eta(h_s)\).
The field \(K_j\) is spherically complete, and
\(P_0\subseteq N\subseteq K_j\). Every positive real norm occurs in
\(P_0\), so its elements can normalize the basis vectors. We thus
obtain an orthonormal basis \(v_1,\ldots,v_d\). More explicitly, choose
an independent subfamily \(\eta(h_{s_l})\) spanning that finite space
and an invertible matrix \(A\in\operatorname{Mat}_d(K_j)\) such that
\[
 v_b=\sum_{l=1}^d A_{bl}\eta(h_{s_l}),\qquad
 \left|\sum_b a_bv_b\right|=\max_b|a_b|
 \quad(a_b\in K_j).
\]
Put \(F_b=\sum_l A_{bl}H_j(h_{s_l})\), a restricted series over
\(P\). The first two already proved clauses give
\(\|F_b\|_{\mathrm G}=|v_b|=1\). The stipulated compatibility of
the flag hull with changes of basis over \(K_j\), applied to this
matrix and this independent subfamily, gives
\[
 |a_b|\le\left\|\sum_l a_lF_l\right\|_{\mathrm G}
 \quad(a_l\in P).
\]
Together with \(\|F_l\|_{\mathrm G}\le1\), this proves
orthonormality over \(P\). This is the use of compatibility between
the flag and its coefficient field.

We next check orthonormality after the arbitrary extension \(P\to Q\).
As in the state-base-change proof, spherical completeness of the large
field \(P\) gives an \(i(P)\)-linear norm-one retraction
\(\pi:Q\to i(P)\). Fix coefficients \(a_l\in Q\) and an index \(b\).
If \(a_b=0\), the desired inequality is immediate. Otherwise divide
all coefficients by \(a_b\) and set
\(\widetilde a_l=i^{-1}\pi(a_l/a_b)\in P\); then
\(\widetilde a_b=1\). For every series coefficient, linearity gives
\[
 i\left([X^D]\sum_l\widetilde a_lF_l\right)
 =\pi\left([X^D]\sum_l(a_l/a_b)i_*F_l\right).
\]
The retraction bound and the orthonormality over \(P\) show
\[
 1\le\left\|\sum_l\widetilde a_lF_l\right\|_{\mathrm G}
 \le\left\|\sum_l(a_l/a_b)i_*F_l\right\|_{\mathrm G}.
\]
Rescaling proves orthonormality over \(Q\), with no restriction on its
coefficients. The upper bound follows from integrality of the \(F_l\).

Write \(\eta(h_s)=\sum_b b_{sb}v_b\), with \(b_{sb}\in K_j\).
The first two clauses, applied to this linear relation, show
\[
 H_j(h_s)=\sum_b b_{sb}F_b:
\]
the difference has Gauss norm zero because its underlying scalar
combination is zero. Therefore
\[
 \left\|\sum_s c_s i_*H_j(h_s)\right\|_{\mathrm G}
 =\max_b\left|\sum_s c_s i(b_{sb})\right|.
\]
An isometric \(\gamma\) fixing \(i(K_j)\) takes the expression inside
each absolute value to the same expression with \(c_s\) replaced by
\(\gamma(c_s)\), without changing its norm. This proves the third
clause via the first. If the finite span is zero, every hull series in
the combination is zero by the second clause, so both sides are zero.
Empty lists and repeated or linearly dependent elements are thus
included, and no new independence hypothesis has been imposed.
\end{proof}

\paragraph{Which field of scalars?}
In the quadratic example the constants \(1,\iota\) in \(Q\) are orthonormal over \(P\)
by its norm formula, but the coefficients
\((\iota,-1)\) in \(Q^2\) make their combination zero. Thus
orthonormality over a smaller field alone does not imply orthonormality
over an extension. In the proof above the matrix compatibility first
gives orthonormality over the entire coefficient field \(P\).
For a different illustration take the four series \(1,X,1+2X,0\).
With scalars \(a,b,d,e\in Q\) their sum is
\((a+d)+(b+2d)X\), so its norm is
\(\max(|a+d|,|b+2d|)\). Conjugating all coefficients preserves both
terms in this maximum even though the four series are dependent.

\begin{theorem}[Ambient-hull formula]
\leavevmode\label{thm:fp2-block-norm-hull}\BookResult{Ambient-hull formula}
For every complete level \(Y\) of every kind \(\kappa\), every big
extension \((Q,i)\), every state \(S'\) that is a base change of
\(S\), and every \(r\ge0\), \(c\in Q^r\), and
\(h'\in(M')^r\),
\[
 B_{S'}(0;c,h')=
 \left\|\sum_{s<r}c_s\,i_*H(h'_s)\right\|_{\mathrm G}.
\]
The map \(H\) is defined on \(K\). In this formula \(h'_s\) denotes
also its image under the inclusion \(M\subseteq K\).
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:fp2-block-norm-hull}]
Keep the full level and big extension notation of the preceding proof,
and put \(m=n-j\). We first compare the two hull maps by an integral
formal substitution. The coordinate-change tuple in the level is
\(\mathbf c\). Write \(\ell\) for the ambient lift.
Both have integral coefficients and zero constant terms. Define
\(\rho_a=\mathbf c_a\circ\ell\) for each of the \(n\) level coordinates.
Then every \(\rho_a\) is integral and has zero constant term. By the
Taylor and lift identities in the level,
\begin{equation}\label{eq:fp2-hull-subst-full}
 H(h)=\Phi(h)\circ\rho\qquad(h\in M).
\end{equation}
These substitutions all have zero constant terms, so their associativity
holds coefficientwise through finite sums.

To eliminate the base components use the equation
\(w(\rho_{\rm base})=0\). Its argument has zero constant term,
\(w(0)=0\), and the linear coefficient matrix of \(w\) is invertible.
If \(\rho_{\rm base}\ne0\), take its least nonzero
homogeneous degree. The corresponding degree of \(w(\rho_{\rm base})\)
is the invertible linear coefficient matrix of \(w\) times that
nonzero homogeneous tuple, a contradiction. This argument also covers
positive characteristic and needs no norm-one assumption on that
Jacobian determinant. It follows from~\eqref{eq:fp2-hull-subst-full} that
\begin{equation}\label{eq:fp2-hull-subst-fibre}
 H(h)=\bigl(\Phi(h)|_{Z_b=0}\bigr)\circ\rho_{\rm fibre}.
\end{equation}

Consider the commutative \(Q\)-algebra \(\mathcal T=Q\otimes_k M\)
and its two \(Q\)-algebra maps
\[
 \Psi_1(c\otimes h)=c\,i_*H_j(h),\qquad
 \Psi_2(c\otimes h)=c\,i_*H(h).
\]
Every element is a finite sum of simple tensors. Both images are
restricted series, since every individual hull series is restricted
and the property is preserved by finite sums, scalar multiples and
isometric coefficient maps. Integral zero-constant substitution is
norm nonincreasing, by the finite coefficient estimate used above.
Combining~\eqref{eq:fp2-hull-subst-fibre} with the first clause of the
flag-hull theorem gives, for every \(x\in\mathcal T\),
\begin{equation}\label{eq:fp2-norm-contraction}
 \|\Psi_2(x)\|_{\mathrm G}\le\|\Psi_1(x)\|_{\mathrm G}.
\end{equation}
This comparison is valid for arbitrary coefficients of the tensors in
\(Q\), not only coefficients belonging to the smaller fields.

To reverse the inequality we need \(m\) independent residue
coordinates in the second image that have integral lifts in the
first. The ambient hull supplies restricted integral
series \(y_1,\ldots,y_m\) in the \(N\)-linear span of \(H(K)\), with
\[
 |G_A|\le\|G(y)\|_{\mathrm G}
 \quad\text{for every }G\in P[Y_1,\ldots,Y_m]
 \text{ and every }A.
\]
Choose finite representations
\(y_l=\sum_s a_{ls}H(h_{ls})\), with \(a_{ls}\in N\) and
\(h_{ls}\in K\). Let
\(v_l=\sum_s a_{ls}\eta(h_{ls})\in L\).
By Theorem~\ref{thm:pff-next-restriction-isometric}, the restricted
Taylor map \(R\) is additive, multiplicative and
isometric, fixes \(N\) as constants, and takes \(\eta(h)\) to
\(H(h)\). Consequently \(R(v_l)=y_l\) and \(|v_l|\le1\).

Put \(q=p^a\), where \(a\) is the exponent of the tangent state.
Because \(K^q\subset M\), we have tensors
\[
 z_l=\sum_s i(a_{ls}^{q})\otimes h_{ls}^{q}\in\mathcal T.
\]
Since \(N\subset K_j\), the first two flag-hull norm conclusions
give
\[
 \|\Psi_1(z_l)\|_{\mathrm G}
 =\left|\sum_s a_{ls}^{q}\eta(h_{ls}^{q})\right|
 =|v_l|^q\le1.
\]
The characteristic-\(p\) identity for finite sums and the algebra-map
property of \(H\) also give
\begin{equation}\label{eq:fp2-independent-powers}
 \Psi_2(z_l)=i_*(y_l^q).
\end{equation}

Use reduction for the restricted series algebra
\cite[\S5.1.4]{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}: reduce the integral coefficients in the
residue field. The reduction is a polynomial because only finitely many
coefficients can have norm one. A restricted integral series has zero
reduction if and only if its Gauss norm is strictly less than one.
Indeed its coefficient norms tend to zero, so a nonzero supremum is
attained among finitely many coefficients above any fixed positive
threshold; if all coefficients have norm less than one their maximum
is also less than one. These statements also hold for the zero series.

The reductions \(\overline y_l\in\widetilde P[X_1,\ldots,X_m]\)
are algebraically independent over \(\widetilde P\). Otherwise lift
the finitely many coefficients of a nonzero polynomial relation to
elements of norm at most one in \(P\). At least one lifted coefficient
has norm one, whereas the evaluated polynomial is restricted with zero
reduction and thus has norm less than one. This contradicts the
displayed coefficient lower bound. Their \(q\)-th powers remain
algebraically independent: substitution \(Y_l\mapsto Y_l^q\) is an
injective map on a polynomial ring. The isometric embedding \(i\)
induces an injective map of residue fields. Algebraic independence of
polynomials over one field persists after a field extension. One direct
verification is to collect the finitely many coefficients of a putative
relation into a basis of their span over the smaller field; comparing
these linearly independent coefficient scalars in the polynomial ring
would give a nonzero relation over that smaller field. Thus
\eqref{eq:fp2-independent-powers} shows that the reductions of
\(\Psi_2(z_l)\) are algebraically independent over \(\widetilde Q\).

We finish with a complete reduction argument which upgrades
\eqref{eq:fp2-norm-contraction} to equality. Suppose for contradiction
that some \(x\in\mathcal T\) gives strict inequality. Since every
nonnegative real norm is represented in the large field \(Q\), scale
\(x\) by an element of norm
\(\|\Psi_1(x)\|_{\mathrm G}^{-1}\). We may then assume
\[
 \|\Psi_1(x)\|_{\mathrm G}=1,
 \qquad \|\Psi_2(x)\|_{\mathrm G}<1.
\]
Write \(F=\overline{\Psi_1(x)}\),
\(W_l=\overline{\Psi_1(z_l)}\), and
\(V_l=\overline{\Psi_2(z_l)}\). Here \(F\ne0\), each \(W_l\) is
a polynomial in \(m\) variables over \(\widetilde Q\), and the
\(V_l\) are algebraically independent. Every polynomial relation
\[
 G(F,W_1,\ldots,W_m)=0
\]
must imply \(G(0,V_1,\ldots,V_m)=0\). In fact lift the finite
coefficient list of \(G\) to the valuation ring of \(Q\), and evaluate
the resulting polynomial at \(x,z_1,\ldots,z_m\) in \(\mathcal T\).
Its first image is restricted and integral with zero reduction,
so has norm less than one. Inequality~\eqref{eq:fp2-norm-contraction}
forces its second image also to have norm less than one. Reduction
therefore gives the asserted relation, since the reduction of
\(\Psi_2(x)\) is zero.

Algebraic dependence in a polynomial ring of transcendence degree \(m\)
\hypertarget{use-18-322}{}\cite[Ch.~VIII, \S1]{work:serge-lang-algebra} gives a nonzero relation between the
\(m+1\) polynomials \(F,W_1,\ldots,W_m\). Indeed, if their
degrees are bounded by \(D\), their products of total exponent degree
at most \(N\) form \(\binom{N+m+1}{m+1}\) elements in the vector
space of polynomials of degree at most \(DN\), of dimension
\(\binom{DN+m}{m}\). For sufficiently large \(N\) the former number
is larger, so there is a nontrivial linear relation among those products.
For \(m=0\) all polynomials are constants and the same conclusion is
immediate. In a nonzero relation \(G(T,U_1,\ldots,U_m)\), remove the
largest common power of \(T\). Since the ambient polynomial ring is a
domain and \(F\ne0\), the remaining polynomial is still a relation
at \((F,W)\), and now \(G(0,U)\ne0\). The preceding paragraph would
make this nonzero polynomial vanish at \(V\), contradicting its
algebraic independence. This proves
\(\|\Psi_1(x)\|_{\mathrm G}=\|\Psi_2(x)\|_{\mathrm G}\) for all
\(x\in\mathcal T\).

Finally take \(x=\sum_s c_s\otimes h_s\), where \(h_s\in M\)
has the same underlying element as the given \(h'_s\in M'\).
The first flag-hull conclusion identifies
\(B_{S'}(0;c,h')\) with \(\|\Psi_1(x)\|_{\mathrm G}\), and the
second tensor map is exactly
\(\sum_s c_s i_*H(h_s)\) in the ambient hull. This proves the
claimed identity.
\end{proof}

\paragraph{Contraction before the residue comparison.}
Over \(\mathbf Q_3\), the maps from \(\mathbf Q_3[T]\) to restricted series
given by \(\Psi_1(T)=X\), \(\Psi_2(T)=3X\) satisfy
\(\|\Psi_2(f)\|_{\mathrm G}\le\|\Psi_1(f)\|_{\mathrm G}\)
for every polynomial, but the inequality is strict for \(f=T\).
There is no element of first norm at most one whose second reduction
is nonconstant, since all its positive-degree second coefficients have
norm less than one. The independent reductions constructed in the
ambient-hull proof rule out precisely this loss of norm.

Likewise the formal equation \(w(\rho)=0\) alone does not force
\(\rho=0\): take \(w=0\) and \(\rho=X\). Both tuples have zero
constant term, but the linear Jacobian of \(w\) is zero. This explains
the precise use of the nonzero determinant in the quotient hypothesis.

\paragraph{Restrictedness is essential for the reduction step.}
Let \(F=\mathbf C((t^{\mathbf R}))\) be the Hahn field, with
\(|t^r|=e^{-r}\). The formal series
\[
 g(X)=\sum_{n\ge0}t^{1/(n+1)}X^n
\]
has bounded coefficients, every coefficient has norm strictly below one,
and its coefficientwise residue is zero. Its Gauss norm is nevertheless
one, since \(e^{-1/(n+1)}\) tends to one. It is not restricted.
For the restricted images in the proof, a nonzero supremum is
attained. This is what makes a zero reduction detect strict contraction.

The two hull formulas now compute the same block norm with arbitrary
coefficients in \(Q\). In the next chapter we use a different consequence
of extending scalars: small changes in the images of a \(p\)-basis
give an isometry on its field, which we can extend to an isometry
of the ambient field.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Homogeneous polydiscs in Taylor coordinates}\label{chapter:19}
\label{credit-20aa5bedba3dee}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\section{The homogeneity theorem}

A descent level gives \(j\) bounded Taylor series \(\beta'_b\) for the
first \(j\) elements of a fixed valued \(p\)-basis frame. We shall
move the centre to any point \(a\) of the open base polydisc.
Translation \(Z\mapsto a+Z\) changes the Taylor series. Homogeneity
says that a single isometry of the coefficient field produces
\emph{the same change on all \(j\) series}. There is a second
comparison at the generic point: the origin then stays fixed, and
an isometry identifies two ways of taking Taylor series in the Gauss
field. The two comparisons are made explicit in
Theorem~\ref{thm:fp2-final-homogeneous-polydisc}.

Fix a perfect field \(k\) of characteristic \(p>0\), a small
isometric point \(\eta:K\to P\) with its ground \(G_0\), the valued
\(p\)-basis frame \((t,s,e')\) with \(t\in K^n\), and a descent
level \(Y\) with \(s\le j\le n\). Its frame indices are the given
\(s,e'\), its analytic ground subfield is \(\kappa_{G_0}\), and it
may be of any of the three kinds \(\mathrm{top},\mathrm{inv},\mathrm{flat}\).
We use the valued fields, tangent state and coordinates of the
preceding chapter. In the anonymous resolution proof the
homogeneity of these base coordinates and the assertion about
Taylor points fixing an orthonormal frame are separate inputs to
Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1126}{156.2} \href{https://hexagonmath.org/abs/2612.01849}{(Paper~6)}. The accompanying
LLM-written account describes the descent and its polydisc hulls in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=40}{the local uniformization paper, \S\S8.5--8.6, pp.~40--43}.
GPT-6 Astra supplied the written reconstruction
of the homogeneous-polydisc assertion~\hypertarget{use-19-39}{}\cite{work:anonymous-resolution-2026}.

\begin{theorem}[Homogeneity in Taylor coordinates]
\leavevmode\label{thm:fp2-final-homogeneous-polydisc}\BookResult{Homogeneity in Taylor coordinates}
At every descent level \(Y\) as above and for every Gauss field
\(G\) over \(P\) in \(j\) variables, write \(O_G\) for its bounded-series algebra. There is a tuple
\(\beta\in(O_G)^j\) with
\[
 \forall m<j,\quad
 \beta_m=\beta'_m\quad\text{in }P[[X_0,\ldots,X_{j-1}]] ,
\]
with the following properties. Its field is large, its Jacobian determinant has constant norm, and it is homogeneous at every point after extension. At the Gauss point it admits a conjugacy fixing the origin, as specified below.
\end{theorem}

\paragraph{The four conditions.}
For a finite variable set, a bounded series has a finite coefficient
supremum; an integral series has every coefficient of norm at most one.
Write \(\mathcal B_j(P)\) for bounded series in \(j\) variables.
For a tuple \(a\), the open-unit-polydisc condition is
\(\forall m,\ |a_m|<1\). For a formal series \(f\),
\(\operatorname{HasConstantNorm}(f)\) means
\[
 f_0\ne0,\qquad \forall I,\quad |f_I|\le |f_0|.
\]
A polydisc automorphism tuple \(\tau\) is exactly an integral tuple
with \(|\tau_m(0)|<1\) for every \(m\) and
\(|\det D\tau(0)|=1\). With a nonzero constant term, composition
means the coefficientwise unordered sum
\[
 [X^J]\operatorname{comp}(\tau,f)
 =\sum_I f_I[X^J]\tau^I.
\]
At a translation we shall bound the tails of this sum by a
geometric sequence.

In this chapter the deck sets are empty. Two coordinate tuples
\(\beta,\beta'\) over \(Q\) are conjugate if there exist a ring
automorphism \(g:Q\to Q\) and a polydisc automorphism \(\tau\) with
\[
 |g(x)|=|x|\ (x\in Q),\qquad
 \operatorname{comp}(\tau,\beta'_m)=g_*\beta_m\quad(m<j).
\]
There are then no further conditions on deck transformations. A
conjugacy moves the origin to \(a\) if \(\tau(0)=a\).

The tuple \(\beta\) is \emph{homogeneous at all points after extension}
if for every large valued \(k\)-field \(Q\), every isometric ring map
\(i:P\to Q\), and every \(a\in Q^j\) with \(|a_m|<1\), the tuple
\(i_*\beta\) is conjugate to itself by a pair \((g,\tau)\) moving the
origin to \(a\). The isometries \(i\) and \(g\) here are ring maps;
their restrictions to \(k\) are not prescribed.

For the generic comparison let \(G\) be a Gauss field over \(P\) in
the same \(j\) variables. Its bounded-series algebra is \(O_G\),
its complete valued field is \(E_G\), and
\(\psi:O_G\to E_G\) realizes the coefficient supremum as a field
norm. Write \(\mathcal T_G\) for its Taylor map. The full
Gauss-field data are described below. A homogeneous polydisc is a
tuple \(\beta\in(O_G)^j\) with the following four properties.
\begin{enumerate}
\item \(P\) is a large valued \(k\)-field.
\item The Jacobian determinant \(\det D\beta\) has constant norm.
\item \(\beta\) is homogeneous at all points after extension, in the sense just defined.
\item There exist a nonarchimedean normed \(k\)-field \(Q\), a
      ring map \(\xi:E_G\to Q\), a ring automorphism \(g\) of
      \(Q\), and a tuple \(\tau\) over \(Q\), with \(Q\) large, \(\xi\) isometric,
      \(\tau_m(0)=0\) for every \(m\), and an empty-deck conjugate
      pair from
      \[
       (\xi\psi C_P)_*\beta_m
       \quad\hbox{to}\quad
       \xi_*\bigl(\mathcal T_G(\psi(\beta_m))\bigr).
      \]
      Here \(C_P:P\to O_G\) includes constant series, and
the source and target tuples are related by the preceding equation
for \(\operatorname{comp}\).
\end{enumerate}

\section{A basis adapted to the base coordinates}

Three facts connect the tangent state with this assertion.
\begin{enumerate}
\item Theorem~\ref{thm:fp2-final-relative-pbasis} completes the
prescribed base elements to a \(p\)-basis of the intermediate field.
\item Lemma~\ref{lem:fp2-final-virtual-base-jacobian} reads the
first derivatives in that basis and shows that the base determinant
at the origin is nonzero.
\item Lemma~\ref{lem:fp2-final-taylor-calculus} identifies the
whole Jacobian series and translates every individual coefficient.
Return to the \hyperlink{homogeneity-proof-in-taylor-coordinates}{proof of Theorem~\ref*{thm:fp2-final-homogeneous-polydisc}} for the ordinary and generic conjugacies.
\end{enumerate}

A finite tuple \(u=(u_i)_{i\in I}\) in a field \(F\) of
characteristic \(p>0\) is a \(p\)-basis here if every \(x\in F\)
has exactly one expression
\[
 x=\sum_{A\in\{0,\ldots,p-1\}^{I}}u^A b_A^p,
 \qquad b_A\in F.
\]
The digit monomials form a vector-space basis over \(F^p\), in the
sense of \href{https://doi.org/10.1515/crll.1937.176.141}{Teichm\"uller, Hilfss\"atze~10--11, pp.~145--146}. We need a relative basis
with a prescribed first block. For a \(k\)-field \(L\), an
intermediate field \(B\subseteq L\) and a finite tuple \(y\),
the relative basis condition here
means that some finite tuple \(b\) generates \(B\) as an intermediate
field over \(k\) and the concatenation \((b,y)\) is an absolute
\(p\)-basis of \(L\). The tuple generating \(B\) is allowed to be
empty. All empty finite index sets below are retained.

\begin{theorem}[A \(p\)-basis extending the prescribed base elements]
\leavevmode\label{thm:fp2-final-relative-pbasis}\BookResult{A p-basis extending the prescribed base elements}
Let \(k\) be any field of prime characteristic \(p\), let \(K\)
be any \(k\)-field, let \(n,j,a\in\mathbf N\), and let
\(t\in K^n\) be a \(p\)-basis of \(K\). Let \(M\) be an
intermediate field with \(K^{p^a}\subseteq M\). Put
\[
 I_b=\{i<n:i<j\},\qquad I_f=\{i<n:j\le i\},
\]
and suppose \(t_i\in M\) for every \(i\in I_b\). Then \(M\)
has a finite \(p\)-basis, and there is a tuple
\(y\in M^{I_f}\) with both of the following properties:
\begin{enumerate}
\item The tuple \(((t_i)_{i\in I_b},y)\) is a relative
      \(p\)-basis over the image of \(k\) in \(M\).
\item The tuple \(y\) is a relative \(p\)-basis over the
      intermediate field of \(M\) generated over \(k\) by
      \((t_i)_{i\in I_b}\).
\end{enumerate}
The first entries of the basis are the given \(t_i\) viewed in
\(M\). The additional entries are indexed by \(I_f\), also when
\(j\ge n\) and \(I_f\) is empty.
\end{theorem}

\begin{proof}
The \(p\)-basis extension argument uses the classical degree
calculus for exponent-one extensions~\hypertarget{use-19-84}{}\cite[Ch.~V, \S13.2]{work:nicolas-bourbaki-elements-of-mathematics-algebra-ii-chapt};
for separating transcendence bases in function fields see Mac~Lane~\hypertarget{use-19-320}{}\cite{work:saunders-mac-lane-modular-fields-i-separating-transcendenc}.
The given monomials \(t^A\), with every exponent
less than \(p\), form a basis of \(K\) over \(K^p\). Hence
\([K:K^p]=p^n\). Frobenius is an isomorphism from each field onto
its image, so
\[
 [K^{p^r}:K^{p^{r+1}}]=p^n\quad(r\ge0),
 \qquad [K:K^{p^a}]=p^{na}.
\]
Since \(K^{p^a}\subseteq M\subseteq K\), the degree \([K:M]\)
is finite. The degrees occurring in the next calculation are finite:
\(M^p\) contains \(K^{p^{a+1}}\). Frobenius identifies the
extensions \(K/M\) and \(K^p/M^p\), so
\[
 [K:M]\,[M:M^p]
 =[K:M^p]
 =[K:K^p]\,[K^p:M^p]
 =p^n[K:M].
\]
Cancellation of the positive finite integer \([K:M]\) gives
\([M:M^p]=p^n\).

Put \(b=\#I_b=\min(n,j)\). The prescribed base elements are
\(p\)-independent in \(M\): any linear relation over \(M^p\)
between their monomials would be a relation over \(K^p\), contradicting
the corresponding subfamily of the original \(p\)-basis monomials.
Consequently
\[
 [M^p((t_i)_{i\in I_b}):M^p]=p^b.
\]
Enlarge the intermediate field one element \(y\) at a time inside
\(M\). Choose \(y\) outside the field already generated. Since
\(y^p\in M^p\), its degree is \(p\).
Indeed a proper monic factor of \(X^p-y^p\) of degree \(i\) with
\(0<i<p\) would have coefficient \(-iy\), placing \(y\) in the
previous field. After \(n-b\) steps the degree is \(p^n\), hence
we have reached \(M\). Multiplying the successive power bases gives
the full digit basis, with unique coefficient roots by injectivity
of Frobenius.

Index the new elements by \(I_f\), of size \(n-b\). The same concatenated
basis gives both relative statements, since the empty tuple generates
the bottom field over \(k\) and the prescribed elements generate
their indicated field. For \(j\ge n\) no new
elements are needed, and for \(a=0\) we already have \(M=K\).
\end{proof}

\paragraph{Removing the power-containment hypothesis.}
Take \(k=\mathbf F_2\), \(K=k(s,t)\), \(n=2\), \(j=1\),
and the absolute \(2\)-basis \((s,t)\). Let \(M=k(s)\).
The prescribed base element belongs to \(M\), and all other
algebraic hypotheses of the relative-basis theorem remain. But
\([M:M^2]=2\). A concatenation \((s,y)\) with one fibre element
could be a \(2\)-basis only if that degree were \(2^2=4\),
which is impossible. The premise \(K^{2^a}\subseteq M\) fails
for every \(a\), since \(t^{2^a}\) is transcendental over
\(k(s)\). Thus that premise cannot simply be omitted.

\section{The determinant in the base directions}
\begin{lemma}[The base linear part of virtual coordinates]
\leavevmode\label{lem:fp2-final-virtual-base-jacobian}\BookResult{The base linear part of virtual coordinates}
Let \(k\) be a perfect field of prime characteristic \(p\), let
\(K\) be a \(k\)-field, and let \(P\) be a nonarchimedean normed
\(k\)-field. Let \(\eta:K\to P\) be a \(k\)-field embedding,
let \(t\in K^n\) be a \(p\)-basis, and let \(j\le n\).
Let \(S\) be tangent data for \((p,\eta,t,j)\) as in the
preceding chapter. Thus \(M\) contains \(K^{p^a}\) and the \(t_b\)
for \(b<j\); its map \(\Phi\) satisfies boundedness, finite-jet
generation in every order and base support. Set the last \(n-j\)
variables to zero in \(\Phi(t_b)\), and call the resulting series
\(\beta_b\). Then
\[
 \det\bigl([Z_l]\beta_b\bigr)_{b,l<j}\ne0.
\]
For \(j=0\) the determinant is the empty determinant, equal to one.
\end{lemma}

\begin{proof}
Let \(M=S.M\), and write \(\eta_M\) for the restriction of
\(\eta\). Apply the preceding theorem, with the original base
memberships in \(S\), to obtain a \(p\)-basis of \(M\) whose
first \(j\) elements are the prescribed \(t_b\), and whose remaining
\(n-j\) elements form a tuple \(y\). Denote this ordered basis
by \(u_1,\ldots,u_n\), with the base elements first.

For every variable \(l<n\), define
\[
 \delta_l(h)=[Z_l]\Phi(h),\qquad h\in M.
\]
Taking the linear coefficient of \(\Phi(h)\Phi(h')\) gives
\[
 \delta_l(hh')=\eta_M(h)\delta_l(h')+
                  \eta_M(h')\delta_l(h).
\]
These maps are additive and kill \(p\)-th powers. The differential
basis formula for a \(p\)-basis~\hypertarget{use-19-350}{}\cite[Theorem~26.5]{work:hideyuki-matsumura-commutative-ring-theory} reads
as follows. If
\(h=\sum_Au^Ab_A^p\) is its unique basis expression, differentiation
of this finite sum gives
\[
 \delta_l(h)=\sum_{i=1}^n\eta_M(\partial_i h)\delta_l(u_i),
 \qquad
 \partial_i h=\sum_{A:A_i>0}A_i u^{A-e_i}b_A^p\in M.
\]
Thus the row vector \((\delta_l(h))_{l<n}\) lies in the
\(P\)-row span of the matrix
\(J=(\delta_l(u_i))_{i,l}\).

That row span is all of \(P^n\). For a coordinate \(m<n\), use
the complete virtual-coordinate generation field at \(N=1\) and
the permitted real bound \(d=2\). Since \(p\ge2\), each linear
exponent is among the exponents whose entries are less than \(p\).
The supplied finite linear combination of \(\Phi(h_s)\) therefore
has linear coefficient vector equal to the \(m\)-th standard vector.
It lies in the row span just described. This holds for every \(m\),
so the square matrix \(J\) is invertible. No approximation or limiting
matrix is being substituted for the exact finite-jet equality.

For a base basis element \(u_b=t_b\), the base-support field of
\(S\) says \(\delta_l(u_b)=0\) for every fibre variable
\(l\ge j\). With the specified orderings, \(J\) is block
triangular, and its upper-left block is
\(B=([Z_l]\operatorname{baseMap}(S,j)(b))_{b,l<j}\).
The equality of these coefficients is exactly the zero-fibre
restriction defining the base map. The determinant of the block
triangular matrix is \(\det(B)\) times the determinant of its other
diagonal block. Since \(\det(J)\ne0\) in the field \(P\),
\(\det(B)\ne0\). For an empty base block this is the determinant
one. This also covers \(j=n\), when the other diagonal block is empty.
\end{proof}

\paragraph{Removing virtual-coordinate generation.}
Take \(k=\mathbf F_3\), \(K=P=k(s)\) with the trivial norm,
\(n=j=1\), \(t_0=s\), \(\eta=\mathrm{id}\), \(M=K\),
and \(a=0\). Put \(\Phi(h)=C(h)\). This is a \(k\)-algebra
map with the required constant term and every coefficient bounded by
\(|h|\). All base memberships, the power containment and the base
support hold. Thus the other tangent-data requirements hold. The resulting base map is
constant, with linear Jacobian zero. Generation fails because a finite
linear combination of constant series never has linear coefficient one.
Thus finite-jet generation is needed to obtain an invertible linear
part from the values of \(\Phi\).

\paragraph{Removing the base-support field.}
Take \(k=\mathbf F_3\), \(K=P=k(s,t)\) with the trivial norm,
\(n=2\), \(j=1\), \(M=K\), \(a=0\), and the ordered basis
\((s,t)\). Define the \(k\)-algebra map by
\[
 \Phi(s)=s+Z_1,\qquad \Phi(t)=t+Z_0.
\]
Substitution extends to rational functions because a nonzero
denominator has its nonzero original value as constant term and is
therefore a unit in the formal series ring. The constant and contraction
fields hold for the trivial norm. The entire generation field holds:
\(Z_0=\Phi(t)-t\Phi(1)\) and
\(Z_1=\Phi(s)-s\Phi(1)\) are exact identities, with coefficient
norms at most one, hence less than each permitted bound \(d>1\),
at every Frobenius jet order. The full linear matrix is
\(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
which is invertible. But the base map obtained by setting \(Z_1=0\)
is the constant \(s\), so its one-by-one Jacobian is zero. The
support assumption is what ties the chosen base element to the base
block.

\section{Translation of Taylor coefficients}
\begin{lemma}[The coefficient identities of a finite-basis Taylor map]
\leavevmode\label{lem:fp2-final-taylor-calculus}\BookResult{The coefficient identities of a finite-basis Taylor map}
Let \(F\) be any field of prime characteristic \(p\), let \(J\)
be any finite set, and let \(u\in F^J\) be a \(p\)-basis.
Suppose \(T:F\to F[[X_J]]\) is a unital ring map with constant
coefficient \(x\) on every input \(x\), and
\(T(u_i)=u_i+X_i\) for each \(i\in J\). Write
\(D_Ax=[X^A]T(x)\). Then for all finite multi-indices \(A,B\)
and all \(x\in F\),
\[
 D_A(D_Bx)=\binom{A+B}{A}D_{A+B}x.
\]
In particular,
\[
 \frac{\partial}{\partial X_i}T(x)=T(D_{e_i}x),
 \qquad
 \det\left(\frac{\partial T(x_b)}{\partial X_l}\right)_{b,l\in J}
 =T\left(\det(D_{e_l}x_b)_{b,l\in J}\right)
\]
for every tuple \(x\in F^J\). The binomial coefficients are their
natural images in \(F\). If moreover \(F\) is nonarchimedean
normed, \(|D_Ah|\le|h|\) for every \(A,h\), and
\(d=\det(D_{e_l}x_b)\ne0\), then
\[
 \operatorname{HasConstantNorm}
 \left(\det\left(\frac{\partial T(x_b)}{\partial X_l}\right)\right).
\]
No completeness or analytic evaluation is assumed in the coefficient
identities. The tuple \(x\) need not itself be a \(p\)-basis; only
the final constant-norm conclusion asks for the displayed nonzero
determinant.
\end{lemma}

\begin{proof}
Use the Hasse--Schmidt Taylor identity: translating by \(X\) and
then by \(Z\) is translation by \(X+Z\). In one variable the
homomorphism identities occur in F.~K.~Schmidt's supplement to
Hasse's paper~\hypertarget{use-19-430}{}\cite[\S4, p.~226]{work:hasse-schmidt-1937}; for iterative higher
derivations see Matsumura~\cite[\S27]{work:hideyuki-matsumura-commutative-ring-theory}. Here the
chosen finite \(p\)-basis forces the identity for the given map
\(T\). For every \(q=p^r\) its elements give digit expansions
\(x=\sum_{0\le A_i<q}u^A b_A^q\), by the algebraic induction in
\eqref{eq:fp2-q-digits}.

There are two ring maps from \(F\) to the formal series ring in
two sets of variables \(X,Z\): apply \(T\) to the coefficients of
\(T(x)\), with the second set of variables named \(Z\), or
substitute \(X+Z\) in \(T(x)\). Both constructions are legitimate
formal maps, because the substituted variables have zero constant
terms and each coefficient uses finitely many terms. Consider their
images modulo all \(X_i^q,Z_i^q\). In characteristic \(p\),
the \(q\)-th power of a series has every nonconstant monomial
divisible by one of these powers. Its class in this quotient is
therefore its constant term to the \(q\)-th power.

Both maps take \(u_i\) to \(u_i+X_i+Z_i\). Applied to the
displayed expression for \(x\), both give in that quotient
\[
 \sum_A (u+X+Z)^A b_A^q.
\]
They therefore agree modulo the indicated powers for every \(r\).
Each fixed coefficient is unaffected by those ideals once \(q\)
is greater than all its exponents. The maps consequently agree as
formal series, without using any analytic convergence. Comparing the
coefficient of \(X^B Z^A\) gives
\[
 D_A(D_Bx)=\binom{A+B}{A}D_{A+B}x.
\]

The coefficient of \(X^A\) in \(\partial T(x)/\partial X_i\)
is \((A_i+1)D_{A+e_i}x\). The formula just proved identifies it
with \(D_A(D_{e_i}x)\), proving the derivative identity. Applying
the ring map \(T\) to the finite determinant expansion proves the
determinant identity. Its constant coefficient is \(d\). Under
the additional norm hypotheses every coefficient of \(T(d)\) has
norm at most \(|d|\), and \(d\ne0\). These are exactly the two
clauses of \(\operatorname{HasConstantNorm}\). All formulas use
empty products and determinants in their ordinary conventions, so
the empty variable set is included.
\end{proof}

\paragraph{Removing the finite-basis hypothesis from coefficient calculus.}
Let \(F=\mathbf F_2(s,t)\), let the variable set be a singleton,
and take the proposed tuple \(u=s\). There is a ring map to
\(F[[X]]\) specified by
\[
 T(s)=s+X,\qquad T(t)=t+sX.
\]
Rational denominators again have nonzero constant term, so this is a
map on the whole field. It has constant term the identity and
the required value on \(u\); with the trivial norm every coefficient
bound also holds. But \(u\) is not a \(2\)-basis of the field of
\(2\)-rank two. The proposed identity at \(A=B=1\) and \(x=t\)
would say
\[
 D_1(D_1t)=D_1s=1
   =\binom21D_2t=0,
\]
which is impossible.

\paragraph{Removing the coefficient bound from the norm conclusion.}
Let \(F=\mathbf F_3(s)\) with \(|s|=1/3\), let \(u=s\),
and let \(T(s)=s+X\), extended to rational functions as above.
This is the finite-basis Taylor map, and the iterativity identities hold.
Choose \(x=s^2\). Its Jacobian series is \(2s+2X\), with
nonzero constant determinant \(2s\). The coefficient of \(X\)
has norm one, whereas the constant coefficient has norm \(1/3\).
Thus \(\operatorname{HasConstantNorm}\) fails. The missing global
coefficient bound already fails on \(T(s)\).

\paragraph{Removing the nonzero constant-determinant condition.}
Let \(F=\mathbf F_2(s)\) with the trivial norm, let \(u=s\),
let \(T(s)=s+X\), and choose \(x=s^2\). All finite-basis,
ring-map and coefficient-bound hypotheses hold. But
\(T(x)=s^2+X^2\) has identically zero derivative. Its constant
Jacobian determinant is zero, so it cannot satisfy the first defining
clause of \(\operatorname{HasConstantNorm}\). This is precisely
why the final norm assertion asks for a nonzero determinant.

\section{The level coordinates and the Gauss point}
We return to the given descent level \(Y\). The linear calculation
uses its tangent data. Its coefficient field supplies another Taylor
map, and the factorization in the level compares the two.

For the tangent state \(S\) of \(Y\), write \(B_b\) for the series
obtained by setting the fibre variables equal to zero in \(\Phi(t_b)\).
The proof of Lemma~\ref{lem:fp2-final-virtual-base-jacobian}
shows that the linear parts of these \(j\) series are independent.

\paragraph{The coefficient field in a full level.}
Let \(F\subseteq P\) be the coefficient field of the level. Its tuple \(u\in F^j\) is an
orthonormal \(p\)-basis as in Theorem~\ref{thm:fp2-ring-hom-unique-displaced};
the digit expansions are unique and each coefficient \(b_A\) obeys
\(|b_A|^p\le |x|\).
The level also gives a subfield \(L\subseteq P\) containing \(F\) and
\(\eta(K)\), and
\[
 \#L<\#\widetilde P,\qquad
 \aleph_0<\#\widetilde P.
\]
The field \(P\) is large. The base subfield \(B_0\) is
the field generated over \(k\) by the first \(j\)
elements of \(t\), and its image under \(\eta\) lies in \(F\).

The level provides its base Taylor map
\(\theta':F\to P[[Z_0,\ldots,Z_{j-1}]]\) with constant
term its input, values \(u_m+Z_m\), and all coefficients bounded
by the norm of the input. Compatibility of the Taylor maps gives membership
of every such coefficient in \(F\), and the identity
\[
 \beta'_b=\theta'(\eta(t_b))
\]
for those elements viewed in \(F\). These are the last two assertions
of Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1080}{148.2} \href{https://hexagonmath.org/abs/2612.01849}{(Paper~6)}.

The level includes quotient coordinates \(w\), their
Artin--Schreier tower and point-separation properties. Here its
factorization gives boundedness of each \(\beta'_b\) and
\[
 B_b
       =\operatorname{subst}(w,\beta'_b).
\]
The tuple \(w\) has zero constant terms. Thus the linear
part of the base map is the product of the linear parts of the
quotient coordinates and of \(\beta'\).

\paragraph{The Gauss field.}
The Gauss point of a polydisc realizes its
Gauss norm as a multiplicative seminorm~\hypertarget{use-19-496}{}\cite[\S2.2]{work:vladimir-g-berkovich-spectral-theory-and-analytic-geometry-ov}.
Here the given Gauss field includes the \(P\)-subalgebra
\(O=O_G=\mathcal B_j(P)\) of bounded formal series and
a complete nonarchimedean normed field \(E=E_G\).
Its ring map \(\psi:O\to E\) satisfies
\[
 |\psi(f)|=\sup_I|f_I|.
\]
For every \(x\in E\) and \(\epsilon>0\), some \(a,b\in O\)
satisfy \(|x-\psi(a)/\psi(b)|<\epsilon\).
Its elements \(u_m\in O\) have underlying series \(Z_m\), and the
tuple \((\psi(u_m))\) is an orthonormal \(p\)-basis of \(E\).
Finally it has a ring map \(\mathcal T=\mathcal T_G:E\to E[[Z]]\), with
\[
 \mathcal T(x)_0=x,\qquad
 \mathcal T(\psi(u_m))=C(\psi(u_m))+Z_m,\qquad
 |[Z^I]\mathcal T(x)|\le|x|.
\]
The conclusion concerns this particular \(O,E,\psi,\mathcal T\),
including the given images of the variables. We will compare Taylor
series after embedding \(E\) in a large valued field.

\paragraph{The two valued-field constructions.}
We shall use the ordinary isometry-extension theorem from
Theorem~\ref{PFF-ISO}. In an algebraically closed, spherically complete
field \(Q\) with all positive real norms, an isometry from a subfield
\(L\) into \(Q\) extends to an automorphism of \(Q\) when
\(\#L<\#\widetilde Q\) and \(\aleph_0<\#\widetilde Q\).
Proposition~\ref{PFF-SELF} also treats an isometry onto its own domain
without the two cardinal inequalities. We will exhibit the strict
cardinal bounds at each of our applications.

For the comparison at the Gauss point we first use
Theorem~\ref{PFF-BIG}. Given a valued \(k\)-field \(E\) on which
\(k^\times\) has norm one and a prescribed cardinal \(c\), it embeds
isometrically over \(k\) in a large field \(Q\) with
\(\#\widetilde Q>c\). Thus the chosen ambient field has all positive
real norms, is algebraically closed and spherically complete, and has
an uncountable set of residues algebraically independent over \(k\).
For the roles of the maximal-field theorem of Kaplansky~\hypertarget{use-19-254}{}\cite[Theorems~4--5]{work:irving-kaplansky-maximal-fields-with-valuations} and the
Hahn-field construction of Poonen~\hypertarget{use-19-395}{}\cite[\S4]{work:poonen-1993} in these extension results, see the proofs of Theorems~\ref{PFF-BIG} and~\ref{PFF-ISO}.

\hypertarget{homogeneity-proof-in-taylor-coordinates}{}
\begin{proof}[Proof of Theorem~\ref{thm:fp2-final-homogeneous-polydisc}]
Fix \(Y\) and \(G\). Give the level coefficient field \(F\) the norm
induced from \(P\), and write \(u\) for its
prescribed orthonormal \(p\)-basis. In particular \(u\)
is a \(p\)-basis of \(F\): its spanning clause gives existence
of the digit expression and its coefficient lower bound makes a zero
expression have every coefficient zero, giving uniqueness.

Taylor compatibility (Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1080}{148.2} \href{https://hexagonmath.org/abs/2612.01849}{(Paper~6)})
places every coefficient of \(\theta'(x)\), \(x\in F\), in \(F\).
This yields a coefficientwise lift to a ring map
\[
 T:F\longrightarrow F[[Z_0,\ldots,Z_{j-1}]].
\]
The coefficient inclusion into \(P\) is injective, so the ring
identities of \(\theta'\) give the ring identities of \(T\).
Its constant term is its input, \(T(u_m)=u_m+Z_m\), and each
coefficient is bounded by the norm of its input.

For each \(b<j\), the element \(\eta(t_b)\) belongs to \(F\):
the prescribed identity for \(B_0\) puts \(t_b\) in that
field, and the original \(B_0\)-inclusion maps it into \(F\).
Write \(x_b=\eta(t_b)\in F\). The
sixth Taylor-compatibility conclusion gives
\begin{equation}\label{eq:fp2-final-beta-taylor}
 \beta'_b=\iota_*T(x_b),
\end{equation}
where \(\iota:F\hookrightarrow P\) is the inclusion. In particular
the series are bounded. Because \(O_G=\mathcal B_j(P)\), these very
series define the required elements \(\beta_b\in O_G\). Thus the
coordinates are fixed before either conjugacy is constructed.

\emph{The field and the Jacobian.} The large-field property is part of \(Y\).
The valued frame gives the absolute \(p\)-basis \(t\)
of \(K\). The preceding base-linear-part lemma applies to the
tangent state \(S\). Its base map has nonzero linear
Jacobian determinant. The factorization through the quotient coordinates gives
\[
 B_b
       =\operatorname{subst}(w,\beta'_b).
\]
Every component of \(w\) has zero constant term. Taking linear
coefficients of this formal identity gives the product of the
linear Jacobian matrices, and hence the product of their determinants.
Since the left determinant is nonzero, the constant Jacobian
determinant of \(\beta'\) is nonzero. Now use
\eqref{eq:fp2-final-beta-taylor} and
Lemma~\ref{lem:fp2-final-taylor-calculus}: the
entire Jacobian series is \(\iota_*T(d)\),
where \(d=\det(D_{e_l}x_b)\in F\) is nonzero. Its coefficients
are bounded by \(|d|\), and its constant coefficient is \(d\).
This proves the constant-norm assertion for the Jacobian.

\paragraph{Homogeneity over every allowed extension.}
Fix a large \(Q\), an allowed embedding \(i\), and a point \(a\) of its open polydisc. The map
\(i:P\to Q\) is an isometric ring map; it is not assumed to be
\(k\)-linear. Spherical completeness of \(Q\) implies ordinary
completeness: a Cauchy sequence has a subsequence contained in nested
closed balls of radii tending to zero, whose common point is its
limit. The finite tuple \(a\) has a common bound \(0\le r<1\)
on its coordinate norms; use their maximum, and use zero for an
empty tuple.

Apply Theorem~\ref{thm:fp2-ring-hom-unique-displaced} to the
orthonormal basis \(u\), the map \(i\iota:F\to Q\),
the Taylor map \(T\), and the tuple \(a\). It gives a ring map
\(\varphi:F\to Q\) and its unordered evaluation formula,
with
\[
 \varphi(x)=\sum_A i(\iota(D_Ax))a^A,
 \qquad |\varphi(x)-i(x)|\le r|x|.
\]
The strict ultrametric equality shows that \(\varphi\) is
isometric: for nonzero \(x\), the displayed difference has norm
strictly below \(|i(x)|=|x|\), and both maps send zero to zero.

The cardinal bound on \(L\) and the inclusion
\(F\subseteq L\) give
\(\#F<\#\widetilde P\) and \(\aleph_0<\#\widetilde P\).
An isometric field embedding induces an injective map of residue
fields: it preserves the valuation ring and its strict unit ideal,
and two residues identified after the map already differed by an
element of norm less than one before it. Hence
\(\#\widetilde P\le\#\widetilde Q\). The subfield
\(i(F)\) therefore satisfies both strict cardinal inequalities
required by the small-domain branch of ordinary
isometry extension, Theorem~\ref{PFF-ISO}. On \(i(F)\) the map
\(i(x)\mapsto\varphi(x)\) is a well-defined isometric field map.
Extend it to a ring automorphism \(g\) of all of \(Q\) preserving the
absolute value.

Set \(\tau_m=a_m+Z_m\). These are integral, their constants have
norm less than one, and their linear Jacobian is the identity.
Thus translation by \(a\) is a polydisc automorphism. We must
identify its action on the entire series with the action of \(g\) on
the coefficients.
For any \(x\in F\) and any multi-index \(A\), the coefficient
of \(Z^A\) after translation of \((i\iota)_*T(x)\) is
\[
 \sum_B\binom{A+B}{A}\,i(\iota(D_{A+B}x))a^B
 =\sum_B i(\iota(D_B(D_Ax)))a^B
 =\varphi(D_Ax)=g(i(\iota(D_Ax))).
\]
The middle equality is the coefficient calculus lemma. Every family
here is genuinely summable: its term norms are at most
\(|x|r^{|B|}\), since integer binomial coefficients have norm at
most one, and there are only finitely many multi-indices of bounded
degree. Terms indexed by an exponent not greater than or equal to
\(A\) in every coordinate are zero in the coefficient formula for composition.
Reindexing the remaining terms by \(A+B\) preserves the unordered
sum. The displacement theorem gives the second evaluation sum
directly as well. If \(r=0\), all its positive-degree terms vanish.
This proves
\[
 \operatorname{comp}(\tau,(i\iota)_*T(x))
       =g_*((i\iota)_*T(x)).
\]
Apply this to each \(x_b\) in
\eqref{eq:fp2-final-beta-taylor}. Together with the isometry of
\(g\) and \(\tau(0)=a\), this gives the third assertion for every
\(Q,i,a\). The deck sets are empty.

\paragraph{The generic Taylor conjugacy.}
Let
\(c:P\to E_G\) be the composite \(P\to O_G\xrightarrow{\psi}E_G\)
on constant series. The Gauss norm of a constant is its original
norm, so \(c\) is an isometric field embedding. Give \(E_G\)
the \(k\)-algebra structure induced by this map. The copy of \(k\) is trivially valued since \(P\) is large.

There is a second isometric embedding
\[
 b:F\longrightarrow E_G,
 \qquad b(x)=\psi\bigl(\iota_*T(x)\bigr).
\]
The series \(\iota_*T(x)\) is bounded, so it belongs to \(O_G\). The ring identities follow from those of \(T\) and \(\psi\). Its
isometry follows because \(T(x)\) has constant term \(x\) and
all coefficients bounded by \(|x|\), so its Gauss norm equals
\(|x|\).

Apply Theorem~\ref{PFF-BIG} to this \(k\)-field \(E_G\)
with cardinal bound
\(\max(\#F,\aleph_0)\). It yields a large valued \(k\)-field
\(Q\) and an isometric \(k\)-embedding
\(\xi:E_G\to Q\) with residue cardinal strictly larger than
that bound. Put \(\nu=\xi c:P\to Q\) and
\(\lambda=\xi b:F\to Q\). Theorem~\ref{PFF-ISO}, applied on
\(\nu(F)\), now gives an isometric ring automorphism \(g\) of
\(Q\) satisfying \(g(\nu(x))=\lambda(x)\) for every \(x\in F\).

To compare all Taylor coefficients, first consider the constants.
The field \(P\) is algebraically closed of characteristic
\(p\), so every \(h\in P\) has a \(p^r\)-th root in \(P\)
for every \(r\). For a nonzero multi-index \(A\), choose
\(q=p^r\) larger than all its exponents. Applying the ring map
\(\mathcal T_G\) to \(c(h)=c(h^{1/q})^q\) shows that the
coefficient at \(A\) is zero. Its constant coefficient is
\(c(h)\). Consequently
\[
 \mathcal T_G(c(h))=C(c(h))\qquad(h\in P).
\]
In particular, for the Gauss values \(v_m=\psi(Z_m)\) of the variables,
\[
 b(u_m)=c(u_m)+v_m,
 \qquad
 \mathcal T_G(b(u_m))=C(b(u_m))+Z_m
\]
by the given values of the Gauss-field Taylor map on the variables.

Consider the two ring maps from \(F\) to \(Q[[Z]]\)
\[
 \Theta_1(x)=\xi_*\bigl(\mathcal T_G(b(x))\bigr),
 \qquad \Theta_2(x)=g_*\bigl(\nu_*T(x)\bigr).
\]
They both have constant coefficient \(\lambda(x)\), and both
take \(u_m\) to \(\lambda(u_m)+Z_m\). For any \(q=p^r\),
use a finite \(q\)-digit expansion
\(x=\sum_Au^A h_A^q\). Modulo all \(Z_m^q\), each of the
two maps takes \(h_A^q\) to the same constant \(\lambda(h_A)^q\).
They therefore agree on \(x\) in that quotient. Increasing \(q\)
beyond the exponents of any fixed coefficient proves \(\Theta_1(x)=\Theta_2(x)\)
as full formal series. No completeness or approximate Taylor
identification is used in this coefficient comparison.

Finally set \(\tau_m=Z_m\), whose constants are zero and whose
Jacobian determinant is one. For each original \(\beta_b\),
\(\psi(\beta_b)=b(x_b)\) by
\eqref{eq:fp2-final-beta-taylor}. The equality \(\Theta_1(x_b)=\Theta_2(x_b)\)
is exactly
\[
 \operatorname{comp}\bigl(\tau,
       \xi_*\mathcal T_G(\psi(\beta_b))\bigr)
 =g_*\bigl((\xi\psi C_P)_*\beta'_b\bigr).
\]
Composition with the identity tuple leaves every coefficient
unchanged. This proves the conjugacy for the supplied Gauss field,
with the origin fixed. The same \(\beta\) thus satisfies all four
requirements for every kind of descent level.
\end{proof}

\paragraph{The coefficient isometry.}
An isometry of a field can act on its ground field and on residues.
For example Frobenius on the trivially valued field \(\mathbf F_4\)
is an isometric ring automorphism. For \(a\notin\mathbf F_2\) it
has \(g(a)\ne a\) and \(|g(a)-a|=1=|a|\). The homogeneity
condition specifies the conjugacy of the Taylor coordinates; extra
conditions on an extension of a given isometry enter separately in
Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=431}{49.5} \href{https://hexagonmath.org/abs/2612.01820}{(Paper~3)}.

\paragraph{Why the translating point belongs to the open disc.}
Over a trivially valued field take
\(f(X)=\sum_{n\ge0}X^n\) and \(\tau(X)=1+X\).
The proposed constant coefficient of composition would be the unordered
sum \(\sum_{n\ge0}1\). Its terms do not tend to zero: outside any
finite set a singleton partial increment still has norm one. The family
is not summable. The strict open-disc bound in the proved translation
argument supplies the geometric decay that is absent here.

\paragraph{Return to the descent.}
At an ordinary point the translation \(Z\mapsto a+Z\) moves the
origin to \(a\), and the accompanying isometry acts on the
coefficients. At the Gauss point the coordinate substitution is the
identity, and the isometry compares the original Taylor series with
the Taylor series of its Gauss value. This supplies homogeneity in
Theorem~\href{https://openmaths.org/resolution-of-singularities/read.html?book=detailed\#page=1126}{156.2} \href{https://hexagonmath.org/abs/2612.01849}{(Paper~6)}. To determine when a
Taylor point can leave an entire chosen frame fixed, continue with
Theorem~\ref{thm:fp2-final-frame-fixed-origin}.
\endgroup

\chapter{The bounded homomorphism of a normal frame}\label{chapter:20}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

%
% GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\section{Extending the two maps from their prescribed values}

Let \(k\) be a field of characteristic \(p>0\). We use the setting
with hull \(T\) and orthonormal flag frame \(F\) defined before
Theorem~\ref{thm:pff-orthonormal-frame-extension}, together with
the Frobenius and ground frame data \(\Delta\). We allow imperfect
\(k\). The problem is to extend the maps on \(T.K'\) and \(\eta(K)\)
to a norm-nonincreasing ring map on the closed ring they generate.
First a uniform closeness estimate forces agreement on the finite ring \(p\)-basis to propagate to the whole ring. Then normality of the frame makes evaluation vanish on its relations. This construction is due to the anonymous Lean development of 6--8 December~\hypertarget{use-20-39}{}\cite{work:anonymous-resolution-2026}.

\begin{lemma}[Uniformly close maps agreeing on a finite ring basis]
\leavevmode\label{lem:fp2-fixed-close-ring-basis}\BookResult{Uniformly close maps agreeing on a finite ring basis}
Let \(R\) be any commutative unital ring, let \(H\) be any
nonarchimedean normed field of prime characteristic \(p\), and
let \(b\in R^I\) be indexed by any finite set. Suppose every
\(x\in R\) has a unique expansion
\[
 x=\sum_{A\in\{0,\ldots,p-1\}^I}b^A r_A^p,\qquad r_A\in R.
\]
Let \(\psi_1,\psi_2:R\to H\) be unital ring maps with
\[
 \psi_1(b_i)=\psi_2(b_i),\qquad |\psi_1(b_i)|\le1
 \quad(i\in I).
\]
If there is a real \(r<1\) such that
\(\forall x\in R,\ |\psi_1(x)-\psi_2(x)|\le r\), then
\(\psi_1=\psi_2\). No completeness of \(H\), no norm on \(R\),
and no nonnegativity premise on \(r\) is added.
\end{lemma}

\begin{lemma}[A bounded map from a closed series quotient]
\leavevmode\label{lem:fp2-fixed-closed-evaluation-quotient}\BookResult{A bounded map from a closed series quotient}
Let \(P,Q\) be complete nonarchimedean normed fields, let \(N\)
be a subfield of \(P\), and let \(i:P\to Q\) be an isometric
unital ring map. Let \(A\subseteq P\) be a closed subring containing
\(N\), let \(I\) be finite, and let \(x\in A^I,z\in Q^I\)
satisfy \(|x_i|\le1\) and \(|z_i|\le1\).
Here a restricted series \(f\in N[[X_I]]\) means that for every
\(\epsilon>0\), only finitely many coefficients have norm at least
\(\epsilon\), with the norm induced from \(P\).

Suppose every \(y\in A\) has a restricted-series representation
\[
 y=f(x),\qquad \forall B,\quad |f_B|\le|y|,
\]
and suppose that, for every restricted series over \(N\),
\[
 f(x)=0\quad\Longrightarrow\quad (i_*f)(z)=0.
\]
All displayed evaluations are unordered sums.
There is exactly one unital ring map \(\chi:A\to Q\) which is
contractive, equals \(i\) on \(N\), and satisfies
\(\chi(x_i)=z_i\). It obeys, for every restricted series over \(N\),
\[
 \chi(f(x))=(i_*f)(z).
\]
No completeness of \(N\), multiplicative section, or norm equality
for \(\chi\) is a premise or conclusion.
\end{lemma}

\paragraph{The complete input datum.}
The setting \(T\) is the original
\(\operatorname{SettingWithHull}(p,\eta,n,n',j,m)\), including
all its inherited ultrametric-setting fields. In particular its
specified coefficient field is \(N=T.K'\), its ground approximation
has field \(\kappa=T.\mathrm{an}.\mathrm{kst}\), map
\(\alpha:\kappa\to N\), lists \(s_0,s_s\), and all original
uniform bounds. A full flag frame \(F\) has the lists
\(h,h_1\), square triangular matrix \(F.A\), matrix \(F.a\),
unit-ball list \(x\), all memberships and equations, the coefficient
lower bound and restricted affine representations, the relation-degree
condition, the original generated ring with its fraction-field property
and ring \(p\)-basis condition, the full kernel presentation, and
the distinguished first coordinate.

The datum \(\Delta:\operatorname{FrobeniusFiniteFrameDatum}(F)\)
has the complete \(41\)-field ground frame \(\Delta.Fr\), all
dimension, matrix, ground-map, equation, index, residue-ideal and
parameter identities, and the original normality field. That field
says that each restricted series vanishing at the reindexed
\(F.x\) belongs to the relation ideal at \(Y=0\), with restricted
coefficient multipliers and the generator \(X_0-1\).
We use this normality identity for the full weighted series, with the ground Taylor map, the generators and all the relation series of \(\Delta\).

\begin{theorem}[A bounded extension on the closed ring of frame values]
\leavevmode\label{thm:fp2-fixed-extends-bounded-hom}\BookResult{A bounded extension on the closed ring of frame values}
For every source \(k\)-field \(K\), nonarchimedean normed
\(k\)-field \(P\), \(k\)-embedding \(\eta:K\to P\),
integers \(n,n',j,m\), and full setting \(T\) as above, take
every full flag frame \(F\), every full datum \(\Delta\), every
subring \(A\subset P\) satisfying the original set equality
\[
 A=\overline{\operatorname{ring}\langle T.K'\cup\eta(K)\rangle},
\]
every big isometric extension \(E=(Q,i)\) of \(P\), and every
\(k\)-map \(q:K\to Q\). Suppose exactly the following original
antecedents:
\begin{enumerate}
\item For every original base index,
\(q(T.tb_i)=i(\eta(T.tb_i))\).
\item For every original \(s_0\)-index,
\(q(T.\mathrm{an}.s_{0,i})
  =i(\alpha(T.\mathrm{an}.s_{0,i}))\).
\item There is one real \(r<1\) such that, for every
\(c\in\kappa\), \(|q(c)-i(\alpha(c))|\le r\).
\item For every original extra-frame index \(r\),
\[
 q(F.h_{1,r})=\sum_l i(F.a_{rl})\,q(F.h_l).
\]
\item For every original matrix row \(a\),
\[
 \left|\sum_l i(F.A_{al})\,q(F.h_l)\right|\le1.
\]
\end{enumerate}
Then there is a unital ring map \(\chi:A\to Q\) such that
\[
 \forall y\in A,\quad |\chi(y)|\le|y|,
\]
\[
 \forall y\in A,\ y\in T.K'\Longrightarrow\chi(y)=i(y),
\]
and, for every \(y\in A\) and \(h\in K\) with
\(y=\eta(h)\), one has \(\chi(y)=q(h)\).
The same \(\chi\) has all three properties for any ground field \(k\) of characteristic \(p\).
\end{theorem}

\section{Uniform agreement, bounded evaluation, and the complete extension}

\begin{proof}[Proof of Lemma~\ref{lem:fp2-fixed-close-ring-basis}]
We use the ring \(p\)-basis in its Frobenius-monomial sense (Stacks Project, Definition~15.47.1 and Lemma~15.47.2, Tags~\StackTag{07P1}--07P2~\hypertarget{use-20-40}{}\cite{Stacks}). Over a field its differentials form a basis, but the expansion inside \(R\) is what allows us to iterate the estimate.
Let \(d=\sup_{x\in R}|\psi_1(x)-\psi_2(x)|\le r<1\).
For \(x=\sum_A b^A r_A^p\) the two maps agree on \(b\), so
\[
 \psi_1(x)-\psi_2(x)=
 \sum_A\psi_1(b^A)(\psi_1(r_A)-\psi_2(r_A))^p.
\]
The common monomial images are integral. Hence \(d\le d^p\),
forcing \(d=0\). This includes the empty basis and uses no
completeness of \(H\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:fp2-fixed-closed-evaluation-quotient}]
For the complete Tate algebra, bounded evaluation and the multiplicative Gauss norm are treated by Bosch, \S2.2, Lemma~1, Definition~2 and Propositions~3 and~5, pp.~12--15~\hypertarget{use-20-72}{}\cite{work:bosch-2014}. Here we need the evaluation bound even when the coefficient ring has yet to be completed.
Write \(N\langle X_I\rangle\) for the restricted series over \(N\).
For such a series the coefficients are bounded and tend to zero
outside finite sets. At any integral tuple in the complete target
field the terms are therefore summable, with sum bounded by the
coefficient supremum.

For multiplication, let \(M_f,M_g\) bound the coefficients of
\(f,g\). Given \(\epsilon>0\), choose finite sets \(F,G\)
outside which the coefficients are below
\(\epsilon/(1+M_g),\epsilon/(1+M_f)\), respectively.
All pairwise products outside \(F\times G\) then have norm below
\(\epsilon\). Thus \(fg\) is restricted and the evaluated double
sum can be grouped by exponent, proving multiplicativity. Additivity
is immediate. Only the target had to be complete.

Since \(A\) contains \(N\) and \(x\), every finite partial sum
of \(f(x)\) belongs to \(A\). Since \(A\) is closed in \(P\),
its limit belongs to \(A\). Consequently evaluation defines a unital
ring map
\[
 e_x:N\langle X_I\rangle\longrightarrow A.
\]
The affine representation hypothesis makes this map surjective.
The map \(e_z:f\mapsto(i_*f)(z)\) is also a unital ring map, and
the stated kernel condition says \(\ker e_x\subseteq\ker e_z\).

By the quotient property there is a unique unital ring map
\(\chi:A\to Q\) with \(\chi e_x=e_z\).
For \(y=e_x(f)\), choose \(f\) with coefficients bounded by \(|y|\).
Isometry of \(i\) and integrality of \(z\) give
\[
 |\chi(y)|=|e_z(f)|\le\sup_B |f_B|\le|y|.
\]
Constant series show that \(\chi\) equals \(i\) on \(N\);
coordinate polynomials show \(\chi(x_i)=z_i\). The very definition
gives the claimed identity on every restricted series.

Any contractive ring map with the prescribed values on \(N,x\)
is continuous and agrees with \(\chi\) on polynomial truncations.
These are dense by surjectivity of \(e_x\), proving uniqueness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fp2-fixed-extends-bounded-hom}]
Write \(\theta\) for \(q:K\to Q\) to distinguish it from the
multipliers of relations. Put
\[
 N=T.K',\qquad \kappa=T.\mathrm{an}.\mathrm{kst},\qquad
 \alpha=T.\mathrm{an}.\mathrm{al}:\kappa\to N.
\]
All fields have characteristic \(p\) via their embeddings of \(k\).
The fields \(P,Q\) are spherically complete, hence complete.

Identify the index sets via the dimension equalities of \(\Delta\).
These bijections preserve coefficients, degrees and finite exceptional
sets, and merely reindex the sums in evaluation.

\emph{From frame coordinates to generators.}
View \(\mathsf M=F.A\) and \(\mathsf a=F.a\) as matrices over
\(N\) by the membership hypotheses on their entries. The lower
triangular matrix \(\mathsf M\) has nonzero diagonal and is invertible.
Define
\[
 z_a=\sum_l i(F.A_{al})\theta(F.h_l).
\]
These coordinates are bounded by one by hypothesis. As \(F.h_0=1\)
and the first row of \(F.A\) is \((1,0,\ldots,0)\),
\begin{equation}\label{eq:fp2-fixed-unit-first-coordinate}
 F.x_0=1,\qquad z_0=1.
\end{equation}

\emph{Evaluating the ground field.}
For \(c\in\kappa\), let
\[
 f_c(X)=\operatorname{setYZero}(\Delta.Fr.\mathrm{alT}(c))
       \in N[[X_0,\ldots,X_{F.M-1}]],
\]
where the variable indices are identified as above. Take
\(R=1,\epsilon=0\) in the weighted estimate, allowed since
\(\Delta.Fr.\rho<1\). Only indices with zero \(Y\)-exponent
retain weight one, so \(f_c\) is restricted. Its coefficients have
norm at most one, and the same parameters in the congruence bound
give a single \(r_\alpha<1\) with
\begin{equation}\label{eq:fp2-fixed-ground-uniform-congruence}
 \forall c\in\kappa,\ \forall B,\qquad
 |[X^B](f_c-C(\alpha(c)))|\le r_\alpha.
\end{equation}
Here \(r_\alpha\ge0\) by taking \(c=0\).
Since both \(\mathrm{alT}\) and specialization at \(Y=0\) are
ring maps, evaluation gives two ring maps
\[
 \alpha_x(c)=f_c(F.x)\in P,\qquad
 \alpha_z(c)=(i_*f_c)(z)\in Q.
\]
Both have values of norm at most one on every \(c\). From
\eqref{eq:fp2-fixed-ground-uniform-congruence} and the unit-ball
coordinate bounds, we have
\[
 |\alpha_x(c)-\alpha(c)|\le r_\alpha,\qquad
 |\alpha_z(c)-i(\alpha(c))|\le r_\alpha
 \quad(c\in\kappa).
\]

To identify these maps with \(\eta|_\kappa,\theta|_\kappa\),
first test the \(p\)-basis \((s_0,s_s)\).
For the \(s_0\)-entries the series is constant \(\alpha(s_0)\),
with the required two values by \(T.\mathrm{an}.\mathrm{al}_{s_0}\)
and the hypothesis on \(\theta\).

Each \(s_s\)-entry has a generator series. The first family
after setting \(Y=0\) is
\[
 G_l(X)=\sum_a(\mathsf M^{-1})_{la}\,
               \operatorname{frameCoord}_a(X).
\]
Here \(\operatorname{frameCoord}_0=1\) and
\(\operatorname{frameCoord}_a=X_a\) for \(a\ne0\).
By \eqref{eq:fp2-fixed-unit-first-coordinate}, evaluation at
\(F.x\) gives \(\eta(F.h_l)\), and coefficient-mapped
evaluation at \(z\) gives \(\theta(F.h_l)\). Indeed these
are the two matrix identities
\[
 \mathsf M^{-1}\mathsf M\,(\eta(F.h_l))_l
       =(\eta(F.h_l))_l,\qquad
 i(\mathsf M^{-1})i(\mathsf M)\,(\theta(F.h_l))_l
       =(\theta(F.h_l))_l.
\]
The extra generator indexed by \(r\) becomes
\(\sum_l\mathsf a_{rl}G_l\), since its \(Y_r\) term has
been set to zero. Thus the frame relation and its counterpart
for \(\theta\) give \(\eta(F.h_{1,r})\) and
\(\theta(F.h_{1,r})\). By \(\Delta.ss_{\rm idx}\) this covers
all remaining basis elements.

To pass from the basis to \(\kappa\), use the two uniform bounds
\[
 |\eta(c)-\alpha(c)|\le T.\mathrm{an}.\rho_0<1
 \quad(c\in\kappa).
\]
and, by hypothesis, for a single \(r_\theta<1\),
\[
 |\theta(c)-i(\alpha(c))|\le r_\theta
 \quad(c\in\kappa).
\]
Combining each with the preceding uniform congruence, the differences
\(\alpha_x-\eta|_\kappa\) and
\(\alpha_z-\theta|_\kappa\) are uniformly bounded by, respectively,
\(\max(r_\alpha,T.\mathrm{an}.\rho_0)<1\) and
\(\max(r_\alpha,r_\theta)<1\).
The evaluated maps have norm at most one on the finite basis.
Lemma~\ref{lem:fp2-fixed-close-ring-basis}, applied separately to the
two target fields, proves
\begin{equation}\label{eq:fp2-fixed-ground-evaluations}
 \alpha_x(c)=\eta(c),\qquad
 \alpha_z(c)=\theta(c)\qquad(c\in\kappa).
\end{equation}
The uniformity in \(c\) is essential in this application.

\emph{Factoring the evaluation.}
Let \(R_i\) denote the \(i\)-th relation series at \(Y=0\).
It is restricted as a polynomial in the \(f_c\) and the affine
generator series. By \eqref{eq:fp2-fixed-ground-evaluations}
and the generator calculation, evaluation at \(z\) after mapping
coefficients gives \(\theta\) applied to the corresponding
polynomial at \((h,h_1)\). This polynomial is a relation by
\(\Delta.f_{\rm eq}\) and \(F.f_{\rm ker}\), so
\begin{equation}\label{eq:fp2-fixed-relations-vanish}
 (i_*R_i)(z)=0\qquad\text{for every original relation index }i.
\end{equation}

If \(f\in N\langle X_{F.M}\rangle\) vanishes at \(F.x\),
normality of \(\Delta\) gives restricted multipliers \(q_i,q_*\)
with
\[
 f=\sum_i q_iR_i+q_*(X_0-1).
\]
Evaluate in the restricted series ring at \(z\) after applying \(i\).
By \eqref{eq:fp2-fixed-relations-vanish} and
\eqref{eq:fp2-fixed-unit-first-coordinate} every term vanishes. Thus
\[
 f(F.x)=0\quad\Longrightarrow\quad(i_*f)(z)=0
\]
for every restricted series over \(N\).

The closed ring \(A\) contains \(N\) and \(\eta(K)\), hence the
integral tuple \(F.x\). Affine generation gives each \(y\in A\)
as a restricted series evaluated there, with coefficients in \(N\)
of norm at most \(|y|\). These bounds are unaffected by viewing
the coefficients in \(N\) with its induced norm. Thus
Lemma~\ref{lem:fp2-fixed-closed-evaluation-quotient} gives
a contractive unital ring map
\[
 \chi:A\longrightarrow Q,\qquad
 \chi|_N=i|_N,\qquad \chi(F.x_a)=z_a,
\]
with the evaluation identity for every restricted series over \(N\).

Now evaluate the generator series and \(f_c\) using this identity.
The preceding calculations give \(\chi\eta=\theta\) on \(F.h\),
\(F.h_1\) and, by \eqref{eq:fp2-fixed-ground-evaluations}, on
\(\kappa\). These generate \(F.Aring\). Since \(K\) is its
fraction field, the two field maps agree on all of \(K\).
No perfection hypothesis on \(k\) enters the argument.
\end{proof}

\section{What can fail without the hypotheses}

The following examples isolate five hypotheses of the two supporting lemmas. They concern those lemmas individually.

\paragraph{The strict radius cannot be replaced by one.}
Take \(R=H=\mathbb F_4\) with its trivial norm and the empty
basis. Frobenius is bijective, so each element has a unique square
root, exactly the required empty-basis expansion. The identity and
Frobenius are distinct unital ring maps. Every difference has norm at
most one; the agreement and norm conditions on the empty tuple are
vacuous. Thus the modified lemma with \(r\le1\) is false.

\paragraph{Agreement on the basis is necessary.}
Take \(R=\mathbb F_p[X]\), its ring \(p\)-basis \((X)\),
and \(H=\mathbb F_p((t))\), where \(0<|t|<1\).
The unique basis expansion groups the exponents of a polynomial
modulo \(p\), and takes the remaining quotient exponents as its
\(p\)-th roots. Define the two maps by
\(X\mapsto t\) and \(X\mapsto t+t^2\).
Both images have norm at most one. For every polynomial \(f\),
the difference \(f(t+t^2)-f(t)\) is divisible by \(t^2\)
in \(\mathbb F_p[[t]]\): the constant terms cancel and
\(u^n-v^n\) is divisible by \(u-v\), while all factors
have norm at most one. Consequently the single uniform bound
\(|t|^2<1\) applies to all polynomials. The two maps are
distinct. Removing only basis agreement therefore falsifies the lemma.

\paragraph{A tuple is not a ring basis merely because it is fixed.}
Take \(R=\mathbb F_p[X,Y]\), the tuple \((X)\), and the
same valued field \(H\). Both maps send \(X\) to zero;
one sends \(Y\) to zero and the other to \(t\).
For every polynomial the constant terms agree and the difference
lies in \(t\mathbb F_p[t]\), hence has norm at most
\(|t|<1\). All other hypotheses of the first lemma hold,
but the maps are different. The tuple is not a ring \(p\)-basis:
in a sum \(\sum_{a<p}X^a r_a^p\), every occurring
\(Y\)-exponent is divisible by \(p\), so such a sum cannot
equal \(Y\). Removing the expansion hypothesis falsifies the lemma.

\paragraph{The single uniform bound must precede every input.}
Let
\[
 R=\bigcup_{n\ge0}\mathbb F_p[t^{1/p^n}],\qquad
 H=\bigcup_{n\ge0}\mathbb F_p(t^{1/p^n}),
\]
with the compatible \(t\)-adic norms on the fields and
\(0<|t|<1\). This is a normed field, without a completeness
requirement in the first lemma. Frobenius is bijective on \(R\):
every finite polynomial has a unique termwise \(p\)-th root
at the next level. Thus the empty tuple is a ring \(p\)-basis.
The inclusion \(\psi_1\) and \(\psi_2(f)=f^p\) are
distinct unital maps. For each fixed \(f\in R\), its
constant coefficient lies in \(\mathbb F_p\) and cancels in
\(f-f^p\). Every remaining term has positive exponent, so
\(|f-f^p|<1\). Nevertheless, at
\(f=t^{1/p^n}\) the two unequal monomials have distinct
norms and
\[
 |f-f^p|=|t|^{1/p^n}\longrightarrow1.
\]
There is no uniform \(r<1\). The two maps thus satisfy
the pointwise hypothesis \(\forall f\,\exists r_f<1\)
bounding the difference at \(f\), yet violate the conclusion.
The remaining basis and agreement hypotheses still hold.

\paragraph{The evaluation kernel must be included.}
For the second lemma take \(N=A=P=Q=\mathbb F_2\)
with the trivial complete norm, \(i=\mathrm{id}\), one
variable, \(x=0\), and \(z=1\). The subring is closed,
both points lie in the unit ball, and every \(y\) has the
constant restricted representation with coefficient bound \(|y|\).
But a unital map fixing \(N\) must be the identity and cannot
send \(x=0\) to \(z=1\). The omitted kernel condition fails
already for \(f=X\). This falsifies the full modified quotient
lemma, rather than only its proof method.

For a finite-field example take
\(N=\mathbb F_2\subset P=Q=A=\mathbb F_4\), with
\(x=u\), \(u^2+u+1=0\), and \(z=u\) or \(u^2\).
Restricted series over the trivially valued coefficient field have
finite support, so they are polynomials. Every polynomial vanishing at
\(u\) also vanishes at its chosen conjugate. The two quotient maps are the identity and Frobenius, and both satisfy the required bound and evaluation identity.

\section{The normality condition}

The frame is given. Its normality controls the entire relation ideal, so the resulting map agrees with the prescribed values on the closed ring. The earlier existence theorem for normal frames supplies such inputs.

In the agreement lemma it is the target field that has characteristic \(p\). In the quotient lemma the coefficient subfield may be incomplete, but the analytic evaluations take their unordered sums in complete fields.

\enlargethispage{2\baselineskip}
\endgroup

\chapter{Isometric Taylor realization}\label{chapter:21}
\label{credit-500bec8d6de9de}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

% GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\section{Isometric realization and invariance of the full block norm}
Let an isometry of a large valued field fix the coefficient field of a descent level. Can its action on the level field be realized by evaluating a Taylor expansion? We construct one point of the open polydisc where all the quotient coordinates vanish, and an ambient isometry \(g\) realizing evaluation there. The remaining factor of the given isometry fixes the level field. The two factors preserve the block norm for different reasons.

Fix a perfect field \(k\) of prime characteristic \(p\).
Let \(K/k\) have valuation \(v\), let \(P\) be a nonarchimedean
normed \(k\)-field and let \(\eta:K\hookrightarrow P\) be a
\(k\)-embedding. Take ground data \(G\), nonnegative integers
\(n,s,e',j\) with \(j\le n\), and \(t\in K^n\) satisfying
\[
 \forall h\in K,\quad |\eta(h)|=v(h),\qquad
 \operatorname{ValuedPBasisFrame}(k,p,v,G,t,s,e'),\qquad s\le j.
\]
For any quotient kind \(\kappa\), choose a descent level
\(Y:\operatorname{DescentLevel}(p,\eta,t,j,\kappa)\) with
\(Y.s_F=s\), \(Y.e_F=e'\), and \(Y.T.\mathrm{an}.\mathrm{kap}=G.\mathrm{kap}\).
Here \(Y.T\) is the setting with hull and \(Y.K_j,Y.KK_j\)
are its specified intermediate and completed fields;
\(Y.\operatorname{tay}_j:Y.KK_j\to P[[Z_0,\ldots,Z_{n-1}]]\)
and \(Y.w\in P[[W_0,\ldots,W_{j-1}]]^j\) are the
given Taylor map and quotient coordinates.
We assume the closedness, completeness, cardinality, coefficient,
approximation, basis, hull and quotient-separation conditions of a descent level.
We use the descent levels and blocks of the anonymous AI-authored resolution development of 6--8 December (\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/PurelyInseparableApproximation/DeckTransformation.lean\#L49-L156}{\path{DeckTransformation.lean}}, lines~49--156, and \emph{Local uniformization}, \S8.6, pp.~41--42~\hypertarget{use-21-39}{}\cite{work:anonymous-resolution-2026}).

A big isometric extension \(E=(Q,i)\) consists of a nonarchimedean
normed \(k\)-field \(Q\) satisfying all five large-field conditions
and an isometric \(k\)-embedding \(i:P\to Q\). Write \(i_*f\)
for the series obtained by applying \(i\) to each coefficient and
\(\widehat a=(a,0)\in Q^n\) for \(a\in Q^j\). Evaluation means the
unordered sum of monomial values.

\begin{lemma}[Full isometric Taylor realization at a descent level]
\leavevmode\label{lem:pff-block-isometry-point-realization}\BookResult{Full isometric Taylor realization at a descent level}
For any quotient kind \(\kappa\), let \(E=(Q,i)\) be a big isometric
extension and \(\sigma\) an isometric \(k\)-automorphism of \(Q\)
fixing \(i(Y.T.K')\) pointwise. There exist an isometric
\(k\)-automorphism \(g\) of \(Q\) and \(a\in Q^j\) such that
\[
\begin{aligned}
 |a_m|&<1,\qquad \operatorname{ev}_a(i_*Y.w_m)=0 &&(m<j),\\
 g(i(x))&=\operatorname{ev}_{\widehat a}(i_*Y.\operatorname{tay}_j(x))
        &&(x\in Y.KK_j),\\
 g(i(x))&=\sigma(i(x)) &&(x\in Y.K_j).
\end{aligned}
\]
The extension gives an ordinary isometry \(g\). Triviality on the graded field is a stronger condition.
\end{lemma}

\begin{theorem}[Isometric invariance of the block norm]
\leavevmode\label{thm:pff-block-isometry-invariance}\BookResult{Isometric invariance of the block norm}
Take \(\kappa=\mathrm{inv}\), a big isometric extension \(E=(Q,i)\)
and a tangent model \(S':\operatorname{TangentModelData}(p,i\circ\eta,t,j)\)
satisfying \(\operatorname{IsBaseChange}(Y.S,E,S')\).
For every isometric \(k\)-automorphism \(\sigma\) of \(Q\) fixing
\(i(Y.T.K')\) pointwise and every \(r\ge0\), \(c\in Q^r\),
\(h'\in(S'.M)^r\),
\[
 \operatorname{blockNorm}(S',j,0;(\sigma(c_s))_s,h')
 =\operatorname{blockNorm}(S',j,0;c,h').
\]
Here the block norm is the Gauss norm of the indicated finite linear
combination of fibre series at the specified base point. The tuple
may be empty or dependent.
\end{theorem}

\section{Four inputs}
We use all six conclusions of Taylor compatibility for every quotient
kind, translation invariance of the block norm over a perfect ground,
all three conclusions of the block and flag-hull norm comparison in
every kind, and both conclusions of uniqueness and displacement for
ring maps.

The uniqueness conclusion used below says that, on any normed field
of characteristic \(p\) with its given finite orthonormal
\(p\)-basis, a contractive unital map to any nonarchimedean normed
commutative ring is determined by its basis values among maps differing
from it by at most \(c|x|\) for one \(c<1\) and every
input \(x\). No uniform displacement constant is chosen separately
for each input. Orthonormality includes the full \(p\)-power
expansion, its coefficient-norm lower bounds and unit bounds on the
specified basis tuple.

For the field extension step we use Theorem~\ref{PFF-ISO}. In a
spherically complete algebraically closed ultrametric field \(Q\)
with all positive real values, an isometric embedding \(\varphi:M\to Q\)
of a subfield extends to an isometric automorphism when
\(\max(\aleph_0,\#M)<\#\widetilde Q\).
If \(\varphi(M)=M\), the same conclusion holds regardless of size
by Theorem~\ref{thm:residue-extension-criterion}.
For extension in maximal valued fields compare Kaplansky, Theorems~4--5~\hypertarget{use-21-254}{}\cite{Kap42}, and Poonen, \S4~\hypertarget{use-21-395}{}\cite{Poo93}. The particular extension criterion with the stated residue-cardinality hypothesis is the one used here.

\section{Proofs}

\begin{proof}[Proof of Lemma~\ref{lem:pff-block-isometry-point-realization}]
The anonymous resolution development uses radicial closeness to realize the restriction of \(\sigma\) by Taylor evaluation while killing the quotient coordinates (\emph{Resolution over \(F\)-finite fields}, \S7.7, p.~42~\cite{work:anonymous-resolution-2026}).
Write
\[
 N=Y.T.K',\qquad C=Y.K_j,\qquad D=Y.KK_j,
 \qquad L=Y.T.KK.
\]
Thus \(N\subseteq C\subseteq D\subseteq L\subseteq P\), using
\(L=D\vee\eta(K)\) for the inclusion \(D\subseteq L\).

\paragraph{The finite coefficient-field span and its exact norm.}
Let \(F_0=Y.P_0\). Denote by \(\mathcal B_j\) the ring
of bounded formal series in the \(j\) base variables over
\(F_0\), with its Gauss norm. Lifting a series from the base
variables to all \(n\) variables preserves every nonzero
coefficient and hence its Gauss norm. By \(Y.O_{\rm eq}\)
it belongs to \(Y.O\). Thus
\[
 v(f)=Y.\xi(\operatorname{baseToAll}(f)),\qquad f\in\mathcal B_j,
\]
is a unital ring map, and \(|v(f)|=\|f\|_{\rm G}\).
The ring properties are those of the given \(\xi\) and the
coefficient-preserving variable embedding. Write \(w_0=Y.w_0\).

We use the full finite basis and radicial approximation already in
\(Y.\mathrm{st}_0.\mathrm{quot}\). Choose the finite list
\(b^0_1,\ldots,b^0_d\in\mathcal B_j\), all of Gauss
norm at most one, such that every bounded \(f\) has an identity
\[
 f=\sum_{\ell=1}^d c_\ell(w_0)b^0_\ell,
 \qquad c_\ell\in\mathcal B_j,
\]
and for every such coefficient family
\begin{equation}\label{eq:block-isometry-quotient-orth}
 \|c_\ell\|_{\rm G}
 \le \left\|\sum_h c_h(w_0)b^0_h\right\|_{\rm G}.
\end{equation}
The list cannot be empty: the representation of the constant series
one would otherwise give \(1=0\). Also choose the specified
integer \(e\ge0\) and real \(c_0<1\) such that every
integral bounded \(f\) has an integral bounded \(g\) with
\begin{equation}\label{eq:block-isometry-radicial}
 \|f^{p^e}-g(w_0)\|_{\rm G}\le c_0.
\end{equation}
This uniform radicial approximation is one of the quotient hypotheses.

Every entry of \(w_0\) is integral and has zero constant term.
Its formal substitution into a bounded series is therefore defined,
is a ring operation, and does not increase Gauss norm. For each fixed
output exponent only finitely many input exponents contribute, because
all substituted series have positive total degree; each finite product
has coefficient norm at most one. These observations prove both the
coefficient bound and compatibility with sums and products directly.
Set
\[
 A_0=\{v(g(w_0)):g\in\mathcal B_j\}\subseteq N,
 \qquad b_\ell=v(b^0_\ell).
\]
The inclusion in \(N\) is exactly \(Y.K'_O\). The set
\(A_0\) is a subring, and \(|b_\ell|\le1\).
For coefficients \(a_\ell=v(c_\ell(w_0))\in A_0\),
the contractivity of substitution, equation
\eqref{eq:block-isometry-quotient-orth}, and the isometry of \(v\)
give
\begin{equation}\label{eq:block-isometry-A0-bound}
 |a_\ell|\le \|c_\ell\|_{\rm G}
 \le\left|\sum_h a_h b_h\right|.
\end{equation}
Different representations of the \(a_\ell\) cause no problem:
the displayed identity uses any chosen representatives and proves a
bound on their actual values.

The same bound holds for coefficients in the fraction field
\(\operatorname{Frac}(A_0)\subseteq P\). Indeed, multiply
all coefficients by the product of their finitely many nonzero
denominators; the products then lie in \(A_0\). Apply
\eqref{eq:block-isometry-A0-bound} and cancel the positive norm of
that common denominator.

We next extend it to every coefficient in the full \(N\), using
the exact approximation field \(Y.K'_{\rm imm}\).
For each nonzero \(c\in N\), that field gives a quotient
\(q\in\operatorname{Frac}(A_0)\) with
\(|c-q|<|c|\). Its denominator is nonzero: a zero denominator
would make the quotient zero and contradict this strict inequality.
For \(c=0\) choose \(q=0\). Given a finite family
\((c_\ell)\) which is not identically zero, put
\(M=\max_\ell|c_\ell|>0\), and make these choices for
all its entries. Then \(|q_\ell|=|c_\ell|\), the fraction-field
bound gives \(\left|\sum q_\ell b_\ell\right|\ge M\),
and
\[
 \left|\sum(c_\ell-q_\ell)b_\ell\right|<M.
\]
The last strict inequality uses finiteness of the list and
\(|b_\ell|\le1\). Adding a vector of smaller norm does not
change the norm of the larger one. Together with the upper ultrametric
bound, this proves
\begin{equation}\label{eq:block-isometry-full-orth}
 \left|\sum_\ell c_\ell b_\ell\right|
   =\max_\ell|c_\ell|\qquad(c_\ell\in N).
\end{equation}
The zero family satisfies the same formula.

Let \(V=\sum_\ell N b_\ell\subseteq P\). Every element
\(v(f)\) of the bounded base-series image lies in \(V\),
by its given finite representation. In particular \(1\in V\).
Products \(b_\ell b_h=v(b^0_\ell b^0_h)\) lie in \(V\),
so \(V\) is an \(N\)-algebra of finite dimension. For
nonzero \(x\in V\), multiplication by \(x\) is an
injective \(N\)-linear endomorphism of \(V\); finite
dimension makes it surjective. A preimage of one is the inverse of
\(x\). Thus \(V\) is a subfield. The original formula
\(Y.Kj_{\rm eq}\) says that \(C\) is generated by \(N\)
and precisely these bounded base-series images. It follows that
\(C\subseteq V\). Conversely each \(b_\ell\) belongs to
that generating set, so \(V\subseteq C\). Hence \(C=V\).

\paragraph{One displacement bound on the entire coefficient field.}
Put \(q_0=p^e>0\), \(c_+=\max(c_0,0)\), and
\(\rho=c_+^{1/q_0}\). Then \(0\le\rho<1\).
Apply \eqref{eq:block-isometry-radicial} to each \(b^0_\ell\).
It gives \(a_\ell\in A_0\subseteq N\) with
\(|b_\ell^{q_0}-a_\ell|\le c_+\).
The automorphism \(\sigma\) fixes \(i(a_\ell)\).
In characteristic \(p\),
\[
 (\sigma(i(b_\ell))-i(b_\ell))^{q_0}
 =\sigma(i(b_\ell^{q_0}-a_\ell))
       -i(b_\ell^{q_0}-a_\ell).
\]
Its norm is at most \(c_+\), since both \(i\) and
\(\sigma\) are isometries. Taking the nonnegative
\(q_0\)-th root gives
\(|\sigma(i(b_\ell))-i(b_\ell)|\le\rho\).
Every \(x\in C\) has the representation above with
\(|c_\ell|\le|x|\) by \eqref{eq:block-isometry-full-orth}.
Since \(\sigma\) fixes \(i(N)\), subtracting this finite
representation gives the single uniform bound
\begin{equation}\label{eq:block-isometry-C-close}
 \forall x\in C,\qquad
 |\sigma(i(x))-i(x)|\le\rho|x|.
\end{equation}
The same \(\rho<1\) works for every input; it is chosen before
any coordinate or field element.

\paragraph{Evaluation on the completed field.}
Let \(u_m=Y.u_{j,m}\in C\), and define
\[
 a_m=\sigma(i(u_m))-i(u_m)\qquad(m<j).
\]
The given orthonormal basis condition implies \(|u_m|\le1\),
so \(|a_m|\le\rho<1\). The target fields are complete by spherical
completeness.

Define the evaluation map
\[
 \psi:D\longrightarrow Q,\qquad
 \psi(x)=\operatorname{ev}_{\widehat a}(i_*Y.\operatorname{tay}_j(x)).
\]
Every coefficient in this series has norm at most \(|x|\),
and its monomial of total degree \(d\) after evaluation has norm
at most \(|x|\rho^d\). There are finitely many monomials
of bounded total degree, so the family is summable. The same estimate
on the doubly indexed product family allows regrouping by the sum of
the two exponent indices; it proves multiplicativity of evaluation.
Additivity follows from the same finite-tail estimate. Thus \(\psi\)
is a unital ring map. The original constant-coefficient field gives
\begin{equation}\label{eq:block-isometry-D-close}
 \forall x\in D,\qquad |\psi(x)-i(x)|\le\rho|x|.
\end{equation}
These conclusions include \(\rho=0\), when every nonconstant
evaluated monomial is zero. In particular \(\psi\) is isometric.

The original coordinate identities \(Y.uj_{\rm eq}\) and
\(Y.\varepsilon j_{\rm eq}\), applied to the same bounded
coordinate series, identify \(u_m\) with the \(m\)-th base
entry of \(Y.\varepsilon_j\). The field \(Y.\operatorname{tay}_{j,\varepsilon}\)
therefore yields \(\psi(u_m)=i(u_m)+a_m=\sigma(i(u_m))\).
On \(C\), both \(\psi\) and \(\sigma\circ i\) are
within \(\rho|x|\) of \(i(x)\), by
\eqref{eq:block-isometry-C-close} and
\eqref{eq:block-isometry-D-close}. Their difference has the same
bound, they agree on the full specified orthonormal \(p\)-basis
\(Y.u_j\), and \(\sigma\circ i\) is contractive.
Uniqueness for maps uniformly close on an orthonormal \(p\)-basis now applies with source field \(C\), target ring \(Q\), and constant
\(\rho<1\). Hence
\begin{equation}\label{eq:block-isometry-psi-C}
 \psi(x)=\sigma(i(x))\qquad(x\in C).
\end{equation}

\paragraph{Extending the evaluation.}
Isometry makes \(\widetilde P\to\widetilde Q\) injective.
Since \(D\subseteq L\) and \(L\) is small,
\[
 \max(\# i(D),\aleph_0)<\#\widetilde P\le\#\widetilde Q .
\]
The large field \(Q\) is spherically complete, algebraically closed
and has all positive real values. By Theorem~\ref{PFF-ISO},
\(i(x)\mapsto\psi(x)\) on \(i(D)\) extends to an isometric
automorphism \(g\) of \(Q\). On \(C\) we have \(g(i(x))=\sigma(i(x))\) for \(x\in C\),
by \eqref{eq:block-isometry-psi-C}.
Thus \(g\) fixes \(k\), since \(k\subseteq Y.T.P_0\subseteq N\subseteq C\)
and \(i,\sigma\) are \(k\)-linear.

\paragraph{Vanishing of the quotient coordinates.}
For these same \(a,g\), Taylor compatibility gives
\(\eta(Y.S.M)\subseteq D\). Put \(q_1=p^{Y.S.a}>0\).
The field \(Y.S.\mathrm{pow}_{\rm mem}\) implies
\(\eta(h)^{q_1}\in D\) for every \(h\in K\).
The set \(\{x\in P:x^{q_1}\in D\}\) is a subfield,
by Frobenius additivity, multiplicativity and inverse preservation.
It contains \(D\) and \(\eta(K)\), hence contains
\(L=D\vee\eta(K)\). For every \(x\in L\), therefore,
\eqref{eq:block-isometry-D-close} and the extension property give
\[
 |g(i(x))-i(x)|^{q_1}
   =|\psi(x^{q_1})-i(x^{q_1})|
   \le\rho|x|^{q_1}.
\]
With \(\delta=\rho^{1/q_1}\in[0,1)\), this is a uniform
bound \(\delta|x|\) on the whole \(L\).

For the original ambient orthonormal \(p\)-basis
\(\varepsilon=Y.T.\varepsilon\), indexed by
\(\operatorname{Fin}(n)\sqcup\operatorname{Fin}(0)\), set
\(b_\nu=g(i(\varepsilon_\nu))-i(\varepsilon_\nu)\).
Its entries have norm at most \(\delta<1\). Evaluation of the
given ambient Taylor map at \(b\) is a unital ring map on \(L\),
by the same coefficient and convergence argument above. It and
\(g\circ i\) are each within \(\delta|x|\) of \(i(x)\),
and they agree on \(\varepsilon\) by the exact ambient
Taylor-coordinate field. Apply the ring-map uniqueness
conclusion once more, with the original \(Y.T.\mathrm{opbK}\),
to obtain
\begin{equation}\label{eq:block-isometry-ambient-eval}
 g(i(x))=\operatorname{ev}_b(i_*Y.T.\operatorname{taylor}(x))
 \qquad(x\in L).
\end{equation}
The formula holds on the whole of \(L\) for the chosen point and isometry.

Write \(\mathfrak c=Y.c\) for the integral coordinate-change
series with zero constant terms. Apply compatibility of the two
Taylor maps under this substitution to each
\(\varepsilon_{j,l}\in D\subseteq L\). The defining Taylor
formula for \(\varepsilon_{j,l}\) gives
\[
 Y.T.\operatorname{taylor}(\varepsilon_{j,l})
       =C(\varepsilon_{j,l})+\mathfrak c_l.
\]
By \eqref{eq:block-isometry-ambient-eval}, the extension property
of \(g\), and the definition of \(\psi\),
\begin{equation}\label{eq:block-isometry-coordinate-change}
 \operatorname{ev}_b(i_*\mathfrak c_l)=\widehat a_l.
\end{equation}
Each original \(Y.T.u_m\) lies in \(N\subseteq C\).
Equation \eqref{eq:block-isometry-psi-C} and the hypothesis on
\(\sigma\) show that \(g\) fixes its image under \(i\).
The original identity
\(Y.T.\mathrm{st}_m=Y.T.\operatorname{taylor}(u_m)-C(u_m)\)
then gives
\[
 \operatorname{ev}_b(i_*Y.T.\mathrm{st}_m)=0.
\]

Finally evaluate
\(Y.T.\mathrm{st}_m=\operatorname{subst}_{\mathfrak c}
(\operatorname{baseToAll}(Y.w_m))\).
If \(s<1\) bounds all \(|b_\nu|\) and \(M\) bounds the coefficients
of \(Y.w_m\), both evaluations of the tail from degree \(d\) are
bounded by \(Ms^d\). Indeed substitution by an integral tuple
with zero constant terms preserves integrality and cannot lower
degree. Thus the finite substitution identity passes to the limit.
By \eqref{eq:block-isometry-coordinate-change} we obtain
\[
 0=\operatorname{ev}_{\widehat a}
       (i_*\operatorname{baseToAll}(Y.w_m))
   =\operatorname{ev}_a(i_*Y.w_m).
\]
This proves all five assertions with one tuple and one automorphism,
including empty base or fibre index sets.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-block-isometry-invariance}]
The factorization \(\sigma=g\circ\gamma\) comes from the same development (\S\S7.2, 7.7, pp.~36--37, 42~\cite{work:anonymous-resolution-2026}). Translation inside the block handles \(g\), and comparison with the flag-hull norm handles the factor \(\gamma=g^{-1}\circ\sigma\) that fixes the level field.
Fix a level of kind \(\mathrm{inv}\),
the given \(E,S'\), its exact base-change identity, and
\(\sigma\). Apply the preceding lemma to obtain \(a,g\).
Write \(\widehat a\) for the base tuple extended by zero.
The Taylor-compatibility conclusion identifies
\(Y.\operatorname{tay}_j(\eta h)\) with \(Y.S.\Phi(h)\)
for every original model-field element. The base-change identity
identifies that series, after coefficient mapping by \(i\),
with \(S'.\Phi(h')\) for the same element of \(K\).
The first base-change clause equates the two model fields as sets,
so this applies to every \(h'\in S'.M\). Consequently
\begin{equation}\label{eq:block-isometry-g-action}
 g(i(\eta(h')))=\operatorname{ev}_{\widehat a}(S'.\Phi(h')).
\end{equation}

Since \(a\) and zero are in the open unit polydisc and every
\(i_*Y.w_m\) has zero constant term, the preceding lemma gives
equal quotient-coordinate values at \(a\) and zero. The full
\(\mathrm{sepE}\) field of \(Y.\mathrm{st}\), for this
same \(E,S'\), therefore implies
\(\operatorname{SameBlock}(S',a,0)\). For kind
\(\mathrm{inv}\) this is exactly the original quotient relation,
not a weaker equality of base coordinates. In particular,
\begin{equation}\label{eq:block-isometry-same-block}
 B_a(d,h')=B_0(d,h')
 \quad\hbox{for every finite }d,h',
\end{equation}
where \(B_z=\operatorname{blockNorm}(S',j,z;\cdot,\cdot)\).

To apply block-translation invariance we verify the following hypotheses. The valuation, ground-field data,
nontriviality and thickness are the original ones in the valued
\(p\)-basis frame. The embedding \(i\circ\eta\)
preserves \(v\), because \(i\) is isometric. Its image is
small relative to the residue field of \(Q\): \(\eta(K)\)
lies in \(Y.T.KK\), the latter has the required smallness,
and the residue-field injection used in the preceding lemma preserves
the strict cardinal inequalities. The same \(t\) is a separating
basis by the full \(\mathrm{sep}\) field of the valued frame
and \(\operatorname{char}K=p\). The field \(Q\) has the
full large-field structure of \(E\); \(S'\) is exactly the
given tangent model. The tuple \(\widehat a\) is open,
\(g\) is a \(k\)-algebra isometry, and
\eqref{eq:block-isometry-g-action} is the entire action hypothesis.
Translation invariance with arbitrary coefficients in \(Q\) gives
\[
 B_a((g(d_s))_s,h')=B_0(d,h').
\]
Combining this with \eqref{eq:block-isometry-same-block} proves
\begin{equation}\label{eq:block-isometry-g-invariant}
 B_0((g(d_s))_s,h')=B_0(d,h')
 \qquad\hbox{for every finite family }d,h'.
\end{equation}

Set \(\gamma=g^{-1}\circ\sigma\). It is a
\(k\)-algebra isometry. For every \(x\in Y.K_j\),
the support lemma gives \(g(i(x))=\sigma(i(x))\), whence
\(\gamma(i(x))=i(x)\). The third conclusion of the block and flag-hull norm comparison therefore applies to this level of kind \(\mathrm{inv}\), to \(E,S'\) and to the specified base change. It gives
\[
 B_0((\gamma(c_s))_s,h')=B_0(c,h').
\]
Since \(g\circ\gamma=\sigma\), applying
\eqref{eq:block-isometry-g-invariant} to the tuple
\((\gamma(c_s))_s\) proves
\[
 B_0((\sigma(c_s))_s,h')
 =B_0((\gamma(c_s))_s,h')=B_0(c,h').
\]
\end{proof}

\section{The norm and span arguments in examples}
\paragraph{A complete valued-field example.}
Fix a prime \(p\), let \(u\) be transcendental over
\(\mathbb F_p\), and set
\[
 C=\mathbb F_p(u)((t)),\qquad
 s=u^p-t^{p-1}u,\qquad 0<|t|<1.
\]
The coefficient field has the trivial norm, and \(C\) has its
complete \(t\)-adic norm. Substitution
\(\sigma(u)=u+t\), \(\sigma(t)=t\) is an isometric field
automorphism. A nonzero rational coefficient \(r(u)\) becomes
a power series \(r(u+t)\) with constant term \(r(u)\) and
norm one: invert its nonzero constant denominator by the formal
geometric expansion. Substituting these into a Laurent series gives
a convergent sum because the \(t\)-orders tend to infinity.
The first nonzero coefficient is unchanged. This proves isometry and
the ring identities; substitution by \(u-t\) is the inverse.
In characteristic \(p\), \(\sigma(s)=s\).

Let \(N\) be the closed subfield generated by \(s,t\).
The embedding of \(\mathbb F_p(s)\) has trivial norm,
since the reduction of \(s\) is the transcendental element
\(u^p\). It extends to \(\mathbb F_p(s)((t))\), whose
complete image is \(N\). The list \(1,u,\ldots,u^{p-1}\)
is orthonormal over \(N\). After scaling a finite linear
combination by a power of \(t\), its leading residue is a
linear combination of these powers over \(\mathbb F_p(u^p)\).
Clearing rational denominators shows that distinct exponent classes
modulo \(p\) cannot cancel. The norm is therefore the maximum
coefficient norm.

The equation \(u^p-t^{p-1}u=s\) bounds \([N(u):N]\)
by \(p\), and the preceding independence makes it exactly
\(p\). This finite-dimensional space is complete by its maximum
coefficient norm, hence closed in \(C\). It contains
\(\mathbb F_p(u)(t)\), a dense subfield of \(C\),
so it is all of \(C\). For \(0\le a<p\),
\[
 |u^{ap}-s^a|\le |t|^{p-1},\qquad
 |\sigma(u^a)-u^a|\le |t|.
\]
Since \(\sigma\) fixes \(N\), the expansion gives
\(|\sigma(x)-x|\le |t|\,|x|\) for every \(x\in C\).
This example concerns only the norm and span argument.

\paragraph{Five limited failures of internal inferences.}
These examples refute only the specified shortcuts. They do not carry
all fields of a modified descent-level predicate.

A spanning list need not satisfy the coordinate norm bound. In any
trivially valued field, the list \((1,1)\) and coefficients
\((1,-1)\) give sum zero and maximum coefficient norm one.
Thus spanning alone cannot replace the original orthogonality data.

A non-strict relative approximation does not preserve the approximant's
norm. In a trivially valued field, \(c=1,q=0\) satisfies
\(|c-q|\le|c|\), but \(|q|\ne|c|\). The proof retains
the strict bound in the full \(K'_{\rm imm}\) field before
taking the finite maximum.

Bounded formal coefficients alone do not allow evaluation on the closed
unit boundary. Over any complete nonarchimedean normed field,
\(\sum_{n\ge0}Z^n\) at \(Z=1\) has summands of norm
one; the necessary condition that the summands tend to zero fails.
The tuple in the proof is open, with geometric tail bounds.

Agreement on the smaller fixed field alone is insufficient.
On trivially valued \(C=\mathbb F_4\), the isometries
\(g=\mathrm{id}\) and \(\sigma=\mathrm{Frob}_2\) agree on
\(N=\mathbb F_2\), but \(g^{-1}\sigma\) moves elements of \(C\).

Composition order matters. On the trivially valued field
\(\mathbb F_2(X,Y)\), let \(g\) exchange \(X,Y\)
and let \(\sigma(X)=X+Y,\sigma(Y)=Y\). Both are isometries.
The correct \(\gamma=g^{-1}\circ\sigma\) satisfies
\(g\circ\gamma=\sigma\). The reversed choice
\(\sigma\circ g^{-1}\) does not: composing it on the left
by \(g\) sends \(X\) to \(X\), whereas
\(\sigma(X)=X+Y\).

The auxiliary lemma supplies the isometry. The finite-basis
conditions and radicial approximation give the agreement on
\(Y.K_j\) required for the factorization.

\endgroup

\chapter{Conjugate points of a polydisc hull}\label{chapter:22}
\label{credit-434b1aa8c8112b}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

% GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\section{Bounded points and conjugate hull points}
Given a contractive character on the closed algebra generated by the function-field values, can we recover it by evaluation on the hull? A single isometry fixing the coefficient field suffices. After composing with this isometry, evaluation at one point of the closed unit polydisc gives the character on the entire algebra. This is the conjugacy construction of the anonymous AI-authored Lean development of 6--8 December (\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/OrthonormalFrames/TateFiniteness.lean}{\path{TateFiniteness.lean}}~\hypertarget{use-22-39}{}\cite{work:anonymous-resolution-2026}).

Let \(k\) be a perfect field of prime characteristic \(p\).
Let \(\eta:K\hookrightarrow P\) embed the extension \(K/k\) in
a nonarchimedean normed \(k\)-field. Fix a setting with hull \(T\)
of dimensions \(n,n',j,m\) as in Theorem~\ref{thm:pff-orthonormal-frame-extension}.
We use the ground approximation, large-field condition, both
orthonormal \(p\)-bases, virtual coordinates, Taylor and action fields,
hull and lift, with all their compatibility, primarity, cardinality,
closure and independence hypotheses.

Write \(N=T.K'\), \(C=T.KK\), and \(P_0=T.P_0\). Thus
\(P_0\subseteq N\subseteq C\subseteq P\),
\(\eta(K)\subseteq C\), \(N\) is spherically complete,
\(C\) is closed, and \(P_0\) has every positive real norm.
Write \(\tau=T.\mathrm{taylor}\) and
\(c=T.\mathrm{lift}\), and define the restricted-Taylor
expression, initially as a formal series, by
\[
 R_T(x)=\tau(x)\circ c\qquad(x\in C).
\]
Its variable set is \(\{1,\ldots,m\}\). The lift has integral
coefficients and zero constant terms, so this is formal substitution.
Put
\[
 A_T=\overline{\operatorname{Ring}(N\cup\eta(K))}\subseteq P,
\]
where \(\operatorname{Ring}\) is the generated unital subring and
the bar is closure in the original norm topology.

A \emph{big isometric extension} \(E=(Q,i)\) is an isometric
\(k\)-embedding \(i:P\to Q\) into a spherically complete,
algebraically closed nonarchimedean field realizing every positive
real norm. Its norm is trivial on \(k^\times\), and it contains an
uncountable family on which every nonzero polynomial over \(k\)
has norm one. Write \(i_*f\) for coefficientwise application of \(i\).

\begin{theorem}[Every bounded point is a conjugate hull point]
\leavevmode\label{thm:pff-bounded-conjugate-hull}\BookResult{Every bounded point is a conjugate hull point}
Put \(A=A_T\). Let \(i:P\to Q\) be a big isometric extension
and \(\chi:A\to Q\) a unital ring map satisfying
\[
 |\chi(y)|\leq |y|\quad(y\in A),\qquad
 \chi(y)=i(y)\quad(y\in A,\ y\in N).
\]
There are a \(k\)-algebra automorphism \(\sigma:Q\to Q\)
and a tuple \(z=(z_1,\ldots,z_m)\in Q^m\) such that
\[
 |\sigma(q)|=|q|\quad(q\in Q),\qquad
 \sigma(i(a))=i(a)\quad(a\in N),\qquad
 |z_\ell|\leq1\quad(1\leq\ell\leq m),
\]
and for every \(y\in A\subseteq C\),
\[
 \chi(y)=\sigma\!\left((i_*R_T(y))(z)\right).
\]
The series is restricted and the sum converges on the closed unit
polydisc. Empty tuples are allowed. No auxiliary flag, frame or
small point is required.
\end{theorem}

The restricted fibre Taylor map is isometric by Theorem~\ref{thm:pff-next-restriction-isometric}. Theorems~\ref{thm:pff-next-flag-basis} and~\ref{thm:pff-forall-orthonormal} give the normalized flag and its orthonormality estimate. They allow us to apply finite reduction over the hull (Theorem~\ref{thm:pff-finite-over-hull}) and to obtain a finite Tate span with bounded coefficients (Theorem~\ref{thm:pff-tate-span-of-flag-basis}). The graph construction of Section~\ref{sec:c6-pff-maximal-graphs} is used to extend the isometry.

\section{Representing the character by a hull point}

\begin{proof}[Proof of Theorem~\ref{thm:pff-bounded-conjugate-hull}]
Identify \(N\) with \(i(N)\) and put \(\mathcal A=A_T=A\).
All series coefficients in \(P\) pass to \(Q\) via \(i\).

Theorem~\ref{thm:pff-next-restriction-isometric} gives
\(\mathcal A\subseteq C\) and an isometric ring map
\[
 R:\mathcal A\longrightarrow P\langle Z_1,\ldots,Z_m\rangle,
 \qquad R(a)=R_T(a),
\]
which fixes \(N\) as constant series and satisfies \(R(\eta(h))=H(h)\)
for \(h\in K\).
The fields \(N,P,Q\) are spherically complete, hence complete.
The field \(N\) is nontrivially valued because it contains the
norm-surjective field \(P_0\).

\paragraph{A finite affinoid presentation of the closed ring.}
We use the affinoid presentation of Conrad, Theorem~1.1.5~\hypertarget{use-22-113}{}\cite{Con08}, and the dimension formula for integral extensions (Stacks Project, Tag~\StackTag{00OK}~\hypertarget{use-22-40}{}\cite{Stacks}).
Collect in \(S\subset K\) the finitely many elements occurring
in the coordinate expressions of \(H.\mathrm{coord}\) and the
independent tuple expressions of \(T.\mathrm{indep}\).
Apply Theorem~\ref{thm:pff-next-flag-basis} with empty initial
list. Its flag \((h,B)\) spans \(\eta(S)\) over \(N\).
By \(N\)-linearity of \(R\) the \(H(h_a)\) span the coordinates
over \(P\) and the same integral independent tuple over \(N\).
The coefficient inequality for the latter is unchanged. This
proves \(T.\operatorname{IsLarge}(h)\).

Put
\[
 x_a=\sum_{\ell<M}B_{a\ell}\eta(h_\ell),\qquad
 r_a=R(x_a)=\sum_{\ell<M}B_{a\ell}H(h_\ell).
\]
Both tuples are integral. Apply orthonormality and finite reduction
to this flag as above. Theorem~\ref{thm:pff-tate-span-of-flag-basis}
gives integral Gauss variables
\(w=(w_1,\ldots,w_m)\in\mathcal A^m\) and a fixed finite
family \(b_1,\ldots,b_s\in\mathcal A\), with \(|b_v|\le1\),
such that, for every \(a\in\mathcal A\),
\begin{equation}\label{eq:pff-bounded-tate-representation}
 a=\sum_{v=1}^s f_v(w)b_v,
 \qquad f_v\in N\langle W_1,\ldots,W_m\rangle,
 \qquad \|f_v\|_{\mathrm G}\le |a|.
\end{equation}

Evaluation on \(w\) embeds \(N\langle W\rangle\) isometrically
in \(\mathcal A\) by the polynomial Gauss identity and density.
By \eqref{eq:pff-bounded-tate-representation} this is a finite
extension and we have a surjection
\[
 N\langle W_1,\ldots,W_m,V_1,\ldots,V_s\rangle
       \longrightarrow\mathcal A,
 \qquad (W,V)\longmapsto(w,b).
\]
Evaluation is contractive and \(a\) lifts to
\(\sum_v f_v(W)V_v\) of norm at most \(|a|\), giving the original
norm as quotient norm. The kernel \(I\) is closed by continuity.
Thus \(\mathcal A\) is an \(N\)-affinoid domain, and dimension
invariance for the finite injection gives
\begin{equation}\label{eq:pff-bounded-affinoid-dimension}
 \dim\mathcal A=m.
\end{equation}
For \(m=0\) this simply says that \(\mathcal A\) is finite
over \(N\), hence a field.

\paragraph{Finiteness of the hull map after scalar extension.}
The scalar extension is the completed affinoid tensor product of Tate, \S4~\hypertarget{use-22-463}{}\cite{Tat71}, Bosch, G\"untzer and Remmert, \S6.1~\hypertarget{use-22-73}{}\cite{BGR84}, and Conrad, Lemma~1.1.5~\hypertarget{use-22-112}{}\cite{Conrad1999} and \S1.2~\cite{Con08}. We lift finiteness of the residue algebra by successive monic division, as in Bosch, G\"untzer and Remmert, \S6.3.5, Theorem~1~\cite{BGR84}.
Reducing the finite polynomial approximations for \((h,B)\)
kills the strict error. The fixed witnesses therefore span
\(\widetilde P[Z]\) over \(\widetilde P[\bar r_1,\ldots,\bar r_M]\).
Each \(Z_\ell\) is integral over this subalgebra. Lift the
coefficients in its monic equation to integral polynomials over
\(P\), obtaining
\[
 Q_\ell(U,Z_\ell)
  =Z_\ell^{d_\ell}
    +\sum_{t<d_\ell}a_{\ell t}(U)Z_\ell^t,
 \qquad d_\ell\ge1,
 \qquad \|Q_\ell(r,Z_\ell)\|_{\mathrm G}<1,
\]
with integral \(a_{\ell t}\). Choose \(0\le\rho<1\) bounding all
these errors. The bound persists under \(i\).

Over \(Q\) divide \(Z^J\) successively by the monic
\(Q_\ell(U,Z_\ell)\) with independent variables \(U\). Each
division uses only integral coefficients and leaves the other
\(Z\)-degrees unchanged or smaller. Quotients and remainders
therefore have norm at most one, and only \(Z^\beta\) with
\(0\le\beta_\ell<d_\ell\) remain. Multiplying by the coefficients
of \(f\in Q\langle Z\rangle\) and summing gives convergent series
\[
 f(Z)=\sum_\beta C_\beta(U)Z^\beta
       +\sum_\ell G_\ell(U,Z)Q_\ell(U,Z_\ell),
\]
where \(C_\beta\in Q\langle U\rangle\),
\(G_\ell\in Q\langle U,Z\rangle\), and their norms are
at most \(\|f\|_{\mathrm G}\).
Substitution \(U=r^i\) is contractive and leaves an error of norm
at most \(\rho\|f\|_{\rm G}\). Iterating on the error gives
corrections bounded by \(\rho^t\|f\|_{\rm G}\), summable in
\(Q\langle U\rangle\). Hence \(Q\langle Z\rangle\) is generated
by these \(Z^\beta\) over the image of \(U\mapsto r^i\), also
for \(m=0\) when the sole generator is \(1\).

Form the usual completed scalar extension
\[
 \mathcal A_Q
   =Q\langle W,V\rangle/IQ\langle W,V\rangle.
\]
The ideal is closed by the basic affinoid theorem, so this is the
affinoid scalar extension of the specified presentation. The images
\(i_*R(w)\), \(i_*R(b)\) are integral restricted series.
They define a \(Q\)-algebra map
\[
 q:\mathcal A_Q\longrightarrow\mathcal B:=Q\langle Z\rangle.
\]
Indeed \(R\) commutes with limits of polynomial truncations,
so the relations in \(I\) vanish and hence so does the extended
ideal. Each \(x_a\) has an integral lift by
\eqref{eq:pff-bounded-tate-representation}, so the map
\(Q\langle U\rangle\to\mathcal B\), \(U\mapsto r^i\), factors
through \(q\). Thus the same \(Z^\beta\) generate \(\mathcal B\)
over \(\mathcal A_Q\), proving finiteness of \(q\).
Its kernel \(J\) is prime since \(\mathcal B\) is a domain.

\paragraph{Components and their isometric conjugacy.}
The character need not lie on the component cut out by \(J\).
We show that we can move this component to one through the character.

Apply Conrad~\cite[Lemmas~1.1.5, 2.1.5, 3.4.1 and Theorem~3.4.2]{Conrad1999}.
Here \(N\) is complete and nontrivially valued, \(Q\) a complete
extension and \(\mathcal A\) an affinoid domain. Complete scalar
extension is faithfully flat, preserves finite modules and preserves
dimension equidimensionally in this case. Thus
\(\dim\mathcal A_Q=m\). Finiteness of \(q\) and dimension
invariance for the induced injection give
\[
 \dim(\mathcal A_Q/J)=\dim\mathcal B=m.
\]
So \(J\) is minimal, since any smaller prime would lengthen a
chain of length \(m\) above \(J\).

Choose a finite separable extension \(N_1/N\) over which all
components of \(\mathcal A\) are geometrically irreducible.
Enlarge it to a finite Galois extension; the property persists.
Embed \(N_1\) in the algebraically closed \(Q\) over the
specified copy of \(N\). The minimal primes of \(\mathcal A_Q\)
correspond to those of \(\mathcal A\otimes_N N_1\), because
these components remain irreducible after complete extension and
each new component belongs to a unique old one.

These primes form a single Galois orbit. Indeed, by flatness
and going down for the finite \'etale base change, they lie over
\((0)\) and correspond to the field factors of
\[
 \operatorname{Frac}(\mathcal A)\otimes_N N_1 .
\]
The invariant ring is \(\operatorname{Frac}(\mathcal A)\), since
the kernels of the fixed-vector equations commute with field
extension. Two or more orbits would give a nontrivial invariant
idempotent, impossible in a field.

Each \(N\)-automorphism of \(N_1\) is isometric by uniqueness of
the extending absolute value. Since its image is \(N_1\), the two
residue images coincide. Theorem~\ref{thm:residue-extension-criterion}
extends it to an isometric automorphism \(\sigma\) of the large
field \(Q\), fixing \(N\) and hence \(k\). Acting on coefficients
preserves restricted series by isometry and preserves the extended
ideal since its generators have coefficients in \(N\). The induced
semilinear automorphisms \(\sigma_*\) fix \(\mathcal A\) and act
transitively on the minimal primes of \(\mathcal A_Q\).

\paragraph{Lift the character and identify every value.}
We now use the prime-ideal and lying-over results of the Stacks Project, Tags~\StackTag{00GQ}, \StackTag{00GS} and \StackTag{00HS}~\cite{Stacks}.
Since \(\chi\) is contractive and fixes \(N\), the integral
presentation gives a \(Q\)-linear character
\[
 \chi_Q:\mathcal A_Q\longrightarrow Q,
 \qquad (W,V)\longmapsto(\chi(w),\chi(b)).
\]
The original relations vanish because contractivity makes
\(\chi\) continuous, hence compatible with their convergent
polynomial truncations. Choose a minimal prime
\(J'\subseteq\ker\chi_Q\). By transitivity choose the preceding
\(\sigma\) so that \(\sigma_*(J)=J'\).
Then
\[
 \tau=\sigma^{-1}\circ\chi_Q\circ\sigma_*
\]
is a \(Q\)-linear character of \(\mathcal A_Q\) annihilating
\(J\). Its scalar linearity follows by applying the three maps
to a scalar: they send it successively to \(\sigma(c)\),
\(\sigma(c)\), and \(c\).

The injection \(\mathcal A_Q/J\hookrightarrow\mathcal B\)
is finite and integral. Lying over gives a prime of \(\mathcal B\)
over the maximal kernel of the induced character \(\tau\).
Its residue is a finite domain over \(Q\). Multiplication by
a nonzero element is injective, hence surjective by finite
dimension. The nonzero qualification is implicit in the last
step of the proof of Stacks Project, Lemma 10.36.19, tag \StackTag{00GS}.
The residue is therefore a finite field extension of the
algebraically closed field \(Q\), and so is \(Q\). We obtain a \(Q\)-algebra character
\(\psi:\mathcal B\to Q\) extending \(\tau\).

Set \(z_\ell=\psi(Z_\ell)\). If \(|z_\ell|>1\), then
\(1-z_\ell^{-1}Z_\ell\) is a unit of \(\mathcal B\):
its inverse is the restricted geometric series. Its image under
\(\psi\) would be zero, a contradiction. Thus \(|z_\ell|\le1\).
For every \(f\in Q\langle Z\rangle\), the telescoping monomial
identity gives
\[
 f-f(z)=\sum_{\ell=1}^m(Z_\ell-z_\ell)g_\ell(Z),
 \qquad g_\ell\in Q\langle Z\rangle.
\]
For completeness, the divided-difference polynomial of each
monomial has norm at most one when \(|z_\ell|\le1\).
Multiplying by the coefficients of \(f\), which tend to zero,
and summing proves convergence in the Tate algebra and the
displayed identity. Applying the ring map \(\psi\) gives
\(\psi(f)=f(z)\), without presupposing continuity of this
abstract character. Empty variables give the same conclusion
because \(\mathcal B=Q\).

For an original \(a\in\mathcal A\), the coefficient action
\(\sigma_*\) fixes \(a\), and the hull map satisfies
\(q(a)=i_*R(a)\). Therefore
\[
 \sigma^{-1}(\chi(a))
   =\tau(a)=\psi(q(a))=(i_*R(a))(z).
\]
Applying \(\sigma\) proves the formula on all of \(\mathcal A\)
with the same \(\sigma,z\).
\end{proof}

\section{Controls of the argument}

The following six attacks specify precisely the intermediate
claims being modified. They are not represented as full
\(\operatorname{SettingWithHull}\) counterexamples.

\paragraph{Coordinate spanning alone does not give a finite map.}
Let \(F\) be any complete nontrivially valued field and choose
\(0<|a|<1\). Consider
\[
 F\langle U\rangle\longrightarrow F\langle Z\rangle,
 \qquad U\longmapsto aZ.
\]
The coordinate \(Z\) lies in the \(F\)-linear span of the
image tuple, and the image contains every polynomial in \(Z\).
Nevertheless the map is not finite. If it were finite, its
injectivity would make it integral, so lying over would give a
prime over \((U-1)\). But the image \(aZ-1\) is a unit,
with inverse given by a convergent geometric series. No such
prime exists. This refutes the proposed shortcut from coordinate
spanning to finiteness; the proof uses the finite reduction
and a uniform contraction instead.

\paragraph{A disconnected algebra does not have one conjugate component orbit.}
For a complete nontrivially valued field \(N\), take
\(D=N\times N\). After any complete extension \(Q/N\),
its scalar extension is \(Q\times Q\). Every coefficient
automorphism fixing \(N\) preserves the two idempotents
\((1,0)\) and \((0,1)\) separately. Thus its two components
are not exchanged by those automorphisms. Both projections are
contractive for the maximum norm, but a character on one factor
does not become the character on the other by coefficient
conjugacy. This is a complete failure of the component-transitivity
claim after replacing the domain assumption by an arbitrary
reduced affinoid algebra.

\paragraph{The point must be allowed on the closed boundary.}
In the elementary affinoid lifting problem, take
\(D=N\langle W\rangle\), its scalar-extension identification
with \(Q\langle Z\rangle\), \(W\mapsto Z\), and the
contractive character \(W\mapsto1\). If a representation
\(\chi(W)=\sigma(z)\) is required with \(|z|<1\), then
isometry gives \(|\sigma(z)|<1\), whereas \(|\chi(W)|=1\).
The representation at \(z=1\) satisfies the closed-unit conclusion.
Thus replacing the closed ball by its open interior fails even
in this one-variable affinoid case.

\paragraph{Fixation of the coefficient field is essential.}
Let \(N=\mathbb F_3((s))\) and
\(D=\mathbb F_9((s))\), with the compatible \(s\)-adic norms.
This is a finite affinoid domain over \(N\), of dimension zero.
Embed it isometrically in a complete algebraically closed extension
\(Q\). Let its hull map be the resulting constant-series
embedding and let \(\chi\) be induced by the isometric
automorphism of \(D\) fixing \(\mathbb F_9\) and taking
\(s\) to \(2s\). The map is contractive but does not fix
\(N\). In dimension zero the proposed conclusion would be
\(\chi(d)=\sigma(d)\) with \(\sigma\) fixing \(N\).
It fails at \(s\). This refutes the corresponding affinoid
lifting statement with the coefficient-fixation hypothesis deleted.

\paragraph{The inverse in the semilinear conjugation cannot be reversed.}
Let \(Q=\mathbb F_8\), let \(\sigma(c)=c^2\), and take
the \(Q\)-algebra \(D=Q\) and the identity character.
The coefficient action is \(\sigma_* =\sigma\).
Then \(\sigma^{-1}\circ\mathrm{id}\circ\sigma_*\) is
\(Q\)-linear, but \(\sigma\circ\mathrm{id}\circ\sigma_*\)
is \(c\mapsto c^4\), which is not \(Q\)-linear.
An element of degree three over \(\mathbb F_2\) witnesses
the failure. This is an exact algebraic counterexample to the
incorrect orientation, rather than a valuation-field model of
the whole target.

\paragraph{Individually small errors need not admit one strict bound.}
In an algebraically closed valued field choose \(0<|a|<1\)
and compatible square roots \(a^{1/2^t}\). Every norm
\(|a|^{1/2^t}\) is less than one, but their supremum is one.
Hence an infinite list of individual strict inequalities does
not provide a common contraction factor. The proof obtains its
factor from a finite list of monic coordinate relations before
iterating. The supremum assertion follows from
\(2^{-t}\to0\).

The proof treats the case of zero hull variables separately.

\section{Two details about affinoid base change}

The presentation and component calculation use the affinoid scalar-extension results of Tate and Conrad~\cite{p96-conrad-components,p96-conrad-approaches} and the dimension formula for integral extensions~\cite{p96-stacks-dimension}.

Two details of the arguments in \cite{p96-conrad-components}
merit clarification. On p.~7 in Lemma 1.1.5(1), the continuous
splitting of the inclusion is a left inverse. It remains a left
inverse on completed tensor products, giving injectivity.
On p.~26 in Lemma 3.4.1, the power of the ideal in the purely
inseparable case can be taken to be the Frobenius power. In fact
for a finite purely inseparable extension \(L/F\) with
\(L^q\subset F\), \(q=p^n\), and any affinoid \(F\)-algebra
\(D\), each \(f\in D\otimes_F L\) has \(f^q\in D\).
Thus for \(I\subset D\otimes_F L\) the ideal generated by all
\(f^q\), \(f\in I\), descends and has the same radical as \(I\).
The construction localizes, and the descended ideals agree
on overlaps by faithful flatness.

\par\begingroup\interlinepenalty=10000
Ordinary ideal powers would not give this descent uniformly
in the field extension. Take \(F=\mathbf F_p((t))\),
\(L=F(\alpha)\), \(\alpha^p=t\). For any proposed \(q=p^n\)
use the affinoid algebra \(D=F[x,y,z]/(x,y,z)^{q+1}\) and
\(I=(x+\alpha y,z)\) after extension. This closed subspace
contains the unique point. Projection of \(I^q\) onto the
coefficient pair of \(xz^{q-1},yz^{q-1}\) gives precisely
the line \(L(1,\alpha)\), by expanding the degree-\(q\)
generators. A descended ideal would project onto a subspace
defined over \(F\), which this line is not. This distinction
does not affect the component theorem.\par\endgroup

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{The point fixing a normal frame}\label{chapter:23}
\label{credit-fa92586bf99ee9}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

% GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\section{Taylor points fixing a frame}
Suppose a point \(e\) of the open Taylor polydisc fixes the prescribed ground values and frame coefficients and preserves the frame up to matrix distance one. We shall prove \(e=0\). The bounded extension of \hyperlink{book-ch:20}{Chapter~20} turns the fixed data into a character. The conjugate-point theorem of \hyperlink{book-ch:22}{Chapter~22} then puts it on the hull, where invariance of the block norm from \hyperlink{book-ch:21}{Chapter~21} applies.

Fix a perfect field \(k\) of characteristic a prime \(p\). Every
normed field below is nonarchimedean. We retain every hypothesis on the descent level and the ground frame.

For each \(\kappa\in\{\mathrm{top},\mathrm{inv},\mathrm{flat}\}\),
the full level quantifier ranges over
\(K,P,v,G_0,\eta,n,t,s,e',j,h_j,Y\), with the given field,
algebra and normed structures; \(\eta:K\to P\) is isometric for
\(v\); the entire valued \(p\)-basis frame condition holds;
\(s\le j\le n\); \(Y\) is a complete level of kind \(\kappa\);
and \(Y.s_F=s\), \(Y.e_F=e'\),
\(Y.T.\mathrm{an}.\mathrm{kap}=G_0.\mathrm{kap}\).
The indices \(s,e'\), their identifications and the representative maps are part of the given level.

\subsection{The exact fixed-frame conclusion}

The orthonormal flag of \(T\) comes with the finite list \(h\),
triangular matrix \(A\), normed list \(x\), additional list \(h_1\),
matrix \(a\), membership and relation conditions, coefficient norm
bounds, affine generation, the bounded
relation degree, the fraction-field condition, the Frobenius expansion
ring and the complete kernel presentation. All its fields are retained,
including \(A_{00}=1\).
The datum \(\operatorname{FrobeniusFiniteFrameDatum}(F)\) retains the
entire ground frame and all field, index, matrix, equation, reduced-ideal,
normality and dimension identities. The distance condition is the one used with these two frames in the anonymous author's \emph{Local uniformization}, \S8.5, p.~40~\hypertarget{use-23-39}{}\cite{work:anonymous-resolution-2026}.

For square matrices \(M_1,M_2\) over a normed field, distance at most one means
\[
 \forall a,l,\quad
 |(M_1M_2^{-1})_{al}|\le1
 \quad\hbox{and}\quad |(M_2M_1^{-1})_{al}|\le1.
\]
Thus either change of coordinates is bounded on the unit ball.

\begin{theorem}[A Taylor point fixing a normal frame is the origin]
\leavevmode\label{thm:fp2-final-frame-fixed-origin}\BookResult{A Taylor point fixing a normal frame is the origin}
For every complete level \(Y\) of kind \(\mathrm{inv}\),
every full orthonormal flag frame \(F\) of \(Y.T\), every full datum
\(D:\operatorname{FrobeniusFiniteFrameDatum}(F)\), every big
isometric extension \(E=(Q,i)\) of \(P\), every tuple
\(e\in Q^j\), and every ring map \(\phi:Y.T.K'\to Q\), suppose
all of the following original antecedents hold:
\begin{enumerate}
\item \(\forall m<j,\quad |e_m|<1\).
\item For every \(x\in Y.T.K'\),
      \(\phi(x)=\operatorname{evalTsum}_e(i_*Y.\mathrm{tay}'(x))\).
\item For every \(x\in Y.T.K'\) whose underlying element of \(P\)
      lies in \(\eta(Y.T.B_0)\), one has \(\phi(x)=i(x)\).
\item For every original pair of indices \(r,l\),
      \(\phi(\langle F.a_{rl},F.a\_\mathrm{mem}_{rl}\rangle)
      =i(F.a_{rl})\).
\item The two-sided matrix distance at radius one holds between
      \(i_*F.A\) and the matrix whose \((a,l)\)-entry is
      \(\phi(\langle F.A_{al},F.A\_\mathrm{mem}_{al}\rangle)\).
\end{enumerate}
Then \(e=0\).
\end{theorem}

\section{Exact inputs and their scope}

The rigidity argument comes from the anonymous Lean development of 6--8 December and its \emph{Resolution over \(F\)-finite fields}, \S\S7.2, 7.7, pp.~36--37, 42~\cite{work:anonymous-resolution-2026}. Taylor compatibility and base change first realize \(e\) by an ambient isometry. The bounded character and its conjugate hull point \(z\) then give a second isometry, \(\gamma=\sigma\circ g_z\). Translation invariance, isometric invariance, and equality of the block and hull norms identify the blocks in which separation forces \(e=0\).

% GPT-6 Astra (OpenAI), ChatGPT Pro mode.

To extend an isometric embedding \(\varphi:M\to Q\) of a subfield
we use Theorem~\ref{PFF-ISO}. Here \(Q\) is spherically complete
and algebraically closed with all positive real norms. We check
\(\max(\aleph_0,\#M)<\#\widetilde Q\) below. If \(\varphi(M)=M\),
Theorem~\ref{thm:residue-extension-criterion} also suffices.

The graded-trivial isometry used later comes from the translation hypothesis on the given hull. Its point-evaluation identity and its norm identity for all coefficient tuples hold at the same closed unit point.

\section{Proof}

\begin{proof}[Proof of Theorem~\ref{thm:fp2-final-frame-fixed-origin}]
Fix the level, the frame and the maps in the theorem, and put
\[
 T=Y.T,\qquad N=T.K',\qquad L=T.KK,
 \qquad \mathcal I=\operatorname{Fin}(n)\sqcup\operatorname{Fin}(0).
\]
Thus \(N\subset L\subset P\), and \(\eta(K)\subset L\).
We shall apply Theorem~\ref{thm:fp2-fixed-extends-bounded-hom}
to the flag \(F\) and its datum \(D\). Both \(P\) and \(Q\) are
large, hence complete.

\emph{Evaluation and an ordinary ambient isometry.}
Suppose the coefficients of \(f\) are bounded by \(M\) and
the evaluation tuple \(a\) by \(0\le r<1\). Terms of degree
at least \(d\) have norm at most \(Mr^d\), so the unordered
sum \(\operatorname{evalTsum}\) converges in \(Q\).
The same bound in total degree permits regrouping the double
series for a product. Thus evaluation is a ring map.

For an integral tuple of series \(b\) with zero constant terms,
\(\|\operatorname{ev}_a(i_*b)\|\le r\). Truncating \(f\)
through degree \(d\) changes either evaluation below by at
most \(Mr^{d+1}\), since substitution cannot lower total degree.
The polynomial identity therefore passes to the limit, giving
\begin{equation}\label{eq:fixed-evaluate-composition}
 \operatorname{ev}_a\bigl(i_*\operatorname{subst}(b,f)\bigr)
 =\operatorname{ev}_{(\operatorname{ev}_a(i_*b_m))_m}(i_*f).
\end{equation}

Surjectivity of \(T.\mathrm{st}\) gives
\(a\in Q^{\mathcal I}\), with every \(|a_i|<1\), such that
\begin{equation}\label{eq:fixed-st-a}
 \operatorname{ev}_a(i_*T.\mathrm{st}_m)=e_m\qquad(m<j).
\end{equation}
Choose \(0\le r_a<1\) bounding its finitely many coordinates;
take \(r_a=0\) if the index set is empty. The Taylor map
on \(L\) defines
\[
 \psi:L\longrightarrow Q,\qquad
 \psi(x)=\operatorname{ev}_a(i_*T.\mathrm{taylor}(x)).
\]
The coefficient bound in \(T\), the constant-coefficient identity,
and the evaluation rules prove that \(\psi\) is a unital ring map
and that
\begin{equation}\label{eq:fixed-psi-close}
 |\psi(x)-i(x)|\le r_a|x|\qquad(x\in L).
\end{equation}
Thus \(\psi\) is isometric by the strict ultrametric inequality.

On the perfect subfield \(T.P_0\), \(\psi=i\). Indeed the Taylor
series of every element there is a \(p^q\)-th power for every
\(q\). Its coefficient at \(I\ne0\) vanishes as soon as \(p^q>|I|\).
Its constant term is the element itself. In particular \(\psi\)
agrees with \(i\) on \(k\).

The isometry \(i\) induces a residue-field injection, so smallness
of \(L\) gives
\[
 \max(\#i(L),\aleph_0)<\#\widetilde P\le\#\widetilde Q .
\]
Apply Theorem~\ref{PFF-ISO} in the large field \(Q\) to
\(i(x)\mapsto\psi(x)\) on \(i(L)\). We obtain an isometric
\(k\)-automorphism \(g\) with
\begin{equation}\label{eq:fixed-g-evaluation}
 g(i(x))=\operatorname{ev}_a(i_*T.\mathrm{taylor}(x))
 \qquad(x\in L).
\end{equation}
At this stage we need only ordinary isometry.

\emph{The restriction of \(g\) and the bounded field point.}
Each \(T.u_m\) has norm at most one by the given orthonormal
\(p\)-basis condition. The formula
\(T.\mathrm{st}_m=T.\mathrm{taylor}(T.u_m)-C(T.u_m)\)
therefore makes \(T.\mathrm{st}\) an integral zero-constant tuple.
Apply \eqref{eq:fixed-evaluate-composition} to the exact identity
\(T.\mathrm{taylor}(x)=\operatorname{subst}(T.\mathrm{st},Y.\mathrm{tay}'(x))\)
for each \(x\in N\). Its outer series has coefficient
bound \(|x|\). By \eqref{eq:fixed-st-a} and the hypothesis on
\(\phi\), this proves
\begin{equation}\label{eq:fixed-g-phi}
 g(i(x))=\phi(x)\qquad(x\in N).
\end{equation}
Define the \(k\)-algebra field map
\[
 Q':K\longrightarrow Q,\qquad Q'(h)=g(i(\eta h)).
\]
Since \(\eta(T.B_0)\subseteq N\) is fixed by \(\phi\) in the
sense of the third hypothesis, we have
\begin{equation}\label{eq:fixed-Q-base}
 Q'(h)=i(\eta h)\qquad(h\in T.B_0).
\end{equation}
In particular this holds on the generators \(T.\mathrm{tb}_i\),
including each \(T.\mathrm{an}.s_{0,i}\). Thus by the defining
identity for \(\mathrm{al}\),
\[
 Q'(T.\mathrm{an}.s_{0,i})
 =i\bigl((T.\mathrm{an}.\mathrm{al}(T.\mathrm{an}.s_{0,i}):N):P\bigr).
\]

Choose \(0\le r_e<1\) bounding all the coordinates of \(e\),
with zero chosen in the empty case. The hypotheses on \(\phi\)
and the coefficient and constant terms of \(Y.\mathrm{tay}'\)
give the uniform estimate
\begin{equation}\label{eq:fixed-phi-close}
 |\phi(x)-i(x)|\le r_e|x|\qquad(x\in N).
\end{equation}
Write \(\alpha=T.\mathrm{an}.\mathrm{al}\), and let \(\rho_0<1\)
be the ground approximation bound. For every
\(c\in T.\mathrm{an}.\mathrm{kst}\), its \(\alpha(c)\) has
norm at most one and
\(|\eta c-\alpha(c)|\le\rho_0\). Inserting \(g(i\alpha(c))\),
then using isometry of \(g,i\), \eqref{eq:fixed-g-phi} and
\eqref{eq:fixed-phi-close}, proves
\begin{equation}\label{eq:fixed-Q-ground}
 |Q'(c)-i(\alpha(c))|\le\max(\rho_0,r_e)<1.
\end{equation}
This one bound works for every \(c\).
Applying \eqref{eq:fixed-g-phi} to the coefficients \(F.a_{rl}\in N\)
fixed by hypothesis, the frame relations give
\begin{equation}\label{eq:fixed-Q-relations}
 Q'(F.h_{1,r})=\sum_l i(F.a_{rl})Q'(F.h_l).
\end{equation}

Put \(A_1=i_*F.A,\ A_2=\phi_*F.A\), viewing the entries of
\(F.A\) in \(N\). As \(\phi\) is injective, \(A_2\) remains
lower triangular with nonzero diagonal. For \(v_l=Q'(F.h_l)\),
the identity \(F.x=F.A\,(\eta(F.h_l))_l\) and
\eqref{eq:fixed-g-phi} give
\[
 (A_2v)_a=g(i(F.x_a)),\qquad |(A_2v)_a|\le1.
\]
We use just one direction of the matrix distance bound.
Each entry of \(A_1A_2^{-1}\) has norm at most one. Hence
\(A_1v=(A_1A_2^{-1})(A_2v)\) gives
\begin{equation}\label{eq:fixed-Q-norm}
 \left|\sum_l i(F.A_{al})Q'(F.h_l)\right|\le1
 \qquad\hbox{for every original row }a.
\end{equation}

Write \(\mathcal A=\overline{N[\eta(K)]}\subseteq P\) for
the closed subring generated by \(N\) and \(\eta(K)\).
We have checked agreement on \(T.\mathrm{tb}\) and \(s_0\),
the uniform estimate \eqref{eq:fixed-Q-ground}, the relations
\eqref{eq:fixed-Q-relations} and the row bounds
\eqref{eq:fixed-Q-norm}. Thus Theorem~\ref{thm:fp2-fixed-extends-bounded-hom}
gives a unital ring map \(\chi:\mathcal A\to Q\) with
\begin{equation}\label{eq:fixed-chi}
 \begin{aligned}
 |\chi(y)|&\le |y| &&(y\in\mathcal A),\\
 \chi(y)&=i(y) &&(y\in\mathcal A,\ y\in N),\\
 \chi(y)&=Q'(h) &&(y\in\mathcal A,\ h\in K,\ y=\eta h).
 \end{aligned}
\end{equation}

\emph{The hull point and its coefficient action.}
By the first two lines of \eqref{eq:fixed-chi},
Theorem~\ref{thm:pff-bounded-conjugate-hull} gives an isometric
\(k\)-automorphism \(\sigma\) of \(Q\) fixing \(i(N)\) pointwise
and an integral \(z\in Q^{n-j}\). For \(y\in\mathcal A\)
represented by \(x\in L\),
\[
 \chi(y)=\sigma\left(
 \operatorname{ev}_z(i_*T.\mathrm{restrictTaylor}(x))\right).
\]
Apply this to \(\eta h\in\mathcal A\cap L\). The last line of
\eqref{eq:fixed-chi} and the hull lift identity give
\begin{equation}\label{eq:fixed-hull-point}
 Q'(h)=\sigma\left(
 \operatorname{ev}_z(i_*T.H.\mathrm{ex}(h))\right)
 \qquad(h\in K).
\end{equation}
The series here are restricted, so they converge even when
\(\|z\|=1\). Hull transport at the same \(z\) gives a
\(k\)-automorphism \(g_z\) of \(Q\) with
\begin{align}
 g_z(i(\eta h))&=\operatorname{ev}_z(i_*T.H.\mathrm{ex}(h)),
     \label{eq:fixed-gz-point}\\
 \left\|\sum_s g_z(c_s)i_*T.H.\mathrm{ex}(h_s)\right\|_G
 &=\left\|\sum_s c_s i_*T.H.\mathrm{ex}(h_s)\right\|_G
 \quad(r\in\mathbb N,\ c\in Q^r,\ h\in K^r).
     \label{eq:fixed-gz-norm}
\end{align}
The hull hypothesis gives \(|g_z(x)-x|<|x|\) for \(x\ne0\),
hence \(g_z\) is isometric. The composite
\(\gamma=\sigma\circ g_z\) is therefore an isometric
\(k\)-automorphism satisfying
\begin{equation}\label{eq:fixed-gamma-restriction}
 \gamma(i(\eta h))=Q'(h)=g(i(\eta h))\qquad(h\in K).
\end{equation}

\emph{Base change and translation of the block.}
Since \(\eta(K)\subseteq L\), it is small. The valued \(p\)-basis
hypotheses give nontriviality and thickness of \(v\), and
\(|\eta h|=v(h)\). Apply Theorem~\ref{thm:fp2-state-base-change}
to the large isometric extension \(i:P\to Q\). The resulting
tangent model \(S'\) for \((p,i\eta,t,j)\) satisfies
\begin{equation}\label{eq:fixed-base-change}
 S'.M=Y.S.M,\qquad
 S'.\Phi(h')=i_*Y.S.\Phi(h)
 \quad\hbox{whenever }(h':K)=h.
\end{equation}

Set
\[
 b_m=\operatorname{ev}_a(i_*Y.c_m),\qquad b'=(b_l)_{l<j}.
\]
Each \(Y.c_m\) is integral with zero constant term, so
\(\|b'\|\le\|b\|\le r_a<1\).
For \(h\in Y.S.M\), Taylor compatibility gives
\(\eta h\in Y.KKj\) and \(Y.\mathrm{tayj}(\eta h)=Y.S.\Phi(h)\).
Substitute \(Y.c\) in this last series, whose coefficients are
bounded by \(|\eta h|\). The coordinate-change identity,
\eqref{eq:fixed-evaluate-composition} and \eqref{eq:fixed-g-evaluation}
give
\[
 g(i(\eta h))=\operatorname{ev}_b(i_*Y.S.\Phi(h)).
\]
Using \eqref{eq:fixed-base-change} and \eqref{eq:fixed-gamma-restriction},
we get
\begin{equation}\label{eq:fixed-gamma-taylor}
 \gamma(i(\eta h'))=\operatorname{ev}_b(S'.\Phi(h'))
 \qquad(h'\in S'.M).
\end{equation}

The embedding \(i\eta\) still realizes \(v\), and the residue
injection preserves the required smallness. The \(p\)-basis
condition on \(t\) gives the separating basis required for block
translation.
Write \(B_u(c,h)=\operatorname{blockNorm}(S',j,u;c,h)\).
Block-translation invariance, for arbitrary coefficients of \(Q\), gives
\begin{equation}\label{eq:fixed-block-translation}
 B_{b'}(\gamma c,h)=B_0(c,h)
 \qquad(r\in\mathbb N,\ c\in Q^r,\ h\in(S'.M)^r).
\end{equation}

Now remove the change of coefficients. Since \(\sigma\) fixes \(i(N)\),
apply Theorem~\ref{thm:pff-block-isometry-invariance}, then use
the block and hull norm equality of Theorem~\ref{thm:fp2-block-norm-hull}
and \eqref{eq:fixed-gz-norm}.
\begin{align*}
 B_0(\gamma c,h)
 &=B_0(\sigma(g_zc),h)\\
 &=B_0(g_zc,h)\\
 &=\left\|\sum_s g_z(c_s)i_*T.H.\mathrm{ex}(h_s)\right\|_G\\
 &=\left\|\sum_s c_s i_*T.H.\mathrm{ex}(h_s)\right\|_G
 =B_0(c,h).
\end{align*}
In particular, applying this identity and
\eqref{eq:fixed-block-translation} to \(\gamma^{-1}c\) gives
\begin{equation}\label{eq:fixed-all-blocks-equal}
 B_{b'}(c,h)=B_0(c,h)\qquad\hbox{for every }r,c,h.
\end{equation}
Here the coefficients range over all of \(Q\) and the entries of
\(h\) may be dependent.

\emph{Base values.}
The condition \(\operatorname{SameBlock}\) also requires equality
of the base values. For \(l<j\) write \(t_l=t(l)\) using the
initial index inclusion. By the tangent model's base condition,
\(S'.\Phi(t_l)\) uses only the first \(j\) variables, and its
zeroth fibre coefficient is \(\operatorname{baseMap}(S',j,l)\). Thus
\[
 \operatorname{ev}_{b'}(\operatorname{baseMap}(S',j,l))
 =\operatorname{ev}_{b}(S'.\Phi(t_l))
 =\gamma(i(\eta t_l)).
\]
The first equality holds termwise. The \(t_l\) generate \(T.B_0\),
so \eqref{eq:fixed-gamma-restriction} and \eqref{eq:fixed-Q-base}
identify the last expression with \(i(\eta t_l)\). This is the
constant term of the base map. Since \(b',0\) lie in the open
polydisc, \eqref{eq:fixed-all-blocks-equal} now gives
\(\operatorname{SameBlock}(S',j,b',0)\).

The invariant-kind equivalence \(Y.\mathrm{st}.\mathrm{sepE}\)
for this \(E,S'\) now gives
\begin{equation}\label{eq:fixed-w-equal}
 \operatorname{ev}_{b'}(i_*Y.w_m)
 =\operatorname{ev}_{0}(i_*Y.w_m)=0\qquad(m<j).
\end{equation}
The last equality uses the zero constant term of \(Y.w_m\).
Finally,
\[
 T.\mathrm{st}_m
 =\operatorname{subst}(Y.c,\operatorname{baseToAll}(Y.w_m)).
\]
Its outer series is bounded by one, and its substitution tuple is
integral with zero constant terms. Equation
\eqref{eq:fixed-evaluate-composition}, followed by the same finite
base-index identification, therefore yields
\[
 e_m
 =\operatorname{ev}_a(i_*T.\mathrm{st}_m)
 =\operatorname{ev}_{b'}(i_*Y.w_m)=0.
\]
Thus \(e_m=0\) for all \(m<j\), proving \(e=0\) also for \(j=0\).
\end{proof}

\section{Five tests of intermediate implications}
The examples concern individual steps. They need not satisfy all
the hypotheses on a descent level and a normal frame.

\emph{The reverse distance direction alone.}
Work in \(\mathbb F_p((t))\), with \(0<|t|<1\). In dimension one
take \(A_1=(t^{-1})\), \(A_2=(1)\), and \(v=(1)\). Both matrices
are invertible and lower triangular. The reverse ratio
\(A_2A_1^{-1}=(t)\) is integral and \(|A_2v|=1\), but
\(|A_1v|=|t|^{-1}>1\). Thus that ratio bound alone does not give
the row norm needed in the proof. The forward ratio is
\(A_1A_2^{-1}\), exactly as used there. This example does not
remove a hypothesis from the whole fixed-frame theorem.

\emph{Testing only individual model vectors.}
In the same valued field, consider the two seminorm expressions on
pairs of coefficients
\[
 N(c_0,c_1)=|c_0+c_1(1+t)|,\qquad
 N_0(c_0,c_1)=|c_0+c_1|.
\]
Both take value one on each coordinate vector. On \((1,-1)\),
however, the first is \(|t|\) and the second is zero. Consequently
checking the norm of every vector in a displayed list cannot replace
the full coefficient-combination test. Dependent lists and cancellation
must be allowed in the norm identity.

\emph{Reversing the hull conjugation.}
On the field \(\mathbb F_2(X,Y)\), let
\(\sigma(X)=Y,\ \sigma(Y)=X\), and
\(g_z(X)=X+Y,\ g_z(Y)=Y\). Each is a field automorphism: the
first is an involution, and applying the second twice is the identity
in characteristic two. But
\[
 (\sigma\circ g_z)(X)=X+Y,
 \qquad (g_z\circ\sigma)(X)=Y.
\]
These rational functions are distinct, since \(X\ne0\). Thus the
composition order in the point equation cannot be reversed.

\emph{A bounded series at a closed boundary point.}
The series \(\sum_{n\ge0}Z^n\) has coefficients of norm one.
At \(Z=1\) every summand has norm one. A summable family in a
nonarchimedean normed field must have only finitely many terms of
norm at least any fixed positive threshold: this follows from the
Cauchy condition for finite partial sums by comparing sums differing
by one term. Hence this family is not summable. In contrast, the
series \(\sum_{n\ge0}t^nZ^n\) is restricted, and at every
\(|z|\le1\) its tails are bounded by \(|t|^d\). Completeness
therefore gives convergence there. The proof uses bounded series at
open points, and the explicitly restricted hull series at its closed
point \(z\), with these distinct conditions preserved.

\emph{Pointwise strict error does not give a single uniform bound.}
Let
\(R=\bigcup_{n\ge0}\mathbb F_p[t^{1/p^n}]\) inside the perfect
closure of \(\mathbb F_p(t)\), with the extension of a valuation
having \(0<|t|<1\). Compare the inclusion with Frobenius on this
ring. A nonconstant element \(f\) is a finite polynomial in some
\(t^{1/p^n}\). Its constant term lies in \(\mathbb F_p\), so it
cancels in \(f^p-f\); every remaining exponent is positive.
Thus \(|f^p-f|<1\) for each \(f\), including the constant case
where the difference is zero. For \(f_n=t^{1/p^n}\), the two terms
have distinct exponents and
\[
 |f_n^p-f_n|=|t|^{1/p^n}\longrightarrow1.
\]
No fixed \(r<1\) bounds all these errors on this ring. In the proof the one number \(\max(\rho_0,r_e)<1\) is chosen before the ground element.

\section{The ground of the fixed frame}
The conclusion holds for a perfect ground and requires no woundness
hypothesis. It uses the full level, hull, frame datum, and bounded-map
conditions, in particular Theorem~\ref{thm:fp2-fixed-extends-bounded-hom}.
\endgroup

\clearpage
\phantomsection\label{references}\hypertarget{paper-refs}{}
\pdfbookmark[0]{References}{references-list}
\chapter*{References}
\markboth{References}{References}
\noindent The chapter numbers after each entry link to the first citation in that chapter.
\begingroup\small
\let\chapter\BookSuppressedBibHeading

\endgroup
\end{document}